\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Gaston Floquet, Papers on Linear Differential Equations with Periodic Coefficients, 1883–1884. Original text with an AI translation into English},
pdfsubject={Floquet's papers of 1883 and 1884, from which Floquet theory comes: linear differential equations with periodic and with doubly periodic coefficients, the fundamental equation that belongs to a period, multipliers, periodic functions of the second kind, in French with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Gaston Floquet},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Floquet-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Floquet}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Floquet}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}

\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\UnitName{or}{1}{1\enspace Équations à coefficients périodiques}
\UnitName{or}{2}{2\enspace Coefficients doublement périodiques}
\UnitName{or}{3}{3\enspace Addition à un mémoire}
\UnitName{en}{1}{1\enspace Equations with periodic coefficients}
\UnitName{en}{2}{2\enspace Doubly periodic coefficients}
\UnitName{en}{3}{3\enspace Addition to a memoir}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Gaston Floquet}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1883 and 1884}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Gaston Floquet}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Papers on Linear Differential Equations with Periodic Coefficients\par}
\vskip 3.5mm
\noindent{\large\color{Ink}the source of Floquet theory\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large If the coefficients of a linear differential equation come back after a period, what do its solutions do? Floquet's answer of 1883 is that they are multiplied by constants, or are polynomials whose coefficients behave in this way. It is used today for the orbits of satellites as well as for electrons in crystals. Here are his two papers and an addition, in French and in English.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{French}
\ReadingChoice{en-1}{English translation}{AI translation of all three papers}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{en-1}{Periodic coefficients (1883)}\par\smallskip
\Go{en-2}{Doubly periodic coefficients (1884)}\par\smallskip
\Go{en-3}{Addition to a memoir (1884)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{1}{1}{Sur les équations différentielles linéaires à coefficients périodiques}{On Linear Differential Equations with Periodic Coefficients}{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (2) 12 (1883), pp.~47--88}
\URow{2}{2}{Sur les équations différentielles linéaires à coefficients doublement périodiques}{On Linear Differential Equations with Doubly Periodic Coefficients}{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (3) 1 (1884), pp.~181--238}
\URow{3}{3}{Addition à un mémoire sur les équations différentielles linéaires}{Addition to a Memoir on Linear Differential Equations}{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (3) 1 (1884), pp.~405--408}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Floquet-or-1,level=0]{AI-transcribed original text}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Équations à coefficients périodiques (1883)}
\Source{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (2) 12 (1883), pp.~47--88}
\PaperTitle{\NFolio{FL83}{47}SUR LES ÉQUATIONS DIFFÉRENTIELLES LINÉAIRES A COEFFICIENTS PÉRIODIQUES,}
\Center{\Name{Par} M. G. FLOQUET,}
\Center{PROFESSEUR A LA FACULTÉ DES SCIENCES DE NANCY.}
Je considère, dans ce travail, une équation différentielle linéaire homogène
\[P(y)=\frac{d^{m}y}{dx^{m}}+p_1\frac{d^{m-1}y}{dx^{m-1}}+p_2\frac{d^{m-2}y}{dx^{m-2}}+\ldots+p_m y=0,\]
à coefficients uniformes et périodiques, de même période \(\omega\), et dont l'intégrale générale est supposée uniforme.

J'étudie la forme analytique des solutions.

Si l'on faisait le changement de variable
\[e^{\frac{2\pi x\sqrt{-1}}{\omega}}=\xi,\]
on obtiendrait une transformée linéaire dont les coefficients seraient des fonctions uniformes de \(\xi\). De l'expression connue de ses intégrales, dans le domaine d'un point singulier, on pourrait conclure, en posant \(\xi=e^{\frac{2\pi x\sqrt{-1}}{\omega}}\), la forme des solutions de \(P(y)=0\).

Mais j'ai préféré aborder la question directement, sur l'équation \(P=0\) elle-même, d'autant plus que, pour suivre cette voie, il suffit de se reporter aux célèbres recherches de M. Fuchs, en adoptant une méthode identique à celle qui l'a guidé dans l'étude des intégrales autour d'un point singulier\Fn{\emph{Journal de Crelle}, t. 66.}.

\NFolio{FL83}{48}J'obtiens ainsi un système fondamental \(S\) de solutions, lié à une certaine équation algébrique \(\Delta=0\), analogue à l'équation fondamentale de M. Fuchs, et que j'appelle l'\emph{équation fondamentale relative à la période \(\omega\)}. Le premier membre \(\Delta\) est un déterminant de degré \(m\) par rapport à l'inconnue \(\varepsilon\). Les éléments du système \(S\) constituent autant de \emph{groupes} que l'équation fondamentale \(\Delta=0\) a de racines distinctes, et, en appliquant le procédé exposé dans un important Mémoire de M. Hamburger\Fn{\emph{Journal de Crelle}, t. 76.}, on peut facilement distinguer ces groupes en \emph{sous-groupes} indépendants les uns des autres.

J'arrive en particulier aux conclusions suivantes:

I. \emph{Soient \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) les racines distinctes de l'équation fondamentale \(\Delta=0\); soit \(\lambda_i\) l'ordre à partir duquel les déterminants mineurs de \(\Delta\) cessent d'être tous nuls pour \(\varepsilon=\varepsilon_i\):}

1° \emph{\(P=0\) admet comme intégrales distinctes \(\lambda_1+\lambda_2+\ldots+\lambda_n\) fonctions périodiques de seconde espèce, et n'en admet pas davantage;}

2° \emph{Il existe un système fondamental de solutions comprenant d'abord \(\lambda_1+\lambda_2+\ldots+\lambda_n\) fonctions périodiques de seconde espèce, puis \(m-(\lambda_1+\lambda_2+\ldots+\lambda_n)\) expressions qui affectent chacune la forme d'un polynôme entier en \(x\), ayant pour coefficients des fonctions périodiques de seconde espèce de même multiplicateur;}

3° \emph{Les multiplicateurs des fonctions périodiques qui figurent dans ce système fondamental soit comme éléments, soit comme coefficients dans les éléments sont égaux aux diverses racines \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) de l'équation fondamentale.}

II. \emph{Pour que \(P=0\) admette comme intégrales distinctes \(m\) fonctions périodiques de seconde espèce, il faut et il suffit que chaque racine de \(\Delta=0\) annule tous les déterminants mineurs de \(\Delta\) jusqu'à l'ordre égal au degré de multiplicité de cette racine exclusivement.}

Je dis qu'une fonction uniforme \(\mathcal{F}(x)\) est une fonction périodique \emph{de seconde espèce}, de période \(\omega\), lorque\Sic{1} l'on a
\[\mathcal{F}(x+\omega)=\varepsilon\mathcal{F}(x),\]
le \emph{multiplicateur} \(\varepsilon\) étant une constante. Si \(\varepsilon=1\), la fonction est périodique; elle est dite aussi périodique \emph{de première espèce}.

\NFolio{FL83}{49}\Head{\HeadMark{1-h14}{I. — Équation fondamentale}I. --- Équation fondamentale.}
\textbf{1.} Désignons par \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) \(m\) solutions distinctes de l'équation \(P=0\), choisies arbitrairement. Si l'on fait décrire à la variable un chemin quelconque allant du point \(x\) au point \(x+\omega\), les fonctions uniformes \(f(x)\) acquièrent en \(x+\omega\) des valeurs déterminées \(f_1(x+\omega)\), \(f_2(x+\omega)\), \(\ldots\), \(f_m(x+\omega)\), tandis que les coefficients périodiques de \(P=0\) reprennent leurs valeurs initiales \(p_1\), \(p_2\), \(\ldots\), \(p_m\). D'où je conclus que \(f_1(x+\omega)\), \(f_2(x+\omega)\), \(\ldots\), \(f_m(x+\omega)\) sont aussi des intégrales de \(P=0\), constituant un système évidemment fondamental. On a donc
\[\begin{array}{llll} f_1(x+\omega) & =A_{11}f_1(x) & +A_{12}f_2(x) & +\ldots+A_{1m}f_m(x), \\ f_2(x+\omega) & =A_{21}f_1(x) & +A_{22}f_2(x) & +\ldots+A_{2m}f_m(x), \\ \hdotsfor{4}, \\ f_m(x+\omega) & =A_{m1}f_1(x) & +A_{m2}f_2(x) & +\ldots+A_{mm}f_m(x), \end{array}\]
le déterminant des \(m^{2}\) constantes \(A\) étant différent de zéro.

Supposons que \(P=0\) admette comme intégrale une fonction périodique de seconde espèce \(F(x)\), de période \(\omega\), au multiplicateur \(\varepsilon\). On a nécessairement
\[F(x)=u_1f_1(x)+u_2f_2(x)+\ldots+u_mf_m(x),\]
les constantes \(u\) n'étant pas toutes nulles, et, par hypothèse,
\[F(x+\omega)=\varepsilon F(x),\]
c'est-à-dire
\[\begin{array}{rlll} & (A_{11}u_1 & +A_{21}u_2 & +\ldots+A_{m1}u_m)f_1(x) \\ + & (A_{12}u_1 & +A_{22}u_2 & +\ldots+A_{m2}'\Sic{2}u_m)f_2(x) \\ + & \hdotsfor{3} \\ + & (A_{1m}u_1 & +A_{2m}u_2 & +\ldots+A_{mm}u_m)f_m(x) \\ & \multicolumn{3}{l}{=\varepsilon[u_1f_1(x)+u_2f_2(x)+\ldots+u_mf_m(x)].} \end{array}\]
Or cette égalité exige que \(u_1\), \(u_2\), \(\ldots\), \(u_m\) et \(\varepsilon\) satisfassent aux \(m\) équations
\[\begin{array}{llll} (A_{11}-\varepsilon)u_1 & +A_{21}u_2 & +\ldots+A_{m1}u_m & =0, \\ A_{12}u_1 & +(A_{22}-\varepsilon)u_2 & +\ldots+A_{m2}u_m & =0, \\ \hdotsfor{4}, \\ A_{1m}u_1 & +A_{2m}u_2 & +\ldots+(A_{mm}-\varepsilon)u_m & =0, \end{array}\] \NFolio{FL83}{50}qui entraînent la suivante:
\[\Delta=\begin{vmatrix} A_{11}-\varepsilon & A_{12} & \ldots & A_{1m} \\ A_{21} & A_{22}-\varepsilon & \ldots & A_{2m} \\ \ldots & \ldots & \ldots & \ldots \\ A_{m1} & A_{m2} & \ldots & A_{mm}-\varepsilon \end{vmatrix}=0.\]

Cette équation \(\Delta=0\), de degré \(m\) en \(\varepsilon\), et qui n'a ni racines nulles, ni racines infinies, est ce que j'appellerai l'\emph{équation fondamentale relative à la période \(\omega\)}, ou simplement l'\emph{équation fondamentale.}

On peut dire alors que:

\emph{Toute intégrale périodique de seconde espèce, de période \(\omega\), a un multiplicateur qui est racine de l'équation fondamentale.}

Réciproquement, à une racine de l'équation fondamentale correspondent, par les équations du premier degré en \(u\), des systèmes de valeurs de \(u_1\), \(u_2\), \(\ldots\), \(u_m\) qui ne sont pas toutes nulles, et par suite des fonctions
\[u_1f_1(x)+u_2f_2(x)+\ldots+u_mf_m(x)\]
différentes de zéro, et périodiques de seconde espèce. Si en particulier l'équation \(\Delta=0\) admettait comme racine une racine de l'équation binôme \(\varepsilon^{k}-1=0\), on obtiendrait une intégrale possédant la période \(k\omega\).

\textbf{2.} \emph{Les racines de l'équation fondamentale sont indépendantes du choix du système fondamental.}

Pour le démontrer directement, considérons un autre système pareil \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_m(x)\), tel que
\[\begin{array}{llll} g_1(x+\omega) & =B_{11}g_1(x) & +B_{12}g_2(x) & +\ldots+B_{1m}g_m(x), \\ g_2(x+\omega) & =B_{21}g_1(x) & +B_{22}g_2(x) & +\ldots+B_{2m}g_m(x), \\ \hdotsfor{4}, \\ g_m(x+\omega) & =B_{m1}g_1(x) & +B_{m2}g_2(x) & +\ldots+B_{mm}g_m(x), \end{array}\]
le déterminant des \(m^{2}\) constantes \(B\) étant différent de zéro. L'équation \NFolio{FL83}{51}fondamentale, pour ce nouveau système, est
\[\Delta_1=\begin{vmatrix} B_{11}-\varepsilon & B_{12} & \ldots & B_{1m} \\ B_{21} & B_{22}-\varepsilon & \ldots & B_{2m} \\ \ldots & \ldots & \ldots & \ldots \\ B_{m1} & B_{m2} & \ldots & B_{mm}-\varepsilon \end{vmatrix}=0.\]

Je dis que les deux polynômes \(\Delta\) et \(\Delta_1\) sont égaux, quel que soit \(\varepsilon\).

Soient, en effet,
\[\begin{array}{llll} g_1(x) & =L_{11}f_1(x) & +L_{12}f_2(x) & +\ldots+L_{1m}f_m(x), \\ g_2(x) & =L_{21}f_1(x) & +L_{22}f_2(x) & +\ldots+L_{2m}f_m(x), \\ \hdotsfor{4}, \\ g_m(x) & =L_{m1}f_1(x) & +L_{m2}f_2(x) & +\ldots+L_{mm}f_m(x) \end{array}\]
les équations qui expriment linéairement les \(g(x)\) à l'aide des \(f(x)\), le déterminant \(\Delta_2\) des \(m^{2}\) constantes,\Sic{3} \(L\) n'étant pas nul. On obtient alors pour \(g_i(x+\omega)\) les deux expressions suivantes:
\[\begin{aligned} g_i(x+\omega)={}&(A_{11}L_{i1}+A_{21}L_{i2}+\ldots+A_{m1}L_{im})f_1(x)+\ldots \\ &+(A_{1m}L_{i1}+\ldots+A_{mm}L_{im})f_m(x), \\ g_i(x+\omega)={}&(B_{i1}L_{11}+B_{i2}L_{21}+\ldots+B_{im}L_{m1})f_1(x)+\ldots \\ &+(B_{i1}L_{1m}+\ldots+B_{im}L_{mm})f_m(x). \end{aligned}\]
Par suite, les coefficients de chaque fonction \(f(x)\) devant être égaux dans ces deux expressions, on a, pour les diverses valeurs de \(i\) et de \(j\),
\[\sum_{k=1}^{k=m}A_{kj}L_{ik}=\sum_{k=1}^{k=m}B_{ik}L_{kj}=C_{ij}.\]
Il résulte de là que les deux déterminants obtenus en multipliant le déterminant \(\Delta_2\) successivement par les déterminants \(\Delta\) et \(\Delta_1\) ont leurs éléments égaux chacun à chacun, et se confondent tous deux avec le déterminant
\[\begin{vmatrix} C_{11}-L_{11}\varepsilon & C_{12}-L_{12}\varepsilon & \ldots & C_{1m}-L_{1m}\varepsilon \\ C_{21}-L_{21}\varepsilon & C_{22}-L_{22}\varepsilon & \ldots & C_{2m}-L_{2m}\varepsilon \\ \ldots & \ldots & \ldots & \ldots \\ C_{m1}-L_{m1}\varepsilon & C_{m2}-L_{m2}\varepsilon & \ldots & C_{mm}-L_{mm}\varepsilon \end{vmatrix}.\]
On a donc\Sic{4} \NFolio{FL83}{52}et, comme \(\Delta_2\) n'est pas nul, les deux polynômes \(\Delta\) et \(\Delta_1\) sont égaux quel que soit \(\varepsilon\).

La démonstration précédente est de M. Hamburger, qui l'a appliquée à l'équation fondamentale de M. Fuchs. M. Hamburger prouve, en outre\Fn{\emph{Journal de Crelle}, t. 76, p. 115, 116 et 117.}, que:

\emph{Si, pour une valeur de \(\varepsilon\), tous les déterminants mineurs jusqu'à l'ordre \(\lambda-1\) sont nuls dans \(\Delta\), sans que tous ceux d'ordre \(\lambda\) le soient, il en est de même dans le déterminant \(\Delta_1\).}

\Head{\HeadMark{1-h27}{II. — Système fondamental S. — Groupes d’intégrales}II. --- Système fondamental S. --- Groupes d'intégrales.}
\textbf{3.} Supposant d'abord les racines de l'équation fondamentale toutes différentes entre elles, je les désigne par \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\). J'en déduis (n° \textbf{1}), par l'intermédiaire des équations en \(u\), \(m\) intégrales périodiques de seconde espèce \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_m(x)\), de période \(\omega\), aux multiplicateurs respectifs \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\). Ces \(m\) fonctions uniformes constituent un système fondamental; car, s'il existait entre elles une relation à coefficients constants de la forme
\[C_1F_1(x)+C_2F_2(x)+\ldots+C_mF_m(x)=0,\]
on en conclurait, en changeant \(x\) en \(x+\omega\) \(m-1\) fois de suite,
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ \varepsilon_1 & \varepsilon_2 & \ldots & \varepsilon_m \\ \varepsilon_1^{2} & \varepsilon_2^{2} & \ldots & \varepsilon_2^{m}\Sic{5} \\ \ldots & \ldots & \ldots & \ldots \\ \varepsilon_1^{m-1} & \varepsilon_2^{m-1} & \ldots & \varepsilon_m^{m-1} \end{vmatrix}=0,\]
ce qui est impossible. Donc:

\emph{Si l'équation fondamentale n'a que des racines simples, \(P=0\) admet comme intégrales distinctes \(m\) fonctions périodiques de seconde espèce, de période \(\omega\) et ayant pour multiplicateurs ces racines.}

\textbf{4.} Considérant maintenant le cas des racines multiples, je désigne par \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) les racines distinctes de l'équation fondamentale, et par \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) leurs ordres de multiplicité respectifs.

\NFolio{FL83}{53}Envisageons d'abord la racine \(\varepsilon_1\).

J'en déduis (n° \textbf{1}), à l'aide des équations en \(u\), une intégrale périodique de seconde espèce \(F_1'(x)\), de période \(\omega\), et de multiplicateur \(\varepsilon_1\), ce qui est toujours possible. Remarquant ensuite que les valeurs des \(m\) constantes \(u\), qui figurent dans
\[F_1'(x)=u_1f_1(x)+u_2f_2(x)+\ldots+u_mf_m(x),\]
ne sont pas toutes nulles, je suppose, par exemple, la valeur de \(u_1\) différente de zéro, et j'observe que dans cette hypothèse le système des intégrales \(F_1'(x)\), \(f_2(x)\), \(f_3(x)\), \(\ldots\), \(f_m(x)\) est aussi fondamental. Je le substitue au système primitif \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\).

Cela posé, soient
\[\begin{array}{llll} F_1'(x+\omega) & =\varepsilon_1F_1'(x), & & \\ f_2(x+\omega) & =B_{21}F_1'(x) & +B_{22}f_2(x) & +\ldots+B_{2m}f_m(x), \\ f_3(x+\omega) & =B_{31}F_1'(x) & +B_{32}f_2(x) & +\ldots+B_{3m}f_m(x), \\ \hdotsfor{4} \\ f_m(x+\omega) & =B_{m1}F_1'(x) & +B_{m2}f_2(x) & +\ldots+B_{mm}f_m(x). \end{array}\]
L'équation
\[\begin{vmatrix} \varepsilon_1-\varepsilon & 0 & \ldots & 0 \\ B_{21} & B_{22}-\varepsilon & \ldots & B_{2m} \\ \ldots & \ldots & \ldots & \ldots \\ B_{m1} & B_{m2} & \ldots & B_{mm}-\varepsilon \end{vmatrix}=0\]
a les mêmes racines (n° \textbf{2}) que l'équation \(\Delta=0\). Par conséquent, l'équation
\[\begin{vmatrix} B_{22}-\varepsilon & \ldots & B_{2m} \\ \ldots & \ldots & \ldots \\ B_{m2} & \ldots & B_{mm}-\varepsilon \end{vmatrix}=0\]
admet encore la racine \(\varepsilon_1\). Il en résulte que, si \(u_2'\), \(u_3'\), \(\ldots\), \(u_m'\) désignent un ensemble de solutions des équations
\[\begin{array}{lll} (B_{22}-\varepsilon_1)u_2 & +\ldots+B_{m2}u_m & =0, \\ \hdotsfor{3} \\ B_{2m}u_2 & +\ldots+(B_{mm}-\varepsilon_1)u_m & =0, \end{array}\]
on pourra supposer que les \(m-1\) constantes \(u'\) ne sont pas toutes \NFolio{FL83}{54}nulles. Si donc on pose
\[F_2'(x)=u_2'f_2(x)+u_3'f_3(x)+\ldots+u_m'f_m(x),\]
l'intégrale \(F_2'(x)\) n'est pas identiquement nulle et satisfait, en outre, à la condition
\[F_2'(x+\omega)=\varepsilon_{21}F_1'(x)+\varepsilon_1F_2'(x),\]
comme on le vérifie aisément. La notation \(\varepsilon_{21}\) désigne la constante
\[B_{21}u_2'+B_{31}u_3'+\ldots+B_{m1}u_m',\]
qui, d'ailleurs, peut être zéro. Supposant, par exemple, \(u_2'\) différent de zéro, je substitue au système \(F_1'(x)\), \(f_2(x)\), \(f_3(x)\), \(\ldots\), \(f_m(x)\) le système \(F_1'(x)\), \(F_2'(x)\), \(f_3(x)\), \(\ldots\), \(f_m(x)\), qui est aussi fondamental.

Raisonnant sur ce nouveau système comme sur le précédent, j'obtiendrai une intégrale \(F_3'(x)\) satisfaisant à la condition
\[F_3'(x+\omega)=\varepsilon_{31}F_1'(x)+\varepsilon_{32}F_2'(x)+\varepsilon_1F_3'(x),\]
\(\varepsilon_{31}\) et \(\varepsilon_{32}\) désignant des constantes qui peuvent être nulles. Puis je remplacerai le système employé par le système
\[F_1'(x), F_2'(x), F_3'(x), f_4(x), \ldots, f_m(x),\]
qui pourra aussi être regardé comme fondamental.

En continuant de la sorte, j'arriverai au système
\[F_1'(x), F_2'(x), \ldots, F_{\mu_1}'(x), f_{\mu_1+1}(x), \ldots, f_m(x).\]

Ayant ainsi déduit de la racine \(\varepsilon_1\) les \(\mu_1\) intégrales \(F'(x)\), on traitera de même la racine \(\varepsilon_2\). On en déduira les \(\mu_2\) intégrales \(F_1''(x)\), \(F_2''(x)\), \(\ldots\), \(F_{\mu_2}''(x)\), et l'on arrivera au système fondamental
\[F_1'(x), F_2'(x), \ldots, F_{\mu_1}'(x), F_1''(x), F_2''(x), \ldots, F_{\mu_2}''(x), f_{\mu_1+\mu_2+1}(x), \ldots, f_m(x).\]

On répétera le même raisonnement successivement pour chacune des autres racines \(\varepsilon_3\), \(\varepsilon_4\), \(\ldots\), \(\varepsilon_n\). Finalement, on aura un système fondamental d'intégrales composé de \(n\) \emph{groupes}, analogues au groupe \(F'(x)\).

D'où cette proposition:

\emph{Soit \(n\) le nombre des racines distinctes \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) de l'équation fondamentale; soient \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) leurs ordres de multiplicité, tels que} \NFolio{FL83}{55}\emph{\(\mu_1+\mu_2+\ldots+\mu_n=m\); il existe un système fondamental de solutions se partageant en \(n\) groupes, correspondant respectivement à ces racines, et les \(\mu\) éléments qui constituent le groupe répondant à la racine \(\varepsilon\), d'ordre \(\mu\), jouissent des propriétés suivantes:}
\[\begin{array}{l} F_1(x+\omega)=\varepsilon F_1(x), \\ F_2(x+\omega)=\varepsilon_{21}F_1(x)+\varepsilon F_2(x), \\ F_3(x+\omega)=\varepsilon_{31}F_1(x)+\varepsilon_{32}F_2(x)+\varepsilon F_3(x), \\ \hdotsfor{1}, \\ F_\mu(x+\omega)=\varepsilon_{\mu 1}F_1(x)+\varepsilon_{\mu 2}F_2(x)+\ldots+\varepsilon_{\mu,\mu-1}F_{\mu-1}(x)+\varepsilon F_\mu(x). \end{array}\]

D'après cela, le premier élément de chaque groupe est une fonction périodique de seconde espèce. Il peut exister d'ailleurs, dans un même groupe, plusieurs éléments de cette nature, car les constantes \(\varepsilon\) affectées d'indices peuvent être nulles. Donc:

\emph{Si \(n\) est le nombre des racines distinctes de l'équation fondamentale, \(P=0\) admet comme intégrales linéairement indépendantes au moins \(n\) fonctions périodiques de seconde espèce, de période \(\omega\) et ayant pour multiplicateurs ces racines.}

Et, par conséquent:

\emph{L'équation \(P=0\) admet toujours comme intégrale au moins une fonction périodique de seconde espèce.}

\textbf{5.} Que l'équation fondamentale ait ou n'ait pas de racines multiples, on vient d'obtenir dans tous les cas \(m\) intégrales distinctes, se comportant d'une manière simple quand on y change \(x\) en \(x+\omega\). Je désignerai dorénavant par la lettre \(S\) ce système fondamental particulier, et par \(\Phi_1\), \(\Phi_2\), \(\ldots\), \(\Phi_n\) les différents groupes, corrélatifs des racines \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\), auxquels il donne lieu.

Il faut remarquer que, lorsque, dans le système \(S\), on remplace une quelconque des intégrales \(F_i(x)\) par une combinaison linéaire
\[C_1F_1(x)+C_2F_2(x)+\ldots+C_iF_i(x)\]
de cette intégrale et de celles qui la précèdent dans le groupe \(\Phi\) auquel elle appartient, si \(C_i\) n'est pas nul, le système total ne cesse pas d'être fondamental, et, de plus, les propriétés du groupe \(\Phi\) sont conservées.

\NFolio{FL83}{56}Observons encore que l'on calcule aisément \(F_1(x+k\omega)\), \(F_2(x+k\omega)\), \(\ldots\), \(F_\mu(x+k\omega)\), \(k\) désignant un nombre entier. On trouve successivement
\[\begin{array}{l} F_1(x+k\omega)=\varepsilon^{k}F_1(x), \\ F_2(x+k\omega)=\varepsilon^{k}\left[k\frac{\varepsilon_{21}}{\varepsilon}F_1(x)+F_2(x)\right], \\ F_3(x+k\omega)=\varepsilon^{k}\left\{\left[\frac{k(k-1)}{1.2}\frac{\varepsilon_{32}\varepsilon_{21}}{\varepsilon^{2}}+\frac{k}{1}\frac{\varepsilon_{31}}{\varepsilon}\right]F_1(x)+\frac{k}{1}\frac{\varepsilon_{32}}{\varepsilon}F_2(x)+F_3(x)\Big]\right\}\Sic{6}, \\ F_4(x+k\omega)=\varepsilon^{k}\left\{\left[\frac{k(k-1)(k-2)}{1.2.3}\frac{\varepsilon_{43}\varepsilon_{32}\varepsilon_{21}}{\varepsilon^{3}}+\frac{k(k-1)}{1.2}\frac{\varepsilon_{43}\varepsilon_{31}+\varepsilon_{42}\varepsilon_{21}}{\varepsilon^{2}}+\frac{k}{1}\frac{\varepsilon_{41}}{\varepsilon}\right]F_1(x)\right. \\ \qquad\qquad\left.+\left[\frac{k(k-1)}{1.2}\frac{\varepsilon_{43}\varepsilon_{32}}{\varepsilon^{2}}+\frac{k}{1}\frac{\varepsilon_{42}}{\varepsilon}\right]F_2(x)+\frac{k}{1}\frac{\varepsilon_{43}}{\varepsilon}F_3(x)+F_4(x)\right\}, \\ \hdotsfor{1}, \\ F_i(x+k\omega)=\varepsilon^{k}[k_{i-1}F_1(x)+k_{i-2}F_2(x)+\ldots+k_jF_{i-j}(x)+\ldots+k_1F_{i-1}(x)+F_i(x)], \end{array}\]
les quantités \(k_{i-1}\), \(k_{i-2}\), \(\ldots\), \(k_1\) étant des polynômes en \(k\), de degrés respectifs \(i-1\), \(i-2\), \(\ldots\), \(1\), et sans termes indépendants de \(k\). Les coefficients des puissances de \(k\) dans ces polynômes sont toujours finis; ils peuvent être nuls. Ces formules seront utiles plus loin.

\textbf{6.} La façon simple dont se comportent les éléments du système \(S\) qui composent un groupe \(\Phi\), lorsqu'on y change \(x\) en \(x+\omega\), va nous permettre d'obtenir leur forme analytique.

Soient \(\mu\) fonctions uniformes \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_\mu(x)\), possédant les propriétés suivantes:
\[\begin{array}{l} F_1(x+\omega)=\varepsilon F_1(x), \\ F_2(x+\omega)=\varepsilon_{21}F_1(x)+\varepsilon F_2(x), \\ F_3(x+\omega)=\varepsilon_{31}F_1(x)+\varepsilon_{32}F_2(x)+\varepsilon F_3(x), \\ \hdotsfor{1}, \\ F_\mu(x+\omega)=\varepsilon_{\mu 1}F_1(x)+\varepsilon_{\mu 2}F_2(x)+\ldots+\varepsilon_{\mu,\mu-1}F_{\mu-1}(x)+\varepsilon F_\mu(x). \end{array}\]

La première est périodique de seconde espèce.

Considérons la seconde. On a
\[\frac{F_2(x+\omega)}{F_1(x+\omega)}=\frac{F_2(x)}{F_1(x)}+\frac{\varepsilon_{21}}{\varepsilon},\] \NFolio{FL83}{57}de sorte que la fonction uniforme
\[\frac{F_2(x)}{F_1(x)}-\frac{\varepsilon_{21}}{\omega\varepsilon}x\]
ne changera pas par le changement de \(x\) en \(x+\omega\). Je peux donc écrire
\[\frac{F_2(x)}{F_1(x)}-\frac{\varepsilon_{21}}{\omega\varepsilon}x=\theta(x),\]
\(\theta(x)\) désignant une fonction périodique. En posant alors
\[F_1(x)\theta(x)=\varphi_{21}(x),\quad \frac{\varepsilon_{21}}{\omega\varepsilon}F_1(x)=\varphi_{22}(x),\]
on aura
\[F_2(x)=\varphi_{21}(x)+x\varphi_{22}(x),\]
\(\varphi_{21}(x)\) et \(\varphi_{22}(x)\) étant des fonctions uniformes, périodiques de seconde espèce, de période \(\omega\) et de multiplicateur \(\varepsilon\), \(\varphi_{22}(x)\) ne différant de \(F_1(x)\) que par un facteur constant.

Si l'on passe à la troisième fonction \(F_3(x)\), on a
\[\frac{F_3(x+\omega)}{F_1(x+\omega)}=\frac{F_3(x)}{F_1(x)}+\frac{\varepsilon_{32}}{\varepsilon}\frac{F_2(x)}{F_1(x)}+\frac{\varepsilon_{31}}{\varepsilon},\]
c'est-à-dire
\[\frac{F_3(x+\omega)}{F_1(x+\omega)}=\frac{F_3(x)}{F_1(x)}+\frac{\varepsilon_{31}}{\varepsilon}\Sic{7}\left[\frac{\varepsilon_{21}}{\omega\varepsilon}x+\frac{\varphi_{21}(x)}{F_1(x)}\right]+\frac{\varepsilon_{31}}{\varepsilon}.\]
On en conclura la périodicité de la fonction
\[\frac{F_3(x)}{F_1(x)}-x\left[\frac{\varepsilon_{32}}{\omega\varepsilon}\frac{\varphi_{21}(x)}{F_1(x)}+\frac{2\varepsilon\varepsilon_{31}-\varepsilon_{32}\varepsilon_{21}}{2\omega\varepsilon^{2}}\right]-\frac{\varepsilon_{32}\varepsilon_{21}}{2\omega^{2}\varepsilon^{2}}x^{2}\]
et, par suite,
\[F_3(x)=\varphi_{31}(x)+x\varphi_{32}(x)+x^{2}\varphi_{33}(x),\]
\(\varphi_{31}(x)\), \(\varphi_{32}(x)\), \(\varphi_{33}(x)\) désignant des fonctions uniformes, périodiques de seconde espèce, de période \(\omega\) et de multiplicateur \(\varepsilon\). La fonction \(\varphi_{33}(x)\) ne diffère de \(F_1(x)\) que par un facteur constant, et \(\varphi_{32}(x)\) est une combinaison linéaire de \(\varphi_{21}(x)\) et de \(F_1(x)\).

On aperçoit maintenant la loi qui régit la forme des fonctions \(F(x)\). Pour l'établir d'une manière générale, je la suppose démontrée pour \NFolio{FL83}{58}\(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{i-1}(x)\), et je vais prouver qu'elle subsiste à l'égard de \(F_i(x)\).

Je fais, pour la symétrie des notations,
\[F_1(x)=\varphi_{11}(x).\]

On a
\[F_i(x+\omega)=\varepsilon_{i1}F_1(x)+\varepsilon_{i2}F_2(x)+\ldots+\varepsilon_{i,i-1}F_{i-1}(x)+\varepsilon F_i(x).\]
D'ailleurs, on peut toujours poser
\[F_i(x)=\varphi_{i1}(x)+x\varphi_{i2}(x)+\ldots+x^{i-1}\varphi_{ii}(x),\]
les fonctions \(\varphi_{i2}(x)\), \(\varphi_{i3}(x)\), \(\ldots\), \(\varphi_{ii}(x)\) étant des fonctions uniformes, périodiques de seconde espèce, de même multiplicateur \(\varepsilon\), qu'on a choisies arbitrairement; la fonction \(\varphi_{i1}(x)\) doit seule être convenablement calculée; elle sera forcément uniforme, puisque \(F_i(x)\) l'est; il s'agit simplement d'établir qu'elle sera périodique de seconde espèce, au multiplicateur \(\varepsilon\), au moins pour certaine détermination de \(\varphi_{i2}(x)\), \(\varphi_{i3}(x)\), \(\ldots\), \(\varphi_{ii}(x)\).

Or nous avons
\[F_i(x+\omega)=\varepsilon_{i1}\varphi_{11}+\varepsilon_{i2}(\varphi_{21}+x\varphi_{22})+\ldots+\varepsilon[\varphi_{i1}(x)+x\varphi_{i2}+\ldots+x^{i-1}\varphi_{ii}],\]
et aussi
\[F_i(x+\omega)=\varepsilon\left[\frac{\varphi_{i1}(x+\omega)}{\varepsilon}+(x+\omega)\varphi_{i2}+\ldots+(x+\omega)^{i-1}\varphi_{ii}\right].\]
Si, dans ces deux expressions, on égale les coefficients de \(x\), \(x^{2}\), \(x^{3}\), \(\ldots\), \(x^{i-1}\), on obtient une équation identique et \(i-2\) équations, faciles à écrire, susceptibles de déterminer \(\varphi_{i3}\), \(\varphi_{i4}\), \(\ldots\), \(\varphi_{ii}\) en fonctions linéaires, homogènes, à coefficients constants, des quantités \(\varphi\) dont le premier indice est inférieur à \(i\). Ces valeurs étant uniformes, périodiques de seconde espèce, de même multiplicateur \(\varepsilon\), on peut supposer qu'elles coïncident avec les expressions des fonctions arbitraires \(\varphi_{i3}\), \(\varphi_{i4}\), \(\ldots\), \(\varphi_{ii}\), et regarder les \(i-2\) équations comme satisfaites. Les parties restantes des deux valeurs de \(F_i(x+\omega)\) doivent alors être identiques, ce qui donne
\[\varepsilon_{i1}\varphi_{11}+\varepsilon_{i2}\varphi_{21}+\ldots+\varepsilon\varphi_{i1}(x)=\varphi_{i1}(x+\omega)+\omega\varepsilon\varphi_{i2}+\ldots+\omega^{i-1}\varepsilon\varphi_{ii}.\]

\NFolio{FL83}{59}Déterminons la fonction périodique de seconde espèce \(\varphi_{i2}\) par l'équation
\[\varepsilon_{i1}\varphi_{11}+\varepsilon_{i2}\varphi_{21}+\ldots+\varepsilon_{i,i-1}\varphi_{i-1,1}=\omega\varepsilon\varphi_{i2}+\ldots+\omega^{i-1}\varepsilon\varphi_{ii},\]
ce qui est permis; il restera
\[\varphi_{i1}(x+\omega)=\varepsilon\varphi_{i1}(x),\]
et, par conséquent, la fonction uniforme \(\varphi_{i1}(x)\) est périodique de seconde espèce, au multiplicateur \(\varepsilon\).

On voit aussi que les fonctions \(\varphi\) sont des combinaisons linéaires de celles d'entre elles dont le second indice est \(1\).

On a en particulier
\[\varphi_{ii}=\frac{\varepsilon_{i,i-1}}{(i-1)\omega\varepsilon}\varphi_{i-1,i-1}\]
et, par suite,
\[\varphi_{ii}=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{32}\varepsilon_{21}}{(i-1)(i-2)\ldots 2.1(\omega\varepsilon)^{i-1}}\varphi_{11},\]
de sorte que les fonctions \(\varphi_{11}\), \(\varphi_{22}\), \(\ldots\), \(\varphi_{\mu,\mu}\) ne diffèrent mutuellement que par des facteurs constants. Si \(\varphi_{ii}\) est identiquement nul, il en est de même de \(\varphi_{i+1,i+1}\), \(\varphi_{i+2,i+2}\), \(\ldots\), \(\varphi_{\mu,\mu}\).

D'où cette proposition:

\emph{Lorsque \(\mu\) fonctions uniformes \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_\mu(x)\) possèdent les propriétés en question, quand on y change \(x\) en \(x+\omega\), elles sont de la forme}
\[\begin{array}{l} F_1(x)=\varphi_{11}(x), \\ F_2(x)=\varphi_{21}(x)+x\varphi_{22}(x), \\ F_3(x)=\varphi_{31}(x)+x\varphi_{32}(x)+x^{2}\varphi_{33}(x), \\ \hdotsfor{1}, \\ F_\mu(x)=\varphi_{\mu 1}(x)+x\varphi_{\mu 2}(x)+x^{2}\varphi_{\mu 3}(x)+\ldots+x^{\mu-1}\varphi_{\mu\mu}(x), \end{array}\]
\emph{où les fonctions \(\varphi(x)\) sont uniformes, périodiques de seconde espèce, de période \(\omega\) et de même multiplicateur \(\varepsilon\). Ces fonctions \(\varphi(x)\) peuvent s'exprimer en fonctions linéaires, homogènes, à coefficients constants, de celles d'entre elles dont le second indice est \(1\), et en particulier \(\varphi_{11}\), \(\varphi_{22}\), \(\ldots\), \(\varphi_{\mu\mu}\), dont les deux indices sont égaux, ne diffèrent mutuellement que par des facteurs constants.}

\NFolio{FL83}{60}Et, par conséquent:

\emph{Les éléments du système fondamental \(S\) qui composent chacun des groupes \(\Phi_1\), \(\Phi_2\), \(\ldots\), \(\Phi_n\) sont de la forme précédente, le multiplicateur dans chaque groupe \(\Phi\) étant la racine correspondante \(\varepsilon\) de l'équation fondamentale.}

\Head{\HeadMark{1-h63}{III. — Sur un système fondamental de même forme que S}III. --- Sur un système fondamental de même forme que S.}
\textbf{7.} Soit \(F_1(x)\) une fonction périodique de seconde espèce, de période \(\omega\) et de multiplicateur \(\varepsilon_1\), satisfaisant à l'équation différentielle \(P=0\). Le multiplicateur \(\varepsilon_1\) est, par conséquent (n° \textbf{1}), une racine de l'équation fondamentale. Posant
\[y=F_1(x)\int z dx\]
dans l'équation \(P=0\), on obtient la transformée d'ordre \(m-1\),
\[Q(z)=\frac{d^{m-1}z}{dx^{m-1}}+q_1\frac{d^{m-2}z}{dx^{m-2}}+\ldots+q_{m-1}z=0.\]

J'observe en premier lieu que, comme la proposée, \emph{cette transformée a ses coefficients uniformes, périodiques, de période \(\omega\), et son intégrale générale uniforme.}

C'est en effet ce qui résulte, \(F_1(x)\) étant uniforme, de la simple inspection des coefficients \(q\):
\[\begin{array}{l} q_1=\frac{1}{F_1(x)}\left[m\frac{dF_1(x)}{dx}+p_1F_1(x)\right], \\ q_2=\frac{1}{F_1(x)}\left[\frac{m(m-1)}{1.2}\frac{d^{2}F_1(x)}{dx^{2}}+(m-1)p_1\frac{dF_1(x)}{dx}+p_2F_1(x)\right], \\ \hdotsfor{1}, \end{array}\]
et de cette remarque, à savoir que \(Q=0\) admet les \(m-1\) solutions distinctes,
\[\frac{d}{dx}\frac{f_2(x)}{F_1(x)}, \frac{d}{dx}\frac{f_3(x)}{F_1(x)}, \ldots, \frac{d}{dx}\frac{f_m(x)}{F_1(x)},\]
\(F_1(x)\), \(f_2(x)\), \(f_3(x)\), \(\ldots\), \(f_m(x)\) désignant un système fondamental d'intégrales de \(P=0\).

Je dis ensuite que, \emph{si \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\), \(\varepsilon_m\) sont les \(m\) racines de l'équation \NFolio{FL83}{61}fondamentale \(\Delta=0\), les \(m-1\) racines de l'équation fondamentale relative à \(Q\) seront les quotients \(\frac{\varepsilon_2}{\varepsilon_1}\), \(\frac{\varepsilon_3}{\varepsilon_1}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_1}\).}

Supposons en effet que l'on ait
\[\begin{array}{l} F_1(x+\omega)=\varepsilon_1F_1(x), \\ f_2(x+\omega)=L_{21}F_1(x)+L_{22}f_2(x)+\ldots+L_{2m}f_m(x), \\ \hdotsfor{1}, \\ f_m(x+\omega)=L_{m1}F_1(x)+L_{m2}f_2(x)+\ldots+L_{mm}f_m(x), \end{array}\]
le déterminant des constantes \(L\) différant de zéro. On a alors
\[\Delta=(\varepsilon_1-\varepsilon)\begin{vmatrix} L_{22}-\varepsilon & \ldots & L_{2m} \\ \ldots & \ldots & \ldots \\ L_{m2} & \ldots & L_{mm}-\varepsilon \end{vmatrix}.\]

Or divisons les premiers membres des équations précédentes par \(F_1(x+\omega)\), et les seconds par l'expression identique \(\varepsilon_1F_1(x)\), puis dérivons par rapport à \(x\); nous obtiendrons
\[\begin{array}{l} \frac{d}{dx}\frac{f_2(x+\omega)}{F_1(x+\omega)}=\frac{L_{22}}{\varepsilon_1}\frac{d}{dx}\frac{f_2(x)}{F_1(x)}+\ldots+\frac{L_{2m}}{\varepsilon_1}\frac{d}{dx}\frac{f_m(x)}{F_1(x)}, \\ \hdotsfor{1}, \\ \frac{d}{dx}\frac{f_m(x+\omega)}{F_1(x+\omega)}=\frac{L_{m2}}{\varepsilon_1}\frac{d}{dx}\frac{f_2(x)}{F_1(x)}+\ldots+\frac{L_{mm}}{\varepsilon_1}\frac{d}{dx}\frac{f_m(x)}{F_1(x)}. \end{array}\]

Il en résulte que l'équation fondamentale relative à \(Q\) peut s'écrire en multipliant son premier membre par \(\varepsilon_1^{m-1}\),
\[\begin{vmatrix} L_{22}-\varepsilon_1\varepsilon & \ldots & L_{2m} \\ \ldots & \ldots & \ldots \\ L_{m2} & \ldots & L_{mm}-\varepsilon_1\varepsilon \end{vmatrix}=0,\]
ce qui démontre la proposition.

Si en particulier l'équation \(\Delta=0\) a plusieurs racines égales à \(\varepsilon_1\), l'équation fondamentale relative à \(Q\) aura au moins une racine égale à l'unité, de sorte qu'il existera certainement une intégrale de \(Q=0\), admettant la période \(\omega\).

\textbf{8.} Je cherche maintenant les propriétés de l'intégrale
\[\int\zeta(x)dx,\] \NFolio{FL83}{62}lorsqu'elle est uniforme, \(\zeta(x)\) désignant une fonction uniforme, périodique de seconde espèce, de période \(\omega\) et de multiplicateur \(\varepsilon\).

Supposant d'abord \(\varepsilon=1\), auquel cas \(\zeta(x)\) est périodique de première espèce, je représente par \(H(x)\) une quelconque des intégrales de \(\zeta(x)dx\). On a
\[\frac{dH(x)}{dx}=\zeta(x),\]
et aussi
\[\frac{dH(x+\omega)}{dx}=\zeta(x+\omega)=\zeta(x).\]

Donc \(H(x+\omega)\) et \(H(x)\) diffèrent par une constante
\[H(x+\omega)=H(x)+C.\]

J'en déduis la forme analytique de \(H(x)\). Si je pose en effet
\[H(x)-\frac{Cx}{\omega}=h(x),\]
la fonction \(h(x)\) sera évidemment uniforme et périodique. Donc \emph{l'intégrale \(H(x)\) est de la forme}
\[H(x)=h(x)+\alpha x,\]
\emph{\(h(x)\) étant une fonction uniforme, périodique, de période \(\omega\) et \(\alpha\) une constante, qui d'ailleurs peut être nulle.}

Supposant en second lieu \(\varepsilon\neq 1\), si je représente encore par \(H(x)\) une quelconque des intégrales de \(\zeta(x)dx\), j'ai aussi
\[\frac{dH(x)}{dx}=\zeta(x).\]
Or on a
\[\frac{dH(x+\omega)}{dx}=\zeta(x+\omega)=\varepsilon\zeta(x).\]

Les fonctions \(H(x+\omega)\) et \(\varepsilon H(x)\) ont donc même dérivée. J'en conclus
\[H(x+\omega)=\varepsilon H(x)+C.\]
Telle est la propriété d'une intégrale quelconque.

L'intégrale indéfinie sera \(H(x)+C'\), \(C'\) étant une constante arbitraire, \NFolio{FL83}{63}et l'on aura
\[H(x+\omega)+C'=\varepsilon H(x)+C+C'=\varepsilon[H(x)+C']+C-C'(\varepsilon-1).\]
Si donc on prend comme valeur de \(C'\)
\[C'=\frac{C}{\varepsilon-1},\]
valeur admissible, puisque \(\varepsilon\) diffère de l'unité, et si l'on pose
\[H(x)+C'=l(x),\]
l'intégrale particulière \(l(x)\) jouira de la propriété
\[l(x+\omega)=\varepsilon l(x).\]

Par conséquent:

\emph{Lorsque \(\zeta(x)\) est vraiment de seconde espèce, on peut toujours déterminer la constante d'intégration de telle sorte que l'intégrale uniforme \(\int\zeta(x)dx\) soit aussi périodique de seconde espèce, la période et le multiplicateur étant les mêmes que pour \(\zeta(x)\).}

\textbf{9.} On sait que l'on obtient un système fondamental d'intégrales \(y_1\), \(y_2\), \(\ldots\), \(y_m\) de l'équation différentielle \(P=0\) quand on déduit ces intégrales les unes des autres par des substitutions successives \(y=y_1\int z dx\). Il est clair qu'on peut choisir les solutions successives \(z\) de manière à tomber exactement sur le système fondamental \(S\). Mais je vais me borner, en utilisant les propositions précédentes, à diriger le calcul en vue d'un système de même forme que \(S\), forme qui est la seule chose intéressante à obtenir.

Examinons d'abord le cas où les \(m\) racines \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\) de l'équation fondamentale \(\Delta=0\) sont distinctes.

Soient \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_m(x)\) les éléments du système \(S\), qui sont alors \(m\) fonctions périodiques de seconde espèce, de multiplicateurs \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\).

Dans \(P=0\), posons
\[y=F_1(x)\int z dx.\]

\NFolio{FL83}{64}Nous obtenons une équation en \(z\), \(Q=0\) remplissant les mêmes (n° \textbf{7}) conditions que \(P=0\), et la nouvelle équation fondamentale a pour racines (n° \textbf{7}) les quotients \(\frac{\varepsilon_2}{\varepsilon_1}\), \(\frac{\varepsilon_3}{\varepsilon_1}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_1}\).

Soient \(R_2(x)\), \(R_3(x)\), \(\ldots\), \(R_m(x)\) les solutions de \(Q=0\), qui constituent le système \(S\) pour cette équation, telles que
\[R_i(x+\omega)=\frac{\varepsilon_i}{\varepsilon_1}R_i(x)\quad (i=2, 3, \ldots, m).\]

Prenons \(z=R_2(x)\). L'intégrale \(\int R_2(x)dx\) est uniforme, puisque \(F_1(x)\int R_2(x)dx\) est une solution de \(P=0\). On peut donc (n° \textbf{8}), en choisissant convenablement la constante d'intégration, prendre
\[\int R_2(x)dx=l(x),\]
\(l(x)\) étant une fonction périodique de seconde espèce, de multiplicateur \(\frac{\varepsilon_2}{\varepsilon_1}\). On aura alors
\[y=F_1(x)l(x),\]
et, par conséquent, l'intégrale \(y\) de \(P=0\) est une fonction périodique de seconde espèce, de multiplicateur \(\varepsilon_2\). Elle est donc de même forme que \(F_2(x)\).

Dans \(Q=0\), posons de même
\[z=R_2(x)\int t dx.\]

La nouvelle équation fondamentale aura pour racines les quotients \(\frac{\varepsilon_3}{\varepsilon_2}\), \(\frac{\varepsilon_4}{\varepsilon_2}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_3}\Sic{8}\), et, en opérant comme précédemment, j'obtiendrai pour \(z\) une fonction périodique de seconde espèce, de multiplicateur \(\frac{\varepsilon_2}{\varepsilon_1}\times\frac{\varepsilon_3}{\varepsilon_2}\) ou \(\frac{\varepsilon_3}{\varepsilon_1}\), et, par suite, pour \(y=F_1(x)\int z dx\), une fonction de multiplicateur \(\frac{\varepsilon_3}{\varepsilon_1}\times\varepsilon_1\) ou \(\varepsilon_3\), qui sera donc de même forme que \(F_3(x)\).

Et ainsi de suite.

Examinons maintenant le cas où l'équation fondamentale a des racines multiples. Soient \(\varepsilon_1\), \(\varepsilon_1\), \(\ldots\), \(\varepsilon_1\), \(\varepsilon_{\mu+1}\), \(\ldots\), \(\varepsilon_m\) ses racines, dont \(\mu\) sont égales à \(\varepsilon_1\).

\NFolio{FL83}{65}Désignons par \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_\mu(x)\), \(\ldots\), \(F_m(x)\) les éléments du système \(S\), dont les \(\mu\) premiers constituent le groupe \(\Phi_1\) répondant à la racine \(\varepsilon_1\).

Dans \(P=0\), je pose
\[y=F_1(x)\int z dx.\]

La nouvelle équation fondamentale a pour racines (n° \textbf{7}) \(\mu-1\) fois l'unité et les quotients \(\frac{\varepsilon_{\mu+1}}{\varepsilon_1}\), \(\frac{\varepsilon_{\mu+2}}{\varepsilon_1}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_1}\). Soient \(R_2(x)\), \(R_3(x)\), \(\ldots\), \(R_\mu(x)\), \(\ldots\), \(R_m(x)\) les éléments qui constituent le système \(S\) pour l'équation \(Q=0\) en \(z\). Le premier \(R_2(x)\) est une fonction périodique de première espèce. Prenons \(z=R_2(x)\). L'intégrale \(\int R_2(x)dx\) étant uniforme, on a (n° \textbf{8})
\[\int R_2(x)dx=h_2(x)+\alpha_2x;\]
\(h_2(x)\) étant une fonction uniforme, périodique, et \(\alpha_2\) une constante. Par suite
\[y=F_1(x)[h_2(x)+\alpha_2x].\]
L'intégrale \(y\) de \(P=0\) est donc de même forme que
\[F_2(x)=\varphi_{21}(x)+x\varphi_{22}(x).\]

Dans \(Q=0\), posons de même
\[z=R_2(x)\int t dx.\]
La nouvelle équation fondamentale aura pour racines \(\mu-2\) fois l'unité et les quotients \(\frac{\varepsilon_{\mu+1}}{\varepsilon_1}\), \(\frac{\varepsilon_{\mu+2}}{\varepsilon_1}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_1}\), c'est-à-dire les mêmes racines que la précédente, sauf l'unité, une fois de moins.

En opérant comme plus haut, j'aurai
\[z=R_2(x)[h_3(x)+\alpha_3x],\]
\(h_3(x)\) étant périodique et \(\alpha_3\) constant. Par suite
\[y=F_1(x)\int R_2(x)[h_3(x)+\alpha_3x]dx.\] \NFolio{FL83}{66}Or on a
\[\int R_2(x)[h_3(x)+\alpha_3x]dx=\int R_2(x)h_3(x)dx+\alpha_3\int R_2(x)x dx.\]
La première intégrale, \(R_2(x)h_3(x)\) étant périodique, est de la forme
\[\int R_2(x)h_3(x)dx=h_1(x)+\alpha_1x.\]
Quant à la seconde, si l'on prend
\[\int R_2(x)dx=h_2(x)+\alpha_2x,\]
on voit que l'intégration par parties
\[\int R_2(x)x dx=x[h_2(x)+\alpha_2x]-\int[h_2(x)+\alpha_2x]dx\]
fera connaître sa forme. On trouve ainsi, pour l'intégrale \(y\) de \(P=0\), une expression de même forme que
\[F_3(x)=\varphi_{31}(x)+x\varphi_{32}(x)+x^{2}\varphi_{33}(x).\]

On peut continuer de la même façon, et l'on obtient successivement des intégrales de \(P=0\) ayant respectivement les mêmes formes que \(F_4(x)\), \(F_5(x)\), \(\ldots\), \(F_\mu(x)\), puis que \(F_{\mu+1}(x)\), \(\ldots\), \(F_m(x)\).

Dans tous les cas, on peut donc par ce procédé construire un système fondamental de même forme que le système \(S\).

\Head{\HeadMark{1-h99}{IV. — Propriété caractéristique des intégrales de P(y) = 0}IV. --- Propriété caractéristique des intégrales de \(P(y)=0\).}
\textbf{10.} Nous avons obtenu la forme analytique des \(m\) éléments qui constituent un système fondamental particulier \(S\). Celle d'une solution quelconque en résulte. Si nous faisons d'abord une combinaison linéaire des éléments d'un même groupe \(\Phi\), corrélatif de la racine \(\varepsilon\) d'ordre \(\mu\), nous obtenons un polynôme entier en \(x\), de degré \(\mu-1\) au plus, dont les coefficients sont des fonctions périodiques de seconde espèce, de même multiplicateur \(\varepsilon\). Pour avoir une solution quelconque, \NFolio{FL83}{67}il suffit de combiner ensuite tous ces polynômes, relatifs aux différents groupes \(\Phi\). Par conséquent:

\emph{Si \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) sont les racines distinctes de l'équation fondamentale, d'ordres respectifs \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\), l'intégrale générale est la somme de \(n\) polynômes entiers en \(x\), à coefficients uniformes, périodiques de seconde espèce; les degrés de ces polynômes sont généralement \(\mu_1-1\), \(\mu_2-1\), \(\ldots\), \(\mu_n-1\), et les multiplicateurs, constants dans chacun d'eux, sont respectivement \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\).}

Cette intégrale peut aussi se mettre sous la forme
\[\begin{array}{rl} & \psi_{11}(x)+x\psi_{12}(x)+\ldots+x^{\mu_1-1}\psi_{1\mu_1}(x), \\ + & \psi_{21}(x)+x\psi_{22}(x)+\ldots+x^{\mu_2-1}\psi_{2\mu_2}(x), \\ + & \hdotsfor{1}, \\ + & \psi_{n1}(x)+x\psi_{n2}(x)+\ldots+x^{\mu_n-1}\psi_{n\mu_n}(x), \end{array}\]
où les \(\psi(x)\) désignent des fonctions uniformes, périodiques de seconde espèces\Sic{9}, de période \(\omega\), celles dont le premier indice est \(i\) ayant pour multiplicateur \(\varepsilon_i\).

La forme analytique obtenue pour les éléments du système fondamental \(S\) est caractéristique des équations différentielles linéaires qui remplissent les conditions imposées à \(P=0\). Car, plus généralement, on démontre ce théorème réciproque:

\emph{Soient \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) \(m\) fonctions uniformes, linéairement indépendantes: si les nouvelles valeurs \(f_1(x+\omega)\), \(f_2(x+\omega)\), \(\ldots\), \(f_m(x+\omega)\) qu'acquièrent ces \(m\) fonctions, lorsqu'on y change \(x\) en \(x+\omega\), peuvent s'exprimer en fonctions linéaires, homogènes, à coefficients constants, des valeurs primitives, ces \(m\) fonctions satisfont à une équation différentielle linéaire, homogène, d'ordre \(m\), à coefficients uniformes et périodiques, de période \(\omega\).}

Supposons, en effet, que l'on ait
\[\begin{array}{llll} f_1(x+\omega) & =A_{11}f_1(x) & +A_{12}f_2(x) & +\ldots+A_{1m}f_m(x), \\ f_2(x+\omega) & =A_{21}f_1(x) & +A_{22}f_2(x) & +\ldots+A_{2m}f_m(x), \\ \hdotsfor{4}, \\ f_m(x+\omega) & =A_{m1}f_1(x) & +A_{m2}f_2(x) & +\ldots+A_{mm}f_m(x), \end{array}\]
le déterminant des constantes \(A\) étant différent de zéro. Écrivons que \NFolio{FL83}{68}les fonctions \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) satisfont à une équation telle que
\[\frac{d^{m}y}{dx^{m}}+p_1\frac{d^{m-1}y}{dx^{m-1}}+p_2\frac{d^{m-2}y}{dx^{m-2}}+\ldots+p_m y=0.\]
Nous aurons ainsi, pour déterminer les \(m\) inconnues \(p_1\), \(p_2\), \(\ldots\), \(p_m\), \(m\) équations du premier degré dont le déterminant n'est pas nul. Résolvons ces équations, nous obtenons pour \(p_i\) le quotient de deux déterminants. Or ils sont uniformes; en outre, si l'on change \(x\) en \(x+\omega\) dans cette fonction, ses deux termes sont multipliés par un même déterminant, celui des constantes \(A\). Donc \(p_i\) est bien une fonction uniforme et périodique, de période \(\omega\).

\Head{\HeadMark{1-h106}{V. — Théorèmes divers}V. --- Théorèmes divers.}
\textbf{11.} On a vu que, dans le cas le plus général, un élément du système fondamental \(S\) est de la forme
\[\mathcal{P}(x)=\chi_1(x)+x\chi_2(x)+\ldots+x^{\eta-1}\chi_\eta(x),\]
les fonctions \(\chi(x)\) étant uniformes, périodiques de seconde espèce, de période \(\omega\) et de même multiplicateur \(\varepsilon\). Je dirai, pour abréger, que \(\varepsilon\) est le multiplicateur de l'expression \(\mathcal{P}(x)\), et que les fonctions \(\chi(x)\) en sont les coefficients.

On voit aisément que:

\emph{Si une expression \(\mathcal{P}(x)\) est identiquement nulle, tous ses coefficients sont identiquement nuls.}

On a, en effet, en divisant par \(\varepsilon^{k}\),
\[\chi_1(x)+(x+k\omega)\chi_2(x)+(x+k\omega)^{2}\chi_3(x)+\ldots+(x+k\omega)^{\eta-1}\chi_\eta(x)=0,\]
quel que soit l'entier \(k\); donc le polynôme en \(V\)
\[\chi_1(x)+V\chi_2(x)+V^{2}\chi_3(x)+\ldots+V^{\eta-1}\chi_\eta(x)\]
a une infinité de racines, et par suite tous ses coefficients sont nuls.

Plus généralement:

\emph{Si la somme de plusieurs expressions \(\mathcal{P}(x)\), à multiplicateurs différents, est identiquement nulle, chacune d'elles est identiquement nulle.}

\NFolio{FL83}{69}Soit, en effet,
\[\mathcal{P}_1(x)+\mathcal{P}_2(x)+\ldots+\mathcal{P}_k(x)=0\]
une pareille identité, \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_k\) étant les multiplicateurs des \(k\) expressions. Supposons que ces expressions ne soient pas identiquement nulles, et désignons alors par \(\chi_{1\eta_1}(x)\), \(\chi_{2\eta_2}(x)\), \(\ldots\), \(\chi_{k\eta_k}(x)\) les coefficients des plus hautes puissances de \(x\) dans \(\mathcal{P}_1(x)\), \(\mathcal{P}_2(x)\), \(\ldots\), \(\mathcal{P}_k(x)\). Dans l'identité, changeons successivement \(x\) en \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+(k-1)\omega\). Nous aurons en tout \(k\) équations, d'où nous déduirons
\[\begin{vmatrix} \mathcal{P}_1(x) & \ldots & \mathcal{P}_k(x) \\ \mathcal{P}_1(x+\omega) & \ldots & \mathcal{P}_k(x+\omega) \\ \ldots & \ldots & \ldots \\ \mathcal{P}_1[x+(k-1)\omega] & \ldots & \mathcal{P}_k[x+(k-1)\omega] \end{vmatrix}=0.\]
Or, si l'on développe ce déterminant, en l'ordonnant par rapport aux puissances de \(x\), on le met facilement sous la forme
\[\chi_1(x)+x\chi_2(x)+\ldots+x^{\eta-1}\chi_\eta(x),\]
les fonctions \(\chi(x)\) étant périodiques de seconde espèce, de même multiplicateur égal au produit \(\varepsilon_1\varepsilon_2\ldots\varepsilon_k\). Donc, d'après le théorème précédent, chacune de ces fonctions doit être identiquement nulle, et en particulier \(\chi_\eta(x)\). Or cela est impossible, car on a
\[\chi_\eta(x)=\begin{vmatrix} 1 & 1 & \ldots & 1 \\ \varepsilon_1 & \varepsilon_2 & \ldots & \varepsilon_k \\ \varepsilon_1^{2} & \varepsilon_2^{2} & \ldots & \varepsilon_k^{2} \\ \ldots & \ldots & \ldots & \ldots \\ \varepsilon_1^{k-1} & \varepsilon_2^{k-1} & \ldots & \varepsilon_k^{k-1} \end{vmatrix}\chi_{1\eta_1}(x)\chi_{2\eta_2}(x)\ldots\chi_{k\eta_k}(x),\]
c'est-à-dire un produit de facteurs dont aucun n'est nul par hypothèse.

Les deux théorèmes qui précèdent donnent lieu aux conséquences suivantes:

\emph{Si deux expressions \(\mathcal{P}(x)\) sont identiques, leurs coefficients sont identiques chacun à chacun.}

\emph{Si deux sommes d'expressions \(\mathcal{P}(x)\) à multiplicateurs différents sont identiques, les expressions qui composent ces deux sommes sont identiques} \NFolio{FL83}{70}\emph{chacune à chacune, et, par conséquent, les coefficients de ces expressions sont les mêmes.}

\textbf{12.} Si l'on applique ces propositions aux intégrales de l'équation différentielle \(P(y)=0\), on en tire ces conséquences:

\emph{Une intégrale ne peut se mettre que d'une seule manière sous la forme du n°} \textbf{10}.

\emph{Si l'expression}
\[\psi_1(x)+x\psi_2(x)+\ldots+x^{i-1}\psi_i(x),\]
\emph{supposée de la forme \(\mathcal{P}(x)\), à multiplicateur \(\varepsilon\), est une intégrale, \(\varepsilon\) est une racine de l'équation fondamentale, et cette expression est une combinaison linéaire des éléments du système \(S\) qui composent le groupe \(\Phi\), corrélatif de la racine \(\varepsilon\).}

\emph{Étant donnée une intégrale, si on la met sous la forme d'une somme d'expressions \(\mathcal{P}(x)\), de telle sorte que les multiplicateurs de deux termes quelconques soient différents, chaque terme \(\mathcal{P}(x)\) de l'intégrale ainsi ordonnée sera aussi une intégrale.}

Nous allons même voir que, dans ce terme, le coefficient de la plus haute puissance de \(x\) est lui-même une solution.

\textbf{13.} Cette dernière propriété résulte du théorème suivant:

\emph{Si l'expression}
\[\psi_1(x)+x\psi_2(x)+\ldots+x^{i-1}\psi_i(x),\]
\emph{supposée de la forme \(\mathcal{P}(x)\), est une intégrale de \(P=0\), il en est de même du coefficient \(\psi_i(x)\) de la plus haute puissance de \(x\).}

Ce théorème est évident dans le cas d'un élément complet du système fondamental \(S\), puisque alors (n° \textbf{6}) \(\psi_i(x)\) ne diffère de \(\varphi_{11}(x)\) que par un facteur constant. On peut le démontrer pour tous les cas et \emph{a priori} par un raisonnement analogue à celui du n° \textbf{11}. Mais je vais le déduire d'une proposition beaucoup plus générale.

\emph{Si l'expression}
\[F(x)=\psi_1(x)+x\psi_2(x)+x^{2}\psi_3(x)+\ldots+x^{i-1}\psi_i(x),\]
\emph{supposée de la forme \(\mathcal{P}(x)\), est une intégrale de l'équation \(P=0\), il en} \NFolio{FL83}{71}\emph{sera de même des \(i-1\) dérivées successives de cette intégrale, prises en considérant les coefficients \(\psi(x)\) comme des constantes.}

J'emploierai la caractéristique \(\partial\) pour représenter ces dérivées \(\frac{\partial F}{\partial x}\), \(\frac{\partial^{2}F}{\partial x^{2}}\), \(\ldots\), \(\frac{\partial^{i-1}F}{\partial x^{i-1}}\).

Puisque \(F(x)\) est solution, \(F(x+k\omega)\) l'est aussi, et il en est de même de
\[\varepsilon^{-k}F(x+k\omega)=\psi_1(x)+(x+k\omega)\psi_2(x)+(x+k\omega)^{2}\Sic{10}+\ldots+(x+k\omega)^{i-1}\psi_i(x),\]
quel que soit le nombre entier \(k\), \(\varepsilon\) désignant le multiplicateur de \(F(x)\). Or on a évidemment
\[\varepsilon^{-k}F(x+k\omega)=F(x)+\frac{k\omega}{1}\frac{\partial F}{\partial x}+\frac{(k\omega)^{2}}{1.2}\frac{\partial^{2}F}{\partial x^{2}}+\ldots+\frac{(k\omega)^{i-1}}{1.2\ldots(i-1)}\frac{\partial^{i-1}F}{\partial x^{i-1}},\]
et cette expression satisfaisant à \(P=0\) pour une infinité de valeurs de \(k\omega\), les dérivées \(\frac{\partial F}{\partial x}\), \(\frac{\partial^{2}F}{\partial x^{2}}\), \(\ldots\), \(\frac{\partial^{i-1}F}{\partial x^{i-1}}\) sont nécessairement des intégrales.

Ainsi, les expressions
\[\begin{array}{rl} \frac{\partial F}{\partial x} & =\psi_2(x)+2x\psi_3(x)+\ldots+(i-1)x^{i-2}\psi_i(x), \\ \frac{1}{1.2}\frac{\partial^{2}F}{\partial x^{2}} & =\psi_3(x)+3x\psi_4(x)+\ldots+\frac{(i-1)(i-2)}{1.2}x^{i-3}\psi_i(x), \\ \hdotsfor{2}, \\ \frac{1}{1.2\ldots(i-2)}\frac{\partial^{i-2}F}{\partial x^{i-2}} & =\psi_{i-1}(x)+(i-1)x\psi_i(x), \\ \frac{1}{1.2\ldots(i-1)}\frac{\partial^{i-1}F}{\partial x^{i-1}} & =\psi_i(x) \end{array}\]
sont des solutions.

On voit qu'en particulier \(\psi_i(x)\) est une intégrale.

\textbf{14.} Appliquons la proposition générale qui précède à l'un des éléments du système fondamental \(S\), par exemple à
\[F_i(x)=\varphi_{i1}(x)+x\varphi_{i2}(x)+\ldots+x^{i-1}\varphi_{ii}(x).\]
On voit d'abord que, quand même cet élément ne serait pas complet, c'est-à-dire quand même \(\varphi_{ii}(x)\) serait identiquement nul, le coefficient \NFolio{FL83}{72}de la plus haute puissance de \(x\) qui figure réellement dans \(F_i(x)\) est une intégrale. On voit ensuite que \(\frac{\partial F_i}{\partial x}\), \(\frac{\partial^{2}F_i}{\partial x^{2}}\), \(\ldots\), \(\frac{\partial^{i-1}F_i}{\partial x^{i-1}}\) sont des solutions. Il en résulte (n° \textbf{12}) que, si \(\Phi\) désigne le groupe, corrélatif de la racine \(\varepsilon\), auquel appartient l'élément \(F_i(x)\), ces dérivées sont des combinaisons linéaires des éléments \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_\mu(x)\) du groupe \(\Phi\).

Je vais prouver que \(\frac{\partial^{j}F_i}{\partial x^{j}}\) \emph{s'obtient en combinant uniquement les \(i-j\) éléments \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{i-j}(x)\):}
\[\frac{\partial^{j}F_i}{\partial x^{j}}=C_1F_1(x)+C_2F_2(x)+\ldots+C_{i-j}F_{i-j}(x)\quad (j=1, 2, 3, \ldots, i-1).\]
Cela peut paraître évident, au moins lorsqu'aucune des fonctions \(\varphi_{11}(x)\), \(\varphi_{22}(x)\), \(\ldots\), \(\varphi_{\mu\mu}(x)\) n'est identiquement nulle. Mais la méthode que je vais employer permettra au besoin de calculer \(C_1\), \(C_2\), \(\ldots\), \(C_{i-j}\).

On a, d'une part,
\[\begin{aligned} F_i(x+k\omega)=\varepsilon^{k}&\left[F_i(x)+\frac{k\omega}{1}\frac{\partial F_i}{\partial x}+\ldots\right. \\ &\left.+\frac{k^{j}\omega^{j}}{1.2\ldots j}\frac{\partial^{j}F_i}{\partial x^{j}}+\ldots+\frac{k^{i-1}\omega^{i-1}}{1.2\ldots(i-1)}\frac{\partial^{i-1}F}{\partial x^{i-1}}\Sic{11}\right], \end{aligned}\]
\(k\) désignant un nombre entier arbitraire. D'autre part, les formules du n° \textbf{5} donnent
\[\begin{aligned} F_i(x+k\omega)=\varepsilon^{k}[&k_{i-1}F_1(x)+k_{i-2}F_2(x)+\ldots \\ &+k_jF_{i-j}(x)+\ldots+k_1F_{i-1}(x)+F_i(x)], \end{aligned}\]
où \(k_{i-1}\), \(k_{i-2}\), \(\ldots\), \(k_j\), \(\ldots\), \(k_1\) désignent des polynômes en \(k\), de degrés marqués respectivement par les indices. Égalons les deux expressions de \(F_i(x+k\omega)\), et nous aurons, quel que soit l'entier \(k\),
\[\begin{aligned} &\frac{k\omega}{1}\frac{\partial F_i}{\partial x}+\ldots+\frac{k^{j}\omega^{j}}{1.2\ldots j}\frac{\partial^{j}F_i}{\partial x^{j}}+\ldots+\frac{k^{i-1}\omega^{i-1}}{1.2\ldots(i-1)}\frac{\partial^{i-1}F_i}{\partial x^{i-1}} \\ &=k_{i-1}F_1(x)+k_{i-2}F_2(x)+\ldots+k_jF_{i-j}(x)+\ldots+k_1F_{i-1}(x). \end{aligned}\]
Pour calculer \(\frac{\partial^{j}F_i}{\partial x^{j}}\), il suffit alors d'égaler \(\frac{\omega^{j}}{1.2.3\ldots j}\frac{\partial^{j}F_i}{\partial x^{j}}\) au coefficient de \(k^{j}\) dans le second membre. Or les polynômes \(k_{i-1}\), \(k_{i-2}\), \(\ldots\), \(k_j\) contiennent \NFolio{FL83}{73}seuls la puissance \(j\) de \(k\); donc l'expression de \(\frac{\omega^{j}}{1.2.3\ldots j}\frac{\partial^{j}F_i}{\partial x^{j}}\) renfermera les seules fonctions \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{i-j}(x)\), et par suite \(\frac{\partial^{j}F_i}{\partial x^{j}}\) est de la forme
\[\frac{\partial^{j}F_i}{\partial x^{j}}=C_1F_1(x)+C_2F_2(x)+\ldots+C_{i-j}F_{i-j}(x).\]
Les constantes \(C\) sont toujours finies.

On trouve, en particulier,
\[\begin{aligned} \frac{\partial F_2}{\partial x}&=\frac{\varepsilon_{21}}{\omega\varepsilon}F_1(x), \\ \frac{\partial F_3}{\partial x}&=\frac{2\varepsilon_{31}\varepsilon-\varepsilon_{32}\varepsilon_{21}}{2\omega\varepsilon^{2}}F_1(x)+\frac{\varepsilon_{32}}{\omega\varepsilon}F_2(x), \\ \frac{\partial^{2}F_3}{\partial x^{2}}&=\frac{\varepsilon_{32}\varepsilon_{21}}{\omega^{2}\varepsilon^{2}}F_1(x), \\ \frac{\partial F_4}{\partial x}&=\frac{2\varepsilon_{43}\varepsilon_{32}\varepsilon_{21}-3\varepsilon_{43}\varepsilon_{31}\varepsilon-3\varepsilon_{42}\varepsilon_{21}\varepsilon+6\varepsilon_{41}\varepsilon^{2}}{6\omega\varepsilon^{3}}F_1(x) \\ &\quad+\frac{2\varepsilon_{42}\varepsilon-\varepsilon_{43}\varepsilon_{32}}{2\omega\varepsilon^{2}}F_2(x)+\frac{\varepsilon_{43}}{\omega\varepsilon}F_3(x), \\ \frac{\partial^{2}F_4}{\partial x^{2}}&=\frac{\varepsilon_{43}\varepsilon_{31}\varepsilon+\varepsilon_{42}\varepsilon_{21}\varepsilon-\varepsilon_{43}\varepsilon_{32}\varepsilon_{21}}{\omega^{2}\varepsilon^{3}}F_1(x)+\frac{\varepsilon_{43}\varepsilon_{32}}{\omega^{2}\varepsilon^{2}}F_2(x), \\ \frac{\partial^{3}F_4}{\partial x^{3}}&=\frac{\varepsilon_{43}\varepsilon_{32}\varepsilon_{21}}{\omega^{3}\varepsilon^{3}}F_1(x). \end{aligned}\]

Remarquons que, les coefficients de \(x^{i-j-1}\) devant être identiques (n° \textbf{11}) dans les deux membres de l'égalité
\[\frac{\partial^{j}F_i}{\partial x^{j}}=C_1F_1(x)+C_2F_2(x)+\ldots+C_{i-j}F_{i-j}(x),\]
on aura
\[(i-1)(i-2)\ldots(i-j)\varphi_{ii}(x)=C_{i-j}\varphi_{i-j,i-j}(x),\]
et, par suite,
\[C_{i-j}=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\varepsilon_{i-2,i-3}\ldots\varepsilon_{i-j+1,i-j}}{(\omega\varepsilon)^{j}},\]
à cause de (n° \textbf{6}) la formule
\[\varphi_{ii}(x)=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{i-j+1,i-j}}{(i-1)(i-2)\ldots(i-j)(\omega\varepsilon)^{j}}\varphi_{i-j,i-j}(x).\]

\NFolio{FL83}{74}\textbf{15.} On vient de voir que,
\[F_i(x)=\varphi_{i1}(x)+x\varphi_{i2}(x)+\ldots+x^{i-1}\varphi_{ii}(x)\]
étant un élément du groupe \(\Phi\) d'intégrales, les solutions \(\frac{\partial F_i}{\partial x}\), \(\frac{\partial^{2}F_i}{\partial x^{2}}\), \(\ldots\), \(\frac{\partial^{i-1}F_i}{\partial x^{i-1}}\) sont de la forme
\[\begin{array}{rl} \frac{\partial F_i}{\partial x} & =C_{11}F_1(x)+C_{12}F_2(x)+\ldots+C_{1,i-1}F_{i-1}(x), \\ \frac{\partial^{2}F_i}{\partial x^{2}} & =C_{21}F_1(x)+C_{22}F_2(x)+\ldots+C_{2,i-2}F_{i-2}(x), \\ \hdotsfor{2}, \\ \frac{\partial^{i-2}F_i}{\partial x^{i-2}} & =C_{i-2,1}F_1(x)+C_{i-2,2}F_2(x), \\ \frac{\partial^{i-1}F_i}{\partial x^{i-1}} & =C_{i-1,1}F_1(x). \end{array}\]
Cherchons à quelle condition on pourra remplacer les éléments \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{i-1}(x)\) respectivement par \(\frac{\partial^{i-1}F_i}{\partial x^{i-1}}\), \(\frac{\partial^{i-2}F_i}{\partial x^{i-2}}\), \(\ldots\), \(\frac{\partial F_i}{\partial x}\), sans que le système total cesse d'être fondamental. Comme l'on sait, la condition est que le déterminant des coefficients \(C\) diffère de zéro, c'est-à-dire
\[C_{1,i-1}C_{2,i-2}\ldots C_{i-2,2}C_{i-1,1}\neq 0.\]
Or, ce produit se calcule facilement, \(C_{j,i-j}\) n'étant autre chose que le coefficient de \(F_{i-j}(x)\) dans l'expression linéaire de \(\frac{\partial^{j}F_i}{\partial x^{j}}\), coefficient qui a été calculé au numéro précédent:
\[C_{j,i-j}=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{i-j+1,i-j}}{(\omega\varepsilon)^{j}}\quad (j=1, 2, 3, \ldots, i-1).\]
La condition devient alors, après réductions,
\[\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\varepsilon_{i-2,i-3}\ldots\varepsilon_{32}\varepsilon_{21}\neq 0,\]
ce que l'on peut aussi écrire
\[\varphi_{ii}(x)\neq 0,\]
à cause (n° \textbf{6}) de la formule
\[\varphi_{ii}(x)=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{32}\varepsilon_{21}}{(i-1)(i-2)\ldots 2.1(\omega\varepsilon)^{i-1}}\varphi_{11}(x).\]

\NFolio{FL83}{75}Par conséquent:

\emph{Lorsque la fonction \(\varphi_{ii}(x)\) n'est pas identiquement nulle, ou, ce qui est la même chose, lorsque le produit \(\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{32}\varepsilon_{21}\) n'est pas nul, on peut, dans le groupe des intégrales \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{i-1}(x)\), \(\ldots\), \(F_\mu(x)\), remplacer les \(i-1\) premières par \(\frac{\partial^{i-1}F_i}{\partial x^{i-1}}\), \(\frac{\partial^{i-2}F_i}{\partial x^{i-2}}\), \(\ldots\), \(\frac{\partial F_i}{\partial x}\), sans que le système total cesse d'être fondamental.}

Il faut observer, en outre, d'après une remarque faite au n° \textbf{5}, que les propriétés du groupe en question sont conservées.

Par exemple, si aucune des constantes \(\varepsilon_{\mu,\mu-1}\), \(\varepsilon_{\mu-1,\mu-2}\), \(\ldots\), \(\varepsilon_{32}\), \(\varepsilon_{21}\) n'est nulle, c'est-à-dire si la fonction \(\varphi_{\mu\mu}(x)\) n'est pas identiquement zéro, le groupe entier des éléments \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_\mu(x)\) pourra se remplacer par le groupe simple
\[\frac{\partial^{\mu-1}F_\mu(x)}{\partial x^{\mu-1}},\quad \frac{\partial^{\mu-2}F_\mu(x)}{\partial x^{\mu-2}},\quad \ldots,\quad \frac{\partial F_\mu}{\partial x},\quad F_\mu.\]

On peut donc substituer à certains éléments d'un même groupe un groupe partiel plus simple, où les relations qui existent entre les fonctions \(\varphi(x)\) sont mises en évidence, chaque solution, dans ce groupe partiel, se déduisant de la dernière par dérivation. Nous sommes ainsi conduits à étudier la distinction des groupes d'intégrales en \emph{sous-groupes.}

\Head{\HeadMark{1-h141}{VI. — Sous-groupes d’intégrales}VI. --- Sous-groupes d'intégrales.}
\textbf{16.} Étant donnée une équation différentielle linéaire et homogène, à coefficients uniformes, on sait qu'à tout point singulier correspondent des groupes d'intégrales, de forme particulière. Chacun de ces groupes donne lieu à son tour à des groupes partiels, indépendants les uns des autres, de telle façon que les relations qui lient entre eux les coefficients uniformes des puissances du logarithme ont lieu chacune à l'intérieur d'un même groupe partiel. De plus, les éléments d'un groupe partiel affectent une forme analytique qui permet d'apercevoir ces relations à leur simple inspection.

C'est cette distinction des groupes d'intégrales fondamentales en \NFolio{FL83}{76}groupes partiels que M. Hamburger a faite le premier\Fn{\emph{Journal de Crelle}, t. 76.}, en appliquant un procédé publié par M. Jordan en 1871\Fn{\emph{Sur la résolution des équations différentielles linéaires} (\emph{Comptes rendus}, t. LXXIII).}.

Or la méthode de M. Hamburger peut s'utiliser d'une manière entièrement analogue dans le cas actuel de l'équation \(P(y)=0\), à coefficients périodiques. Je vais l'appliquer, en me bornant à exposer succinctement les résultats.

\textbf{17.} Soit \(\varepsilon_1\) une racine d'ordre de multiplicité \(\mu_1\) de l'équation fondamentale \(\Delta=0\).

Supposons que, pour \(\varepsilon=\varepsilon_1\), tous les déterminants mineurs, jusqu'à l'ordre \(\lambda-1\) inclusivement, soient nuls dans \(\Delta\), sans que tous ceux d'ordre \(\lambda\) le soient. On démontre qu'il existe alors \(\lambda\) intégrales distinctes \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_\lambda(x)\), satisfaisant aux conditions
\[g_i(x+\omega)=\varepsilon_1g_i(x)\quad (i=1, 2, 3, \ldots, \lambda).\]

Si donc \(\lambda=\mu_1\), ces \(\lambda\) fonctions périodiques de seconde espèce, de même multiplicateur \(\varepsilon_1\), sont toutes les intégrales qui répondent à la racine \(\varepsilon_1\), et nous disons qu'elles constituent \(\mu_1\) groupes partiels d'un élément.

Si \(\lambda\neq\mu_1\), dans le système fondamental \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\), qui a servi à écrire \(\Delta=0\), remplaçons \(\lambda\) éléments par les fonctions \(g(x)\), de manière que le nouveau système \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_\lambda(x)\), \(f_{\lambda+1}(x)\), \(\ldots\), \(f_m(x)\) soit aussi fondamental, et formons le déterminant \(\Delta\) pour ce dernier système: il est de la forme \((\varepsilon_1-\varepsilon)^{\lambda}\Delta'\), \(\Delta'\) étant un déterminant d'ordre \(m-\lambda\), et l'on a (n° \textbf{2})
\[\Delta=(\varepsilon_1-\varepsilon)^{\lambda}\Delta'.\]
Donc \(\lambda\) est moindre que \(\mu_1\).

Cela étant, \(\varepsilon_1\) sera racine \(\mu_1-\lambda\) fois de l'équation \(\Delta'=0\). Supposons que pour \(\varepsilon=\varepsilon_1\) tous les déterminants mineurs jusqu'à l'ordre \(\lambda'-1\) inclusivement soient nuls dans \(\Delta'\), sans que tous ceux d'ordre \(\lambda'\) le soient. On prouve que dans ce cas \(\lambda'\) est au plus égal à \(\lambda\), et il existe \(\lambda'\) intégrales distinctes \(g_1'(x)\), \(g_2'(x)\), \(\ldots\), \(g_{\lambda'}'(x)\), satisfaisant aux conditions
\[g_i'(x+\omega)=\varepsilon_1g_i'(x)+\gamma_i[g_1(x), g_2(x), \ldots, g_\lambda(x)]\quad (i=1, 2, 3, \ldots \lambda'),\] \NFolio{FL83}{77}\(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{\lambda'}\) désignant des fonctions linéaires, homogènes, à coefficients constants, et linéairement indépendantes, de \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_\lambda(x)\).

Si alors \(\lambda+\lambda'=\mu_1\), nous avons les \(\mu_1\) intégrales qui répondent à la racine \(\varepsilon_1\), savoir
\[g_1'(x), g_2'(x), \ldots, g_{\lambda'}'(x), \gamma_1, \gamma_2, \ldots, \gamma_{\lambda'}\text{ et }\gamma_{\lambda'+1}, \gamma_{\lambda'+2}, \ldots, \gamma_\lambda,\]
les \(\lambda-\lambda'\) dernières étant les \(\lambda-\lambda'\) autres combinaisons linéaires de \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_\lambda(x)\), qui ne sont en relation linéaire ni entre elles, ni avec \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{\lambda'}\). Nous disons que ces \(\mu_1\) intégrales constituent \(\lambda'\) groupes partiels de deux éléments
\[\begin{array}{lcll} \text{Premier} & \text{groupe partiel} & g_1'(x) & \gamma_1 \\ \text{Deuxième} & \text{»} & g_2'(x) & \gamma_2 \\ \hdotsfor{4} \\ \lambda'^{\text{ième}} & \text{»} & g_{\lambda'}'(x) & \gamma_{\lambda'} \end{array}\]
dont les propriétés sont
\[g_i'(x+\omega)=\varepsilon_1g_i'(x)+\gamma_i(x),\quad \gamma_i(x+\omega)=\varepsilon_1\gamma_i(x),\]
et \(\lambda-\lambda'\) groupes partiels de un élément
\[\gamma_{\lambda'+1}(x), \gamma_{\lambda'+2}(x), \ldots, \gamma_\lambda(x),\]
tels que
\[\gamma(x+\omega)=\varepsilon_1\gamma(x).\]

Si \(\lambda+\lambda'\neq\mu_1\), dans le système fondamental \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_\lambda(x)\), \(f_{\lambda+1}(x)\), \(\ldots\), \(f_m(x)\), remplaçons \(\lambda+\lambda'\) éléments par les \(\lambda\) fonctions \(\gamma(x)\) et les \(\lambda'\) fonctions \(g'(x)\), de manière que le nouveau système \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_\lambda\), \(g_1'\), \(g_2'\), \(\ldots\), \(g_{\lambda'}'\), \(f_{\lambda+\lambda'+1}(x)\), \(\ldots\), \(f_m(x)\) soit aussi fondamental, et formons le déterminant \(\Delta\) pour ce dernier système: il est de la forme \((\varepsilon_1-\varepsilon)^{\lambda+\lambda'}\Delta''\), \(\Delta''\) étant un déterminant d'ordre \(m-(\lambda+\lambda')\), et l'on a
\[\Delta=(\varepsilon_1-\varepsilon)^{\lambda+\lambda'}\Delta''.\]
Donc \(\lambda+\lambda'\) est moindre que \(\mu_1\).

Cela étant, \(\varepsilon_1\) sera racine \(\mu_1-(\lambda+\lambda')\) fois de l'équation \(\Delta''=0\). Soit \(\lambda''\) le nombre analogue pour \(\Delta''\) aux nombres \(\lambda\) et \(\lambda'\). On prouve que \(\lambda''\) est au plus égal à \(\lambda'\), et, si \(\lambda+\lambda'+\lambda'''\Sic{12}=\mu_1\), il y a \(\mu_1\) intégrales répondant à la racine \(\varepsilon_1\), et constituant \(\lambda''\) groupes partiels de trois éléments, \NFolio{FL83}{78}\(\lambda'-\lambda''\) groupes partiels de deux éléments, et \(\lambda-\lambda'\) groupes partiels de un élément.

Si \(\lambda+\lambda'+\lambda''\neq\mu_1\), on reconnaîtra qu'il lui est inférieur, et l'on continuera de la même façon jusqu'à ce que l'on soit arrivé au nombre \(\lambda^{(\varkappa)}\), tel que \(\lambda+\lambda'+\lambda''+\ldots+\lambda^{(\varkappa)}=\mu_1\).

Dans la série \(\lambda\), \(\lambda'\), \(\lambda''\), \(\ldots\), \(\lambda^{(\varkappa)}\), chaque nombre sera au plus égal au précédent, et l'on aura alors un groupe de \(\mu_1\) intégrales, répondant à la racine \(\varepsilon_1\), et se distinguant en \(\lambda\) groupes partiels de la manière suivante:
\[\begin{array}{cccc} \lambda^{(\varkappa)} & \text{groupes partiels de} & \varkappa+1 & \text{éléments.} \\ \lambda^{(\varkappa-1)}-\lambda^{(\varkappa)} & \text{»} & \varkappa & \text{»} \\ \hdotsfor{4} \\ \lambda'-\lambda'' & \text{»} & 2 & \text{»} \\ \lambda-\lambda' & \text{»} & 1 & \text{»} \end{array}\]
Les \(\nu\) intégrales \(G_1(x)\), \(G_2(x)\), \(\ldots\), \(G_\nu(x)\), qui composent un des groupes partiels de \(\nu\) éléments, satisfont aux relations
\[\begin{array}{lll} G_1(x+\omega) & =\varepsilon_1G_1(x), & \\ G_2(x+\omega) & =G_1(x) & +\varepsilon_1G_2(x), \\ G_3(x+\omega) & =G_2(x) & +\varepsilon_1G_3(x), \\ \hdotsfor{3}, \\ G_\nu(x+\omega) & =G_{\nu-1}(x) & +\varepsilon_1G_\nu(x). \end{array}\]

Les nombres \(\lambda\) sont, d'ailleurs, bien déterminés, d'après l'énoncé final du n° \textbf{2}, et entièrement indépendants du système fondamental \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) choisi arbitrairement au début.

\textbf{18.} M. Casorati a montré récemment\Fn{\emph{Comptes rendus}, t. XCII, n\textsuperscript{os} 4 et 5.} comment, en précisant le procédé de M. Hamburger, on peut énoncer les conclusions précédentes sous une forme plus simple, que M. Stickelberger a obtenue par une autre voie. Il est possible de rattacher directement au déterminant \(\Delta\) et le nombre des groupes partiels, et le nombre des éléments qui composent chacun d'eux. Il suffit pour cela d'utiliser convenablement la notion des diviseurs élémentaires de M. Weierstrass.

Soit, en effet, \(l^{(i)}\) l'exposant de la plus haute puissance de \(\varepsilon_1-\varepsilon\) par \NFolio{FL83}{79}laquelle sont divisibles à la fois tous les déterminants mineurs d'ordre \(i\), dans le déterminant \(\Delta\), auquel cas \(l^{(\lambda)}=0\) et \(l=\mu_1\). On a nécessairement
\[l>l'>l''\ldots>l^{(\lambda-1)},\]
et, si l'on pose
\[l-l'=w,\quad l'-l''=w',\quad \ldots,\quad l^{(\lambda-2)}-l^{(\lambda-1)}=w^{(\lambda-2)},\quad l^{(\lambda-1)}=w^{(\lambda-1)},\]
les nombres \(w\), \(w'\), \(w''\), \(\ldots\), \(w^{(\lambda-1)}\) sont tous positifs. M. Weierstrass appelle \emph{diviseurs élémentaires} du déterminant \(\Delta\), relatifs au facteur \(\varepsilon_1-\varepsilon\), les puissances
\[(\varepsilon_1-\varepsilon)^{w}, (\varepsilon_1-\varepsilon)^{w'}, \ldots, (\varepsilon_1-\varepsilon)^{w^{(\lambda-1)}},\]
dont les \(\lambda-i\) dernières, multipliées entre elles, donnent \(l^{(i)}\Sic{13}\).

Or les déterminants \(\Delta\) et \(\Delta_1\) du n° \textbf{2} possèdent les mêmes diviseurs élémentaires. La démonstration même de M. Hamburger\Fn{\emph{Journal de Crelle}, t. 76, p. 115, 116 et 117.}, relative aux propriétés communes à ces deux déterminants, le fait voir. Cela posé, M. Casorati établit que la conclusion de M. Hamburger revient à la proposition suivante:

\emph{Soit \(\varepsilon_1\) une racine, d'ordre de multiplicité \(\mu_1\), de l'équation fondamentale \(\Delta=0\), et soit}
\[(\varepsilon_1-\varepsilon)^{w},\quad (\varepsilon_1-\varepsilon)^{w^{1}}\Sic{14},\quad \ldots,\quad (\varepsilon_1-\varepsilon)^{w^{(\lambda-1)}}\]
\emph{la suite des diviseurs élémentaires du déterminant \(\Delta\), relatifs au facteur \(\varepsilon_1-\varepsilon\); le groupe des \(\mu_1\) intégrales qui répondent à la racine \(\varepsilon_1\) donne lieu à autant de groupes partiels qu'il y a de diviseurs dans la suite précédente, et chaque groupe partiel contient un nombre d'éléments égal à l'exposant du diviseur qui lui correspond.}

Par exemple, si \(\lambda=1\), il y a un seul groupe partiel de \(\mu_1\) éléments. Si \(\lambda=\mu_1\), il y a \(\mu_1\) groupes partiels, chacun d'un élément.

\textbf{19.} En opérant comme l'a fait M. Hamburger dans sa recherche analogue\Fn{\emph{Journal de Crelle}, t. 76, p. 122 et 123.}, on trouve sans peine la forme analytique des \(\nu\) intégrales \NFolio{FL83}{80}uniformes \(G_1(x)\), \(G_2(x)\), \(\ldots\), \(G_\nu(x)\) qui composent un groupe partiel de \(\nu\) éléments et qui satisfont aux conditions
\[G_i(x+\omega)=G_{i-1}(x)+\varepsilon_1G_i(x)\quad (i=1, 2, 3, \ldots, \nu).\]

Si l'on désigne par \(g(x)\) une expression de la forme \(\mathcal{P}(x)\) du n° \textbf{11},
\[g(x)=\varpi_1(x)+x\varpi_2(x)+x^{2}\varpi_3(x)+\ldots+x^{\nu-1}\varpi_\nu(x),\]
de degré \(\nu-1\), \(\varpi_\nu(x)\) n'étant pas identiquement nul, on obtient les expressions suivantes:
\[\begin{array}{ll} G_1(x) & =\varepsilon_1^{\nu-1}\delta^{\nu-1}g(x), \\ G_2(x) & =\varepsilon_1^{\nu-2}\delta^{\nu-2}g(x), \\ G_3(x) & =\varepsilon_1^{\nu-3}\delta^{\nu-3}g(x), \\ \hdotsfor{2}, \\ G_{\nu-1}(x) & =\varepsilon_1\delta g(x), \\ G_\nu(x) & =g(x), \end{array}\]
\(\delta^{i}g(x)\) représentant la différence d'ordre \(i\) de \(g(x)\) pour l'accroissement \(\omega\) de \(x\), mais en changeant \(x\) en \(x+\omega\), seulement en dehors des coefficients \(\varpi(x)\), ces coefficients restant invariables.

\textbf{20.} Je vais substituer au groupe partiel \(G_1(x)\), \(G_2(x)\), \(\ldots\), \(G_\nu(x)\) un groupe partiel équivalent, de forme analytique plus commode dans les applications, vu que chaque élément se déduira du dernier par simple dérivation.

Les conditions
\[G_i(x+\omega)=G_{i-1}(x)+\varepsilon_1G_i(x),\]
auxquelles satisfont les fonctions \(G(x)\), étant un cas particulier des conditions du n° \textbf{6},
\[F_i(x+\omega)=\varepsilon_{i1}F_1(x)+\varepsilon_{i2}F_2(x)+\ldots+\varepsilon_{i,i-1}F_{i-1}(x)+\varepsilon F_i(x),\]
auxquelles satisfaisaient les \(\mu\) fonctions \(F(x)\), on voit déjà (n° \textbf{6}) que \(G_\nu(x)\) est de la forme
\[G_\nu(x)=g(x)=\varpi_1(x)+x\varpi_2(x)+\ldots+x^{\nu-1}\varpi_\nu(x),\]
les fonctions \(\varpi(x)\) étant périodiques de seconde espèce, de même multiplicateur \(\varepsilon_1\); en outre, la relation
\[\varphi_{ii}=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{32}\varepsilon_{21}}{(i-1)(i-2)\ldots 2.1.(\omega\varepsilon)^{i-1}}\varphi_{11}\] \NFolio{FL83}{81}du n° \textbf{6} montre que \(\varpi_\nu(x)\) n'est pas identiquement nul, car ici \(\varepsilon_{21}\), \(\varepsilon_{32}\), \(\ldots\), \(\varepsilon_{\nu,\nu-1}\) sont égaux à l'unité. Nous retrouvons ainsi la forme de \(G_\nu(x)\) mentionnée plus haut.

Mais raisonnons actuellement sur le groupe partiel \(G(x)\) comme on a raisonné au n° \textbf{14} sur le groupe des \(F(x)\); nous voyons que l'intégrale \(\frac{\partial^{j}G_\nu(x)}{\partial x^{j}}\), c'est-à-dire la dérivée prise en considérant les coefficients \(\varpi(x)\) comme des constantes, est une combinaison linéaire de \(G_1(x)\), \(G_2(x)\), \(\ldots\), \(G_{\nu-j}(x)\). D'autre part, \(\varpi_\nu(x)\) n'est pas identiquement nul. On peut donc (n° \textbf{15}), sans que le système total cesse d'être fondamental, substituer au groupe partiel \(G_1(x)\), \(G_2(x)\), \(\ldots\), \(G_\nu(x)\) le groupe partiel \(\frac{\partial^{\nu-1}G_\nu(x)}{\partial x^{\nu-1}}\), \(\frac{\partial^{\nu-2}G_\nu(x)}{\partial x^{\nu-2}}\), \(\ldots\), \(\frac{\partial G_\nu(x)}{\partial x}\), \(G_\nu(x)\).

C'est à ce nouveau groupe partiel que je donnerai spécialement le nom de \emph{sous-groupe.} Il a ce caractère que ses éléments se déduisent tous du dernier par dérivation. Si dans un élément de ce sous-groupe on change \(x\) en \(x+\omega\), sa nouvelle valeur ne s'exprimera plus uniquement à l'aide de cet élément et du précédent, comme cela avait lieu pour les \(G(x)\), mais en fonction linéaire de cet élément et de tous les précédents, par des formules faciles à écrire. A chacun des groupes partiels obtenus plus haut, correspond un sous-groupe, et inversement. La forme générale d'un sous-groupe de \(\nu\) éléments est
\[\begin{array}{rl} \frac{\partial^{\nu-1}g(x)}{\partial x^{\nu-1}} & =1.2.3\ldots(\nu-1)\varpi_\nu(x), \\ \frac{\partial^{\nu-2}g(x)}{\partial x^{\nu-2}} & =1.2.3\ldots(\nu-2)[\varpi_{\nu-1}(x)+(\nu-1)x\varpi_\nu(x)]. \\ \frac{\partial^{\nu-3}g(x)}{\partial x^{\nu-3}} & =1.2.3\ldots(\nu-3)\left[\varpi_{\nu-2}(x)+(\nu-2)x\varpi_{\nu-1}(x)+\frac{(\nu-1)(\nu-2)}{1.2}x^{2}\varpi_\nu(x)\right], \\ \hdotsfor{2}, \\ \frac{\partial g(x)}{\partial x} & =\varpi_2(x)+2x\varpi_3(x)+\ldots+(\nu-1)x^{\nu-2}\varpi_\nu(x), \\ g(x) & =\varpi_1(x)+x\varpi_2(x)+x^{2}\varpi_3(x)+\ldots+x^{\nu-1}\varpi_\nu(x), \end{array}\]
les fonctions \(\varpi(x)\) étant périodiques de seconde espèce, de même multiplicateur, la dernière \(\varpi_\nu(x)\) n'étant pas identiquement nulle.

J'ai obtenu les sous-groupes en utilisant les considérations des n\textsuperscript{os} \textbf{14} et \textbf{15}, qui me sont propres. Mais il est clair qu'on peut les déduire des \NFolio{FL83}{82}expressions trouvées au n° \textbf{19} pour les éléments d'un groupe partiel. Il suffit de remarquer que \(\delta^{i}g(x)\) est une combinaison linéaire des dérivées \(\frac{\partial^{i}g(x)}{\partial x^{i}}\), \(\frac{\partial^{i+1}g(x)}{\partial x^{i+1}}\), \(\ldots\), \(\frac{\partial^{\nu-1}g(x)}{\partial x^{\nu-1}}\).

\textbf{21.} Je termine ce sujet par une remarque concernant une intégrale de la forme
\[\psi_1(x)+x\psi_2(x)+x^{2}\psi_3(x)+\ldots+x^{i-1}\psi_i(x),\]
les fonctions \(\psi(x)\) étant périodiques de seconde espèce de même multiplicateur \(\varepsilon\).

Cette intégrale est forcément (n° \textbf{12}) une combinaison linéaire des éléments des sous-groupes qui répondent à la racine \(\varepsilon\) de l'équation fondamentale \(\Delta=0\). Mais je dis qu'\emph{elle contiendra tout au plus ceux de ces éléments où le plus haut exposant de \(x\) est inférieur à \(i\), c'est-à-dire les \(i\) premiers éléments de chaque sous-groupe, tels que}
\[\frac{\partial^{\nu-1}g(x)}{\partial x^{\nu-1}}, \frac{\partial^{\nu-2}g(x)}{\partial x^{\nu-2}}, \ldots, \frac{\partial^{\nu-i}g(x)}{\partial x^{\nu-i}}.\]

Si, en effet, elle contenait d'autres éléments, soient
\[\begin{array}{l} \varpi_{11}(x)+x\varpi_{12}(x)+\ldots+x^{i-1+j}\varpi_{1,i+j}(x), \\ \varpi_{21}(x)+x\varpi_{22}(x)+\ldots+x^{i-1+j}\varpi_{2,i+j}(x), \\ \hdotsfor{1} \end{array}\]
ceux de ces derniers où le plus haut exposant de \(x\) est le plus grand. On aurait, en identifiant,
\[C_1\varpi_{1,i+j}(x)+C_2\varpi_{2,i+j}(x)+\ldots=0,\]
ce qui est impossible, car aucune des fonctions \(\varpi_{1,i+j}(x)\), \(\varpi_{2,i+j}(x)\), \(\ldots\), qui terminent les éléments des sous-groupes, n'est identiquement nulle, et de plus ces fonctions sont linéairement indépendantes, puisqu'elles sont, à des facteurs constants près, des éléments des sous-groupes.

\Head{\HeadMark{1-h171}{VII. — Conclusions}VII. --- Conclusions.}
\textbf{22.} Nous avons reconnu (n° \textbf{4}) que:

\emph{L'équation différentielle \(P(y)=0\) admet toujours comme intégrale au moins une fonction périodique de seconde espèce.}

\NFolio{FL83}{83}Nous avons même constaté que:

\(P=0\) \emph{admet comme intégrales linéairement indépendantes au moins autant de fonctions périodiques de seconde espèce que l'équation fondamentales\Sic{15} a de racines distinctes, c'est-à-dire qu'il y a de groupes \(\Phi\).}

\emph{Si, en particulier, l'équation fondamentale n'a que des racines simples, \(P=0\) admet \(m\) solutions périodiques de seconde espèce distinctes.}

Il est facile d'évaluer exactement, et dans tous les cas, le nombre des intégrales distinctesqui\Sic{16} sont périodiques de seconde espèce.

Si je considère les \(m\) intégrales qui composent l'ensemble des sous-groupes répondant aux diverses racines de l'équation fondamentale \(\Delta=0\), j'observe que, parmi elles, les premières de chaque sous-groupe et celles-là seulement sont des fonctions périodiques de seconde espèce. On peut donc conclure déjà que \(P=0\) admet comme solutions distinctes au moins autant de fonctions périodiques de seconde espèce qu'il y a de sous-groupes.

Je dis maintenant que \(P=0\) n'en admet pas davantage. Soient en effet \(\beta\) le nombre total des sous-groupes, et \(y_1\), \(y_2\), \(\ldots\), \(y_\beta\) les premiers éléments de chacun d'eux. Une intégrale périodique de seconde espèce est forcément (n° \textbf{21}) une combinaison linéaire de \(y_1\), \(y_2\), \(\ldots\), \(y_\beta\) tout au plus. Or, avec \(\beta\) quantités, on ne peut former plus de \(\beta\) combinaisons linéaires distinctes; donc il n'existe pas plus de \(\beta\) intégrales périodiques linéairement indépendantes.

D'où cette proposition:

\emph{L'équation \(P=0\) admet comme intégrales distinctes exactement autant de fonctions périodiques de seconde espèce qu'il existe de sous-groupes.}

Supposons que la racine \(\varepsilon_1\) de \(\Delta=0\) annule tous les déterminants mineurs de \(\Delta\) jusqu'à l'ordre \(\lambda\) exclusivement; à cette racine correspondent alors (n° \textbf{17}) \(\lambda\) sous-groupes. D'où cet énoncé, équivalent au précédent:

\emph{Soient \(\varepsilon_1\), \(\varepsilon\Sic{17}\), \(\ldots\), \(\varepsilon_n\) les \(n\) racines distinctes de l'équation fondamentale \(\Delta=0\); si \(\lambda_i\) désigne l'ordre à partir duquel les déterminants mineurs de \(\Delta\) cessent d'être tous nuls pour \(\varepsilon_1\Sic{18}=\varepsilon_i\), la somme \(\lambda_1+\lambda_2+\ldots+\lambda_n\) est le nombre exact des fonctions périodiques de seconde espèce, linéairement indépendantes, qui satisfont à \(P=0\).}

\NFolio{FL83}{84}\textbf{23.} On déduit de là que:

\emph{Pour que \(P=0\) admette comme intégrales distinctes \(m\) fonctions périodiques de seconde espèce, il faut et il suffit qu'il existe \(m\) sous-groupes.}

Ou encore:

\emph{Pour que \(P=0\) admette comme intégrales distinctes \(m\) fonctions périodiques de seconde espèce, il faut et il suffit que chaque racine de \(\Delta=0\) annule tous les mineurs de \(\Delta\) jusqu'à l'ordre égal au degré de multiplicité de cette racine exclusivement.}

Les mêmes propositions s'énoncent aussi simplement à l'aide des diviseurs élémentaires de M. Weierstrass.

\textbf{24.} \emph{Les multiplicateurs des solutions périodiques sont les racines de l'équation fondamentale.}

Une ou plusieurs de ces racines pouvant être égales à l'unité, il peut y avoir des solutions périodiques de première espèce.

Si à chacune des racines \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) de l'équation fondamentale correspond un seul sous-groupe, c'est-à-dire si le nombre des sous-groupes est égal au nombre des groupes \(\Phi\), c'est-à-dire encore (n° \textbf{17}), si \(\lambda_1=\lambda_2=\ldots=\lambda_n=1\), les solutions périodiques, qui sont alors au nombre de \(n\), ont des multiplicateurs distincts, égaux respectivement à \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\). Sinon, plusieurs solutions périodiques auront même multiplicateur. La condition pour qu'elles aient toutes le même serait que l'équation fondamentale eût toutes ses racines égales entre elles. En particulier:

\emph{Pour que \(P=0\) admette comme intégrales distinctes \(m\) fonctions périodiques de première espèce, il faut et il suffit que les éléments du déterminant \(\Delta\) soient tous nuls pour \(\varepsilon=1\).}

\textbf{25.} L'équation \(P=0\) ayant \(\lambda_1+\lambda_2+\ldots+\lambda_n\) solutions périodiques de seconde espèce distinctes, et n'en ayant pas davantage, admet \(m-(\lambda_1+\lambda_2+\ldots+\lambda_n)\) solutions distinctes non périodiques, et, dans tout système fondamental d'intégrales, il y en a au moins ce nombre. Si l'on considère le système fondamental que constituent les éléments de tous les sous-groupes, on voit que \emph{les solutions non périodiques, dans ce système, au nombre de \(m-(\lambda_1+\lambda_2+\ldots+\lambda_n)\), affectent la forme de polynômes entiers en \(x\), ayant pour coefficients des fonctions} \NFolio{FL83}{85}\emph{périodiques de seconde espèce. Dans chaque polynôme, les coefficients périodiques ont le même multiplicateur, qui est d'ailleurs une racine de l'équation fondamentale.}

\textbf{26.} Observons enfin que les fonctions périodiques de seconde espèce s'expriment à l'aide des fonctions de première.

Soit, en effet, \(\mathcal{F}(x)\) une fonction uniforme, telle que
\[\mathcal{F}(x+\omega)=\varepsilon\mathcal{F}(x).\]
Posons \(\varepsilon=e^{\omega r}\) et prenons pour \(r\) une quelconque des valeurs de \(\frac{\log\varepsilon}{\omega}\). La fonction \(e^{-rx}\mathcal{F}(x)\) admet évidemment la période \(\omega\). Si je la désigne par \(\theta(x)\), on a
\[\mathcal{F}(x)=e^{rx}\theta(x),\]
et, par conséquent:

\emph{Une fonction uniforme, périodique de seconde espèce, de période \(\omega\) et de multiplicateur \(\varepsilon\), est de la forme \(e^{rx}\theta(x)\), \(r\) désignant une quelconque des valeurs de \(\frac{\log\varepsilon}{\omega}\), et \(\theta(x)\) une fonction uniforme, périodique de première espèce, de période \(\omega\).}

Pour deux fonctions périodiques de seconde espèce, à même période et à même multiplicateur, les deux quantités \(r\) différeront ou de zéro ou d'un multiple de \(\frac{2\pi}{\omega}\sqrt{-1}\); si les multiplicateurs sont distincts, la différence des quantités \(r\) ne sera ni nulle, ni un multiple de \(\frac{2\pi}{\omega}\sqrt{-1}\).

De là les conséquences suivantes:

\emph{Si l'équation fondamentale n'a que des racines simples, les éléments du système \(S\) sont de la forme}
\[e^{r_i x}\theta^{(i)}(x)\quad (i=1, 2, 3, \ldots, m),\]
\emph{les différences mutuelles des quantités \(r_i\) ne pouvant être ni nulles, ni un multiple de \(\frac{2\pi}{\omega}\sqrt{-1}\).}

\emph{Si l'équation fondamentale a des racines multiples, les \(\mu\) éléments du système \(S\) qui composent le groupe \(\Phi\) répondant à la racine \(\varepsilon=e^{\omega r}\)} \NFolio{FL83}{86}\emph{d'ordre \(\mu\) sont de la forme}
\[\begin{aligned} & e^{rx}\theta_{11}(x), \\ & e^{rx}[\theta_{21}(x)+x\theta_{22}(x)], \\ & e^{rx}[\theta_{31}(x)+x\theta_{32}(x)+x^2\theta_{33}(x)], \\ \hdotsfor{2}, \\ & e^{rx}[\theta_{\mu 1}(x)+x\theta_{\mu 2}(x)+x^2\theta_{\mu 3}(x)+\ldots+x^{\mu-1}\theta_{\mu\mu}(x)], \end{aligned}\]
\emph{les différences mutuelles des quantités \(r_1\), \(r_2\), \(\ldots\), \(r_n\), relatives aux différents groupes, ne pouvant être ni nulles, ni un multiple de \(\frac{2\pi}{\omega}\sqrt{-1}\). Les fonctions périodiques \(\theta(x)\), appartenant à un même groupe, sont d'ailleurs des combinaisons linéaires de celles d'entre elles dont le second indice est l'unité, et en particulier \(\theta_{11}(x)\), \(\theta_{22}(x)\), \(\ldots\), \(\theta_{\mu\mu}(x)\) ne diffèrent mutuellement que par des facteurs constants.}

\emph{Les éléments qui constituent un sous-groupe de \(\nu\) éléments, déduit du groupe \(\Phi\), seront de la forme}
\[\begin{aligned} & \frac{\partial^{\nu-1}g(x)}{\partial x^{\nu-1}} && =1.2.3\ldots(\nu-1)e^{rx}\theta_\nu(x), \\ & \frac{\partial^{\nu-2}g(x)}{\partial x^{\nu-2}} && =1.2.3\ldots(\nu-2)e^{rx}[\theta_{\nu-1}(x)+(\nu-1)x\theta_\nu(x)], \\ \hdotsfor{4}, \\ & \frac{\partial g(x)}{\partial x} && =e^{rx}[\theta_2(x)+2x\theta_3(x)+\ldots+(\nu-1)x^{\nu-2}\theta_\nu(x)], \\ & g(x) && =e^{rx}[\theta_1(x)+x\theta_2(x)+x^2\theta_3(x)+\ldots+x^{\nu-1}\theta_\nu(x)], \end{aligned}\]
\emph{la fonction périodique \(\theta_\nu(x)\) n'étant pas identiquement nulle.}

\Head{\HeadMark{1-h202}{VIII. — Cas où P(y) = 0 est à coefficients constants}VIII. --- Cas où \(P(y)=0\) est à coefficients constants.}
\textbf{27.} Lorsque les coefficients \(p_1\), \(p_2\), \(\ldots\), \(p_m\) de l'équation différentielle proposée sont des constantes, ils peuvent être considérés comme périodiques, de période arbitraire. De là la possibilité de retrouver, par les considérations précédentes, la forme analytique des solutions, bien connue dans ce cas. Pour y arriver, on peut suivre différentes voies.

Soit \(\omega\) une quantité quelconque. Regardons \(p_1\), \(p_2\), \(\ldots\), \(p_m\) comme périodiques, de période \(\omega\). Je me bornerai à examiner le cas où \NFolio{FL83}{87}l'équation fondamentale \(\Delta=0\), relative à la période \(\omega\), n'a que des racines simples \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\).

\(P=0\) admet alors comme intégrales distinctes \(m\) fonctions périodiques de seconde espèce, de période \(\omega\) et de multiplicateurs respectifs \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\). Désignons par \(F(x)\) l'une d'elles, telle que
\[F(x+\omega)=\varepsilon F(x).\]
Les coefficients constants \(p\) pouvant être considérés comme possédant aussi les périodes quelconques \(\omega'\), \(\omega''\), \(\ldots\), les fonctions \(F(x+\omega')\), \(F(x+\omega'')\), \(\ldots\) sont aussi des intégrales. Or on a
\[F(x+\omega'+\omega)=\varepsilon F(x+\omega'),\quad F(x+\omega''+\omega)=\varepsilon F(x+\omega''),\quad \ldots.\]
Ces intégrales prennent donc le même multiplicateur \(\varepsilon\) que \(F(x)\), lorsqu'on y change \(x\) en \(x+\omega\). D'où (n° \textbf{12}) les égalités
\[F(x+\omega')=\varepsilon' F(x),\quad F(x+\omega'')=\varepsilon'' F(x),\quad \ldots,\]
\(\varepsilon'\), \(\varepsilon''\), \(\ldots\) étant des constantes; et, par conséquent, la fonction \(F(x)\) est périodique de seconde espèce à période arbitraire. Elle est donc de la forme
\[F(x)=Ce^{\rho x},\]
\(C\) et \(\rho\) désignant des constantes. A cause de
\[F(x+\omega)=\varepsilon F(x),\]
on aura
\[e^{\omega\rho}=\varepsilon,\]
c'est-à-dire que \(\rho\) est une des valeurs de \(\frac{\log\varepsilon}{\omega}\).

Si donc l'équation \(\Delta=0\) n'a que des racines simples, \(P=0\) admet \(m\) solutions distinctes de la forme
\[e^{\rho_1 x}, e^{\rho_2 x}, \ldots, e^{\rho_m x},\]
les différences mutuelles des quantités \(\rho\) ne pouvant être ni nulles, ni un multiple de \(\frac{2\pi}{\omega}\sqrt{-1}\).

Les fonctions périodiques désignées par \(\theta(x)\) au n° \textbf{26} sont ici de la forme \(Ce^{\frac{2k\pi x}{\omega}\sqrt{-1}}\).

\NFolio{FL83}{88}On sait que les quantités \(\rho\) sont les racines de l'équation algébrique
\[\rho^m+p_1\rho^{m-1}+\ldots+p_{m-1}\rho+p_m=0,\]
qu'on appelle ordinairement l'équation caractéristique. On voit donc que l'équation caractéristique a pour racines les logarithmes, divisés par \(\omega\), des racines de l'équation fondamentale relative à la période \(\omega\).

Dans le cas considéré, où \(\Delta=0\) n'a que des racines simples, l'équation caractéristique a aussi ses racines distinctes. Mais cette dernière peut n'avoir que des racines simples, \(\Delta=0\) ayant des racines multiples. C'est ce qui a lieu lorsque, parmi les différences mutuelles des racines de l'équation caractéristique, il y a des multiples entiers de \(\frac{2\pi}{\omega}\sqrt{-1}\).

Dans ce travail, j'ai considéré une équation différentielle linéaire, homogène, \(P=0\), à coefficients uniformes, et admettant une période \(\omega\), l'intégrale générale étant supposée uniforme. J'ai obtenu la forme analytique des solutions. Les équations à coefficients constants rentrant dans le type \(P=0\), on peut retrouver par cette voie les expressions connues de leurs intégrales. L'équation de Lamé, qu'ont mise en lumière les profondes recherches de M. Hermite, et, en général, la classe importante des équations à coefficients doublement périodiques, récemment étudiées par M. Picard, rentrent aussi dans le type \(P=0\), et constituent le cas intermédiaire entre le cas des coefficients à une seule période et celui des coefficients constants. Ces équations possèdent donc un système fondamental d'intégrales tel que \(S\), et la question de déterminer la forme de leurs solutions revient à trouver la forme plus particulière qu'affectent les fonctions périodiques désignées par \(\theta(x)\), lorsque les coefficients \(p\) admettent une seconde période \(\omega'\). Posé dans ces termes, le problème a une solution facile, que je me propose d'exposer ultérieurement.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{2}{No. 2}{2. Coefficients doublement périodiques (1884)}
\Source{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (3) 1 (1884), pp.~181--238}
\PaperTitle{\NFolio{FL84a}{181}SUR LES ÉQUATIONS DIFFÉRENTIELLES LINÉAIRES A COEFFICIENTS DOUBLEMENT PÉRIODIQUES,}
\Center{\Name{Par} M. G. FLOQUET,}
\Center{PROFESSEUR A LA FACULTÉ DES SCIENCES DE NANCY.}
Dans un travail antérieur\Fn{\emph{Annales de l'École Normale supérieure} (février et mars 1883).}, j'ai considéré une équation différentielle linéaire homogène, d'ordre \(m\), à coefficients uniformes, et dont l'intégrale générale était supposée uniforme. J'ai regardé les coefficients comme simplement périodiques, de même période \(\omega\), et j'ai établi que cette périodicité entraînait l'existence de \(m\) solutions distinctes de la forme
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+x^2\varphi_2(x)+\ldots+x^i\varphi_i(x),\]
où \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\) désignent des fonctions simplement périodiques de seconde espèce, de même multiplicateur, et de la période \(\omega\). Les expressions \(\mathcal{P}(x)\) se réduisent généralement à leur premier terme, de sorte que, en général, il existe \(m\) solutions distinctes qui sont simplement périodiques de seconde espèce. Il y a d'ailleurs toujours une solution de cette nature.

Il est tout indiqué d'examiner ensuite le cas plus spécial des coefficients doublement périodiques. Ce sont les beaux travaux de M. Hermite sur l'équation de Lamé qui ont suggéré l'étude de ce cas important, et l'intégration de cette équation, celle de certaines équations particulières, les recherches de M. Picard\Fn{\emph{Journal de Crelle}, t. 90.}, de M. Mittag-Leffler \NFolio{FL84a}{182}sur les équations d'ordre quelconque, ont montré combien sont intéressantes, dans ce cas, les propriétés des intégrales.

Je me suis proposé ici, \emph{étant donné que les coefficients de l'équation considérée admettent deux périodes distinctes \(\omega\) et \(\omega'\), de trouver comment cette double périodicité se traduit dans la forme des intégrales.}

J'ai résolu la question en prouvant qu'il existe \(m\) solutions distinctes affectant la forme de polynômes aux deux variables \(x\) et \(Z(x)\), les coefficients de chaque polynôme étant des fonctions doublement périodiques de seconde espèce, de mêmes multiplicateurs, aux périodes \(\omega\) et \(\omega'\); \(Z(x)\) désigne une fonction uniforme qui augmente de quantités constantes quand on y remplace \(x\) par \(x+\omega\) ou par \(x+\omega'\)
\[Z(x+\omega)=Z(x)+q,\quad Z(x+\omega')=Z(x)+q',\]
et telle que \(\omega q'-q\omega'\) diffère de zéro. Si, dans le rapport \(\frac{\omega'}{\omega}\), le coefficient de \(\sqrt{-1}\) est positif, on prendra
\[Z(x)=\mathcal{D}\log\theta(x)=\frac{\theta'(x)}{\theta(x)},\]
\(\theta(x)\) étant l'une des quatre fonctions \(\theta\), auquel cas on aura
\[q=0,\quad q'=-\frac{2\pi\sqrt{-1}}{\omega},\quad \omega q'-q\omega'=-2\pi\sqrt{-1}.\]
Si, au contraire, le coefficient de \(\sqrt{-1}\) est négatif, on prendra
\[Z(x)=\mathcal{D}\log\vartheta(x)=\frac{\vartheta'(x)}{\vartheta(x)},\]
\(\vartheta(x)\) étant l'une des fonctions \(\vartheta\), et l'on aura
\[q=\frac{2\pi\sqrt{-1}}{\omega'},\quad q'=0,\quad \omega q'-q\omega'=-2\pi\sqrt{-1}.\]

Nos polynômes en \(x\) et \(Z(x)\) se réduisent généralement à leur terme indépendant de ces variables, de sorte que, en général, il existe un système fondamental d'intégrales doublement périodiques de seconde espèce, ce qui constitue le beau théorème de M. Picard. Je démontre d'ailleurs que, pour qu'il en soit ainsi, il faut et il suffit que deux équations algébriques, appelées équations fondamentales, aient leurs \NFolio{FL84a}{183}racines inégales, ou au moins que les racines multiples remplissent certaines conditions déterminées. Il y a toujours une solution de seconde espèce, et j'étudie, dans un cas quelconque, le nombre de celles qui sont distinctes.

Les fonctions doublement périodiques, soit de première espèce, soit de seconde espèce, qui vont figurer dans ce travail, étant toujours aux périodes \(\omega\) et \(\omega'\), je me dispenserai de spécifier chaque fois ces deux périodes.

Pour abréger, j'écrirai s. p. d. s. e. et d. p. d. s. e. au lieu de simplement périodique de seconde espèce et de doublement périodique de seconde espèce. J'écrirai pareillement s. p. d. p. e. et d. p. d. p. e. pour les fonctions de première espèce.

Je continuerai à employer la notation \(\mathcal{P}(x)\) pour désigner une expression de la forme
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^i\varphi_i(x),\]
où \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\) sont des fonctions s. p. d. s. e., de même multiplicateur et de la période \(\omega\). Je dirai alors que cette expression est de la forme \(\mathcal{P}(x)\), avec ce multiplicateur et le degré \(i\).

Je désignerai de même par \(\mathcal{P}'(x)\) une expression telle que
\[\mathcal{P}'(x)=\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\]
où \(\varphi_0'(x)\), \(\varphi_1'(x)\), \(\ldots\), \(\varphi_{i'}'(x)\) sont s. p. d. s. e., de même multiplicateur, et de la période \(\omega'\).

\Head{\HeadMark{2-h222}{I. — Équations fondamentales}I. --- Équations fondamentales.}
\textbf{1.} Soit l'équation différentielle linéaire homogène
\[P(y)=\frac{d^m y}{dx^m}+p_1\frac{d^{m-1}y}{dx^{m-1}}+p_2\frac{d^{m-2}y}{dx^{m-2}}+\ldots+p_m y=0,\]
à coefficients uniformes et doublement périodiques, de périodes \(\omega\) et \(\omega'\), et dont l'intégrale générale est supposée uniforme.

Faisons abstraction, pour le moment, de la période \(\omega'\), et regardons les coefficients comme périodiques, de période \(\omega\).

L'intégration dépend alors d'une certaine équation algébrique \(\Delta=0\), \NFolio{FL84a}{184}que j'ai appelée l'\emph{équation fondamentale relative à la période \(\omega\)}, et dont le premier membre est un déterminant
\[\Delta=\begin{vmatrix} A_{11}-\varepsilon & A_{12} & \ldots & A_{1m} \\ A_{21} & A_{22}-\varepsilon & \ldots & A_{2m} \\ \hdotsfor{4} \\ A_{m1} & A_{m2} & \ldots & A_{mm}-\varepsilon \end{vmatrix},\]
de degré \(m\) par rapport à l'inconnue \(\varepsilon\)\Fn{\emph{Annales de l'École Normale supérieure}, p. 49; 1883.}.

Chaque racine \(\varepsilon_i\) de \(\Delta=0\) a, pour ainsi dire, deux caractéristiques, son degré de multiplicité \(\mu_i\) et l'ordre \(\lambda_i\) à partir duquel les déterminants mineurs de \(\Delta\) cessent d'être tous nuls pour \(\varepsilon=\varepsilon_i\), auquel cas on a \(\lambda_i\leq\mu_i\)\Fn{\emph{Ibid.}, p. 76.}. La première \(\mu_i\) représente le nombre maximum des solutions distinctes qui sont de la forme \(\mathcal{P}(x)\) avec le multiplicateur \(\varepsilon_i\)\Fn{\emph{Ibid.}, p. 70.}, et la seconde \(\lambda_i\) représente le nombre maximum des solutions distinctes qui sont s. p. d. s. e., de période \(\omega\), avec le multiplicateur \(\varepsilon_i\)\Fn{\emph{Ibid.}, p. 83.}.

\(\mu_i\) solutions distinctes \(\mathcal{P}(x)\), appartenant au multiplicateur \(\varepsilon_i\), proviennent du \emph{groupe}\Fn{\emph{Ibid.}, p. 52.} d'intégrales corrélatif de la racine \(\varepsilon_i\), et le nombre des \emph{sous-groupes}\Fn{\emph{Ibid.}, p. 75.} engendrés par ce groupe est égal à \(\lambda_i\).

Si \(n\) est le nombre des racines distinctes \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) de \(\Delta=0\), il y a ainsi \(n\) groupes corrélatifs des diverses racines, et leur ensemble comprend \(\mu_1+\mu_2+\ldots+\mu_n\) éléments, c'est-à-dire \(m\) éléments, constituant un système fondamental. Quant au nombre total des sous-groupes, il est égal à \(\lambda_1+\lambda_2+\ldots+\lambda_n\), et je poserai
\[\lambda_1+\lambda_2+\ldots+\lambda_n=\nu,\]
de sorte que \(\nu\) représentera le nombre maximum des solutions distinctes qui sont s. p. d. s. e., de période \(\omega\), tel que \(P=0\) en admette \(\nu\), et pas davantage. Je désignerai par \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\) \(\nu\) solutions distinctes de cette nature.

Toute intégrale de la forme \(\mathcal{P}(x)\) a pour multiplicateur une racine \NFolio{FL84a}{185}de \(\Delta=0\), et, si \(\varepsilon_i\) est cette racine, l'intégrale est une combinaison linéaire des éléments du groupe corrélatif de \(\varepsilon_i\). J'ai même démontré\Fn{\emph{Annales de l'École Normale supérieure}, p. 82; 1883.} que, si cette intégrale de la forme \(\mathcal{P}(x)\) est du degré \(i\), elle s'obtiendra en combinant seulement quelques éléments des divers sous-groupes corrélatifs de \(\varepsilon_i\), ceux du degré égal ou inférieur à \(i\). En particulier, une solution s. p. d. s. e., de période \(\omega\), sera une combinaison linéaire de celles des fonctions \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\) qui appartiennent à son multiplicateur.

Enfin la condition nécessaire et suffisante pour qu'il existe \(m\) intégrales distinctes qui soient s. p. d. s. e., de période \(\omega\), étant que l'on ait \(\nu=m\), ou
\[\lambda_1+\lambda_2+\ldots+\lambda_n=\mu_1+\mu_2+\ldots+\mu_n,\]
équivaudra à
\[\lambda_1=\mu_1,\quad \lambda_2=\mu_2,\quad \ldots,\quad \lambda_n=\mu_n,\]
à cause de \(\lambda_i\leq\mu_i\). Autrement dit, chaque racine doit annuler tous les mineurs de \(\Delta\) jusqu'à l'ordre marqué par son degré de multiplicité exclusivement. Cette condition est remplie d'elle-même lorsque \(\Delta=0\) n'a que des racines simples.

\textbf{2.} Si maintenant nous faisons abstraction de la période \(\omega\), pour n'envisager, dans les coefficients \(p_1\), \(p_2\), \(\ldots\), \(p_m\), que la période \(\omega'\), nous aurons des propriétés en tout point analogues aux précédentes. Nous obtiendrons un système fondamental de solutions de la forme \(\mathcal{P}'(x)\), qui se partagera en groupes et en sous groupes\Sic{19}, et qui sera lié à une certaine équation algébrique
\[\Delta'=\begin{vmatrix} A_{11}'-\varepsilon' & A_{12}' & \ldots & A_{1m}' \\ A_{21}' & A_{22}'-\varepsilon' & \ldots & A_{2m}' \\ \hdotsfor{4} \\ A_{m1}' & A_{m2}' & \ldots & A_{mm}'-\varepsilon' \end{vmatrix}=0,\]
n'ayant, comme \(\Delta=0\), ni racines nulles, ni racines infinies, et qu'on appellera l'\emph{équation fondamentale relative à la période \(\omega'\)}.

Je désignerai par \(n'\) le nombre des racines distinctes de \(\Delta'=0\), par \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_{n'}'\) ces racines, par \(\mu_1'\), \(\mu_2'\), \(\ldots\), \(\mu_{n'}'\) leurs degrés de multiplicité \NFolio{FL84a}{186}respectifs, et par \(\lambda_1'\), \(\lambda_2'\), \(\ldots\), \(\lambda_{n'}'\) les ordres à partir desquels les mineurs de \(\Delta'\) cessent d'être tous nuls, quand on y remplace \(\varepsilon'\) successivement par \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_{n'}'\).

Si je pose
\[\lambda_1'+\lambda_2'+\ldots+\lambda_{n'}'=\nu',\]
\(P=0\) admet alors \(\nu'\) intégrales distinctes s. p. d. s. e., de période \(\omega'\), et n'en admet pas davantage. Je représenterai par \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_{\nu'}'(x)\), \(\nu'\) solutions distinctes de cette nature. Pour exprimer qu'elles sont au nombre de \(m\), on écrira
\[\lambda_1'=\mu_1',\quad \lambda_2'=\mu_2',\quad \ldots,\quad \lambda_{n'}'=\mu_{n'}'.\]

\Head{\HeadMark{2-h234}{II. — Sur le nombre des solutions distinctes qui sont doublement périodiques de seconde espèce}II. --- Sur le nombre des solutions distinctes qui sont doublement périodiques de seconde espèce.}
\textbf{3.} Considérant maintenant les deux périodes simultanées \(\omega\) et \(\omega'\), j'envisage les intégrales désignées au n° \textbf{1} par \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\), et les intégrales désignées au n° \textbf{2} par \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_{\nu'}'(x)\).

Puisque les coefficients de \(P=0\) possèdent la période \(\omega'\), les fonctions \(S_1(x+\omega')\), \(S_2(x+\omega')\), \(\ldots\), \(S_\nu(x+\omega')\) sont aussi des solutions. En outre, comme le changement de \(x\) en \(x+\omega'\) dans l'identité
\[S_i(x+\omega)=\varepsilon_i S_i(x)\]
donne celle-ci
\[S_i(x+\omega'+\omega)=\varepsilon_i S_i(x+\omega'),\]
ces solutions sont s. p. d s. e., de même période \(\omega\) que \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\), et respectivement des mêmes multiplicateurs.

Pareillement, les fonctions \(S_1'(x+\omega)\), \(S_2'(x+\omega)\), \(\ldots\), \(S_{\nu'}'(x+\omega)\) sont des intégrales s. p. d. s. e., de période \(\omega'\), et respectivement des mêmes multiplicateurs que \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_{\nu'}'(x)\).

De cette remarque et d'une proposition rappelée plus haut découle le théorème suivant:

\emph{Si, parmi les intégrales \(S(x)\) ou parmi les intégrales \(S'(x)\), une fonction se trouve seule de son multiplicateur, elle est doublement périodique de seconde espèce.}

En effet, \(S_i(x+\omega')\), par exemple, étant une intégrale de même période \NFolio{FL84a}{187}\(\omega\) et de même multiplicateur \(\varepsilon_i\) que \(S_i(x)\), s'obtiendra en combinant linéairement \(S_i(x)\) et toutes celles des fonctions \(S(x)\) qui appartiennent au multiplicateur \(\varepsilon_i\). Si donc \(S_i(x)\) est seule dans ce cas, on aura
\[S_i(x+\omega')=\varepsilon_i' S_i(x),\]
\(\varepsilon_i'\) étant une constante, c'est-à-dire que \(S_i(x)\) admet aussi \(\omega'\) comme période de seconde espèce.

Supposons que l'une des deux équations fondamentales, \(\Delta=0\) par exemple, n'ait pas de racines multiples; on a alors\Fn{\emph{Annales de l'École Normale supérieure}, p. 52; 1883.}
\[\nu=n=m;\]
autrement dit, les intégrales \(S(x)\) sont au nombre de \(m\), et chacune est seule de son multiplicateur. D'où cette proposition, conséquence du théorème précédent:

\emph{Si l'une des deux équations fondamentales n'a que des racines simples, l'équation \(P=0\) admet comme intégrales distinctes \(m\) fonctions doublement périodiques de seconde espèce.}

Comme, \emph{en général}, une des équations fondamentales aura ses racines toutes différentes entre elles, on peut dire que:

\emph{En général, l'équation \(P=0\) admet, comme intégrales distinctes, \(m\) fonctions doublement périodiques de seconde espèce.}

C'est là le théorème de M. Picard.

\textbf{4.} Il est clair que \(P=0\) n'admet pas toujours ces \(m\) solutions. Le nombre des intégrales distinctes qui sont d. p. d. s. e. ne peut évidemment surpasser celui des intégrales s. p. d. s. e. de l'une ou de l'autre période. Autrement dit:

\emph{Le nombre maximum \(N\) des fonctions distinctes, doublement périodiques de seconde espèce, qui satisfont à l'équation \(P=0\), ne peut surpasser aucun des deux nombres \(\nu\) et \(\nu'\).}

Le plus petit de ces deux nombres est ainsi une limite supérieure du \NFolio{FL84a}{188}nombre \(N\). Cette limite pouvant être inférieure à \(m\), il en est de même du nombre \(N\).

Si, par exemple, l'une des deux équations fondamentales n'a qu'une racine, de degré de multiplicité \(m\), n'annulant pas tous les mineurs du premier ordre, \(P=0\) n'aura pas deux intégrales distinctes d. p. d. s. e.

\textbf{5.} Mais nous allons voir que \(P=0\) admet toujours au moins une solution de cette nature et trouver une limite inférieure du nombre \(N\).

Dans ce but, je remarque que le théorème du n° \textbf{3} peut s'étendre ainsi:

\emph{Si, parmi les intégrales \(S(x)\) ou parmi les intégrales \(S'(x)\), plusieurs fonctions se trouvent du même multiplicateur, il existe au moins une combinaison linéaire de ces fonctions qui est doublement périodique de seconde espèce.}

Supposons, en effet, que \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\) appartiennent au même multiplicateur. Les fonctions \(S_1(x+\omega')\), \(S_2(x+\omega')\), \(\ldots\), \(S_\lambda(x+\omega')\) sont alors des solutions (n° \textbf{3}) admettant, pour la période \(\omega\), ce même multiplicateur. Il en résulte (n° \textbf{1}) que ces solutions sont \(\lambda\) combinaisons linéaires des intégrales \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\), car on suppose que ces intégrales sont les seules à admettre le multiplicateur en question. Le déterminant des \(\lambda^2\) coefficients constants est d'ailleurs différent de zéro. Or j'ai démontré\Fn{\emph{Annales de l'École Normale supérieure}, p. 55; 1883.} que, dans ces conditions, il existe toujours au moins une combinaison linéaire de \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\), qui est s. p. d. s. e., de période \(\omega'\). Comme une pareille combinaison admet évidemment la période de seconde espèce \(\omega\), puisque, pour cette période, les multiplicateurs de \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\) sont égaux, elle constituera une intégrale d. p. d. s. e.

De ce théorème et du théorème n° \textbf{3}, je conclus que:

\emph{L'équation \(P=0\) admet toujours, comme intégrale, une fonction doublement périodique de seconde espèce.}

C'est la proposition qu'ont établie, pour la première fois, MM. Picard\Fn{\emph{Comptes rendus des séances de l'Académie des Sciences}, 16 février 1880.} et Mittag-Leffler\Fn{\emph{Ibid.}}.

\NFolio{FL84a}{189}D'après les deux mêmes théorèmes, à chaque multiplicateur des fonctions \(S(x)\) par exemple, répond au moins une intégrale d. p. d. s. e. Il existe donc au moins autant d'intégrales de cette nature qu'il y a de multiplicateurs, c'est-à-dire au moins \(n\). Elles sont d'ailleurs distinctes, car une relation linéaire et homogène entre elles en donnerait une entre les fonctions \(S(x)\). Par conséquent:

\emph{L'équation \(P=0\) admet comme intégrales linéairement indépendantes au moins autant de fonctions doublement périodiques de seconde espèce que l'une quelconque des équations fondamentales a de racines distinctes.}

Nous avons ainsi une limite inférieure du nombre \(N\). Ce nombre est au moins égal au plus grand des deux entiers \(n\) et \(n'\), et en tout cas au moins égal à l'unité.

\textbf{6.} Nous avons reconnu (n° \textbf{3}) que, si l'une des équations fondamentales n'a que des racines simples, \(P=0\) admet comme intégrales distinctes \(m\) fonctions d. p. d. s. e. Nous en avons conclu que \(P=0\) est \emph{généralement} dans ce cas, en ce sens que \emph{généralement} l'une des équations fondamentales aura toutes ses racines différentes entre elles. Mais il importe de préciser les circonstances où \(P=0\) remplira ces conditions, ce qui peut avoir lieu, comme on va le voir, lorsque \(n\) et \(n'\) diffèrent de \(m\).

Observons d'abord que, si \(N\) est égal à \(m\), il en est de même de \(\nu\) et de \(\nu'\) à cause de l'inégalité
\[N\leq\nu\text{ et }\nu',\]
établie au n° \textbf{4}, les nombres \(\nu\) et \(\nu'\) ne pouvant surpasser \(m\).

Réciproquement, si \(\nu\) et \(\nu'\) sont égaux à \(m\), il en sera de même de \(N\).

Si, en effet, \(\nu\) est égal à \(m\), les intégrales \(S(x)\) étant au nombre de \(m\) constituent un système fondamental.

Soient \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\mu(x)\) toutes celles qui appartiennent à un certain multiplicateur. On a vu que \(S_1(x+\omega')\), \(S_2(x+\omega')\), \(\ldots\), \(S_\mu(x+\omega')\) sont alors \(\mu\) combinaisons linéaires distinctes des solutions \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\mu(x)\). Or j'ai démontré\Fn{\emph{Annales de l'École Normale supérieure}, p. 52; 1883.} que, dans ce cas, on peut toujours combiner linéairement ces \(\mu\) solutions, de manière à obtenir \NFolio{FL84a}{190}\(\mu\) fonctions distinctes \(D(x)\), qui soient de la forme \(\varphi_0'(x)\) ou de la forme
\[\varphi_0'(x)+x\varphi_1'(x)+x^2\varphi_2'(x)+\ldots+x^i\varphi_i'(x),\]
les \(\varphi'(x)\) étant s. p. d. s. e., de période \(\omega'\). Concevons donc qu'on ait construit ces \(\mu\) intégrales \(D(x)\).

Elles possèdent évidemment la période de seconde espèce \(\omega\); mais elles admettent aussi \(\omega'\) comme période de seconde espèce, c'est-à-dire qu'elles sont toutes de la première forme, de la forme \(\varphi_0'(x)\), car, \(\nu'\) étant égal à \(m\), les solutions \(S'(x)\) constituent un système fondamental. Les \(\mu\) fonctions \(D(x)\) en sont donc des combinaisons linéaires. Or cela exige, entre autres choses, qu'aucune d'elles ne renferme \(x\) explicitement. Toutes sont donc de la forme \(\varphi_0'(x)\).

Nous avons ainsi \(\mu\) fonctions d. p. d. s. e. \(D(x)\), qui sont des combinaisons linéaires distinctes des \(\mu\) éléments \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\mu(x)\), et qui, par conséquent, peuvent être substituées à ces \(\mu\) éléments dans le système fondamental \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_m(x)\).

Cette substitution étant faite, considérons maintenant les intégrales \(S(x)\) qui appartiennent à un autre multiplicateur et opérons parallèlement, puis faisons de même successivement avec tous les multiplicateurs. On voit que finalement on aura substitué au système fondamental des \(S(x)\) un système fondamental composé uniquement de fonctions d. p. d. s. e.

Et, par conséquent, si l'on a \(\nu=\nu'=m\), il existe \(m\) fonctions distinctes de cette nature qui satisfont à \(P=0\).

Les conditions nécessaires et suffisantes pour que \(N\) soit égal à \(m\) sont donc
\[\nu=\nu'=m,\]
qui équivalent, comme on sait (n\textsuperscript{os} \textbf{1} et \textbf{2}), aux \(n+n'\) égalités
\[\begin{aligned} & \lambda_1=\mu_1, && \lambda_2=\mu_2, && \ldots, && \lambda_n=\mu_n, \\ & \lambda_1'=\mu_1', && \lambda_2'=\mu_2', && \ldots, && \lambda_{n'}'=\mu_{n'}'. \end{aligned}\]

D'où cette proposition:

\emph{Pour que \(P=0\) admette comme intégrales distinctes \(m\) fonctions doublement périodiques de seconde espèce, il faut et il suffit que toute racine de chaque équation fondamentale annule tous les mineurs du premier} \NFolio{FL84a}{191}\emph{membre jusqu'à l'ordre marqué par son degré de multiplicité exclusivement.}

Remarquons que, quand l'une des équations fondamentales, \(\Delta=0\) par exemple, n'a que des racines simples, auquel cas \(\nu=m\), comme alors \(N=m\), le nombre \(\nu'\) sera aussi égal à \(m\); autrement dit, la condition de nullité des mineurs sera nécessairement remplie pour l'autre équation fondamentale.

\textbf{7.} On peut se demander ce qui a lieu lorsqu'un seul des deux nombres \(\nu\) et \(\nu'\) est égal à \(m\). Il est facile de voir que \(N\) est alors égal à l'autre.

Faisons, en effet, \(\nu'=m\), et répétons la démonstration de la réciproque précédente, en y supposant \(\nu\neq m\). On verra que l'on peut combiner linéairement les \(\lambda\) intégrales \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\), qui répondent à un même multiplicateur, de manière à obtenir \(\lambda\) fonctions d. p. d. s. e. Ces \(\lambda\) fonctions sont distinctes et peuvent, par conséquent, remplacer \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\) dans la suite \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\). En faisant la substitution analogue pour chaque multiplicateur, on aura finalement \(\nu\) intégrales distinctes d. p. d. s. e. Comme \(N\) ne peut surpasser \(\nu\), on a donc \(N=\nu\).

D'où ce théorème:

\emph{Quand l'un des nombres \(\nu\) et \(\nu'\) est égal à \(m\), \(N\) est égal à l'autre.}

Ce théorème, et la réciproque du n° \textbf{6}, qui en est un cas particulier, peuvent d'ailleurs s'établir aussi aisément de la manière suivante:

\(\nu'\) étant égal à \(m\), les intégrales \(S'(x)\) constituent un système fondamental. En écrivant que \(S_1'(x+\omega)\), \(S_2'(x+\omega)\), \(\ldots\), \(S_m'(x+\omega)\) sont des combinaisons linéaires de \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_m'(x)\), on en déduira alors l'équation fondamentale \(\Delta=0\). Comme \(S_i'(x+\omega)\) s'obtient en combinant uniquement celles des fonctions \(S'(x)\) qui appartiennent à un même multiplicateur, on verra que le déterminant \(\Delta\) se présente sous une forme particulière, produit de plusieurs déterminants, et telle que le nombre \(\nu\), relatif au déterminant total \(\Delta\), soit la somme des nombres analogues relatifs aux déterminants composants. On en conclura sans peine que \(N\) est égal à \(\nu\).

\NFolio{FL84a}{192}\textbf{8.} Supposant maintenant les nombres \(\nu\) et \(\nu'\) quelconques, je me propose, connaissant les intégrales \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\), par exemple, de calculer les solutions d. p. d. s. e. et, par conséquent, aussi le nombre \(N\).

Soient, comme toujours, \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) les \(n\) multiplicateurs distincts des fonctions \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\). Une intégrale d. p. d. s. e. admet\Fn{\emph{Annales de l'École Normale supérieure}, p. 50; 1883.}, pour la période \(\omega\), un de ces multiplicateurs. Pour obtenir toutes ces intégrales, il suffira donc de construire successivement toutes celles qui, pour la période \(\omega\), répondent au multiplicateur \(\varepsilon_1\), puis au multiplicateur \(\varepsilon_2\), etc.

Cherchons celles qui répondent au multiplicateur \(\varepsilon_1\).

Soient \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_{\lambda_1}(x)\) toutes celles des fonctions \(S(x)\) qui possèdent le multiplicateur \(\varepsilon_1\). Chaque combinaison linéaire de ces \(\lambda_1\) fonctions jouit de la même propriété. Si donc je construis celles de ces combinaisons qui possèdent la période de seconde espèce \(\omega'\), j'obtiendrai des intégrales d. p. d. s. e. au multiplicateur commun \(\varepsilon_1\) pour \(\omega\). Toutes les intégrales cherchées seront, d'ailleurs, obtenues par ce moyen, car on sait (n° \textbf{1}) qu'une intégrale qui admet la période de seconde espèce \(\omega\) et le multiplicateur \(\varepsilon_1\) est une combinaison linéaire de \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_{\lambda_1}(x)\).

La question est par conséquent ramenée à ce problème: « Trouver les expressions
\[C_1 S_1(x)+C_2 S_2(x)+\ldots+C_{\lambda_1}S_{\lambda_1}(x)\]
qui admettent \(\omega'\) comme période de seconde espèce, \(C_1\), \(C_2\), \(\ldots\), \(C_{\lambda_1}\) désignant des constantes. »

Or, si l'on observe que \(S_1(x+\omega')\), \(S_2(x+\omega')\), \(\ldots\), \(S_{\lambda_1}(x+\omega')\) sont des combinaisons linéaires de \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_{\lambda_1}(x)\), on sait résoudre le problème précédent. Soient, en effet,
\[\begin{aligned} S_1(x+\omega') & =L_{11}S_1(x)+\ldots+L_{1\lambda_1}S_{\lambda_1}(x), \\ S_2(x+\omega') & =L_{21}S_1(x)+\ldots+L_{2\lambda_1}S_{\lambda_1}(x), \\ \hdotsfor{2}, \\ S_{\lambda_1}(x+\omega') & =L_{\lambda_1 1}S_1(x)+\ldots+L_{\lambda_1\lambda_1}S_{\lambda_1}(x) \end{aligned}\] \NFolio{FL84a}{193}les relations linéaires distinctes. On formera l'équation
\[\begin{vmatrix} L_{11}-\varepsilon & \ldots & L_{1\lambda_1} \\ L_{21} & \ldots & L_{2\lambda_1} \\ \hdotsfor{3} \\ L_{\lambda_1 1} & \ldots & L_{\lambda_1\lambda_1}-\varepsilon \end{vmatrix}=0.\]
Si ses diverses racines annulent les mineurs jusqu'aux ordres respectifs \(\lambda_{11}\), \(\lambda_{12}\), \(\ldots\), \(\lambda_{1n_1}\), et si l'on pose
\[\lambda_{11}+\lambda_{12}+\ldots+\lambda_{1n_1}=\nu_1,\]
on trouvera \(\nu_1\) expressions distinctes \(C_1 S_1(x)+\ldots+C_{\lambda_1}S_{\lambda_1}(x)\) admettant la période de seconde espèce \(\omega'\), c'est-à-dire \(\nu_1\) intégrales d. p. d. s. e.

En opérant de cette façon à l'égard de tous les multiplicateurs \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\), on obtiendra successivement toutes les solutions d. p. d. s. e. qui, pour la période \(\omega\), admettent ces multiplicateurs, c'est-à-dire toutes les fonctions d. p. d. s. e. qui satisfont à \(P=0\).

Observons d'ailleurs que si, pour chaque multiplicateur, on forme des fonctions distinctes, toutes les intégrales ainsi obtenues, répondant aux divers multiplicateurs, seront elles-mêmes distinctes, de sorte qu'on en obtiendra le plus grand nombre possible, en prenant chaque fois le nombre maximum. Or, pour \(\varepsilon_1\), ce nombre maximum était \(\nu_1\); si donc je désigne par \(\nu_2\), \(\nu_3\), \(\ldots\), \(\nu_n\) les nombres analogues pour \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\), \(\varepsilon_n\), on voit que l'on a
\[N=\nu_1+\nu_2+\ldots+\nu_n;\]
autrement dit:

\emph{L'équation \(P=0\) admet comme intégrales distinctes \(\nu_1+\nu_2+\ldots+\nu_n\) fonctions doublement périodiques de seconde espèce et n'en admet pas davantage.}

\textbf{9.} Il est facile d'obtenir d'autres représentations du nombre \(N\). Auparavant, je vais établir un lemme.

Une intégrale d. p. d. s. e. admettant, pour la période \(\omega\), un certain multiplicateur, est une combinaison de celles des fonctions \(S(x)\) qui appartiennent à ce multiplicateur. Pareillement, l'intégrale considérée \NFolio{FL84a}{194}est une combinaison linéaire des fonctions \(S'(x)\) qui possèdent son multiplicateur relatif à la période \(\omega'\).

Il en résulte qu'une somme d'intégrales d. p. d. s. e. peut se mettre sous la forme
\[C_1 S_1(x)+C_2 S_2(x)+\ldots+C_\nu S_\nu(x),\]
et aussi sous la forme
\[C_1'S_1'(x)+C_2'S_2'(x)+\ldots+C_{\nu'}'S_{\nu'}'(x),\]
les \(C\) désignant des constantes.

Je dis que, réciproquement, toute expression susceptible de ces deux formes est une somme d'intégrales d. p. d. s. e.

Soit, en effet, \(y\) une telle expression. Dans la combinaison linéaire de \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\) qui, par hypothèse, représente \(y\), groupons les termes de même multiplicateur, et désignons par \(s_i(x)\) la somme des termes de multiplicateur \(\varepsilon_i\). Soit de même \(s_i'(x)\) la somme des termes de multiplicateur \(\varepsilon_i'\), dans la combinaison linéaire de \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_{\nu'}'(x)\) qui exprime \(y\). Nous aurons
\[y=s_1(x)+s_2(x)+\ldots+s_n(x)=s_1'(x)+s_2'(x)+\ldots+s_{n'}'(x),\]
les fonctions \(s(x)\) et \(s'(x)\) étant telles que
\[s_i(x+\omega)=\varepsilon_i s_i(x),\quad s_i'(x+\omega')=\varepsilon_i's_i'(x).\]

Dans l'identité
\[s_1(x)+s_2(x)+\ldots+s_n(x)=s_1'(x)+s_2'(x)+\ldots+s_{n'}'(x),\]
changeons \(x\) successivement en \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+(n-1)\omega\). Nous aurons \(n\) équations, d'où l'on peut tirer \(s_1(x)\), \(s_2(x)\), \(\ldots\), \(s_n(x)\), car le déterminant est le produit des différences des \(n\) quantités distinctes \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\), et, par conséquent, n'est pas nul. J'obtiens ainsi
\[\begin{aligned} s_i(x)= & L_1 s_1'(x)+L_2 s_1'(x+\omega)+\ldots+L_n s_1'[x+(n-1)\omega] \\ & +L_1 s_2'(x)+L_2 s_2'(x+\omega)+\ldots+L_n s_2'[x+(n-1)\omega] \\ & +\ldots \\ & +L_1 s_{n'}'(x)+L_2 s_{n'}'(x+\omega)+\ldots+L_n s_{n'}'[x+(n-1)\omega], \end{aligned}\]
c'est-à-dire
\[s_i(x)=\sigma_1(x)+\sigma_2(x)+\ldots+\sigma_{n'}(x),\] \NFolio{FL84a}{195}les fonctions \(\sigma(x)\) étant des solutions, et des solutions telles que
\[\sigma_j(x+\omega')=\varepsilon_j'\sigma_j(x).\]
Chaque ligne \(L_1 s_j'(x)+L_2 s_j'(x+\omega)+\ldots+L_n s_j'[x+(n-1)\omega]\) est, en effet, dans ce cas.

Dans l'identité
\[s_i(x)=\sigma_1(x)+\sigma_2(x)+\ldots+\sigma_{n'}(x),\]
changeons maintenant \(x\) en \(x+\omega\), et il vient
\[\varepsilon_i s_i(x)=\sigma_i\Sic{20}(x+\omega)+\sigma_2(x+\omega)+\ldots+\sigma_{n'}(x+\omega)\]
ou bien
\[\sigma_1(x+\omega)-\varepsilon_i\sigma_1(x)+\sigma_2(x+\omega)-\varepsilon_i\sigma_2(x)+\ldots+\sigma_{n'}(x+\omega)-\varepsilon_i\sigma_{n'}(x)=0.\]
Or, les différences \(\sigma_j(x+\omega)-\varepsilon_i\sigma_j(x)\) admettent chacune la période de seconde espèce \(\omega'\), avec des multiplicateurs différents Elles sont donc\Fn{\emph{Annales de l'École Normale supérieure}, p. 69; 1883.} nulles séparément; d'où
\[\sigma_j(x+\omega)=\varepsilon_i\sigma_j(x),\]
c'est-à-dire que les intégrales \(\sigma(x)\) sont d. p. d. s. e.

Chaque solution \(s_i(x)\) est donc une somme d'intégrales de cette nature, et, par conséquent, il en est de même de l'expression \(y\).

\textbf{10.} Le lemme qui précède conduit à deux interprétations du nombre \(N\).

Une combinaison linéaire d'intégrales d. p. d. s. e. s'exprimant sous la forme
\[C_1 S_1(x)+C_2 S_2(x)+\ldots+C_\nu S_\nu(x)\]
et aussi sous la forme
\[C_1'S_1'(x)+C_2'S_2'(x)+\ldots+C_{\nu'}'S_{\nu'}'(x)\]
donne lieu à l'égalité
\[C_1 S_1(x)+C_2 S_2(x)+\ldots+C_\nu S_\nu(x)=C_1'S_1'(x)+C_2'S_2'(x)+\ldots+C_{\nu'}'S_{\nu'}'(x),\]
c'est-à-dire à une relation linéaire et homogène, à coefficients constants, entre les \(\nu+\nu'\) fonctions \(S(x)\) et \(S'(x)\). Comme, avec les \(N\) intégrales \NFolio{FL84a}{196}doublement périodiques, on peut construire \(N\) combinaisons linéaires distinctes, il existera \(N\) relations distinctes de cette forme.

Il n'y en a pas davantage. En effet, considérons-en \(N+1\), et écrivons-les ainsi:
\[\sigma_1=\sigma_1',\quad \sigma_2=\sigma_2',\quad \ldots,\quad \sigma_N=\sigma_N',\quad \sigma_{N+1}=\sigma_{N+1}',\]
les \(\sigma\) ne contenant que les \(S(x)\), et les \(\sigma'\) que les \(S'(x)\). D'après le lemme, les \(\sigma\) et les \(\sigma'\) sont alors des combinaisons linéaires des \(N\) intégrales d. p. d. s. e. Comme avec \(N\) quantités on ne peut former plus de \(N\) combinaisons linéaires distinctes, on voit sans peine que l'une des \(N+1\) relations est une conséquence des autres. Il n'y en a donc pas plus de \(N\) distinctes.

D'où cette proposition:

\emph{Il existe, entre les intégrales \(S_1(x)\), \(\ldots\), \(S_\nu(x)\), \(S_1''(x)\), \(\ldots\), \(S_{\nu'}''(x)\)\Sic{21}, autant de relations linéaires distinctes que \(P=0\) a de solutions distinctes doublement périodiques de seconde espèce, et il n'en existe pas davantage.}

Les intégrales \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\) satisfont\Fn{\emph{Annales de l'École Normale supérieure}, p. 67; 1883.} à une équation différentielle linéaire homogène \(P_\omega=0\), d'ordre \(\nu\), à coefficients périodiques, de période \(\omega\), car les \(S(x+\omega)\) sont des combinaisons linéaires des \(S(x)\). Pareillement, les intégrales \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_{\nu'}'(x)\) vérifient une équation analogue \(P_{\omega'}=0\), d'ordre \(\nu'\). Un théorème, démontré plus loin, montre même que les coefficients de ces deux équations sont doublement périodiques. Une solution d. p. d. s. e. de \(P=0\), ou une somme de pareilles solutions, étant à la fois une combinaison linéaire des \(S(x)\) et une combinaison de \(S'(x)\), satisfera à la fois aux deux équations \(P_\omega=0\) et \(P_{\omega'}=0\). Réciproquement, toute intégrale commune à ces deux équations, étant susceptible des deux formes, sera, d'après le lemme, une somme des solutions d. p. d. s. e.

Les intégrales communes aux équations \(P_\omega=0\) et \(P_{\omega'}=0\) sont donc les solutions de cette nature, et leurs combinaisons linéaires. Par conséquent:

\(P_\omega=0\) \emph{et \(P_{\omega'}=0\) ont autant d'intégrales communes distinctes que} \NFolio{FL84a}{197}\(P=0\) \emph{a de solutions distinctes doublement périodiques de seconde espèce, et n'en ont pas davantage.}

\textbf{11.} Nous avons reconnu (n\textsuperscript{os} \textbf{4} et \textbf{5}) que le nombre \(N\) satisfait aux inégalités
\[n\text{ et }n'\leq N\leq\nu\text{ et }\nu',\]
ce qui prouve incidemment que
\[n\leq\nu'\text{ et }n'\leq\nu.\]
La première proposition du numéro précédent conduit à la nouvelle inégalité
\[\nu+\nu'-N\leq m.\]
En effet, puisqu'il existe, entre les \(\nu\) intégrales \(S(x)\) et les \(\nu'\) intégrales \(S'(x)\), \(N\) relations linéaires distinctes, et seulement \(N\), il y a \(\nu+\nu'-N\) de ces intégrales qui sont linéairement indépendantes, et, par conséquent:

\emph{Le nombre entier positif \(\nu+\nu'-N\) est toujours au plus égal à l'ordre \(m\) de l'équation différentielle.}

Cette dernière inégalité contient la proposition du n° \textbf{7} et, par conséquent, la réciproque du n° \textbf{6}, qui en est un cas particulier. Elle montre en effet que, si \(\nu'\), par exemple, est égal à \(m\), \(N\) sera égal à \(\nu\), qu'il ne peut surpasser.

Si l'on suppose \(\nu=\nu'=m-1\), elle montre que \(N\) sera égal à \(m-1\) ou à \(m-2\).

Quant aux inégalités
\[n\text{ et }n'\leq N\leq\nu\text{ et }\nu',\]
je les ai déjà utilisées. En voici deux conséquences que je n'ai pas énoncées.

\emph{Si aucune des racines de l'une des équations fondamentales n'annule tous les mineurs du premier ordre dans son premier membre, le nombre \(N\) est égal au nombre des racines distinctes de cette équation.}

\emph{Si le nombre \(\nu\), pour l'une des équations fondamentales, est égal au nombre de racines distinctes de l'autre, il représente exactement la valeur de \(N\).}

\NFolio{FL84a}{198}\Head{\HeadMark{2-h311}{III. — Propriétés des intégrales}III. --- Propriétés des intégrales.}
\textbf{12.} Désignons par \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) \(m\) solutions distinctes de l'équation \(P=0\), choisies arbitrairement. Comme les coefficients de \(P=0\) possèdent la période \(\omega\), les valeurs \(f_1(x+\omega)\), \(f_2(x+\omega)\), \(\ldots\), \(f_m(x+\omega)\) qu'acquièrent ces \(m\) solutions, lorsqu'on y change \(x\) en \(x+\omega\), s'expriment en fonctions linéaires, homogènes, à coefficients constants, des valeurs primitives. Pareillement, à cause de la période \(\omega'\),
\[f_1(x+\omega'),\quad f_2(x+\omega'),\quad \ldots,\quad f_m(x+\omega')\]
sont des combinaisons linéaires de \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\).

Ces propriétés caractérisent les équations différentielles qui remplissent les conditions imposées à \(P=0\); car réciproquement:

\emph{Soient \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) \(m\) fonctions uniformes, linéairement indépendantes: si les valeurs que prennent ces fonctions, lorsqu'on y change \(x\) en \(x+\omega\), et les valeurs qu'elles acquièrent, lorsqu'on y change \(x\) en \(x+\omega'\), peuvent s'exprimer en fonctions linéaires, homogènes, à coefficients constants, des valeurs primitives, ces \(m\) fonctions satisfont à une équation différentielle linéaire, homogène, d'ordre \(m\), à coefficients uniformes et doublement périodiques, de périodes \(\omega\) et \(\omega'\).}

En effet, les \(f(x+\omega)\) étant des combinaisons linéaires distinctes des fonctions \(f(x)\), ces fonctions satisfont\Fn{\emph{Annales de l'École Normale supérieure}, p. 67; 1883.} à une équation différentielle de la même forme que \(P=0\), à coefficients uniformes, mais simplement périodiques, de période \(\omega\). Comme, d'autre part, les \(f(x+\omega')\) sont des combinaisons des fonctions \(f(x)\), ces mêmes fonctions vérifient une équation différentielle, toujours de la forme \(P=0\), à coefficients uniformes, mais de période \(\omega'\). Or les premiers membres de ces deux équations différentielles sont identiques; car elles ont un système fondamental d'intégrales commun, et, si les premiers membres ne coïncidaient pas, leur différence, qui est au plus d'ordre \(m-1\), serait annulée par \(m\) fonctions distinctes, ce qui est impossible.

\NFolio{FL84a}{199}Ce théorème montre, en particulier, que les équations \(P_\omega=0\) et \(P_{\omega'}=0\) du n° \textbf{10} sont à coefficients doublement périodiques.

\textbf{13.} Je me propose actuellement de former un système fondamental d'intégrales possédant des propriétés simples.

Ce problème est résolu dans le cas où l'on a
\[\nu=\nu'=m,\]
et par conséquent dans le cas général, qui est celui où l'une au moins des deux équations fondamentales n'a pas de racines multiples. Nous avons vu, en effet, qu'alors \(P=0\) admet un système fondamental composé de fonctions d. p. d. s. e.

\textbf{14.} Je vais examiner le cas le plus général après celui-là, celui où, les deux équations fondamentales ayant des racines multiples, aucune de leurs racines n'annule tous les mineurs du premier ordre dans le premier membre: c'est le cas où l'on a
\[n<m,\quad n'<m,\quad \nu=n,\quad \nu'=n'.\]

Comme \(\nu\) et \(\nu'\) ne sont pas tous deux égaux à \(m\), \(P=0\) n'admet pas \(m\) solutions distinctes d. p. d. s. e. D'ailleurs, nos inégalités donnent ici
\[N=n=\nu=n'=\nu',\]
c'est-à-dire que le nombre des racines distinctes est le même pour les deux équations fondamentales et que ce nombre représente celui des solutions distinctes qui sont d. p. d. s. e. Ces \(n\) solutions ont, par conséquent, des multiplicateurs distincts relativement à chaque période.

Envisageons les coefficients de \(P=0\) au point de vue de la période \(\omega\). Puisque aucune des racines de \(\Delta=0\) n'annule tous les mineurs du premier ordre dans \(\Delta\), le groupe d'intégrales qui correspond à chacune d'elles ne donne lieu qu'à un seul sous-groupe\Fn{\emph{Annales de l'École Normale supérieure}, p. 78; 1883.}. Soient \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\) les éléments qui composent le groupe corrélatif \NFolio{FL84a}{200}de la racine \(\varepsilon_1\), d'ordre de multiplicité \(\mu_1\). On sait\Fn{\emph{Annales de l'École Normale supérieure}, p. 59; 1883.} qu'ils sont de la forme
\[\EqKey{or-eq-321-1}\left\{\begin{aligned} & F_1(x)=\varphi_{11}(x), \\ & F_2(x)=\varphi_{21}(x)+x\varphi_{22}(x), \\ \hdotsfor{2}, \\ & F_i(x)=\varphi_{i1}(x)+x\varphi_{i2}(x)+\ldots+x^{i-1}\varphi_{ii}(x), \\ \hdotsfor{2}, \\ & F_{\mu_1}(x)=\varphi_{\mu_1 1}(x)+x\varphi_{\mu_1 2}(x)+\ldots+x^{\mu_1-1}\varphi_{\mu_1\mu_1}(x), \end{aligned}\right.\tag{1}\]
où les fonctions \(\varphi(x)\) sont telles que
\[\varphi(x+\omega)=\varepsilon_1\varphi(x).\]
Ces fonctions sont des combinaisons linéaires de celles d'entre elles où le second indice est 1, et l'on a
\[\varphi_{ij}(x)=C_1\varphi_{11}(x)+C_2\varphi_{21}(x)+\ldots+C_{i-1}\varphi_{i-1,1}(x).\]
En particulier, \(\varphi_{11}(x)\), \(\varphi_{22}(x)\), \(\ldots\), \(\varphi_{\mu_1\mu_1}(x)\) ne diffèrent mutuellement que par des facteurs constants. Enfin aucune de ces dernières fonctions, à indices égaux, n'est identiquement nulle. En effet, le groupe \Go{or-eq-321-1}{(1)} ne donnant lieu qu'à un seul sous-groupe, un élément de ce sous-groupe renfermera la puissance \(\mu_1-1\) de \(x\). C'est ce qui ne pourrait avoir lieu si \(\varphi_{\mu_1\mu_1}(x)\) était nulle, car les éléments du sous-groupe coïncident avec les expressions \Go{or-eq-321-1}{(1)}, ou en sont des combinaisons linéaires. Il faut donc que \(\varphi_{\mu_1\mu_1}(x)\) diffère de zéro. Mais alors \(\varphi_{ii}(x)\) en diffère aussi\Fn{\emph{Ibid.}, p. 59.}.

Comme les coefficients de \(P=0\) possèdent également la période \(\omega'\), \(F_1(x+\omega')\), \(F_2(x+\omega')\), \(\ldots\), \(F_{\mu_1}(x+\omega')\) sont aussi des solutions, et, à cause de
\[\varphi(x+\omega'+\omega)=\varepsilon_1\varphi(x+\omega'),\]
ces solutions sont respectivement des mêmes formes que \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\). Il en résulte\Fn{\emph{Ibid.}, p. 80.} que \(F_i(x+\omega')\) est une combinaison linéaire de \NFolio{FL84a}{201}\(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_i(x)\), et l'on a, par conséquent,
\[\EqKey{or-eq-322-2}\left\{\begin{aligned} F_1(x+\omega') & =L_{11}F_1(x), \\ F_2(x+\omega') & =L_{21}F_1(x)+L_{22}F_2(x), \\ \hdotsfor{2}, \\ F_{\mu_1}(x+\omega') & =L_{\mu_1 1}F_1(x)+L_{\mu_1 2}F_2(x)+\ldots+L_{\mu_1\mu_1}F_{\mu_1}(x), \end{aligned}\right.\tag{2}\]
les coefficients \(L\) étant constants.

Je dis que les coefficients \(L_{11}\), \(L_{22}\), \(\ldots\), \(L_{\mu_1\mu_1}\), à indices égaux, sont égaux.

Si, en effet, dans les égalités \Go{or-eq-322-2}{(2)}, nous remplaçons les \(F(x+\omega')\) et les \(F(x)\) par leurs valeurs tirées de \Go{or-eq-321-1}{(1)}, les coefficients de \(x\) devront être identiques\Fn{\emph{Annales de l'École Normale supérieure}, p. 69; 1883.} dans les deux membres de chaque égalité. Égalons, en particulier, les coefficients des plus hautes puissances de \(x\); il vient
\[\begin{aligned} \varphi_{11}(x+\omega') & =L_{11}\varphi_{11}(x), \\ \varphi_{22}(x+\omega') & =L_{22}\varphi_2\Sic{23}(x), \\ \hdotsfor{2}, \\ \varphi_{\mu_1\mu_1}(x+\omega') & =L_{\mu_1\mu_1}\varphi_{\mu_1\mu_1}(x). \end{aligned}\]
Or \(\varphi_{11}(x)\), \(\varphi_{22}(x)\), \(\ldots\), \(\varphi_{\mu_1\mu_1}(x)\) ne sont pas nulles et ne diffèrent mutuellement que par des facteurs constants. On a donc
\[L_{11}=L_{22}=\ldots=L_{\mu_1\mu_1}.\]
Les coefficients \(L\), à indices égaux, étant égaux, je désignerai par \(\varepsilon_1'\) leur valeur commune.

Si maintenant nous considérons successivement les \(n-1\) autres groupes, corrélatifs des \(n-1\) autres racines \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\), \(\varepsilon_n\) de \(\Delta=0\), chacun d'eux conduira à des relations pareilles aux relations \Go{or-eq-322-2}{(2)}. Qu'on écrive alors toutes ces relations, qu'on désigne par \(\varepsilon_2'\), \(\varepsilon_3'\), \(\ldots\), \(\varepsilon_n'\) les valeurs communes des coefficients à indices égaux, qu'on forme le déterminant \(\Delta'\) qui, égalé à zéro, donne l'équation fondamentale relative à la période \(\omega'\), et l'on verra que cette équation en \(\varepsilon'\) est
\[(\varepsilon_1'-\varepsilon')^{\mu_1}(\varepsilon_2'-\varepsilon')^{\mu_2}\ldots(\varepsilon_n'-\varepsilon')^{\mu_n}=0.\] \NFolio{FL84a}{202}Les constantes \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_n'\), associées respectivement à \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\), sont donc les racines de \(\Delta'=0\), ce qui était bien visible. Mais on voit de plus que chacune d'elles est du même ordre de multiplicité que la racine de \(\Delta=0\) qui lui est associée, car \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_n'\) sont distincts, puis\Sic{24} \(n'\) est égal à \(n\).

Cela posé, revenons au groupe \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\), corrélatif de \(\varepsilon_1\). Il renferme donc autant d'intégrales qu'il y a d'unités dans le degré de multiplicité de la racine \(\varepsilon_1'\) de \(\Delta'=0\), et par conséquent, eu égard aux relations \Go{or-eq-322-2}{(2)}, il constitue un groupe complet au point de vue de la période \(\omega'\). On a
\[\EqKey{or-eq-326-3}\left\{\begin{aligned} F_1(x) & =\varphi_{11}'(x), \\ F_2(x) & =\varphi_{21}'(x)+x\varphi_{22}'(x), \\ F_3(x) & =\varphi_{31}'(x)+x\varphi_{32}'(x)+\ldots+x^2\Sic{25}\varphi_{33}'(x), \\ \hdotsfor{2}, \\ F_{\mu_1}(x) & =\varphi_{\mu_1 1}'(x)+x\varphi_{\mu_1 2}'(x)+x^2\varphi_{\mu_1 3}'(x)+\ldots+x^{\mu_1-1}\varphi_{\mu_1\mu_1}'(x), \end{aligned}\right.\tag{3}\]
où les fonctions \(\varphi'(x)\) sont s. p. d. s. e., de période \(\omega'\) et de même multiplicateur \(\varepsilon_1'\). Ces fonctions sont des combinaisons linéaires de celles d'entre elles où le second indice est 1, et, en particulier, \(\varphi_{11}'(x)\), \(\varphi_{22}'(x)\), \(\ldots\), \(\varphi_{\mu_1\mu_1}'(x)\) ne diffèrent mutuellement que par des facteurs constants. Observons enfin qu'aucune des fonctions \(\varphi_{11}'(x)\), \(\varphi_{22}'(x)\), \(\ldots\), \(\varphi_{\mu_1\mu_1}'(x)\) ne sera identiquement nulle, puisque, par hypothèse, \(\varepsilon_1'\) n'annulant pas tous les mineurs du premier ordre dans \(\Delta'\), à \(\varepsilon_1'\) répondra un seul sous-groupe.

Tout groupe d'intégrales de l'équation \(P=0\), considérée comme à coefficients périodiques de période \(\omega\), est donc composé d'éléments susceptibles chacun des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\) avec le même degré, ainsi que l'indiquent les formules \Go{or-eq-321-1}{(1)} et \Go{or-eq-326-3}{(3)}, et l'on a la proposition suivante:

\emph{Lorsque, les deux équations fondamentales ayant des racines multiples, aucune de ces racines n'annule tous les mineurs du premier ordre, chaque racine de \(\Delta=0\) est associée à une racine de \(\Delta'=0\) ayant même degré de multiplicité. Soit \(n\) la valeur commune des nombres de racines distinctes; soient \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) ces racines pour \(\Delta=0\), et \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_n'\) les racines respectivement associées de \(\Delta'=0\); soient \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) les valeurs communes de leurs ordres de multiplicité. Il existe un système fondamental} \NFolio{FL84a}{203}\emph{d'intégrales se partageant en \(n\) groupes, répondant respectivement aux \(n\) couples de racines associées, et les \(\mu\) éléments qui composent le groupe corrélatif du couple \((\varepsilon, \varepsilon')\), d'ordre de multiplicité \(\mu\), peuvent s'exprimer sous les deux formes}
\[\left\{\begin{aligned} \varphi_{11}(x) & =\varphi_{11}'(x), \\ \varphi_{21}(x)+x\varphi_{22}(x) & =\varphi_{21}'(x)+x\varphi_{22}'(x), \\ \varphi_{31}(x)+x\varphi_{32}(x)+x^2\varphi_{33}(x) & =\varphi_{31}'(x)+x\varphi_{32}'(x)+x^2\varphi_{33}'(x)_3\Sic{26} \\ \hdotsfor{2}, \\ \varphi_{\mu 1}(x)+x\varphi_{\mu 2}(x)+\ldots+x^{\mu-1}\varphi_{\mu\mu}(x) & =\varphi_{\mu 1}'(x)+x\varphi_{\mu 2}'(x)+\ldots+x^{\mu-1}\varphi_{\mu\mu}'(x), \end{aligned}\right.\tag{4}\]
\emph{où les fonctions \(\varphi(x)\) et \(\varphi'(x)\) sont uniformes, et telles que}
\[\varphi(x+\omega)=\varepsilon\varphi(x),\quad \varphi'(x+\omega')=\varepsilon'\varphi'(x),\]
\emph{aucune de celles qui multiplient les plus hautes puissances de \(x\), dans chaque expression, n'étant identiquement nulle. Ce système fondamental renferme le nombre maximum \(n\) de solutions distinctes, doublement périodiques de seconde espèce, que possède dans ce cas \(P=0\), qui sont aussi les solutions distinctes, en nombre maximum, simplement périodiques de seconde espèce, de l'une et de l'autre période. Chacune des fonctions \(\varphi_{ij}(x)\) est d'ailleurs une combinaison linéaire de celles d'entre elles où le second indice est 1 et le premier inférieur à \(i\), et, en particulier, \(\varphi_{11}(x)\), \(\varphi_{22}(x)\), \(\ldots\), \(\varphi_{\mu\mu}(x)\) ne diffèrent que par des facteurs constants. Il en est de même pour les fonctions \(\varphi'(x)\).}

\textbf{15.} Me plaçant maintenant dans un cas quelconque, je me propose toujours d'obtenir un système fondamental dont les éléments se comportent simplement et de manière à mettre en évidence, s'il est possible, les solutions d. p. d. s. e. et les solutions s. p. d. s. e.

Envisageons les coefficients de \(P=0\) au point de vue de la période \(\omega\). A chacune des racines \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) de \(\Delta=0\) correspond un groupe d'intégrales. Soient \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\) celles qui composent le groupe corrélatif de la racine \(\varepsilon_1\), d'ordre de multiplicité \(\mu_1\). On sait qu'elles sont de la forme \Go{or-eq-321-1}{(1)} du n° \textbf{14}, c'est-à-dire de la forme \(\mathcal{P}(x)\). Seulement, toutes les fonctions \(\varphi(x)\) à indices égaux ne sont plus nécessairement différentes de zéro.

Comme les coefficients de \(P=0\) possèdent également la période \(\omega'\), \(F_1(x+\omega')\), \(F_2(x+\omega')\), \(\ldots\), \(F_{\mu_1}(x+\omega')\) sont aussi des solutions et \NFolio{FL84a}{204}des solutions de même forme que \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\), appartenant au même multiplicateur \(\varepsilon_1\). Il en résulte que l'on a
\[\begin{aligned} F_1(x+\omega') & =L_{11}F_1(x)+\ldots+L_{1\mu_1}F_{\mu_1}(x), \\ \hdotsfor{2}, \\ F_{\mu_1}(x+\omega') & =L_{\mu_1 1}F_1(x)+\ldots+L_{\mu_1\mu_1}F_{\mu_1}(x), \end{aligned}\]
les coefficients \(L\) étant constants.

Si alors on considère l'équation
\[\begin{vmatrix} L_{11}-\varepsilon' & \ldots & L_{1\mu_1} \\ \hdotsfor{3} \\ L_{\mu_1 1} & \ldots & L_{\mu_1\mu_1}-\varepsilon' \end{vmatrix}=0,\]
que l'on désigne par \(\nu_1'\) la somme des ordres à partir desquels les mineurs de ce déterminant cessent d'être tous nuls pour ses diverses racines, on sait\Fn{\emph{Annales de l'École Normale supérieure}, p. 78; 1883.} qu'il existe \(\mu_1\) combinaisons linéaires distinctes de \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\), c'est-à-dire \(\mu_1\) intégrales de la forme \(\mathcal{P}(x)\), se partageant en \(\nu_1'\) sous-groupes, dont les éléments sont de la forme \(\mathcal{P}'(x)\), le premier de chaque sous-groupe étant s. p. d. s. e., de période \(\omega'\).

Le groupe \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\), corrélatif de la racine \(\varepsilon_1\) de \(\Delta=0\), donne ainsi \(\mu_1\) intégrales distinctes, qui sont à la fois des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), et dont \(\nu_1'\) admettent \(\omega'\) comme période de seconde espèce.

Considérons maintenant les \(n-1\) autres groupes, corrélatifs des \(n-1\) autres racines \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\), \(\varepsilon_n\) de \(\Delta-0\Sic{27}\). Chacun d'eux conduira à des intégrales analogues.

D'où l'on conclut que \(P=0\) admet un système fondamental de solutions susceptibles des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), et dont \(\nu_1'+\nu_2'+\ldots+\nu_n'\) admettent \(\omega'\) comme période de seconde espèce, \(\nu_2'\), \(\nu_3'\), \(\ldots\), \(\nu_n'\) étant les nombres analogues à \(\nu_1'\).

On reconnaît d'ailleurs sans peine que l'on a
\[\nu_1'+\nu_2'+\ldots+\nu_n'=\nu',\]
de sorte que \(\nu_1'+\nu_2'+\ldots+\nu_n'\) est le nombre maximum des solutions distinctes qui admettent \(\omega'\) comme période de seconde espèce.

\NFolio{FL84a}{205}D'où cette proposition:

\(P=0\) \emph{admet toujours \(m\) intégrales distinctes susceptibles chacune des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), et parmi lesquelles se trouvent les solutions distinctes simplement périodiques de seconde espèce, de période \(\omega'\), en nombre maximum \(\nu'\).}

Et, par analogie:

\(P=0\) \emph{admet toujours \(m\) intégrales distinctes susceptibles chacune des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), et parmi lesquelles se trouvent les solutions distinctes simplement périodiques de seconde espèce, de période \(\omega\), en nombre maximum \(\nu\).}

Cela posé, désignons respectivement par
\[\EqKey{or-eq-341-1}S_1, S_2, \ldots, S_\nu;\quad T_1, T_2, \ldots, T_{m-\nu}\tag{1}\]
et
\[\EqKey{or-eq-341-2}S_1', S_2', \ldots, S_{\nu'}';\quad T_1', T_2', \ldots, T_{m-\nu}'\Sic{28}\tag{2}\]
les systèmes fondamentaux du second et du premier énoncé qui précèdent.

Soit, comme toujours, \(N\) le nombre maximum des solutions distinctes \(D_1\), \(D_2\), \(\ldots\), \(D_N\) qui sont doublement périodiques de seconde espèce.

J'observe d'abord que, dans chacun des systèmes \Go{or-eq-341-1}{(1)} et \Go{or-eq-341-2}{(2)}, on peut remplacer \(N\) des éléments périodiques de seconde espèce par les \(N\) intégrales distinctes \(D_1\), \(D_2\), \(\ldots\), \(D_N\). Considérons en effet le système \Go{or-eq-341-1}{(1)}, par exemple. Les fonctions \(D_1\), \(D_2\), \(\ldots\), \(D_N\) sont \(N\) combinaisons linéaires distinctes de \(S_1\), \(S_2\), \(\ldots\), \(S_\nu\). Parmi les déterminants de \(N^2\) éléments que l'on peut former en prenant de toutes les manières possibles \(N\) colonnes dans le tableau des coefficients constants de ces combinaisons, il en est donc au moins un qui n'est pas nul. Les \(N\) fonctions \(S\) qui lui correspondent peuvent, par conséquent, être remplacées par \(D_1\), \(D_2\), \(\ldots\), \(D_N\), sans que le système \Go{or-eq-341-1}{(1)} cesse d'être fondamental.

Soient alors
\[\EqKey{or-eq-344-3}D_1, D_2, \ldots, D_N;\quad S_{N+1}, S_{N+2}, \ldots, S_\nu;\quad T_1, T_2, \ldots, T_{m-\nu};\tag{3}\]
\[\EqKey{or-eq-344-4}D_1, D_2, \ldots, D_N;\quad S_{N+1}', S_{N+2}', \ldots, S_{\nu'}';\quad T', T'\Sic{29}, \ldots, T_{m-\nu'}'\tag{4}\]
les nouveaux systèmes.

\NFolio{FL84a}{206}Envisageons le premier. Je remarque que l'on a (n° \textbf{11})
\[\nu'-N\leq m-\nu,\]
c'est-à-dire que le nombre des éléments \(S'\) du second est au plus égal au nombre des éléments \(T\), et je vais prouver que, dans le système \Go{or-eq-344-3}{(3)}, on peut remplacer \(\nu'-N\) des fonctions \(T\) par les fonctions \(S_{N+1}'\), \(S_{N+2}'\), \(\ldots\), \(S_{\nu'}'\) du système \Go{or-eq-344-4}{(4)}.

Les intégrales \(S_{N+1}'\), \(S_{N+2}'\), \(\ldots\), \(S_{\nu'}'\) sont en effet \(\nu'-N\) combinaisons linéaires des éléments \(D_1\), \(D_2\), \(\ldots\), \(D_N\), \(S_{N+1}'\), \(S_{N+2}'\)\Sic{30}, \(\ldots\), \(S_\nu\), \(T_1\), \(T_2\), \(\ldots\), \(T_{m-\nu}\) du système \Go{or-eq-344-3}{(3)}. Il suffit donc d'établir que, si l'on considère le tableau des coefficients des fonctions \(T\) dans ces combinaisons, puis les déterminants obtenus en prenant de toutes les manières possibles \(\nu'-N\) colonnes dans ce tableau, l'un au moins de ces déterminants ne sera pas nul. Or, supposons que tous soient nuls; il en résulterait une égalité de la forme
\[C_{N+1}'S_{N+1}'+\ldots+C_{\nu'}'S_{\nu'}'=C_1 D_1+\ldots+C_N D_N+C_{N+1}S_{N+1}+\ldots+C_\nu S_\nu,\]
qui est impossible; car alors chaque membre de cette égalité serait (n° \textbf{9}) une combinaison linéaire de \(D_1\), \(D_2\), \(\ldots\), \(D_N\), de sorte qu'on aurait une relation linéaire entre \(D_1\), \(D_2\), \(\ldots\), \(D_N\) et \(S_{N+1}'\), \(S_{N+2}'\), \(\ldots\), \(S_{\nu'}'\), par exemple. On peut donc toujours, dans le système \Go{or-eq-344-3}{(3)}, remplacer \(\nu'-N\) des fonctions \(T\) par \(S_{N+1}'\), \(S_{N+2}'\), \(\ldots\), \(S_{\nu'}'\), sans que ce système cesse d'être fondamental.

Faisons cette substitution, et nous obtenons un système de la forme
\[D_1 D_2\ldots D_N S_{N+1}S_{N+2}\ldots S_\nu S_{N+1}'S_{N+2}'\ldots S_{\nu'}'T_1 T_2\ldots T_{m-(\nu+\nu'-N)}.\]

D'où cette proposition générale:

\emph{L'équation \(P=0\) admet toujours un système fondamental d'intégrales susceptibles chacune des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\) et comprenant:} 1° \(N\) \emph{fonctions \(D(x)\);} 2° \(\nu-N\) \emph{fonctions \(S(x)\);} 3° \(\nu'-N\) \emph{fonctions \(S'(x)\). Ce système renferme donc à la fois les intégrales distinctes, simplement périodiques de seconde espèce, en nombre maximum, pour chaque période, et, parmi elles, les intégrales doublement périodiques de seconde espèce distinctes en nombre maximum.}

Ainsi, dans un cas quelconque, une intégrale fondamentale de \(P=0\) \NFolio{FL84a}{207}jouit de cette propriété d'être susceptible à la fois des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\). C'est cette propriété qui nous conduira à l'expression de cette intégrale. Mais auparavant je vais appliquer ce qui précède au cas où \(P=0\) est du second ordre.

\textbf{16.} \(P=0\) étant du second ordre, les équations fondamentales sont du second degré et les entiers \(n\), \(n'\), \(\nu\), \(\nu'\) ne peuvent avoir que les valeurs 1 et 2.

Si chaque équation fondamentale, ou seulement l'une d'elles, a ses racines inégales, \(P=0\) admet deux solutions \(D(x)\) distinctes. Il en est de même si chaque équation fondamentale a une racine double annulant tous les mineurs du premier ordre dans son premier membre.

Reste à examiner ce qui a lieu lorsque, chaque équation ayant une racine double, ces racines n'annulent pas tous les mineurs du premier ordre dans les deux premiers membres. Ce sont les cas \(\nu=1\) avec \(\nu'=1\), puis \(\nu=1\) avec \(\nu'=2\), et \(\nu=2\) avec \(\nu'=1\).

Dans ces trois cas, il n'y a pas deux intégrales d. p. d. s. e. qui soient distinctes, et il existe un système fondamental dont un élément \(y_1\) a la forme \(D(x)\), tandis que l'autre \(y_2\) est susceptible des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), l'une au moins de ces formes étant du premier degré, et toutes deux étant au plus du premier degré, puisque l'ordre de multiplicité des racines est 2.

1° \(\nu=1\), \(\nu'=1\). C'est le cas du n° \textbf{14}, et l'on a, par conséquent,
\[y_1=\varphi_{11}(x)=\varphi_{11}'(x),\quad y_2=\varphi_{21}(x)+x\varphi_{22}(x)=\varphi_{21}'(x)+x\varphi_{22}'(x),\]
où \(\varphi_{22}(x)\) et \(\varphi_{22}'(x)\) ne sont pas nulles et ne diffèrent chacune de \(\varphi_{11}(x)\) ou \(\varphi_{11}'(x)\) que par un facteur constant. Il vient donc
\[y_1=D(x),\quad y_2=\varphi(x)+CxD(x)=\varphi'(x)+C'xD(x),\quad \text{avec } C\neq 0,\quad C'\neq 0.\]

2° \(\nu=1\), \(\nu'=2\). On peut prendre \(y_2\) de la forme \(S'(x)\), d'après le n° \textbf{15}, et l'on a, par conséquent,
\[y_1=D(x),\quad y_2=\varphi_0(x)+x\varphi_1(x)=S'(x),\]
\(\varphi_1(x)\) n'étant pas nulle, sans quoi \(P=0\) admettrait deux intégrales d. p. d. s. e. distinctes. De plus, \(\varphi_1(x)\) ne diffère de \(D(x)\) que par un \NFolio{FL84a}{208}facteur constant, car \(\varphi_0(x)+x\varphi_1(x)\) étant une solution, il en est de même de \(\varphi_1(x)\); on a donc
\[\varphi_1(x)=CD(x)+C_1[\varphi_0(x)+x\varphi_1(x)],\]
qui donne \(C_1\varphi_1(x)=0\) ou \(C_1=0\), puisque \(\varphi_1(x)\) n'est pas nulle. Il vient, par conséquent,
\[y_1=D(x),\quad y_2=\varphi(x)+CxD(x)=S'(x),\quad \text{avec } C'\Sic{31}\neq 0.\]

3° \(\nu=2\), \(\nu'=1\). On aura, par analogie,
\[y_1=D(x),\quad y_2=S(x)=\varphi'(x)+C'xD(x),\quad \text{avec } C'\neq 0.\]

\Head{\HeadMark{2-h358}{IV. — Expression d’une fonction capable des deux formes P(x) et P′(x)}IV. --- Expression d'une fonction capable des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\).}
\textbf{17.} Nous avons reconnu, au n° \textbf{15}, l'existence de \(m\) intégrales distinctes possédant ce caractère d'être susceptibles chacune des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\). Si ces formes sont toutes deux du degré zéro, l'intégrale correspondante est d. p. d. s. e.; mais sinon, quelle est l'expression analytique de l'intégrale? Autrement dit, quelle est l'expression d'une fonction capable des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\) de degrés quelconques? Tel est le problème qui va nous occuper actuellement.

La fonction \(Z(x)\), qui représentera la dérivée logarithmique \(\frac{\theta'(x)}{\theta(x)}\) ou \(\frac{\vartheta'(x)}{\vartheta(x)}\) de l'une quelconque des quatre fonctions \(\theta\) ou \(\vartheta\) (suivant que, dans le rapport \(\frac{\omega'}{\omega}\), le coefficient de \(\sqrt{-1}\) sera positif ou négatif), étant telle que
\[Z(x+\omega)=Z(x)+q,\quad Z(x+\omega')=Z(x)+q',\quad \omega q'-q\omega'=-2\pi\sqrt{-1}\]
(\(q\) étant nul dans le premier cas et \(q'\) dans le second), je poserai
\[+\frac{\omega\omega'}{2\pi\sqrt{-1}}\left[Z(x)-\frac{qx}{\omega}\right]=u(x),\quad -\frac{\omega\omega'}{2\pi\sqrt{-1}}\left[Z(x)-\frac{q'x}{\omega'}\right]=u'(x),\]
de sorte qu'on aura
\[\begin{gathered}\begin{aligned}u(x+\omega)&=u(x), & u'(x+\omega)&=u'(x)-\omega, \\ u(x+\omega')&=u(x)-\omega', & u'(x+\omega\Sic{32})&=u'(x),\end{aligned} \\ u+u'+x=0.\end{gathered}\]

\NFolio{FL84a}{209}Soit alors \(F(x)\) une fonction capable des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), avec les multiplicateurs \(\varepsilon\) et \(\varepsilon'\). Je vais chercher son expression analytique, en supposant d'abord \(\mathcal{P}'(x)\) du degré zéro. Le cas où \(\mathcal{P}(x)\) serait du degré zéro et \(\mathcal{P}'(x)\) du degré \(i'\) se conclura par analogie. Quant au cas général des degrés \(i\) et \(i'\) quelconques, il se ramènera aux précédents.

\textbf{18.} Considérons l'expression
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)\]
du multiplicateur \(\varepsilon\) et de degré \(i\), \(\varphi_i(x)\) n'étant pas identiquement nulle. Supposons que \(\mathcal{P}(x)\) admette \(\omega'\) comme période de seconde espèce avec le multiplicateur \(\varepsilon'\).

On a
\[\mathcal{P}(x+\omega')=\varepsilon'\mathcal{P}(x),\]
c'est-à-dire
\[\begin{aligned}&\varphi_0(x+\omega')+(x+\omega')\varphi_1(x+\omega')+\ldots+(x+\omega')^{i}\varphi_i(x+\omega') \\ &\quad =\varepsilon'[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)].\end{aligned}\]
Ordonnons le premier membre par rapport aux puissances de \(x\). Nous obtenons ainsi une expression de la forme \(\mathcal{P}(x)\), de multiplicateur \(\varepsilon\) et de degré \(i\), qui sera identique terme à terme \Fn{\emph{Annales de l'École Normale supérieure}, p. 69; 1883.} avec le second membre. Identifions, et nous aurons \((i+1)\) équations du premier degré, qui vont donner \(\varphi_0(x+\omega')\), \(\varphi_1(x+\omega')\), \(\ldots\), \(\varphi_i(x+\omega')\), en fonction de \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\). Ces équations sont
\[\begin{gathered}\begin{aligned}&\varphi_{i-k}(x+\omega')+\frac{i-k+1}{1}\omega'\varphi_{i-k+1}(x+\omega') \\ &\quad +\frac{(i-k+1)(i-k+2)}{1.2}\omega'^{2}\varphi_{i-k+2}(x+\omega')+\ldots \\ &\quad +\frac{(i-k+1)(i-k+2)\ldots(i-1)i}{1.2.3\ldots k}\omega'^{k}\varphi_i(x+\omega')=\varepsilon'\varphi_{i-k}(x),\end{aligned} \\ k=0,1,2,3,\ldots,i.\end{gathered}\]

\NFolio{FL84a}{210}Elles donnent
\[\begin{aligned}\varphi_i(x+\omega')&=\varepsilon'\varphi_i(x), \\ \varphi_{i-1}(x+\omega')&=-\frac{i}{1}\varepsilon'\omega'\varphi_i(x)+\varepsilon'\varphi_{i-1}(x), \\ \varphi_{i-2}(x+\omega')&=+\frac{i(i-1)}{1.2}\varepsilon'\omega'^{2}\varphi_i(x)-\frac{i-1}{1}\varepsilon'\omega'\varphi_{i-1}(x)+\varepsilon'\varphi_{i-2}(x), \\ \hdotsfor{2}, \\ \varphi_{i-k}(x+\omega')&=(-1)^{k}\frac{i(i-1)\ldots(i-k+1)}{1.2.3\ldots k}\varepsilon'\omega'^{k}\varphi_i(x)+\ldots \\ &\quad -\frac{i-k+1}{1}\varepsilon'\omega'\varphi_{i-k+1}(x)+\varepsilon'\varphi_{i-k}(x), \\ \hdotsfor{2}, \\ \varphi_0(x+\omega')&=(-1)^{i}\varepsilon'\omega'^{i}\varphi_i(x)+\ldots+\varepsilon'\omega'^{2}\varphi_2(x)-\varepsilon'\omega'\varphi_1(x)+\varepsilon'\varphi_0(x).\end{aligned}\]

Lorsqu'on change \(x\) en \(x+\omega'\), les fonctions s. p. d. s. e. \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\) se comportent donc d'une manière simple, qui va nous permettre de les exprimer.

J'observe d'abord que, d'après la première équation, la fonction \(\varphi_i(x)\) est d. p. d. s. e. aux multiplicateurs \(\varepsilon\) et \(\varepsilon'\). Je pose
\[\varphi_i(x)=\varpi_{00}(x).\]

Considérons la fonction suivante \(\varphi_{i-1}(x)\). On a
\[\frac{\varphi_{i-1}(x+\omega')}{\varphi_i(x+\omega')}=\frac{\varphi_{i-1}(x)}{\varphi_i(x)}-i\omega',\]
de sorte que la fonction uniforme et périodique, de période \(\omega\),
\[\frac{\varphi_{i-1}(x)}{\varphi_i(x)}-iu(x),\]
ne changera pas par le changement de \(x\) en \(x+\omega'\). Je peux donc écrire
\[\frac{\varphi_{i-1}(x)}{\varphi_i(x)}-iu(x)=\chi_1(x),\]
\(\chi_1(x)\) désignant une fonction doublement périodique. En posant alors
\[\chi_1(x)\varphi_i(x)=\varpi_{10}(x),\] \NFolio{FL84a}{211}il viendra
\[\varphi_{i-1}(x)=\varpi_{10}(x)+\frac{i}{1}\varpi_{00}(x)u(x),\]
\(\varpi_{10}(x)\) étant une fonction uniforme d. p. d. s. e. aux multiplicateurs \(\varepsilon\) et \(\varepsilon'\), comme \(\varpi_{00}(x)\).

Passons à la fonction \(\varphi_{i-2}(x)\). On a
\[\frac{\varphi_{i-2}(x+\omega')}{\varphi_i(x+\omega')}=\frac{\varphi_{i-2}(x)}{\varphi_i(x)}-\frac{i-1}{1}\omega'\frac{\varphi_{i-1}(x)}{\varphi_i(x)}+\frac{i(i-1)}{1.2}\omega'^{2},\]
c'est-à-dire
\[\frac{\varphi_{i-2}(x+\omega')}{\varphi_i(x+\omega')}-\frac{\varphi_{i-2}(x)}{\varphi_i(x)}\Sic{33}-\frac{i-1}{1}\omega'[iu(x)+\chi_1(x)]+\frac{i(i-1)}{1.2}\omega'^{2}.\]
On en conclura que la fonction périodique, de période \(\omega\),
\[\frac{\varphi_{i-2}(x)}{\varphi_i(x)}-\frac{i-1}{1}\chi_1(x)u(x)-\frac{i(i-1)}{1.2}u^{2}(x)\]
admet aussi la période \(\omega'\). En désignant alors par \(\chi_2(x)\) cette fonction doublement périodique, puis posant
\[\chi_2(x)\varphi_i(x)=\varpi_{20}(x),\]
on aura
\[\varphi_{i-2}(x)=\varpi_{20}(x)+\frac{i-1}{1}\varpi_{10}(x)u(x)+\frac{i(i-1)}{1.2}\varpi_{00}(x)u^{2}(x),\]
\(\varpi_{20}(x)\) étant une fonction uniforme d. p. d. s. e. de multiplicateurs \(\varepsilon\) et \(\varepsilon'\), comme \(\varpi_{10}(x)\) et \(\varpi_{00}(x)\).

On aperçoit maintenant la loi qui régit la forme des fonctions \(\varphi(x)\). Pour montrer sa généralité, je la suppose établie pour \(\varphi_i(x)\), \(\varphi_{i-1}(x)\), \(\varphi_{i-2}(x)\), \(\ldots\), \(\varphi_{i-k+1}(x)\), et je vais prouver qu'elle subsiste à l'égard de \(\varphi_{i-k}(x)\).

En effet, je puis toujours poser
\[\begin{aligned}\varphi_{i-k}(x)&=\varpi_{k0}(x)+\frac{i-k+1}{1}\varpi_{k-1,0}(x)u(x) \\ &\quad +\frac{(i-k+2)(i-k+1)}{1.2}\varpi_{k-2,0}(x)u^{2}(x)+\ldots \\ &\quad +\frac{i(i-1)\ldots(i-k+2)(i-k+1)}{1.2.3\ldots k}\varpi_{00}(x)u^{k}(x),\end{aligned}\]
sauf à déterminer \(\varpi_{k0}(x)\) en conséquence.

\NFolio{FL84a}{212}Or la fonction \(\varpi_{k0}(x)\) est forcément uniforme, périodique de seconde espèce, de période \(\omega\) et de multiplicateur \(\varepsilon\), puisque \(\varphi_{i-k}(x)\), \(\varpi_{k-1,0}(x)\), \(\varpi_{k-2,0}(x)\), \(\ldots\), \(\varpi_{00}(x)\) et \(u(x)\) sont dans ce cas. Je dis qu'en outre elle admet la période \(\omega'\) avec le multiplicateur \(\varepsilon'\); car on a, d'une part,
\[\begin{aligned}\varphi_{i-k}(x+\omega')&=\varpi_{k0}(x+\omega')+\varepsilon'\frac{i-k+1}{1}\varpi_{k-1,0}(x)[u(x)-\omega'] \\ &\quad +\varepsilon'\frac{(i-k+2)(i-k+1)}{1.2}\varpi_{k-2,0}(x)[u(x)-\omega']^{2}+\ldots \\ &\quad +\varepsilon'\frac{i(i-1)\ldots(i-k+2)(i-k+1)}{1.2.3\ldots k}\varpi_{00}(x)[u(x)-\omega']^{k}\end{aligned}\]
et, d'autre part,
\[\begin{aligned}\varphi_{i-k}(x+\omega')&=(-1)^{k}\frac{i(i-1)\ldots(i-k+2)(i-k+1)}{1.2.3\ldots k}\varepsilon'\omega'^{k}\varpi_{00}(x)+\ldots \\ &\quad -\frac{i-k+1}{2}\Sic{34}\varepsilon'\omega'\left[\varpi_{k-1,0}(x)+\frac{i-k+2}{1}\varpi_{k-2,0}(x)u(x)+\ldots\right. \\ &\qquad \left.+\frac{i(i-1)\ldots(i-k+2)}{1.2\ldots(k-1)}\varpi_{00}(x)u^{k-1}(x)\right] \\ &\quad +\varepsilon'\left[\varpi_{k0}(x)+\frac{i-k+1}{1}\varpi_{k-1,0}(x)u(x)+\ldots\right. \\ &\qquad \left.+\frac{i(i-1)\ldots(i-k+2)(i-k+1)}{1.2.3\ldots k}\varpi_{00}(x)u^{k}(x)\right],\end{aligned}\]
et, si l'on égale ces deux valeurs, on obtient une égalité qui se réduit à
\[\varpi_{k0}(x+\omega')=\varepsilon'\varpi_{k0}(x).\]

La loi est donc générale, et par conséquent:

\emph{Lorsque la forme}
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x),\]
\emph{de multiplicateur \(\varepsilon\) et de degré \(i\), admet \(\omega'\) comme période de seconde espèce, avec le multiplicateur \(\varepsilon'\), ses coefficients \(\varphi(x)\) s'expriment de la} \NFolio{FL84a}{213}\emph{manière suivante:}
\[\begin{aligned}\varphi_i(x)&=\varpi_{00}(x), \\ \varphi_{i-1}(x)&=\varpi_{10}(x)+\frac{i}{1}\varpi_{00}(x)u(x), \\ \varphi_{i-2}(x)&=\varpi_{20}(x)+\frac{i-1}{1}\varpi_{10}(x)u(x)+\frac{i(i-1)}{1.2}\varpi_{00}(x)u^{2}(x), \\ \hdotsfor{2}, \\ \varphi_1(x)&=\varpi_{i-1,0}(x)+\frac{2}{1}\varpi_{i-2,0}(x)u(x)+\frac{3.2}{1.2}\varpi_{i-3,0}(x)u^{2}(x)+\ldots+\frac{i(i-1)\ldots 3.2}{1.2.3\ldots(i-1)}\varpi_{00}(x)u^{i-1}(x). \\ \varphi_0(x)&=\varpi_{i0}(x)+\frac{1}{1}\varpi_{i-1,0}(x)u(x)+\frac{2.1}{1.2}\varpi_{i-2,0}(x)u^{2}(x)+\ldots+\frac{i(i-1)\ldots 2.1}{1.2.3\ldots i}\varpi_{00}(x)u^{i}(x),\end{aligned}\]
\emph{où les fonctions \(\varpi(x\Sic{35}\) sont uniformes, doublement périodiques de seconde espèce, de multiplicateurs \(\varepsilon\) et \(\varepsilon'\).}

Comme \(\mathcal{P}(x)\) est supposé de degré \(i\), \(\varpi_{00}(x)\) n'est pas identiquement nulle, et les coefficients \(\varphi_i(x)\), \(\varphi_{i-1}(x)\), \(\varphi_{i-2}(x)\), \(\ldots\), \(\varphi_0(x)\) sont toujours des degrés respectifs 0, 1, 2, \(\ldots\), \(i\), relativement à \(u(x)\).

Connaissant maintenant l'expression des coefficients \(\varphi(x)\) de \(\mathcal{P}(x)\), on en déduit celle de \(\mathcal{P}(x)\). Nous aurons
\[\begin{aligned}\mathcal{P}(x)&=\varphi_0(x)+x\varphi_1(x)+x^{2}\varphi_2(x)+\ldots+x^{i-2}\varphi_{i-2}(x)+x^{i-1}\varphi_{i-1}(x)+x^{i}\varphi_i(x) \\ &=\varpi_{i0}(x)+x\varpi_{i-1,0}(x)+x^{2}\varpi_{i-2,0}(x)+\ldots+x^{i-2}\varpi_{20}(x)+x^{i-1}\varpi_{10}(x)+x^{i}\varpi_{00}(x) \\ &\quad +\frac{u(x)}{1}[\varpi_{i-1,0}(x)+2x\varpi_{i-2,0}(x)+\ldots+(i-1)x^{i-2}\varpi_{10}(x)+ix^{i-1}\varpi_{00}(x)] \\ &\quad +\frac{u^{2}(x)}{1.2}[2.1.\varpi_{i-2,0}(x)+\ldots+i(i-1)x^{i-2}\varpi_{00}(x)] \\ &\quad +\ldots \\ &\quad +\frac{u^{i}(x)}{1.2.3\ldots i}i(i-1)\ldots 3.2.1.\varpi_{00}(x).\end{aligned}\]
Or on voit immédiatement que, si l'on pose
\[\varpi_{i0}(x)+x\varpi_{i-1,0}(x)+x^{2}\varpi_{i-2,0}(x)+\ldots+x^{i}\varpi_{00}(x)=\Pi(x),\]
les coefficients de \(\frac{u(x)}{1}\), de \(\frac{u^{2}(x)}{1.2}\), \(\ldots\), de \(\frac{u^{i}(x)}{1.2.3\ldots i}\), dans l'expression précédente, sont les dérivées de \(\Pi(x)\), prises en y considérant \(\varpi_{i0}(x)\), \(\varpi_{i-1,0}(x)\), \(\varpi_{i-2,0}(x)\), \(\ldots\), \(\varpi_{00}(x)\) comme des constantes, de sorte que, si nous employons la caractéristique \(\partial\) pour représenter ce genre de \NFolio{FL84a}{214}dérivées, il viendra
\[\mathcal{P}(x)=\Pi(x)+\frac{u(x)}{1}\frac{\partial\Pi(x)}{\partial x}+\frac{u^{2}(x)}{1.2}\frac{\partial^{2}\Pi(x)}{\partial x^{2}}+\ldots+\frac{u^{i}(x)}{1.2.3\ldots i}\frac{\partial^{i}\Pi(x)}{\partial x^{i}};\]
d'où il résulte que \(\mathcal{P}(x)\) coïncide avec le résultat obtenu en remplaçant, dans \(\Pi(x)\), \(x\) par \(x+u(x)\), mais seulement en dehors de \(\varpi_{i0}(x)\), \(\varpi_{i-1,0}(x)\), \(\varpi_{i-2,0}(x)\), \(\ldots\), \(\varpi_{00}(x)\). Or \(x+u(x)\) est égal à \(-u'(x)\). On a donc finalement
\[\begin{aligned}\mathcal{P}(x)&=\varpi_{i0}(x)-\varpi_{i-1,0}(x)u'(x)+\varpi_{i-2,0}(x)u'^{2}(x)+\ldots \\ &\quad +(-1)^{j}\varpi_{i-j,0}(x)u'^{j}(x)+\ldots+(-1)^{i}\varpi_{00}\Sic{36}u'^{i}(x),\end{aligned}\]
ce que j'écrirai
\[\mathcal{P}(x)=\varpi_0(x)+\varpi_1(x)u'(x)+\varpi_2(x)u'^{2}(x)+\ldots+\varpi_i(x)u'^{i}(x),\]
en posant
\[(-1)^{j}\varpi_{i-j,0}(x)=\varpi_j(x).\]

Remarquons que l'on a
\[\varpi_i(x)=(-1)^{i}\varpi_{00}(x)=(-1)^{i}\varphi_i(x).\]
D'où cette proposition:

\emph{Lorsque la forme}
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x),\]
\emph{de multiplicateur \(\varepsilon\) et de degré \(i\), admet \(\omega'\) comme période de seconde espèce, avec le multiplicateur \(\varepsilon'\), elle a pour expression}
\[\varpi_0(x)+\varpi_1(x)u'(x)+\varpi_2(x)u'^{2}(x)+\ldots+\varpi_i(x)u'^{i}(x),\]
\emph{où les fonctions \(\varpi(x)\) sont doublement périodiques de seconde espèce, de périodes \(\omega\) et \(\omega'\), et de multiplicateurs \(\varepsilon\) et \(\varepsilon'\). Les deux formes de \(\mathcal{P}(x)\), en \(x\) et \(u'(x)\), sont toujours du même degré, et les coefficients \(\varphi_i(x)\) et \(\varpi_i(x)\) des termes de degré le plus élevé sont égaux au signe près:}
\[\varpi_i(x)=(-1)^{i}\varphi_i(x).\]

\textbf{19.} L'expression de
\[\mathcal{P}'(x)=\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\] \NFolio{FL84a}{215}au multiplicateur \(\varepsilon'\) et de degré \(i'\), se conclut par analogie, lorsque \(\mathcal{P}'(x)\) admet \(\omega\) comme période de seconde espèce, avec le multiplicateur \(\varepsilon\). Cette expression sera
\[\varpi_0'(x)+\varpi_1'(x)u(x)+\varpi_2'(x)u^{2}(x)+\ldots+\varpi_{i'}'(x)u^{i}\Sic{37}(x),\]
où les fonctions \(\varpi'(x)\) sont doublement périodiques de seconde espèce, \(\varpi_{i'}'(x)\) étant égal, au signe près, à \(\varphi_{i'}'(x)\):
\[\varpi_{i'}'(x)=(-1)^{i'}\varphi_{i'}'(x).\]

\textbf{20.} Quelle est maintenant l'expression de la fonction \(F(x)\), capable des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), lorsque ces formes sont toutes deux de degrés quelconques? Pour l'obtenir, j'établirai préalablement un théorème qui permettra de ramener ce cas général aux précédents.

Supposons que la fonction
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x),\]
de multiplicateur \(\varepsilon\) et de degré \(i\), soit susceptible de la forme
\[\mathcal{P}'(x)=\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\]
de multiplicateur \(\varepsilon'\) et de degré \(i'\), auquel cas on a
\[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)=\mathcal{P}'(x).\]

Dans cette identité, changeons successivement \(x\) en \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+i\omega\). Nous obtenons \(i\) nouvelles identités qui, avec la précédente, donnent les \(i+1\) égalités
\[\begin{array}{rrrl}\varphi_0(x)+ & x\varphi_1(x)+\ldots+ & x^{i}\varphi_i(x) & =\mathcal{P}'(x), \\ \varepsilon\varphi_0(x)+ & (x+\omega)\varepsilon\varphi_1(x)+\ldots+ & (x+\omega)^{i}\varepsilon\varphi_i(x) & =\mathcal{P}'(x+\omega), \\ \hdotsfor{4}, \\ \varepsilon^{i}\varphi_0(x)+ & (x+i\omega)\varepsilon^{i}\varphi_1(x)+\ldots+ & (x+i\omega)^{i}\varepsilon^{i}\varphi_i(x) & =\mathcal{P}'(x+i\omega),\end{array}\]
suffisantes pour calculer les \(i+1\) inconnues \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\).

Faisons le calcul. La valeur de \(\varphi_k(x)\) sera
\[\varphi_k(x)=\frac{1}{L}[L_0\mathcal{P}'(x)+L_1\mathcal{P}'(x+\omega)+\ldots+L_j\mathcal{P}'(x+j\omega)+\ldots+L_i\mathcal{P}'(x+i\omega)],\]
\(L\) désignant le déterminant des coefficients des inconnues, et \(L_j\) étant \NFolio{FL84a}{216}le produit par \((-1)^{j+k}\) du déterminant que l'on déduit du précédent en supprimant la \((j+1)^{\text{ième}}\) ligne et la \((k+1)^{\text{ième}}\) colonne.

Or, dans le déterminant des coefficients des inconnues, on peut mettre en facteur \(\varepsilon^{1+2+3+\ldots+i}\), c'est-à-dire \(\varepsilon^{\frac{i(i+1)}{2}}\), et l'on aperçoit immédiatement que l'autre facteur est le produit des différences mutuelles des \(i+1\) quantités \(x\), \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+i\omega\), produit égal à \(\omega^{\frac{i(i+1)}{2}}.1^{i}.2^{i-1}\ldots(i-1)^{2}.i^{1}\). On a donc
\[L=(\varepsilon\omega)^{\frac{i(i+i)}{2}}\Sic{38}.1^{i}.2^{i-1}.3^{i-2}\ldots(i-1)^{2}.i^{1}.\]

Calculons maintenant \(L_j\). Si, dans le déterminant des coefficients des inconnues, on supprime la \((j+1)^{\text{ième}}\) ligne et la \((k+1)^{\text{ième}}\) colonne, on obtient un déterminant où l'on peut mettre en facteur la puissance \(1+2+\ldots+(j-1)+(j+1)+\ldots+i\) de \(\varepsilon\), c'est-à-dire \(\varepsilon^{\frac{i(i+1)}{2}-j}\). L'autre facteur est de la forme
\[\begin{vmatrix}1 & \alpha & \ldots & \alpha^{k-1} & \alpha^{k+1} & \ldots & \alpha^{i} \\ 1 & \beta & \ldots & \beta^{k-1} & \beta^{k+1} & \ldots & \beta^{i} \\ \hdotsfor{7} \\ 1 & \eta & \ldots & \eta^{k-1} & \eta^{k+1} & \ldots & \eta^{i}\end{vmatrix},\]
\(\alpha\), \(\beta\), \(\ldots\), \(\eta\) désignant les \(i\) quantités \(x\), \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+(j-1)\omega\), \(x+(j+1)\omega\), \(\ldots\), \(x+i\omega\). Or on sait qu'un pareil déterminant est le produit des différences mutuelles des \(i\) quantités \(\alpha\), \(\beta\), \(\ldots\), \(\eta\), multiplié par la somme de leurs produits \(i-k\) à \(i-k\). Soit donc \(S_{j,i-k}\) la somme des produits \(i-k\) à \(i-k\) des \(i\) quantités \(x\), \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+(j-1)\omega\), \(x+(j+1)\omega\), \(\ldots\), \(x+i\omega\); comme le produit de leurs différences mutuelles, qui se calcule aisément, est égal à \(\omega^{\frac{i(i-1)}{2}}.1^{i-1}.2^{i-2}.3^{i-3}\ldots(i-2)^{2}.(i-1)^{1}C_i^{(j)}\), \(C_i^{(j)}\) désignant le nombre des combinaisons de \(i\) objets \(j\) à \(j\), on aura
\[L_j=(-1)^{j+k}\varepsilon^{\frac{i(i+1)}{2}-j}\omega^{\frac{i(i-1)}{2}}.1^{i-1}.2^{i-2}\ldots(i-1)^{1}.C_i^{(j)}.S_{j,i-k}.\]

Connaissant \(L\) et \(L_j\), j'en déduis
\[\frac{L_j}{L}=(-1)^{j+k}\frac{C_i^{(j)}\varepsilon^{i-j}S_{j,i-k}}{(\varepsilon\omega)^{i}.1.2.3\ldots i},\] \NFolio{FL84a}{217}d'où
\[\begin{aligned}\varphi_k(x)=\frac{(-1)^{k}}{(\varepsilon\omega)^{i}.1.2.3\ldots i}\{&C_i^{(0)}\varepsilon^{i}S_{0,i-k}\mathcal{P}'(x)-C_i^{(1)}\varepsilon^{i-1}S_{1,i-k}\mathcal{P}'(x+\omega) \\ &+C_i^{(2)}\varepsilon^{i-2}S_{2,i-k}\mathcal{P}'(x+2\omega)-\ldots \\ &+(-1)^{i-1}C_i^{(i-1)}\varepsilon S_{i-1,i-k}\mathcal{P}'[x+(i-1)\omega] \\ &\quad +(-1)^{i}C_i^{(i)}S_{i,i-k}\mathcal{P}'(x+i\omega)\},\end{aligned}\]
pour \(k=0,\penalty300 1,\penalty300 2,\penalty300 3,\penalty300 \ldots,\penalty300 i\). On a, en particulier,
\[\varphi_i(x)=\frac{1}{(\varepsilon\omega)^{i}.1.2.3\ldots i}\delta_{\omega,\varepsilon}^{i}\mathcal{P}'(x),\]
en posant, d'une manière générale,
\[\begin{aligned}&f(x+i\omega)-C_i^{(i-1)}\varepsilon f[x+(i-1)\omega]+\ldots \\ &\quad +(-1)^{i-1}C_i^{(1)}\varepsilon^{i-1}f(x+\omega)+(-1)^{i}\varepsilon^{i}f(x)=\delta_{\omega,\varepsilon}^{i}f(x).\end{aligned}\]

On voit, par conséquent, que \(\varphi_k(x)\) est une fonction linéaire, homogène, des quantités \(\mathcal{P}'(x)\), \(\mathcal{P}'(x+\omega)\), \(\ldots\), \(\mathcal{P}'(x+i\omega)\), dont les coefficients sont des polynômes en \(x\), tous de degré \(i-k\). Or, \(\mathcal{P}'(x+\omega)\), \(\mathcal{P}'(x+2\omega)\), \(\ldots\), \(\mathcal{P}'(x+i\omega)\) sont des expressions de même forme que \(\mathcal{P}'(x)\), de même multiplicateur \(\varepsilon'\), et de même degré \(i'\). D'où il résulte que \(\varphi_k(x)\) est aussi une expression de la forme \(\mathcal{P}'(x)\), de même multiplicateur \(\varepsilon'\), mais d'un degré égal ou inférieur à \(i'+i-k\).

Faisant successivement \(k=i\), \(i-1\), \(i-2\), \(\ldots\), 1, 0, on aura pour \(\varphi_i(x)\), \(\varphi_{i-1}(x)\), \(\varphi_{i-2}(x)\), \(\ldots\), \(\varphi_1(x)\), \(\varphi_0(x)\), des expressions de la forme \(\mathcal{P}'(x)\), du même multiplicateur \(\varepsilon'\), mais de degrés respectivement égaux ou inférieurs à \(i'\), \(i'+1\), \(i'+2\), \(\ldots\), \(i'+i-1\), \(i'+i\). Les coefficients des termes en \(x^{i'}\), \(x^{i'+1}\), \(\ldots\), \(x^{i'+i}\), dans ces expressions, sont d'ailleurs
\[\EqKey{or-eq-387-1}\left\{\begin{aligned}&\frac{C_i^{(0)}}{(\varepsilon\omega)^{i}.1.2.3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x), \\ &\frac{-C_i^{(1)}}{(\varepsilon\omega)^{i}.1.2.3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x), \\ &\ldots, \\ &\frac{(-1)^{i}C_i^{(i)}}{(\varepsilon\omega)^{i}.1.2.3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x),\end{aligned}\right.\tag{1}\]
et ne diffèrent mutuellement que par des facteurs constants.

\NFolio{FL84a}{218}On peut donc énoncer ce théorème:

\emph{Si les deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), de degrés \(i\) et \(i'\), représentent une même fonction, chaque coefficient de l'une d'elles admet la forme de l'autre, ainsi que son multiplicateur, mais sous un degré égal ou inférieur à la différence entre \(i+i'\) et l'exposant de la puissance de \(x\) qui multiplie ce coefficient.}

Si \(i'=0\), on voit que \(\varphi_i(x)\) sera du degré zéro; d'où ce corollaire, déjà trouvé au n° \textbf{18}:

\emph{Si la forme \(P\Sic{39}(x)\) admet la période \(\omega'\) avec le multiplicateur \(\varepsilon'\), il en est de même du coefficient \(\varphi_i(x)\) de la plus haute puissance de \(x\), et ce coefficient est par conséquent doublement périodique de seconde espèce.}

\textbf{21.} Le théorème précédent étant admis, je vais en déduire l'expression d'une fonction \(F(x)\) affectant la forme
\[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x),\]
avec le multiplicateur \(\varepsilon\) et le degré \(i\) et aussi la forme
\[\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\]
avec le multiplicateur \(\varepsilon'\) et le degré \(i'\).

En effet, puisque \(\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)\) est capable de la forme \(\mathcal{P}'(x)\), de multiplicateur \(\varepsilon'\) et de degré \(i'\), les coefficients \(\varphi_i(x)\), \(\varphi_{i-1}(x)\), \(\ldots\), \(\varphi_0(x)\) sont de la même forme, avec le même multiplicateur \(\varepsilon'\), et avec des degrés qui, en général, sont respectivement égaux à \(i'\), \(i'+1\), \(\ldots\), \(i'+i\). On a donc
\[\begin{gathered}\varphi_{i-k}(x)=\varphi_{k0}'(x)+x\varphi_{k1}'(x)+\ldots+x^{i'+k}\varphi_{k,i'+k}'(x) \\ (k=0,1,2,3,\ldots,i),\end{gathered}\]
les fonctions \(\varphi'(x)\), à deux indices, étant entièrement analogues aux fonctions \(\varphi'(x)\) à un seul indice. Remarquons que, d'après les égalités \Go{or-eq-387-1}{(1)} du n° \textbf{20}, on a
\[\EqKey{or-eq-393-2}\varphi_{k,i'+k}'(x)=\frac{(-1)^{k}C_i^{(k)}}{(\varepsilon\omega)^{i}1.2.3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x).\tag{2}\]

Mais la forme \(\varphi_{k0}'(x)+x\varphi_{k1}'(x)+\ldots+x^{i'+k}\varphi_{k,i'+k}'(x)\), étant égale à \NFolio{FL84a}{219}\(\varphi_{i-k}(x)\), admet la période \(\omega\) avec le multiplicateur \(\varepsilon\) et, par conséquent (n° \textbf{19}), on a
\[\begin{gathered}\varphi_{i-k}(x)=\varpi_{k0}'(x)+\varpi_{k1}'(x)u(x)+\ldots+\varpi_{ki'}'(x)u^{i'}(x)+\ldots+\varpi_{k,i'+k}'(x)u^{i'+k}(x) \\ (k=0,1,2,3,\ldots,i),\end{gathered}\]
où les fonctions \(\varpi'(x)\) sont d. p. d. s. e., de multiplicateurs \(\varepsilon\) et \(\varepsilon'\). Remarquons incidemment que, d'après le même n° \textbf{19}, on a
\[\EqKey{or-eq-394-3}\varpi_{k,i'+k}'(x)=(-1)^{i'+k}\varphi_{k,i'+k}'(x).\tag{3}\]

La fonction considérée \(F(x)\), qui est égale à
\[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x),\]
s'exprime donc de la manière suivante:
\[F(x)=U_{i'+i}+xU_{i'+i-1}+x^{2}U_{i'+i-2}+\ldots+x^{i}U_{i'}\]
en désignant par \(U_{i'+k}\) un polynôme en \(u(x)\), de degré \(i'+k\), dont les coefficients sont des fonctions d. p. d. s. e., de multiplicateurs \(\varepsilon\) et \(\varepsilon'\).

D'où cette proposition:

\emph{Si une fonction est capable de la forme \(\mathcal{P}(x)\), avec le multiplicateur \(\varepsilon\) et le degré \(i\), et aussi de la forme \(\mathcal{P}'(x)\) avec le multiplicateur \(\varepsilon'\) et le degré \(i'\), elle coïncide avec un polynôme aux deux variables \(x\) et \(u(x)\), de degré au plus égal à \(i+i'\) et toujours de degré \(i\) seulement par rapport à \(x\), les coefficients de ce polynôme étant des fonctions doublement périodiques de seconde espèce, de multiplicateurs \(\varepsilon\) et \(\varepsilon'\).}

La réciproque n'est pas exacte. Tout polynôme de cette nature ne sera pas nécessairement de la forme \(\mathcal{P}'(x)\) avec le degré \(i'\). Il faut, en effet, qu'il existe certaines relations linéaires et homogènes entre les coefficients d. p. d. s. e., relations qu'on obtiendra aisément de la manière suivante.

Tel qu'il est écrit, le polynôme en \(x\) et \(u(x)\), qui exprime \(F(x)\), est visiblement de la forme
\[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x).\]
Mais il doit être aussi de la forme
\[\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\] \NFolio{FL84a}{220}et cette forme n'est pas mise en évidence. Pour la faire apparaître, remplaçons, dans le polynôme, \(u(x)\) par son égal \(-x-u'(x)\) et ordonnons par rapport aux puissances de \(x\). Il viendra
\[F(x)=\varphi_0''(x)+x\varphi_1''(x)+\ldots+x^{i'}\varphi_{i'}''(x)+x^{i'+1}\varphi_{i'+1}''(x)+\ldots+x^{i'+i}\varphi_{i'+i}''(x),\]
les \(\varphi''(x)\) étant s. p. d. s. e. de période \(\omega'\). Cette forme de \(F(x)\) est bien la forme \(\mathcal{P}'(x)\), mais avec le degré \(i'+i\). Pour qu'elle coïncide avec
\[\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\]
il est nécessaire que l'on ait
\[\varphi_{i'+1}''(x)=0,\quad \varphi_{i'+2}''(x)=0,\quad \ldots,\quad \varphi_{i'+i}''(x)=0.\]
Or les premiers membres de ces équations sont des polynômes en \(u'(x)\), dont les coefficients sont d. p. d. s. e. Tous ces coefficients devront être nuls, d'après un théorème que nous verrons plus loin (n° \textbf{23}). En les égalant à zéro, on reconnaît sans peine que:

\emph{Il existe \(\frac{i(i+1)}{2}\) relations linéaires et homogènes entre les coefficients du polynôme \(F(x)\), savoir: une entre les coefficients des termes de degré \(i'+1\), deux entre les coefficients des termes de degré \(i'+2\), \(\ldots\), \(i\) entre les coefficients des termes de degré \(i'+i\).}

Comme les termes de degré \(i'+i\) sont au nombre de \(i+1\), et qu'il existe entre leurs coefficients \(i\) relations linéaires et homogènes, ces coefficients ne différeront mutuellement que par des facteurs constants.

Ceci résulte, d'ailleurs, de ce qui a été dit plus haut. Considérons, en effet le terme en \(x^{i-k}R^{i'+k}\Sic{40}(x)\). Son coefficient est \(\varpi_{k,i'+k}'(x)\). Or les égalités \Go{or-eq-394-3}{(3)} et \Go{or-eq-393-2}{(2)} donnent
\[\begin{gathered}\varpi_{k,i'+k}'(x)=(-1)^{i'+k}\frac{(-1)^{k}C_i^{(k)}}{(\varepsilon\omega)^{i}1.2.3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x)=(-1)^{i'}\frac{\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x)}{(\varepsilon\omega)^{i}1.2.3\ldots i}C_i^{(k)} \\ (k=0,1,2,3,\ldots,i).\end{gathered}\]

Les coefficients \(\varpi_{0,i'}'(x)\), \(\varpi_{1,i'+1}'(x)\), \(\varpi_{2,i'+2}'(x)\), \(\ldots\), \(\varpi_{i,i'+i}'(x)\) des termes de degré \(i+i'\) ne diffèrent donc respectivement de la fonction
\[\frac{(-1)^{i'}}{(\varepsilon\omega)^{i}1.2.3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x)\] \NFolio{FL84a}{221}que par les facteurs constants \(C_i^{(0)}\), \(C_i^{(1)}\), \(C_i^{(2)}\), \(\ldots\), \(C_i^{(i)}\), qui sont les coefficients du binôme.

\textbf{22.} J'ai obtenu l'expression
\[F(x)=U_{i'+i}+xU_{i'+i-1}+x^{2}U_{i'+i-2}+\ldots+x^{i-1}U_{i'+1}+x^{i}U_{i'},\]
en calculant \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\), de manière que
\[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)\]
soit susceptible de la forme \(\mathcal{P}'(x)\). On aurait pu faire le contraire et calculer \(\varphi_0'(x)\), \(\varphi_1'(x)\), \(\ldots\), \(\varphi_{i'}'(x)\), de façon que
\[\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x)\]
soit susceptible de la forme \(\mathcal{P}(x)\). Il est clair qu'en opérant ainsi on obtiendra pour \(F(x)\) l'expression suivante:
\[F(x)=U_{i+i'}'+xU_{i+i'-1}'+x^{2}U_{i+i'-2}'+\ldots+x^{i'-1}U_{i+1}'+x^{i'}U_i',\]
où \(U_{i+k}'\) désigne un polynôme en \(u'(x)\), de degré \(i+k\), dont les coefficients sont des fonctions d. p. d. s. e., de multiplicateurs \(\varepsilon\) et \(\varepsilon'\).

\textbf{23.} Les deux expressions de \(F(x)\), obtenues aux n\(^{\text{os}}\) \textbf{21} et \textbf{22}, ne mettent en évidence chacune que l'une des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), et, pour avoir l'autre, il faut introduire certaines relations entre les coefficients. Mais ces deux expressions de \(F(x)\) vont en fournir une troisième, que nous adopterons finalement et qui présentera cet avantage de renfermer à la fois les deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), sans qu'aucune relation soit nécessaire.

Voici auparavant quelques théorèmes qui seront utiles.

\Name{Théorème} I. --- \emph{Si le polynôme en \(u(x)\)}
\[\psi_0'(x)+\psi_1'(x)u(x)+\psi_2'(x)u^{2}(x)+\ldots+\psi_{\rho}'(x)u^{\rho}(x),\]
\emph{dont les coefficients \(\psi'(x)\) admettent la période de seconde espèce \(\omega'\), avec le même multiplicateur \(\varepsilon'\), est identiquement nul, tous ses coefficients sont identiquement nuls.}

\NFolio{FL84a}{222}On a, en effet,
\[\psi_0'(x+k\omega')+\psi_1'(x+k\omega')u(x+k\omega')+\ldots+\psi_{\rho}'(x+k\omega')u^{\rho}(x+k\omega')=0,\]
ce qui s'écrit, en divisant par \(\varepsilon'^{k}\),
\[\psi_0'(x)+\psi_1'(x)[u(x)-k\omega']+\ldots+\psi_{\rho}'(x)[u(x)-k\omega']^{\rho}=0,\]
quel que soit le nombre entier \(k\). Le polynôme en \(W\)
\[\psi_0'(x)+\psi_1'(x)W+\psi_2'(x)W^{2}+\ldots+\psi_{\rho}'(x)W^{\rho}\]
a donc une infinité de racines, et, par suite, tous les coefficients \(\psi_0'(x)\), \(\psi_1'(x)\), \(\psi_2'(x)\), \(\ldots\), \(\psi_{\rho}'(x)\) sont identiquement nuls.

On en conclut, par analogie, le théorème suivant:

\Name{Théorème} II. --- \emph{Si le polynôme en \(u'(x)\),}
\[\psi_0(x)+\psi_1(x)u'(x)+\psi_2(x)u'^{2}(x)+\ldots+\psi_{\rho'}(x)u'^{\rho'}(x),\]
\emph{dont les coefficients \(\psi(x)\) admettent la période de seconde espèce \(\omega\), avec le même multiplicateur \(\varepsilon\), est identiquement nul, tous ses coefficients sont identiquement nuls.}

C'est ce théorème que, par anticipation, nous avons invoqué un peu plus haut.

\Name{Théorème} III. --- \emph{Si un polynôme aux deux variables \(u(x)\) et \(u'(x)\), dont les coefficients admettent les périodes de seconde espèce \(\omega\) et \(\omega'\), avec les mêmes multiplicateurs \(\varepsilon\) et \(\varepsilon'\), est identiquement nul, tous ses coefficients sont identiquement nuls.}

En effet, ordonnons-le par rapport à \(u(x)\). Les coefficients des diverses puissances de \(u(x)\) sont alors de la forme \(\psi'(x)\) du théorème I. Donc, d'après ce théorème, ils sont identiquement nuls; mais ce sont des polynômes en \(u'(x)\), dont les coefficients sont de la forme \(\psi(x)\) du théorème II. Donc, les divers coefficients de ces polynômes sont tous identiquement nuls.

On en déduit cette proposition:

\Name{Théorème} IV. --- \emph{Si deux polynômes, aux deux variables \(u(x)\) et \(u'(x)\), dont les coefficients admettent les périodes de seconde espèce \(\omega\) et \(\omega'\), avec} \NFolio{FL84a}{223}\emph{les mêmes multiplicateurs \(\varepsilon\) et \(\varepsilon'\), sont identiques, tous leurs coefficients sont identiques chacun à chacun.}

\textbf{24.} Ces théorèmes étant démontrés, je reviens à la recherche d'une expression de \(F(x)\), telle que, réciproquement, toute expression de même nature soit capable des formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\).

Nous avons trouvé
\[F(x)=U_{i'+i}+xU_{i'+i-1}+x^{2}U_{i'+i-2}+\ldots+x^{i-1}U_{i'+1}+x^{i}U_{i'}.\]
En dehors des \(U\), remplaçons \(x\) par son égal \(-[u(x)+u'(x)]\), et il viendra
\[\begin{aligned}F(x)&=U_{i'+i}-[u(x)+u'(x)]U_{i'+i-1} \\ &\quad +[u(x)+u'(x)]^{2}U_{i'+i-2}+\ldots+(-1)^{i}[u(x)+u'(x)]^{i}U_{i'}.\end{aligned}\]
Nous obtenons ainsi \(F(x)\) sous forme d'un polynôme aux deux variables \(u(x)\) et \(u'(x)\) à coefficients d. p. d. s. e., toujours de degré \(i\) par rapport à \(u'(x)\) et de degré égal ou inférieur à \(i+i'\) par rapport à \(u(x)\).

Je dis que ce polynôme est de degré \(i'\) par rapport à \(u(x)\).

En effet, on a aussi
\[F(x)=U_{i+i'}'+xU_{i+i'-1}'+x^{2}U_{i+i'-2}'+\ldots+x^{i'-1}U_{i+1}'+x^{i'}U_i',\]
ou, en remplaçant \(x\) par \(-[u(x)+u'(x)]\),
\[\begin{aligned}F(x)&=U_{i+i'}'-[u(x)+u'(x)]U_{i+i'-1}' \\ &\quad +[u(x)+u'(x)]^{2}U_{i+i'-2}'+\ldots+(-1)^{i'}[u(x)+u'(x)]^{i'}U_i'\end{aligned}\]
Cette seconde expression de \(F(x)\) doit être identique à la première, ce qui exige, d'après le théorème IV, que les coefficients de ces deux polynômes en \(u(x)\) et \(u'(x)\) soient identiques chacun à chacun. Or le second est seulement de degré \(i'\) par rapport à \(u(x)\). Il en est donc de même du premier.

D'où cette proposition qui résout le problème que l'on s'est proposé au commencement de ce Chapitre (n° \textbf{17}):

\emph{Si une fonction \(F(x)\) est capable de la forme \(\mathcal{P}(x)\), avec le multiplicateur \(\varepsilon\) et le degré \(i\), et aussi de la forme \(\mathcal{P}'(x)\) avec le multiplicateur \(\varepsilon'\) et le degré \(i'\), elle coïncide avec un polynôme aux deux variables \(u(x)\) et \(u'(x)\), dont les coefficients sont des fonctions doublement périodiques de} \NFolio{FL84a}{224}\emph{seconde espèce, de multiplicateurs \(\varepsilon\) et \(\varepsilon'\). Ce polynôme est généralement du degré \(i+i'\). Il est toujours du degré \(i'\) par rapport à \(u\), et toujours de degré \(i\) par rapport à \(u'\). D'ailleurs \(F(x)\) ne peut s'exprimer ainsi que d'une seule manière} (n° \textbf{23}.)

Réciproquement, tout polynôme de cette nature, de degré \(i'\) en \(u\), de degré \(i\) en \(u'\), représente une fonction \(F(x)\), susceptible des formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\), de degrés \(i\) et \(i'\), et, pour les mettre en évidence, il suffit de remplacer dans le polynôme \(u'\) par son égal \(-(x+u)\), ce qui donne \(\mathcal{P}(x)\), ou \(u\) par \(-(x+u')\), ce qui donne \(\mathcal{P}'(x)\).

\textbf{25.} Le polynôme en \(u\) et \(u'\), qui exprime \(F(x)\), et que je désignerai par \(\mathcal{R}(x,u,u')\), est généralement du degré \(i+i'\). Mais il peut être de degré inférieur sans cesser d'être de degré \(i'\) en \(u\), et de degré \(i\) en \(u'\). Voici un cas où il est effectivement de degré inférieur:

Reprenons le raisonnement du n° \textbf{21}, en y supposant \(i'=i\), de façon que l'on ait
\[F(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)=\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i}\varphi_i'(x).\]
Supposons de plus que les coefficients \(\varphi_i(x)\), \(\varphi_{i-1}(x)\), \(\ldots\), \(\varphi_1(x)\), \(\varphi_0(x)\), qui sont alors de la forme \(\mathcal{P}'(x)\), en soient avec des degrés respectivement égaux ou inférieurs à 0, 1, \(\ldots\), \(i-1\), \(i\), \(\varphi_i(x)\) étant du degré zéro.

\(\varphi_i(x)\) sera d. p. d. s. e., et l'on aura
\[\varphi_{i-k}(x)=U_k,\quad (k=1,2,3,\ldots,i),\]
\(U_k\) désignant un polynôme en \(u\), de degré égal ou inférieur à \(k\), à coefficients d. p. d. s. e.

Il vient, par conséquent,
\[F(x)=U_i+xU_{i-1}+\ldots+x^{i-1}U_1+x^{i}\varphi_i(x)\]
ou, en remplaçant \(x\) par \(-(u+u')\),
\[F(x)=U_i-(u+u')U_{i-1}+\ldots+(-1)^{i-1}(u+u')^{i-1}U_1+(-1)^{i}(u+u')^{i}\varphi_i(x),\]
polynôme aux deux variables \(u\) et \(u'\), de degré \(i\) seulement, et non de degré \(2i\).

\NFolio{FL84a}{225}Ainsi, dans ce cas, le polynôme \(\mathcal{R}(x,u,u')\) est seulement du degré \(i\). Les termes en \(u^{i}\) et \(u'^{i}\) sont \((-1)^{i}\varphi_i'(x)u^{i}\) et \((-1)^{i}\varphi_i(x)u'^{i}\).

\textbf{26.} Soit \(r(x)\) un polynôme en \(u\)
\[r(x)=\psi_0'(x)+\psi_1'(x)u+\psi_2'(x)u^{2}+\ldots+\psi_{\rho}'(x)u^{\rho},\]
dont les coefficients \(\psi'(x)\) admettent \(\omega'\) comme période de seconde espèce, avec un même multiplicateur. Soit \(r'(x)\) un polynôme en \(u'\)
\[r'(x)=\psi_0(x)+\psi_1(x)u'+\ldots+\psi_{\rho'}(x)u'^{\rho'},\]
dont les coefficients \(\psi(x)\) admettent \(\omega\) comme période de seconde espèce, avec un même multiplicateur. Soit \(\mathcal{R}\), comme précédemment, un polynôme aux deux variables \(u\) et \(u'\), dont les coefficients admettent \(\omega\) et \(\omega'\) comme périodes de seconde espèce, avec les mêmes multiplicateurs respectifs.

Aux quatre théorèmes démontrés plus haut (n° \textbf{23}) à l'égard de ces polynômes \(r(x)\), \(r'(x)\) et \(\mathcal{R}\), on peut ajouter les suivants:

\Name{Théorème} V. --- \emph{Si la somme de plusieurs polynômes \(r(x)\), à multiplicateurs différents, est identiquement nulle, chacun d'eux est identiquement nul.}

Soit, en effet,
\[r_0(x)+r_1(x)+r_2(x)+\ldots+r_k(x)=0\]
une pareille identité, \(\varepsilon_0'\), \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_k'\) étant les multiplicateurs des \(k+1\) polynômes. Supposons que ces polynômes ne soient pas nuls, et désignons par \(\psi_{0\rho_0}'(x)\), \(\psi_{1\rho_1}'(x)\), \(\psi_{2\rho_2}'(x)\), \(\ldots\), \(\psi_{k\rho_k}'(x)\) les coefficients des plus hautes puissances de \(u\) dans \(r_0(x)\), \(r_1(x)\), \(r_2(x)\), \(\ldots\), \(r_k(x)\). Dans l'identité, changeons successivement \(x\) en \(x+\omega'\), \(x+2\omega'\), \(\ldots\), \(x+k\omega'\). Nous avons en tout \(k+1\) équations, d'où nous déduirons
\[\begin{vmatrix}r_0(x) & r_1(x) & \ldots & r_k(x) \\ r_0(x+\omega') & r_1(x+\omega') & \ldots & r_k(x+\omega') \\ \hdotsfor{4} \\ r_0(x+k\omega') & r_1(x+k\omega') & \ldots & r_k(x+k\omega')\end{vmatrix}=0.\]
Or, si l'on développe le déterminant, en observant que \(u^{i}(x+j\omega')\) est \NFolio{FL84a}{226}égal à \([u(x)-j\omega']^{i}\), l'égalité qui précède prend la forme
\[\psi_0'(x)+\psi_1'(x)u(x)+\psi_2'(x)u^{2}(x)+\ldots+\psi_{\rho}'(x)u^{\rho}(x)=0,\]
les fonctions \(\psi'(x)\) étant s. p. d. s. e, de période \(\omega'\) et de même multiplicateur égal au produit \(\varepsilon_0'\varepsilon_1'\varepsilon_2'\ldots\varepsilon_k'\). Donc, d'après le théorème I (n° \textbf{23}), chacune de ces fonctions doit être identiquement nulle et, en particulier, \(\psi_{\rho}'(x)\). Or ce n'est pas possible, car on a
\[\psi_{\rho}'(x)=\begin{vmatrix}1 & 1 & \ldots & 1 \\ \varepsilon_0' & \varepsilon_1' & \ldots & \varepsilon_k' \\ \varepsilon_0'^{2} & \varepsilon_1'^{2} & \ldots & \varepsilon_k'^{2} \\ \hdotsfor{4} \\ \varepsilon_0'^{k} & \varepsilon_1'^{k} & \ldots & \varepsilon_k'^{k}\end{vmatrix}\psi_{0\rho_0}'(x)\psi_{1\rho_1}'(x)\ldots\psi_{k\rho_k}'(x),\]
c'est-à-dire que \(\psi_{\rho}'(x)\) est un produit de facteurs dont aucun n'est nul par hypothèse.

Pareillement:

\Name{Théorème} VI. --- \emph{Si la somme de plusieurs polynômes \(r'(x)\), à multiplicateurs différents, est identiquement nulle, chacun d'eux est nul.}

\Name{Théorème} VII. --- \emph{Si la somme de plusieurs polynômes \(\mathcal{R}\), tels que deux quelconques d'entre eux aient au moins un multiplicateur différent, est identiquement nulle, chacun d'eux est identiquement nul.}

Soit, en effet,
\[\mathcal{R}_0+\mathcal{R}_1+\mathcal{R}_2+\ldots+\mathcal{R}_k=0\]
une pareille identité.

Je désigne par \(\varepsilon_{\gamma_1}\), \(\varepsilon_{\gamma_2}\), \(\ldots\), \(\varepsilon_{\gamma_i}\) les multiplicateurs distincts relativement à la période \(\omega\) des \(k+1\) polynômes \(\mathcal{R}\) et j'appelle \(\mathcal{R}_{\gamma_1}\) la somme de ceux qui, relativement à \(\omega\), appartiennent au multiplicateur \(\varepsilon_{\gamma_1}\); \(\mathcal{R}_{\gamma_2}\), \(\mathcal{R}_{\gamma_3}\), \(\ldots\), \(\mathcal{R}_{\gamma_i}\) représentent les sommes analogues.

L'identité proposée s'écrit alors
\[\mathcal{R}_{\gamma_1}+\mathcal{R}_{\gamma_2}+\ldots+\mathcal{R}_{\gamma_i}=0.\]

Or, dans \(\mathcal{R}_{\gamma_1}\), les coefficients des diverses puissances de \(u'\) admettent évidemment la période de seconde espèce \(\omega\), avec un même multiplicateur \(\varepsilon_{\gamma_1}\), et il en est de même dans \(\mathcal{R}_{\gamma_2}\), \(\mathcal{R}_{\gamma_3}\), \(\ldots\), \(\mathcal{R}_{\gamma_i}\). Notre identité est donc de la forme
\[r_{\gamma_1}'(x)+r_{\gamma_2}'(x)+\ldots+r_{\gamma_i}'(x)=0,\] \NFolio{FL84a}{227}où les multiplicateurs \(\varepsilon_{\gamma_1}\), \(\varepsilon_{\gamma_2}\), \(\ldots\), \(\varepsilon_{\gamma_i}\) sont distincts, et, par conséquent, d'après le théorème VI, les sommes \(\mathcal{R}_{\gamma_1}\), \(\mathcal{R}_{\gamma_2}\), \(\ldots\), \(\mathcal{R}_{\gamma_i}\) sont identiquement nulles.

Mais les fonctions \(\mathcal{R}\) dont la somme égale \(\mathcal{R}_{\gamma_1}\) sont évidemment de la forme \(r(x)\) et ont de plus, relativement à \(\omega'\), des multiplicateurs distincts. Donc, d'après le théorème V, chacune d'elles est nulle, puisque \(\mathcal{R}_{\gamma_1}\) l'est, et il en est de même des fonctions \(\mathcal{R}\) qui composent \(\mathcal{R}_{\gamma_2}\), \(\mathcal{R}_{\gamma_3}\), \(\ldots\), \(\mathcal{R}_{\gamma_i}\), c'est-à-dire des \(k+1\) fonctions \(\mathcal{R}\).

On en déduit la proposition suivante:

\Name{Théorème} VIII. --- \emph{Soient deux sommes de polynômes \(\mathcal{R}\), telles que, dans chacune d'elles, deux polynômes quelconques aient au moins un multiplicateur différent: si ces deux sommes sont identiques, les polynômes \(\mathcal{R}\) qui les composent seront identiques chacun à chacun, et, par conséquent (théorème IV), les coefficients de ces polynômes seront les mêmes.}

\Head{\HeadMark{2-h442}{V. — Forme analytique des intégrales}V. --- Forme analytique des intégrales.}
\textbf{27.} Nous avons vu (n° \textbf{15}) que, dans tous les cas, \(P(y)=0\) admet \(m\) solutions distinctes possédant ce caractère d'être capables chacune des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\). Ce caractère nous donne la forme analytique des intégrales. Il résulte, en effet, du Chapitre précédent, que chacune de ces \(m\) solutions coïncide avec un polynôme \(\mathcal{R}(x,u,u')\), c'est-à-dire avec \emph{un polynôme aux deux variables \(u\) et \(u'\), dont les coefficients sont des fonctions doublement périodiques de seconde espèce, aux périodes \(\omega\) et \(\omega'\). Les deux multiplicateurs, dans ce polynôme, sont d'ailleurs deux racines des équations fondamentales \(\Delta=0\) et \(\Delta'=0\).}

Une intégrale quelconque de \(P=0\) est, par conséquent, la somme de \(m\) polynômes \(\mathcal{R}\) et, d'après le théorème VIII du n° \textbf{26}, elle ne peut se mettre sous cette forme que d'une seule manière.

Ainsi, \emph{la forme analytique d'une intégrale fondamentale est celle d'un polynôme aux deux variables \(x\) et \(Z(x)\), ayant pour coefficients des fonctions doublement périodiques de seconde espèce, de mêmes multiplicateurs racines des équations fondamentales.}

\textbf{28.} Lorsqu'on a \(\nu=\nu'=m\), les \(m\) polynômes qui expriment les intégrales fondamentales se réduisent à leurs termes indépendants de \(u\) \NFolio{FL84a}{228}et de \(u'\), et ces \(m\) intégrales sont d. p. d. s. e. (n° \textbf{6}). C'est ce qui a lieu, dans le cas général où l'une au moins des équations fondamentales n'a pas de racines multiples.

Le cas le plus général, après celui-là, est celui où, les deux équations fondamentales ayant des racines multiples, aucune de leurs racines n'annule tous les mineurs du premier ordre dans le premier membre. C'est le cas du n° \textbf{14}. Reportons-nous à la proposition et aux formules \Go{or-eq-344-4}{(4)} de ce numéro.

La première formule montre que \(\varphi_{11}(x)\) est d. p. d. s. e.

Dans la seconde, \(\varphi_{22}(x)\), ne différant de \(\varphi_{11}(x)\) que par un facteur constant, est aussi d. p. d. s. e. Mais alors cette seconde formule, donnant
\[\varphi_{21}(x)=\varphi_{21}'(x)+x[\varphi_{22}'(x)-\varphi_{22}(x)],\]
montre que \(\varphi_{21}(x)\) est de la forme \(\mathcal{P}'(x)\), avec un degré égal ou inférieur à l'unité.

Dans la troisième, \(\varphi_{33}(x)\) est d. p. d. s. e. pour la même raison que \(\varphi_{22}(x)\). Puis, \(\varphi_{32}(x)\), étant une combinaison linéaire de \(\varphi_{21}(x)\) et de \(\varphi_{11}(x)\), est de la forme \(\mathcal{P}'(x)\) avec un degré égal ou inférieur à l'unité. Mais alors cette troisième formule, donnant
\[\varphi_{31}(x)=\varphi_{31}'(x)+x[\varphi_{32}'(x)-\varphi_{32}(x)]+x^{2}[\varphi_{33}'(x)-\varphi_{33}(x)],\]
montre que \(\varphi_{31}(x)\) est de la forme \(\mathcal{P}'(x)\) avec un degré égal ou inférieur à 2.

Et ainsi de suite. La fonction \(\varphi_{\mu\mu}(x)\) sera d. p. d. s. e. Puis \(\varphi_{\mu,\mu-1}(x)\), \(\varphi_{\mu,\mu-2}(x)\), \(\ldots\), \(\varphi_{\mu,2}(x)\) \(\varphi_{\mu,1}(x)\) seront de la forme \(\mathcal{P}'(x)\) avec des degrés respectivement égaux ou inférieurs à 1, 2, \(\ldots\), \(\mu-2\), \(\mu-1\).

Les \(\mu\) éléments \Go{or-eq-344-4}{(4)} du n° \textbf{14} sont donc exactement dans le cas de la remarque faite au n° \textbf{25}, et, par conséquent, si l'on applique ce qui a été dit alors, on voit qu'ils s'expriment ainsi:
\[\EqKey{or-eq-452-1}\left\{\begin{aligned}&a_{11}, \\ &a_{22}+(b_{20}u+b_{21}u'), \\ &a_{33}+(b_{30}u+b_{31}u')+(c_{30}u^{2}+c_{31}uu'+c_{32}u'^{2}), \\ &\ldots, \\ &a_{ii}+(b_{i0}u+b_{i1}u')+(c_{i0}u^{2}+c_{i1}uu'+c_{i2}u'^{2})+\ldots+(h_{i0}u^{i-1}+\ldots+h_{i,i-1}u'^{i-1}), \\ &\ldots, \\ &a_{\mu\mu}+(b_{\mu0}u+b_{\mu1}u')+(c_{\mu0}u^{2}+c_{\mu1}uu'+c_{\mu2}u'^{2})+\ldots+(l_{\mu0}u^{\mu-1}+\ldots+l_{\mu,\mu-1}u'^{\mu-1}),\end{aligned}\right.\tag{1}\] \NFolio{FL84a}{229}où les coefficients \(a\), \(b\), \(c\), \(\ldots\), \(h\), \(\ldots\), \(l\) désignent des fonctions d. p. d. s. e., de multiplicateurs \(\varepsilon\) et \(\varepsilon'\), aucun des coefficients \(b_{20}\), \(b_{21}\), \(c_{30}\), \(c_{32}\), \(\ldots\), \(h_{i0}\), \(h_{i,i-1}\), \(\ldots\), \(l_{\mu0}\), \(l_{\mu,\mu-1}\), qui multiplient les plus hautes puissances de \(u\) et de \(u'\), n'étant identiquement nul.

Il existe, d'ailleurs, certaines relations entre les coefficients. Ainsi, ces coefficients, qui multiplient les plus hautes puissances de \(u\) et de \(u'\), ne diffèrent mutuellement que par des facteurs constants. En effet, la même remarque du n° \textbf{25} donne
\[h_{i0}=(-1)^{i-1}\varphi_{ii}'(x),\quad h_{i,i-1}=(-1)^{i-1}\varphi_{ii}(x).\]
Or, \(\varphi_{ii}(x)\) et \(\varphi_{ii}'(x)\) ne diffèrent de \(\varphi_{11}(x)\) et de \(\varphi_{11}'(x)\), c'est-à-dire de \(a_{11}\), que par des facteurs constants. Si donc l'on pose
\[\varphi_{ii}(x)=C_ia_{11},\quad \varphi_{ii}'(x)=C_i'a_{11},\]
il viendra
\[h_{i0}=(-1)^{i-1}C_i'a_{11},\quad h_{i,i-1}=(-1)^{i-1}C_ia_{11},\]
et, par conséquent, tous les coefficients qui multiplient les plus hautes puissances de \(u\) et de \(u'\) ne diffèrent mutuellement que par des facteurs constants.

La proposition du n° \textbf{14} donne donc la suivante:

\emph{Lorsque, les deux équations fondamentales ayant des racines multiples, aucune de ces racines n'annule tous les mineurs du premier ordre, chaque racine de \(\Delta=0\) est associée à une racine de \(\Delta'=0\), ayant même ordre de multiplicité. Soit \(n\) la valeur commune des nombres de racines distinctes; soient \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) ces racines pour \(\Delta=0\) et \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_n'\) les racines respectivement associées de \(\Delta'=0\); soient \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) les valeurs communes de leurs ordres de multiplicité. Il existe un système fondamental d'intégrales se partageant en \(n\) groupes, répondant respectivement aux \(n\) couples de racines associées et les \(\mu\) éléments qui composent le groupe corrélatif du couple \((\varepsilon,\varepsilon')\), d'ordre de multiplicité \(\mu\), ont la forme analytique \Go{or-eq-452-1}{(1)}, c'est-à-dire coïncident avec des polynômes \(\mathcal{R}_0\), \(\mathcal{R}_1\), \(\ldots\), \(\mathcal{R}_{\mu-1}\), de degrés 0, 1, 2, \(\ldots\), \(\mu-1\) et de multiplicateurs \(\varepsilon\) et \(\varepsilon'\). Les coefficients \(b_{20}\), \(b_{21}\), \(c_{30}\), \(c_{32}\), \(\ldots\), \(l_{\mu0}\), \(l_{\mu,\mu-1}\), qui multiplient les plus hautes puissances de \(u\) et de \(u'\), sont tous différents de zéro et ne diffèrent entre eux que par des facteurs constants. Ce système fondamental renferme le nombre maximum des solutions distinctes doublement périodiques de seconde} \NFolio{FL84a}{230}\emph{espèce, qui sont aussi les solutions distinctes, en nombre maximum, simplement périodiques de seconde espèce, de l'une et de l'autre période.}

\textbf{29.} Me plaçant enfin dans un cas quelconque, j'observe que \(P=0\) admet (n° \textbf{15}) un système fondamental d'intégrales comprenant: 1° \(N\) fonctions \(D(x)\); 2° \(\nu-N\) fonctions \(S(x)\); 3° \(\nu'-N\) fonctions \(S'(x)\); 4° \(m-(\nu+\nu'-N)\) fonctions \(T(x)\), ces intégrales étant toutes capables des deux formes \(\mathcal{P}(x)\) et \(\mathcal{P}'(x)\). D'où cette proposition générale résultant des n\(^{\text{os}}\) \textbf{18}, \textbf{19} et \textbf{24}:

\emph{\(P=0\) admet toujours, comme intégrales distinctes, \(m\) polynômes \(\mathcal{R}\). Leurs multiplicateurs sont les racines des équations fondamentales. Un polynôme qui appartient aux multiplicateurs \(\varepsilon\) et \(\varepsilon'\), racines multiples d'ordres \(\mu\) et \(\mu'\), est de degré inférieur à \(\mu'\) par rapport à \(u\), et de degré inférieur à \(\mu\) par rapport à \(u'\). \(N\) de ces polynômes sont indépendants de \(u\) et de \(u'\), \(\nu-N\) de \(u'\), et \(\nu'-N\) de \(u\), de sorte que ce système fondamental renferme à la fois les intégrales distinctes simplement périodiques de seconde espèce, en nombre maximum, pour chaque période, et parmi elles toutes les solutions doublement périodiques de seconde espèce.}

\textbf{30.} Je vais examiner le cas particulier où l'équation différentielle \(P=0\) est du second ordre.

Reportons-nous au n° \textbf{16}. Quatre cas sont à considérer:

1° \(\nu=2\), \(\nu'=2\). \(P=0\) admet alors deux solutions \(D(x)\) distinctes.

2° \(\nu=1\), \(\nu'=1\). J'ai obtenu, pour cette hypothèse, le système fondamental
\[\begin{aligned}y_1&=D(x), \\ y_2&=\varphi(x)+CxD(x)=\varphi'(x)+C'xD(x),\end{aligned}\]
où \(C\) et \(C'\) sont différents de zéro. C'est le cas du n° \textbf{28}, et l'on a, par conséquent,
\[\begin{gathered}y_2=a_{22}+b_{20}u+b_{21}u', \\ b_{20}=-C'D(x),\quad b_{21}=-CD(x);\end{gathered}\]
d'où
\[\begin{aligned}y_1&=D(x), \\ y_2&=\varpi_0(x)-C'D(x)u-CD(x)u',\end{aligned}\]
\(\varpi_0(x)\) étant identique à \(a_{22}\).

\NFolio{FL84a}{231}3° \(\nu=1\), \(\nu'=2\). On a obtenu, pour ce cas, le système
\[\begin{aligned}y_1&=D(x), \\ y_2&=\varphi(x)+CxD(x)=S'(x),\end{aligned}\]
où \(C\) n'est pas nul. D'après le n° \textbf{18}, on a donc
\[\begin{aligned}y_2&=\varpi_0(x)+\varpi_1(x)u', \\ \varpi_1(x)&=-CD(x);\end{aligned}\]
d'où
\[\begin{aligned}y_1&=D(x), \\ y_2&=\varpi_0(x)-CD(x)u'.\end{aligned}\]

4° \(\nu=2\), \(\nu'=1\). On a pareillement (n° \textbf{19})
\[\begin{aligned}y_1&=D(x), \\ y_2&=\varpi_0(x)-C'D(x)u,\end{aligned}\]
\(C'\) différant de zéro.

Ces quatre cas peuvent se représenter empiriquement par les formules uniques
\[\begin{aligned}y_1&=\varpi(x), \\ y_2&=\varpi_0(x)+C'(\nu'-2)\varpi(x)u+C(\nu-2)\varpi(x)u',\end{aligned}\]
les facteurs \(\nu-2\) et \(\nu'-2\) faisant évanouir, quand il le faut, les termes en \(u\) et \(u'\).

Si je remplace maintenant les fonctions \(u\) et \(u'\) par leurs valeurs
\[u=+\frac{\omega\omega'}{2\pi\sqrt{-1}}\left[Z(x)-\frac{qx}{\omega}\right],\quad u'=-\frac{\omega\omega'}{2\pi\sqrt{-1}}\left[Z(x)-\frac{q'x}{\omega'}\right],\]
voici, pour l'équation du second ordre, le système fondamental qui répond à tous les cas:
\[y_1=\varpi(x),\quad y_2=\varpi_0(x)+Ax\varpi(x)+BZ(x)\varpi(x),\]
\(\varpi_0(x)\) et \(\varpi(x)\) étant d. p. d. s. e. Les constantes \(A\) et \(B\) sont nulles si \(\nu\) et \(\nu'\) sont tous deux égaux à 2. Sinon, une au moins diffère de zéro, et \(\varpi_0(x)\), \(\varpi(x)\) ont toujours alors mêmes multiplicateurs. On a \(A=-\frac{Bq}{\omega}\) lorsque \(\nu=2\), \(\nu'=1\), et \(A=-\frac{Bq'}{\omega'}\) lorsque \(\nu=1\), \(\nu'=2\).

\NFolio{FL84a}{232}\textbf{31.} Je vais chercher le système fondamental \(y_1\), \(y_2\) pour une équation différentielle de second ordre, en suivant une tout autre voie.

Voici préalablement quelques propriétés générales.

Considérons l'équation \(P=0\), d'ordre \(m\). Soit \(\varpi(x)\) une intégrale d. p. d. s. e., de périodes \(\omega\) et \(\omega'\), de multiplicateurs \(\varepsilon_1\) et \(\varepsilon_1'\). Ces multiplicateurs satisfont respectivement aux équations fondamentales \(\Delta=0\) et \(\Delta'=0\).

Si, dans \(P=0\), nous posons
\[y=\varpi(x)\int z\,dx,\]
nous obtenons la transformée d'ordre \(m-1\)
\[Q(z)=\frac{d^{m-1}z}{dx^{m-1}}+q_1\frac{d^{m-2}z}{dx^{m-2}}+\ldots+q_{m-1}z=0.\]
Cette transformée aura \Fn{\emph{Annales de l'École Normale supérieure}, p. 60; 1883.} ses coefficients uniformes, doublement périodiques, de périodes \(\omega\) et \(\omega'\), et son intégrale générale uniforme. En outre:

\emph{Si \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\), \(\varepsilon_m\) désignent les \(m\) racines de l'équation fondamentale \(\Delta=0\), et \(\varepsilon_1'\), \(\varepsilon_2'\), \(\varepsilon_3'\), \(\ldots\), \(\varepsilon_m'\) les \(m\) racines de l'équation fondamentale \(\Delta'=0\), les \(m-1\) racines des équations fondamentales relatives à \(Q(z)=0\) seront respectivement les quotients \(\frac{\varepsilon_2}{\varepsilon_1}\), \(\frac{\varepsilon_3}{\varepsilon_1}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_1}\), et les quotients \(\frac{\varepsilon_2'}{\varepsilon_1'}\), \(\frac{\varepsilon_3'}{\varepsilon_1'}\), \(\ldots\), \(\frac{\varepsilon_m'}{\varepsilon_1}\Sic{41}\).}

Quelles sont maintenant les propriétés de l'intégrale \(\int\mathcal{G}(x)dx\), supposée uniforme, lorsque \(\mathcal{G}(x)\) est d. p. d. s. e. aux périodes \(\omega\) et \(\omega'\), et aux multiplicateurs \(\varepsilon\) et \(\varepsilon'\)? On peut les déduire de la définition même de la périodicité et trouver, pour tous les cas, la forme analytique de \(\int\mathcal{G}(x)dx\).

Supposant d'abord que \(\varepsilon\) et \(\varepsilon'\) diffèrent de l'unité, si je représente par \(G(x)\) une quelconque des intégrales de \(\mathcal{G}(x)dx\), j'aurai
\[\frac{dG(x)}{dx}=\mathcal{G}(x),\]
et j'en déduis
\[\frac{dG(x+\omega)}{dx}=\mathcal{G}(x+\omega)=\varepsilon\mathcal{G}(x).\] \NFolio{FL84a}{233}Les fonctions \(G(x+\omega)\) et \(\varepsilon G(x)\) ont donc même dérivée. J'en conclus
\[G(x+\omega)=\varepsilon G(x)+C.\]
On a pareillement
\[G(x+\omega')=\varepsilon'G(x)+C'.\]
Telles sont les propriétés d'une intégrale quelconque.

L'intégrale indéfinie sera \(G(x)+C_1\), \(C_1\) étant une constante arbitraire, et l'on aura
\[\begin{aligned}&G(x+\omega)+C_1=\varepsilon G(x)+C+C_1=\varepsilon[G(x)+C_1]+(\varepsilon-1)\left(\frac{C}{\varepsilon-1}-C_1\right), \\ &G(x+\omega')+C_1=\varepsilon'[G(x)+C_1]+(\varepsilon'-1)\left(\frac{C'}{\varepsilon'-1}-C_1\right).\end{aligned}\]
Or \(G(x+\omega+\omega')\) s'exprime des deux manières suivantes:
\[\begin{aligned}\varepsilon G(x+\omega')+C&=\varepsilon\varepsilon'G(x)+C'\varepsilon+C, \\ \varepsilon'G(x+\omega)+C'&=\varepsilon'\varepsilon G(x)+C\varepsilon'+C',\end{aligned}\]
et, par conséquent, il vient
\[C'\varepsilon+C=C\varepsilon'+C'\text{ ou }\frac{C}{\varepsilon-1}=\frac{C'}{\varepsilon'-1}.\]

Si donc on prend comme valeur de \(C_1\)
\[C_1=\frac{C}{\varepsilon-1}=\frac{C'}{\varepsilon'-1},\]
valeur admisible\Sic{42}, puisque \(\varepsilon\) et \(\varepsilon'\) diffèrent de l'unité, et si l'on pose
\[G(x)+C_1=g(x),\]
l'intégrale particulière \(g(x)\) jouira des propriétés
\[\begin{aligned}g(x+\omega)&=\varepsilon g(x), \\ g(x+\omega')&=\varepsilon'g(x),\end{aligned}\]
et, par conséquent, sera aussi d. p. d. s. e. aux mêmes périodes et aux mêmes multiplicateurs que \(\mathcal{G}(x)\).

Supposant en second lieu que l'un des deux multiplicateurs de \(\mathcal{G}(x)\) \NFolio{FL84a}{234}est égal à l'unité, soit \(\varepsilon'=1\), je représente encore par \(G(x)\) une quelconque des intégrales de \(\mathcal{G}(x)dx\). J'aurai
\[\begin{aligned}G(x+\omega)&=\varepsilon G(x)+C, \\ G(x+\omega')&=G(x)+C'.\end{aligned}\]
Mais on en déduit
\[\begin{aligned}G(x+\omega+\omega')&=\varepsilon G(x+\omega')+C=\varepsilon G(x)+C'\varepsilon+C, \\ G(x+\omega+\omega')&=G(x+\omega)+C'=\varepsilon G(x)+C+C'\end{aligned}\]
et, par suite,
\[C'\varepsilon=C'\text{ ou }C'(\varepsilon-1)=0,\]
c'est-à-dire \(C'=0\). \(G(x)\) admet donc la période \(\omega'\). Il en est de même de l'intégrale indéfinie \(G(x)+C_1\). On a d'ailleurs
\[G(x+\omega)+C_1=\varepsilon[G(x)+C_1]+C-C_1(\varepsilon-1).\]

Si donc on prend comme valeur de la constante arbitraire \(C_1\)
\[C_1=\frac{C}{\varepsilon-1}\]
et si l'on pose
\[G(x)+C_1=g(x),\]
l'intégrale particulière \(g(x)\) jouira des propriétés
\[\begin{aligned}g(x+\omega)&=\varepsilon g(x), \\ g(x+\omega')&=g(x)\end{aligned}\]
et, par conséquent, sera encore une fonction d. p. d. s. e. aux mêmes multiplicateurs que \(\mathcal{G}(x)\).

Ainsi, \emph{lorsque les multiplicateurs de \(\mathcal{G}(x)\) ne sont pas tous les deux égaux à l'unité, on peut toujours déterminer la constante d'intégration de telle sorte que l'intégrale uniforme \(\int\mathcal{G}(x)dx\) soit aussi doublement périodique de seconde espèce, les multiplicateurs étant les mêmes que pour \(\mathcal{G}(x)\).}

Il n'en est plus de même, en général, lorsque \(\varepsilon\) et \(\varepsilon'\) sont tous deux égaux à l'unité, c'est-à-dire lorsque \(\mathcal{G}(x)\) est de première espèce. Le \NFolio{FL84a}{235}raisonnement précédent est en défaut, et dans ce cas on a, pour toute intégrale \(G(x)\) de \(\mathcal{G}(x)dx\),
\[\EqKey{or-eq-478-1}\left\{\begin{aligned}G(x+\omega)&=G(x)+C, \\ G(x+\omega')&=G(x)+C'.\end{aligned}\right.\tag{1}\]
Il peut se faire cependant que l'une des constantes \(C\) et \(C'\), ou toutes les deux, soient nulles. Dans ce dernier cas, \(G(x)\) est d. p. d. p. e. Quelle est, d'ailleurs, la forme analytique de \(G(x)\), convenant aux cas où \(C\) et \(C'\) ne seraient pas nuls? Elle va résulter des égalités \Go{or-eq-478-1}{(1)}.

En effet, d'après ces égalités, \(G(x)-\frac{Cx}{\omega}\) admet la période \(\omega\) et augmente de \(\frac{C'\omega-C\omega'}{\omega}\) quand on y change \(x\) en \(x+\omega'\). Or, d'après les propriétés de la fonction \(u(x)\), \(\frac{C'\omega-C\omega'}{\omega\omega'}u(x)\) admet aussi la période \(\omega\), et diminue de \(\frac{C'\omega-C\omega'}{\omega}\) quand on y change \(x\) en \(x+\omega'\). Donc, la fonction
\[G(x)-\frac{Cx}{\omega}+\frac{C'\omega-C\omega'}{\omega\omega'}u(x)\]
est d. p. d. p. e. Désignons-la par \(\chi(x)\), et il vient
\[G(x)=\chi(x)+\frac{Cx}{\omega}+\frac{C\omega'-C'\omega}{\omega\omega'}u(x)\]
ou, en remplaçant \(x\) par son égal \(-u(x)-u'(x)\),
\[G(x)=\chi(x)-\frac{C'}{\omega'}u(x)-\frac{C}{\omega}u'(x).\]
Telle est la forme analytique de \(G(x)\).

Ainsi, \emph{lorsque \(\mathcal{G}(x)\) est doublement périodique de première espèce, toute intégrale de \(\mathcal{G}(x)dx\) est de la forme}
\[\chi(x)+A_0u(x)+A_1u'(x),\]
o\emph{ù \(\chi(x)\) est doublement périodique de première espèce, et où \(A_0\) et \(A_1\) désignent des constantes, qui peuvent d'ailleurs être nulles.}

\NFolio{FL84a}{236}\textbf{32.} Cela posé, supposons que l'équation différentielle \(P=0\) soit du second ordre.

\(P=0\) admet toujours une intégrale d. p. d. s. e. Désignons-la par \(\varpi(x)\), et, dans \(P=0\), posons
\[y=\varpi(x)\int z\,dx.\]
La transformée \(Q(z)=0\) est du premier ordre et de même nature que \(P(y)=0\). Elle admet une intégrale \(\mathcal{G}(x)\) d. p. d. s. e.

Si l'on pose alors
\[\begin{aligned}y_1&=\varpi(x), \\ y_2&=\varpi(x)\int\mathcal{G}(x)dx,\end{aligned}\]
\(y_1\) et \(y_2\) constituent un système fondamental de solutions de \(P=0\).

Or, soient \(\varepsilon_1\) et \(\varepsilon_1'\) les multiplicateurs de \(\varpi(x)\), racines de \(\Delta=0\) et de \(\Delta'=0\), et soient \(\varepsilon_2\) et \(\varepsilon_2'\) les autres racines de ces deux équations fondamentales. D'après ce qui précède, les multiplicateurs de \(\mathcal{G}(x)\) sont les quotients \(\frac{\varepsilon_2}{\varepsilon_1}\) et \(\frac{\varepsilon_2'}{\varepsilon_1'}\).

Si donc ces deux quotients ne sont pas tous deux égaux à l'unité, c'est-à-dire si l'une au moins des équations fondamentales a ses racines inégales, on pourra déterminer la constante d'intégration, de manière que l'intégrale \(\int\mathcal{G}(x)dx\), qui est uniforme, soit d. p. d. s. e., avec les mêmes multiplicateurs \(\frac{\varepsilon_2}{\varepsilon_1}\) et \(\frac{\varepsilon_2'}{\varepsilon_1'}\) que \(\mathcal{G}(x)\), et alors \(y_2\) sera lui-même d. p. d. s. e., avec les multiplicateurs \(\varepsilon_1\times\frac{\varepsilon_2}{\varepsilon_1}\) et \(\varepsilon_1'\times\frac{\varepsilon_2'}{\varepsilon_1'}\) ou \(\varepsilon_2\) et \(\varepsilon_2'\).

Si, au contraire, les deux quotients sont égaux à l'unité, c'est-à-dire si les deux équations fondamentales ont leurs racines égales, \(\varepsilon_2=\varepsilon_1\), \(\varepsilon_2'=\varepsilon_1'\), \(\mathcal{G}(x)\) est alors d. p. d. p. e., et, en général, \(\int\mathcal{G}(x)dx\) sera de la forme
\[\chi(x)+A_0u(x)+A_1u'(x),\]
et par suite on aura
\[y_2=\varpi_0(x)+A_0\varpi(x)u(x)+A_1\varpi(x)u'(x),\]
où \(\varpi_0(x)\) est d. p. d. s. e., avec les mêmes multiplicateurs \(\varepsilon_1\) et \(\varepsilon_1'\) que \NFolio{FL84a}{237}\(\varpi(x)\), et où \(A_0\) et \(A_1\) désignent des constantes, qui d'ailleurs peuvent être nulles.

Ces résultats sont complètement d'accord avec ceux que nous avons trouvés au n° \textbf{30}.

\textbf{33.} En terminant ce travail, je reviens au cas général où \(P=0\) est d'ordre \(m\), et je vais établir un théorème concernant les solutions qui affectent la forme des intégrales fondamentales, à savoir, celle d'un polynôme aux deux variables \(u(x)\) et \(u'(x)\), à coefficients d. p. d. s. e. de mêmes multiplicateurs \(\varepsilon\) et \(\varepsilon'\).

\emph{Si le polynôme \(\mathcal{R}(x,u,u')\) est une intégrale de \(P=0\), il en sera de même de toutes ses dérivées partielles successives, prises par rapport aux deux variables \(u\) et \(u'\), les coefficients doublement périodiques de seconde espèce étant considérés comme des constantes.}

En effet, \(\mathcal{R}[x,u(x),u'(x)]\) étant une solution, il en est de même de
\[\EqKey{or-eq-490-1}\mathcal{R}[x+k\omega+k'\omega',u(x+k\omega+k'\omega'),u'(x+k\omega+k'\omega')],\tag{1}\]
quels que soient les nombres entiers \(k\) et \(k'\). Or on a
\[\begin{aligned}u(x+k\omega+k'\omega')&=u(x)-k'\omega', \\ u'(x+k\omega+k'\omega')&=u'(x)-k\omega.\end{aligned}\]
On en déduit que l'expression \Go{or-eq-490-1}{(1)} est identique à
\[\varepsilon^{k}\varepsilon'^{k'}\mathcal{R}[x,u-k'\omega',u'-k\omega],\]
et, par conséquent, \(\mathcal{R}[x,u-k'\omega',u'-k\omega]\) est une intégrale. Or elle se développe ainsi:
\[\begin{aligned}&\mathcal{R}(x,u,u')-\frac{k'\omega'}{1}\frac{\partial\mathcal{R}}{\partial u}-\frac{k\omega}{1}\frac{\partial\mathcal{R}}{\partial u'}+\frac{(k'\omega')^{2}}{1.2}\frac{\partial^{2}\mathcal{R}}{\partial u^{2}}+\frac{(k\omega)^{2}}{1.2}\frac{\partial^{2}\mathcal{R}}{\partial u'^{2}} \\ &\quad +\frac{2.(k\omega)(k'\omega')}{1.2}\frac{\partial^{2}\mathcal{R}}{\partial u.\partial u'}+\ldots.\end{aligned}\]
Comme ce développement satisfait à \(P=0\) pour une infinité de valeurs \NFolio{FL84a}{238}indépendantes de \(k\omega\) et de \(k'\omega'\), les coefficients \(\frac{\partial\mathcal{R}}{\partial u}\), \(\frac{\partial\mathcal{R}}{\partial u'}\), \(\frac{\partial^{2}\mathcal{R}}{\partial u^{2}}\), \(\frac{\partial^{2}\mathcal{R}}{\partial u'^{2}}\), \(\frac{\partial^{2}\mathcal{R}}{\partial u.\partial u'}\), \(\ldots\), qui multiplient les puissances de \(k\omega\) et de \(k'\omega'\), sont aussi des intégrales, ce qui démontre le théorème.

On voit en particulier que, \emph{dans l'ensemble des termes de degré le plus élevé de \(\mathcal{R}(x,u,u')\), chaque coefficient est une intégrale.}

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{3}{No. 3}{3. Addition à un mémoire (1884)}
\Source{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (3) 1 (1884), pp.~405--408}
\PaperTitle{\NFolio{FL84b}{405}ADDITION A UN MÉMOIRE SUR LES ÉQUATIONS DIFFÉRENTIELLES LINÉAIRES,}
\Center{\Name{Par} M. G. FLOQUET,}
\Center{PROFESSEUR A LA FACULTÉ DES SCIENCES DE NANCY.}
Soit \(f(x)\) une fonction supposée uniforme autour du point \(x=0\) et présentant en ce point une singularité essentielle. Supposons, en outre, que \(x=0\) soit un point singulier isolé, c'est-à-dire qu'il n'existe ni pôle, ni point essentiel, à distance infiniment petite de l'origine, auquel cas \(f(x)\) est développable en une double série, procédant suivant les puissances entières, positives et négatives de \(x\), et convergente dans le domaine de l'origine. Les dérivées \(f'(x)\), \(f''(x)\), \(\ldots\), \(f^{(i)}(x)\), \(\ldots\) seront aussi développables de cette manière. Mais il s'en faut qu'il en soit toujours de même de la dérivée logarithmique \(\frac{f'(x)}{f(x)}\) et des fonctions \(\frac{f^{(i)}(x)}{f(x)}\).

Si \(f(x)\) n'a pas de zéros infiniment voisins de l'origine, \(\frac{f^{(i)}(x)}{f(x)}\) ne présentera aucune discontinuité à distance infiniment petite du point \(x=0\), et sera développable en double série convergente. Mais l'équation \(f(x)=0\) peut admettre une infinité de solutions dans tout domaine du point \(x=0\), si petit qu'il soit, auquel cas \(\frac{f^{(i)}(x)}{f(x)}\) admettra une infinité de pôles. Ce rapport n'est plus alors développable à la manière de \(f(x)\).

De là la nécessité d'apporter une restriction à une remarque et à un \NFolio{FL84b}{406}théorème que j'ai énoncés dans un Mémoire antérieur, publié comme Supplément au tome VIII des \emph{Annales de l'École Normale supérieure}, année 1879. Il s'agissait d'une équation différentielle linéaire
\[P(y)=\frac{d^{m}y}{dx^{m}}+p_1\frac{d^{m-1}y}{dx^{m-1}}+\ldots+p_my=0,\]
dont les coefficients sont de la forme \(\sum\limits_{-\infty}^{+\infty}C_ix^{i}\), c'est-à-dire développables en doubles séries convergentes dans le domaine du point zéro.

A la page 17 (n° \textbf{18}), je suppose qu'il existe une intégrale telle que \(x^{\rho}\psi(x)\), \(\psi(x)\) désignant une fonction holomorphe dans le domaine de l'origine, différente de zéro en ce point, et je fais la substitution
\[y=x^{\rho}\psi(x)\int z\,dx.\]
J'obtiens la transformée en \(z\)
\[Q(z)=\frac{d^{m-1}z}{dx^{m-1}}+q_1\frac{d^{m-2}z}{dx^{m-2}}+\ldots+q_{m-1}z=0,\]
dont les coefficients \(q\) sont donnés par les formules marquées du signe (1). Observant que \(q_k\) se compose de \(p_k\), augmenté d'une somme de termes tels que \(\sum\limits_{0}^{h}C_{\alpha}x^{-\alpha}\frac{\psi^{(h-\alpha)}(x)}{\psi(x)}\), où \(\psi^{(h-\alpha)}(x)\) est la dérivée \((h-\alpha)^{\text{ième}}\) de \(\psi(x)\), j'en conclus que les coefficients \(q\) sont uniformes et continus dans le domaine du point \(x=0\), à ce point près, et par conséquent de la forme \(\sum\limits_{-\infty}^{+\infty}C_ix^{i}\), comme les coefficients \(p\). Cette conclusion est entièrement rigoureuse. Mais la remarque qui la suit (p. 18, ligne 3) demande à être complétée. « Pour que les coefficients \(q\) possèdent ces propriétés, il n'est pas nécessaire que \(\psi(x)\) ne contienne dans son développement que des puissances positives de \(x\): il suffit que \(\psi(x)\) soit de la forme \(\sum\limits_{-\infty}^{+\infty}C_ix^{i}\). » Il faut ajouter, d'après ce qui a été dit plus haut: « et que \(\psi(x)\) n'ait pas de zéros infiniment voisins de l'origine ».

\NFolio{FL84b}{407}Il résulte de là que le théorème énoncé à la page 121 (n° \textbf{95}) doit être rectifié. S'il est toujours possible de décomposer l'expression \(P(y)\) en facteurs premiers symboliques, il n'est pas toujours permis de les supposer de la forme \(\frac{dy}{dx}-y\sum\limits_{-\infty}^{+\infty}C_ix^{i}\). Pour que cette forme soit possible, il faut et il suffit que les fonctions désignées par \(\varphi_1(x)\), \(\varphi_2(x)\), \(\ldots\), \(\varphi_m(x)\) n'admettent pas de zéros à une distance infiniment petite de l'origine. Par exemple, on a
\[\begin{aligned}&\frac{d^{2}y}{dx^{2}}-\frac{1}{x^{4}}\left(\sin^{2}\frac{1}{x}-\cos\frac{1}{x}\right)y \\ &\quad =\left[\frac{dy}{dx}+\frac{1}{x}\left(1+\frac{1}{x}\sin\frac{1}{x}\right)y\right]\left[\frac{dy}{dx}-\frac{1}{x}\left(1+\frac{1}{x}\sin\frac{1}{x}\right)y\right],\end{aligned}\]
tandis qu'il n'existe pas une seule décomposition de
\[\frac{d^{2}y}{dx^{2}}+\frac{2}{x}\frac{dy}{dx}+\frac{1}{x^{4}}y=\left[\frac{dy}{dx}+\frac{1}{x}\left(2-\frac{1}{x}\cot\frac{1}{x}\right)y\right]\left(\frac{dy}{dx}+\frac{1}{x^{2}}\cot\frac{1}{x}y\right),\]
où les facteurs aient la forme en question.

La proposition I (p. 122) doit donc s'énoncer ainsi:

\emph{Si l'expression \(P(y)\) est décomposable en facteurs symboliques de la forme \(\frac{dy}{dx}-y\sum\limits_{-\infty}^{+\infty}C_ix^{i}\), le degré \(\gamma\) de sa fonction déterminante est égal au nombre total \(j\) des facteurs réguliers qui entrent dans cette décomposition.}

La proposition II est exacte, à cause de la remarque qui est au bas de la page 124. Les théorèmes I, II et III de la page 125 sont toujours des conséquences des deux propositions précédentes. Quant aux quelques raisonnements qui suivent, il est trop aisé de reconnaître ce qu'on doit y modifier pour que nous insistions.

Puisque j'ai été amené à revenir sur cette question, de la décomposition d'une expression différentielle linéaire en facteurs symboliques, je vais, en terminant, l'appliquer au cas où \(P(y)=0\) est à coefficients périodiques, l'intégrale étant uniforme.

Supposons les coefficients simplement périodiques; \(P(y)=0\) admet toujours comme intégrale une fonction \(v_1\) périodique de seconde espèce. \NFolio{FL84b}{408}Je pose \(y=v_1\int z\,dx\). La transformée \(Q(z)=0\), d'ordre \(m-1\), est de même forme que \(P(y)=0\), et je possède une intégrale \(v_2\) telle que \(v_1\). Je pose \(z=v_2\int t\,dx\), et de l'équation en \(t\), je déduis pareillement \(v_3\), et ainsi de suite jusqu'à \(v_m\). Considérons la décomposition en facteurs premiers symboliques
\[P=A_mA_{m-1}\ldots A_2A_1,\]
corrélative du système fondamental
\[y_1=v_1,\quad y_2=v_1\int v_2\,dx,\quad \ldots,\quad y_m=v_1\int v_2\,dx\ldots\int v_m\,dx.\]
On a
\[A_i=\frac{dy}{dx}-a_iy,\quad a_i=\frac{d}{dx}\log(v_1v_2\ldots v_i)\quad (i=1,2,3,\ldots,m).\]
Or, le produit \(v_1v_2\ldots v_i\) étant périodique de seconde espèce, sa dérivée logarithmique \(a_i\) est périodique de première espèce; par conséquent, dans le cas considéré, l'expression \(P(y)\) est toujours décomposable en \(m\) facteurs à coefficients périodiques.

Le même raisonnement prouvera que, si les coefficients de \(P(y)\) sont doublement périodiques, il existe toujours une décomposition à coefficients doublement périodiques. Soit, par exemple, l'équation
\[\frac{d^{2}y}{dx^{2}}+k^{2}\frac{\operatorname{sn}x\operatorname{cn}x}{\operatorname{dn}x}\frac{dy}{dx}+y\operatorname{dn}^{2}x=0,\]
où \(k\) désigne le module, et où les coefficients possèdent les périodes \(2K\) et \(2K'\sqrt{-1}\). Elle admet les deux solutions \(\operatorname{sn}x\) et \(\operatorname{cn}x\), qui sont doublement périodiques de seconde espèce, aux multiplicateurs égaux à \(-1\) pour la période \(2K\), aux multiplicateurs \(+1\) et \(-1\) pour la période \(2K'\sqrt{-1}\). Son premier membre se décompose ainsi:
\[\left(\frac{dy}{dx}-a_2y\right)\left(\frac{dy}{dx}-a_1y\right),\]
\(a_1\) et \(a_2\) ayant pour expressions
\[a_1=-\frac{\operatorname{sn}x\operatorname{dn}x}{\operatorname{cn}x},\quad a_2=\frac{\operatorname{sn}x\operatorname{dn}x}{\operatorname{cn}x}-k^{2}\frac{\operatorname{sn}x\operatorname{cn}x}{\operatorname{dn}x},\]
fonctions qui sont bien de première espèce.

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Floquet-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Equations with periodic coefficients (1883)}
\Source{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (2) 12 (1883), pp.~47--88}
\PaperTitle{\NFolio{FL83}{47}On Linear Differential Equations with Periodic Coefficients,}
\Center{\Name{By} Mr. G. Floquet,}
\Center{Professor at the Faculty of Science in Nancy.}
In this paper I consider a homogeneous linear differential equation
\[P(y)=\frac{d^{m}y}{dx^{m}}+p_1\frac{d^{m-1}y}{dx^{m-1}}+p_2\frac{d^{m-2}y}{dx^{m-2}}+\ldots+p_m y=0\]
with single-valued periodic coefficients, all of period \(\omega\), whose general integral is assumed to be single-valued.

I study the analytic form of the solutions.

If we made the change of variable
\[e^{\frac{2\pi x\sqrt{-1}}{\omega}}=\xi,\]
we would get a transformed linear equation whose coefficients would be single-valued functions of \(\xi\). From the known expression for its integrals in the domain of a singular point, we could deduce, by setting \(\xi=e^{\frac{2\pi x\sqrt{-1}}{\omega}}\), the form of the solutions of \(P(y)=0\).

But I preferred to tackle the question directly, on the equation \(P=0\) itself, especially since, to follow this route, we need only turn to Mr. Fuchs's celebrated investigations and adopt the same method that guided him in studying the integrals about a singular point\Fn{\emph{Journal de Crelle}, vol. 66.}.

\NFolio{FL83}{48}In this way I obtain a fundamental system \(S\) of solutions, linked to a certain algebraic equation \(\Delta=0\), analogous to Mr. Fuchs's fundamental equation, which I call the \emph{fundamental equation for the period \(\omega\)}. The left-hand side \(\Delta\) is a determinant of degree \(m\) in the unknown \(\varepsilon\). The elements of the system \(S\) form as many \emph{groups} as the fundamental equation \(\Delta=0\) has distinct roots, and, by applying the procedure set out in an important paper by Mr. Hamburger\Fn{\emph{Journal de Crelle}, vol. 76.}, one can easily divide these groups into \emph{subgroups} independent of one another.

In particular, I reach the following conclusions:

I. \emph{Let \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) be the distinct roots of the fundamental equation \(\Delta=0\); let \(\lambda_i\) be the least order at which the minors of \(\Delta\) do not all vanish for \(\varepsilon=\varepsilon_i\):}

1° \emph{\(P=0\) admits \(\lambda_1+\lambda_2+\ldots+\lambda_n\) periodic functions of the second kind as distinct integrals, and admits no more;}

2° \emph{There is a fundamental system of solutions consisting first of \(\lambda_1+\lambda_2+\ldots+\lambda_n\) periodic functions of the second kind, and then of \(m-(\lambda_1+\lambda_2+\ldots+\lambda_n)\) expressions, each in the form of a polynomial in \(x\) whose coefficients are periodic functions of the second kind with the same multiplier;}

3° \emph{The multipliers of the periodic functions appearing in this fundamental system, whether as elements or as coefficients in the elements, are equal to the various roots \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) of the fundamental equation.}

II. \emph{For \(P=0\) to admit \(m\) periodic functions of the second kind as distinct integrals, it is necessary and sufficient that each root of \(\Delta=0\) make all the minors of \(\Delta\) of order less than the multiplicity of that root vanish.}

I call a single-valued function \(\mathcal{F}(x)\) a periodic function \emph{of the second kind}, with period \(\omega\), when
\[\mathcal{F}(x+\omega)=\varepsilon\mathcal{F}(x),\]
the \emph{multiplier} \(\varepsilon\) being a constant. If \(\varepsilon=1\), the function is periodic; it is also called periodic \emph{of the first kind}.

\NFolio{FL83}{49}\Head{\HeadMark{1-h14}{I. — Fundamental Equation}I. --- Fundamental Equation.}
\textbf{1.} Let \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) denote \(m\) arbitrarily chosen distinct integrals of the equation \(P=0\). If we let the variable follow any path from the point \(x\) to the point \(x+\omega\), the single-valued functions \(f(x)\) take definite values \(f_1(x+\omega)\), \(f_2(x+\omega)\), \(\ldots\), \(f_m(x+\omega)\) at \(x+\omega\), while the periodic coefficients of \(P=0\) return to their original values \(p_1\), \(p_2\), \(\ldots\), \(p_m\). From this I conclude that \(f_1(x+\omega)\), \(f_2(x+\omega)\), \(\ldots\), \(f_m(x+\omega)\) are also integrals of \(P=0\), and obviously form a fundamental system. We therefore have
\[\begin{array}{llll} f_1(x+\omega) & =A_{11}f_1(x) & +A_{12}f_2(x) & +\ldots+A_{1m}f_m(x), \\ f_2(x+\omega) & =A_{21}f_1(x) & +A_{22}f_2(x) & +\ldots+A_{2m}f_m(x), \\ \hdotsfor{4}, \\ f_m(x+\omega) & =A_{m1}f_1(x) & +A_{m2}f_2(x) & +\ldots+A_{mm}f_m(x), \end{array}\]
the determinant of the \(m^{2}\) constants \(A\) being nonzero.

Suppose that \(P=0\) admits as an integral a periodic function of the second kind \(F(x)\), with period \(\omega\) and multiplier \(\varepsilon\). We necessarily have
\[F(x)=u_1f_1(x)+u_2f_2(x)+\ldots+u_mf_m(x),\]
the constants \(u\) not all being zero, and, by hypothesis,
\[F(x+\omega)=\varepsilon F(x),\]
that is,
\[\begin{array}{rlll} & (A_{11}u_1 & +A_{21}u_2 & +\ldots+A_{m1}u_m)f_1(x) \\ + & (A_{12}u_1 & +A_{22}u_2 & +\ldots+A_{m2}u_m)f_2(x) \\ + & \hdotsfor{3} \\ + & (A_{1m}u_1 & +A_{2m}u_2 & +\ldots+A_{mm}u_m)f_m(x) \\ & \multicolumn{3}{l}{=\varepsilon[u_1f_1(x)+u_2f_2(x)+\ldots+u_mf_m(x)].} \end{array}.\]
Now this equality requires \(u_1\), \(u_2\), \(\ldots\), \(u_m\) and \(\varepsilon\) to satisfy the \(m\) equations
\[\begin{array}{llll} (A_{11}-\varepsilon)u_1 & +A_{21}u_2 & +\ldots+A_{m1}u_m & =0, \\ A_{12}u_1 & +(A_{22}-\varepsilon)u_2 & +\ldots+A_{m2}u_m & =0, \\ \hdotsfor{4}, \\ A_{1m}u_1 & +A_{2m}u_2 & +\ldots+(A_{mm}-\varepsilon)u_m & =0, \end{array}\]
\NFolio{FL83}{50}which imply the following one:
\[\Delta=\begin{vmatrix} A_{11}-\varepsilon & A_{12} & \ldots & A_{1m} \\ A_{21} & A_{22}-\varepsilon & \ldots & A_{2m} \\ \ldots & \ldots & \ldots & \ldots \\ A_{m1} & A_{m2} & \ldots & A_{mm}-\varepsilon \end{vmatrix}=0.\]

This equation \(\Delta=0\), of degree \(m\) in \(\varepsilon\), with neither zero nor infinite roots, is what I will call the \emph{fundamental equation for the period \(\omega\)}, or simply the \emph{fundamental equation.}

We can now say that:

\emph{Every periodic integral of the second kind, with period \(\omega\), has a multiplier that is a root of the fundamental equation.}

Conversely, to a root of the fundamental equation there correspond, through the equations of the first degree in \(u\), sets of values of \(u_1\), \(u_2\), \(\ldots\), \(u_m\) that are not all zero, and hence nonzero functions
\[u_1f_1(x)+u_2f_2(x)+\ldots+u_mf_m(x)\]
that are periodic of the second kind. If, in particular, the equation \(\Delta=0\) were to have as a root a root of the binomial equation \(\varepsilon^{k}-1=0\), we would get an integral with period \(k\omega\).

\textbf{2.} \emph{The roots of the fundamental equation are independent of the choice of fundamental system.}

To prove this directly, consider another such system \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_m(x)\), for which
\[\begin{array}{llll} g_1(x+\omega) & =B_{11}g_1(x) & +B_{12}g_2(x) & +\ldots+B_{1m}g_m(x), \\ g_2(x+\omega) & =B_{21}g_1(x) & +B_{22}g_2(x) & +\ldots+B_{2m}g_m(x), \\ \hdotsfor{4}, \\ g_m(x+\omega) & =B_{m1}g_1(x) & +B_{m2}g_2(x) & +\ldots+B_{mm}g_m(x), \end{array}\]
the determinant of the \(m^{2}\) constants \(B\) being nonzero. The \NFolio{FL83}{51}fundamental equation for this new system is
\[\Delta_1=\begin{vmatrix} B_{11}-\varepsilon & B_{12} & \ldots & B_{1m} \\ B_{21} & B_{22}-\varepsilon & \ldots & B_{2m} \\ \ldots & \ldots & \ldots & \ldots \\ B_{m1} & B_{m2} & \ldots & B_{mm}-\varepsilon \end{vmatrix}=0.\]

I claim that the two polynomials \(\Delta\) and \(\Delta_1\) are equal whatever \(\varepsilon\) may be.

Indeed, let
\[\begin{array}{llll} g_1(x) & =L_{11}f_1(x) & +L_{12}f_2(x) & +\ldots+L_{1m}f_m(x), \\ g_2(x) & =L_{21}f_1(x) & +L_{22}f_2(x) & +\ldots+L_{2m}f_m(x), \\ \hdotsfor{4}, \\ g_m(x) & =L_{m1}f_1(x) & +L_{m2}f_2(x) & +\ldots+L_{mm}f_m(x) \end{array}\]
be the equations that express the \(g(x)\) linearly in terms of the \(f(x)\), the determinant \(\Delta_2\) of the \(m^{2}\) constants \(L\) being nonzero. We then get the following two expressions for \(g_i(x+\omega)\):
\[\begin{aligned} g_i(x+\omega)={}&(A_{11}L_{i1}+A_{21}L_{i2}+\ldots+A_{m1}L_{im})f_1(x)+\ldots \\ &+(A_{1m}L_{i1}+\ldots+A_{mm}L_{im})f_m(x), \\ g_i(x+\omega)={}&(B_{i1}L_{11}+B_{i2}L_{21}+\ldots+B_{im}L_{m1})f_1(x)+\ldots \\ &+(B_{i1}L_{1m}+\ldots+B_{im}L_{mm})f_m(x). \end{aligned}\]
Since the coefficients of each function \(f(x)\) must therefore be equal in these two expressions, we have, for the various values of \(i\) and \(j\),
\[\sum_{k=1}^{k=m}A_{kj}L_{ik}=\sum_{k=1}^{k=m}B_{ik}L_{kj}=C_{ij}.\]
It follows that the two determinants obtained by multiplying the determinant \(\Delta_2\) in turn by the determinants \(\Delta\) and \(\Delta_1\) have their corresponding entries equal, and both coincide with the determinant
\[\begin{vmatrix} C_{11}-L_{11}\varepsilon & C_{12}-L_{12}\varepsilon & \ldots & C_{1m}-L_{1m}\varepsilon \\ C_{21}-L_{21}\varepsilon & C_{22}-L_{22}\varepsilon & \ldots & C_{2m}-L_{2m}\varepsilon \\ \ldots & \ldots & \ldots & \ldots \\ C_{m1}-L_{m1}\varepsilon & C_{m2}-L_{m2}\varepsilon & \ldots & C_{mm}-L_{mm}\varepsilon \end{vmatrix}.\]
Thus we have \(\Delta_2\Delta=\Delta_2\Delta_1\), \NFolio{FL83}{52}and, since \(\Delta_2\) is not zero, the two polynomials \(\Delta\) and \(\Delta_1\) are equal whatever \(\varepsilon\) may be.

The preceding proof is due to Mr. Hamburger, who applied it to Mr. Fuchs's fundamental equation. Mr. Hamburger also proves\Fn{\emph{Journal de Crelle}, vol. 76, pp. 115, 116, and 117.} that:

\emph{If, for a value of \(\varepsilon\), all the minors through order \(\lambda-1\) vanish in \(\Delta\), but those of order \(\lambda\) do not all vanish, the same holds in the determinant \(\Delta_1\).}

\Head{\HeadMark{1-h27}{II. — Fundamental System S. — Groups of Integrals}II. --- Fundamental System S. --- Groups of Integrals.}
\textbf{3.} Suppose first that the roots of the fundamental equation are all different, and denote them by \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\). From them I deduce (no. \textbf{1}), by means of the equations in \(u\), \(m\) integrals \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_m(x)\) that are periodic functions of the second kind, with period \(\omega\) and multipliers \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\), respectively. These \(m\) single-valued functions form a fundamental system; for if there were a relation among them with constant coefficients of the form
\[C_1F_1(x)+C_2F_2(x)+\ldots+C_mF_m(x)=0,\]
we would conclude, by replacing \(x\) by \(x+\omega\) \(m-1\) times in succession, that
\[\begin{vmatrix} 1 & 1 & \ldots & 1 \\ \varepsilon_1 & \varepsilon_2 & \ldots & \varepsilon_m \\ \varepsilon_1^{2} & \varepsilon_2^{2} & \ldots & \varepsilon_m^{2} \\ \ldots & \ldots & \ldots & \ldots \\ \varepsilon_1^{m-1} & \varepsilon_2^{m-1} & \ldots & \varepsilon_m^{m-1} \end{vmatrix}=0,\]
which is impossible. Thus:

\emph{If the fundamental equation has only simple roots, \(P=0\) admits as distinct integrals \(m\) periodic functions of the second kind, with period \(\omega\) and with these roots as their multipliers.}

\textbf{4.} Turning now to the case of multiple roots, I denote the distinct roots of the fundamental equation by \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\), and their respective multiplicities by \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\).

\NFolio{FL83}{53}Let us consider the root \(\varepsilon_1\) first.

Using the equations in \(u\) (no. \textbf{1}), I deduce from it an integral \(F_1'(x)\) that is a periodic function of the second kind, with period \(\omega\) and multiplier \(\varepsilon_1\), which is always possible. Next, noting that the values of the \(m\) constants \(u\) appearing in
\[F_1'(x)=u_1f_1(x)+u_2f_2(x)+\ldots+u_mf_m(x)\]
are not all zero, I suppose, for example, that the value of \(u_1\) is nonzero, and observe that under this assumption the system of integrals \(F_1'(x)\), \(f_2(x)\), \(f_3(x)\), \(\ldots\), \(f_m(x)\) is also fundamental. I use it in place of the original system \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\).

This done, let
\[\begin{array}{llll} F_1'(x+\omega) & =\varepsilon_1F_1'(x), & & \\ f_2(x+\omega) & =B_{21}F_1'(x) & +B_{22}f_2(x) & +\ldots+B_{2m}f_m(x), \\ f_3(x+\omega) & =B_{31}F_1'(x) & +B_{32}f_2(x) & +\ldots+B_{3m}f_m(x), \\ \hdotsfor{4} \\ f_m(x+\omega) & =B_{m1}F_1'(x) & +B_{m2}f_2(x) & +\ldots+B_{mm}f_m(x). \end{array}\]
The equation
\[\begin{vmatrix} \varepsilon_1-\varepsilon & 0 & \ldots & 0 \\ B_{21} & B_{22}-\varepsilon & \ldots & B_{2m} \\ \ldots & \ldots & \ldots & \ldots \\ B_{m1} & B_{m2} & \ldots & B_{mm}-\varepsilon \end{vmatrix}=0\]
has the same roots (no. \textbf{2}) as the equation \(\Delta=0\). Consequently, the equation
\[\begin{vmatrix} B_{22}-\varepsilon & \ldots & B_{2m} \\ \ldots & \ldots & \ldots \\ B_{m2} & \ldots & B_{mm}-\varepsilon \end{vmatrix}=0\]
still has the root \(\varepsilon_1\). It follows that if \(u_2'\), \(u_3'\), \(\ldots\), \(u_m'\) denote a set of solutions of the equations
\[\begin{array}{lll} (B_{22}-\varepsilon_1)u_2 & +\ldots+B_{m2}u_m & =0, \\ \hdotsfor{3} \\ B_{2m}u_2 & +\ldots+(B_{mm}-\varepsilon_1)u_m & =0, \end{array}\]
we may suppose that the \(m-1\) constants \(u'\) are not all \NFolio{FL83}{54}zero. Thus, if we set
\[F_2'(x)=u_2'f_2(x)+u_3'f_3(x)+\ldots+u_m'f_m(x),\]
the integral \(F_2'(x)\) is not identically zero and also satisfies the condition
\[F_2'(x+\omega)=\varepsilon_{21}F_1'(x)+\varepsilon_1F_2'(x),\]
as one can easily check. The notation \(\varepsilon_{21}\) denotes the constant
\[B_{21}u_2'+B_{31}u_3'+\ldots+B_{m1}u_m',\]
which may, of course, be zero. Supposing, for example, that \(u_2'\) is nonzero, I replace the system \(F_1'(x)\), \(f_2(x)\), \(f_3(x)\), \(\ldots\), \(f_m(x)\) by the system \(F_1'(x)\), \(F_2'(x)\), \(f_3(x)\), \(\ldots\), \(f_m(x)\), which is also fundamental.

Reasoning with this new system as with the preceding one, I will get an integral \(F_3'(x)\) satisfying the condition
\[F_3'(x+\omega)=\varepsilon_{31}F_1'(x)+\varepsilon_{32}F_2'(x)+\varepsilon_1F_3'(x),\]
where \(\varepsilon_{31}\) and \(\varepsilon_{32}\) denote constants that may be zero. Then I will replace the system used by the system
\[F_1'(x), F_2'(x), F_3'(x), f_4(x), \ldots, f_m(x),\]
which can also be taken as fundamental.

Continuing in this way, I will arrive at the system
\[F_1'(x), F_2'(x), \ldots, F_{\mu_1}'(x), f_{\mu_1+1}(x), \ldots, f_m(x).\]

Having thus deduced the \(\mu_1\) integrals \(F'(x)\) from the root \(\varepsilon_1\), we treat the root \(\varepsilon_2\) in the same way. From it we deduce the \(\mu_2\) integrals \(F_1''(x)\), \(F_2''(x)\), \(\ldots\), \(F_{\mu_2}''(x)\), and arrive at the fundamental system
\[F_1'(x), F_2'(x), \ldots, F_{\mu_1}'(x), F_1''(x), F_2''(x), \ldots, F_{\mu_2}''(x), f_{\mu_1+\mu_2+1}(x), \ldots, f_m(x).\]

We repeat the same reasoning in turn for each of the other roots \(\varepsilon_3\), \(\varepsilon_4\), \(\ldots\), \(\varepsilon_n\). In the end we have a fundamental system of integrals made up of \(n\) \emph{groups}, analogous to the group \(F'(x)\).

Hence this proposition:

\emph{Let \(n\) be the number of distinct roots \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) of the fundamental equation; let \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) be their multiplicities, so that} \NFolio{FL83}{55}\emph{\(\mu_1+\mu_2+\ldots+\mu_n=m\); there is a fundamental system of solutions that divides into \(n\) groups corresponding to these roots in turn, and the \(\mu\) elements making up the group corresponding to the root \(\varepsilon\) of order \(\mu\) have the following properties:}
\[\begin{array}{l} F_1(x+\omega)=\varepsilon F_1(x), \\ F_2(x+\omega)=\varepsilon_{21}F_1(x)+\varepsilon F_2(x), \\ F_3(x+\omega)=\varepsilon_{31}F_1(x)+\varepsilon_{32}F_2(x)+\varepsilon F_3(x), \\ \hdotsfor{1}, \\ F_\mu(x+\omega)=\varepsilon_{\mu 1}F_1(x)+\varepsilon_{\mu 2}F_2(x)+\ldots+\varepsilon_{\mu,\mu-1}F_{\mu-1}(x)+\varepsilon F_\mu(x). \end{array}\]

Thus the first element of each group is a periodic function of the second kind. There may, moreover, be several such elements in the same group, since the constants \(\varepsilon\) with indices may be zero. Thus:

\emph{If \(n\) is the number of distinct roots of the fundamental equation, \(P=0\) admits as linearly independent integrals at least \(n\) periodic functions of the second kind, with period \(\omega\) and with these roots as their multipliers.}

And consequently:

\emph{The equation \(P=0\) always admits at least one periodic function of the second kind as an integral.}

\textbf{5.} Whether or not the fundamental equation has multiple roots, we have now found, in all cases, \(m\) distinct integrals that behave simply when \(x\) is replaced by \(x+\omega\) in them. From now on I will denote this particular fundamental system by the letter \(S\), and the various groups it gives rise to by \(\Phi_1\), \(\Phi_2\), \(\ldots\), \(\Phi_n\), corresponding to the roots \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\).

Note that when, in the system \(S\), we replace any one of the integrals \(F_i(x)\) by a linear combination
\[C_1F_1(x)+C_2F_2(x)+\ldots+C_iF_i(x)\]
of that integral and those that precede it in the group \(\Phi\) to which it belongs, then, if \(C_i\) is not zero, the whole system remains fundamental and, moreover, the properties of the group \(\Phi\) are preserved.

\NFolio{FL83}{56}Let us also note that it is easy to calculate \(F_1(x+k\omega)\), \(F_2(x+k\omega)\), \(\ldots\), \(F_\mu(x+k\omega)\), where \(k\) denotes an integer. We find in succession
\[\begin{array}{l} F_1(x+k\omega)=\varepsilon^{k}F_1(x), \\ F_2(x+k\omega)=\varepsilon^{k}\left[k\frac{\varepsilon_{21}}{\varepsilon}F_1(x)+F_2(x)\right], \\ F_3(x+k\omega)=\varepsilon^{k}\left\{\left[\frac{k(k-1)}{1\cdot 2}\frac{\varepsilon_{32}\varepsilon_{21}}{\varepsilon^{2}}+\frac{k}{1}\frac{\varepsilon_{31}}{\varepsilon}\right]F_1(x)+\frac{k}{1}\frac{\varepsilon_{32}}{\varepsilon}F_2(x)+F_3(x)\right\}, \\ F_4(x+k\omega)=\varepsilon^{k}\left\{\left[\frac{k(k-1)(k-2)}{1\cdot 2\cdot 3}\frac{\varepsilon_{43}\varepsilon_{32}\varepsilon_{21}}{\varepsilon^{3}}+\frac{k(k-1)}{1\cdot 2}\frac{\varepsilon_{43}\varepsilon_{31}+\varepsilon_{42}\varepsilon_{21}}{\varepsilon^{2}}+\frac{k}{1}\frac{\varepsilon_{41}}{\varepsilon}\right]F_1(x)\right. \\ \qquad\qquad\left.+\left[\frac{k(k-1)}{1\cdot 2}\frac{\varepsilon_{43}\varepsilon_{32}}{\varepsilon^{2}}+\frac{k}{1}\frac{\varepsilon_{42}}{\varepsilon}\right]F_2(x)+\frac{k}{1}\frac{\varepsilon_{43}}{\varepsilon}F_3(x)+F_4(x)\right\}, \\ \hdotsfor{1}, \\ F_i(x+k\omega)=\varepsilon^{k}[k_{i-1}F_1(x)+k_{i-2}F_2(x)+\ldots+k_jF_{i-j}(x)+\ldots+k_1F_{i-1}(x)+F_i(x)], \end{array}\]
the quantities \(k_{i-1}\), \(k_{i-2}\), \(\ldots\), \(k_1\) being polynomials in \(k\), of degrees \(i-1\), \(i-2\), \(\ldots\), \(1\), respectively, with no terms independent of \(k\). The coefficients of the powers of \(k\) in these polynomials are always finite; they may be zero. These formulas will be useful later.

\textbf{6.} The simple way in which the elements of the system \(S\) making up a group \(\Phi\) behave when we replace \(x\) by \(x+\omega\) will let us find their analytic form.

Let \(\mu\) single-valued functions \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_\mu(x)\) have the following properties:
\[\begin{array}{l} F_1(x+\omega)=\varepsilon F_1(x), \\ F_2(x+\omega)=\varepsilon_{21}F_1(x)+\varepsilon F_2(x), \\ F_3(x+\omega)=\varepsilon_{31}F_1(x)+\varepsilon_{32}F_2(x)+\varepsilon F_3(x), \\ \hdotsfor{1}, \\ F_\mu(x+\omega)=\varepsilon_{\mu 1}F_1(x)+\varepsilon_{\mu 2}F_2(x)+\ldots+\varepsilon_{\mu,\mu-1}F_{\mu-1}(x)+\varepsilon F_\mu(x). \end{array}\]

The first is a periodic function of the second kind.

Consider the second. We have
\[\frac{F_2(x+\omega)}{F_1(x+\omega)}=\frac{F_2(x)}{F_1(x)}+\frac{\varepsilon_{21}}{\varepsilon},\]
\NFolio{FL83}{57}so that the single-valued function
\[\frac{F_2(x)}{F_1(x)}-\frac{\varepsilon_{21}}{\omega\varepsilon}x\]
will not change when we replace \(x\) by \(x+\omega\). I can therefore write
\[\frac{F_2(x)}{F_1(x)}-\frac{\varepsilon_{21}}{\omega\varepsilon}x=\theta(x),\]
where \(\theta(x)\) denotes a periodic function. Setting
\[F_1(x)\theta(x)=\varphi_{21}(x),\quad \frac{\varepsilon_{21}}{\omega\varepsilon}F_1(x)=\varphi_{22}(x),\]
we then have
\[F_2(x)=\varphi_{21}(x)+x\varphi_{22}(x),\]
where \(\varphi_{21}(x)\) and \(\varphi_{22}(x)\) are single-valued periodic functions of the second kind, with period \(\omega\) and multiplier \(\varepsilon\), and \(\varphi_{22}(x)\) differs from \(F_1(x)\) only by a constant factor.

If we turn to the third function \(F_3(x)\), we have
\[\frac{F_3(x+\omega)}{F_1(x+\omega)}=\frac{F_3(x)}{F_1(x)}+\frac{\varepsilon_{32}}{\varepsilon}\frac{F_2(x)}{F_1(x)}+\frac{\varepsilon_{31}}{\varepsilon},\]
that is,
\[\frac{F_3(x+\omega)}{F_1(x+\omega)}=\frac{F_3(x)}{F_1(x)}+\frac{\varepsilon_{32}}{\varepsilon}\left[\frac{\varepsilon_{21}}{\omega\varepsilon}x+\frac{\varphi_{21}(x)}{F_1(x)}\right]+\frac{\varepsilon_{31}}{\varepsilon}.\]
From this we conclude that the function
\[\frac{F_3(x)}{F_1(x)}-x\left[\frac{\varepsilon_{32}}{\omega\varepsilon}\frac{\varphi_{21}(x)}{F_1(x)}+\frac{2\varepsilon\varepsilon_{31}-\varepsilon_{32}\varepsilon_{21}}{2\omega\varepsilon^{2}}\right]-\frac{\varepsilon_{32}\varepsilon_{21}}{2\omega^{2}\varepsilon^{2}}x^{2}\]
is periodic, and hence that
\[F_3(x)=\varphi_{31}(x)+x\varphi_{32}(x)+x^{2}\varphi_{33}(x),\]
where \(\varphi_{31}(x)\), \(\varphi_{32}(x)\), \(\varphi_{33}(x)\) denote single-valued periodic functions of the second kind, with period \(\omega\) and multiplier \(\varepsilon\). The function \(\varphi_{33}(x)\) differs from \(F_1(x)\) only by a constant factor, and \(\varphi_{32}(x)\) is a linear combination of \(\varphi_{21}(x)\) and \(F_1(x)\).

We can now see the rule governing the form of the functions \(F(x)\). To establish it generally, I suppose it proved for \NFolio{FL83}{58}\(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{i-1}(x)\), and will prove that it still holds for \(F_i(x)\).

For symmetry of notation I set
\[F_1(x)=\varphi_{11}(x).\]

We have
\[F_i(x+\omega)=\varepsilon_{i1}F_1(x)+\varepsilon_{i2}F_2(x)+\ldots+\varepsilon_{i,i-1}F_{i-1}(x)+\varepsilon F_i(x).\]
Moreover, we can always set
\[F_i(x)=\varphi_{i1}(x)+x\varphi_{i2}(x)+\ldots+x^{i-1}\varphi_{ii}(x),\]
where the functions \(\varphi_{i2}(x)\), \(\varphi_{i3}(x)\), \(\ldots\), \(\varphi_{ii}(x)\) are arbitrarily chosen single-valued periodic functions of the second kind with the same multiplier \(\varepsilon\); only the function \(\varphi_{i1}(x)\) has to be calculated accordingly. It must be single-valued, since \(F_i(x)\) is; all we need to show is that it will be periodic of the second kind, with multiplier \(\varepsilon\), for at least one choice of \(\varphi_{i2}(x)\), \(\varphi_{i3}(x)\), \(\ldots\), \(\varphi_{ii}(x)\).

Now we have
\[F_i(x+\omega)=\varepsilon_{i1}\varphi_{11}+\varepsilon_{i2}(\varphi_{21}+x\varphi_{22})+\ldots+\varepsilon[\varphi_{i1}(x)+x\varphi_{i2}+\ldots+x^{i-1}\varphi_{ii}],\]
and also
\[F_i(x+\omega)=\varepsilon\left[\frac{\varphi_{i1}(x+\omega)}{\varepsilon}+(x+\omega)\varphi_{i2}+\ldots+(x+\omega)^{i-1}\varphi_{ii}\right].\]
If we equate the coefficients of \(x\), \(x^{2}\), \(x^{3}\), \(\ldots\), \(x^{i-1}\) in these two expressions, we get an identity and \(i-2\) equations, easy to write down, from which we can determine \(\varphi_{i3}\), \(\varphi_{i4}\), \(\ldots\), \(\varphi_{ii}\) as homogeneous linear functions, with constant coefficients, of the quantities \(\varphi\) whose first index is less than \(i\). Since these values are single-valued and periodic of the second kind with the same multiplier \(\varepsilon\), we can take them to coincide with the expressions for the arbitrary functions \(\varphi_{i3}\), \(\varphi_{i4}\), \(\ldots\), \(\varphi_{ii}\) and regard the \(i-2\) equations as satisfied. The remaining parts of the two values of \(F_i(x+\omega)\) must then be identical, which gives
\[\varepsilon_{i1}\varphi_{11}+\varepsilon_{i2}\varphi_{21}+\ldots+\varepsilon\varphi_{i1}(x)=\varphi_{i1}(x+\omega)+\omega\varepsilon\varphi_{i2}+\ldots+\omega^{i-1}\varepsilon\varphi_{ii}.\]

\NFolio{FL83}{59}Let us determine the periodic function of the second kind \(\varphi_{i2}\) by the equation
\[\varepsilon_{i1}\varphi_{11}+\varepsilon_{i2}\varphi_{21}+\ldots+\varepsilon_{i,i-1}\varphi_{i-1,1}=\omega\varepsilon\varphi_{i2}+\ldots+\omega^{i-1}\varepsilon\varphi_{ii},\]
as we may. This leaves
\[\varphi_{i1}(x+\omega)=\varepsilon\varphi_{i1}(x),\]
and consequently the single-valued function \(\varphi_{i1}(x)\) is periodic of the second kind, with multiplier \(\varepsilon\).

We also see that the functions \(\varphi\) are linear combinations of those among them whose second index is \(1\).

In particular, we have
\[\varphi_{ii}=\frac{\varepsilon_{i,i-1}}{(i-1)\omega\varepsilon}\varphi_{i-1,i-1},\]
and therefore
\[\varphi_{ii}=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{32}\varepsilon_{21}}{(i-1)(i-2)\ldots 2\cdot 1(\omega\varepsilon)^{i-1}}\varphi_{11},\]
so that the functions \(\varphi_{11}\), \(\varphi_{22}\), \(\ldots\), \(\varphi_{\mu,\mu}\) differ from one another only by constant factors. If \(\varphi_{ii}\) is identically zero, so are \(\varphi_{i+1,i+1}\), \(\varphi_{i+2,i+2}\), \(\ldots\), \(\varphi_{\mu,\mu}\).

Hence this proposition:

\emph{When \(\mu\) single-valued functions \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_\mu(x)\) have the properties in question under the replacement of \(x\) by \(x+\omega\), they are of the form}
\[\begin{array}{l} F_1(x)=\varphi_{11}(x), \\ F_2(x)=\varphi_{21}(x)+x\varphi_{22}(x), \\ F_3(x)=\varphi_{31}(x)+x\varphi_{32}(x)+x^{2}\varphi_{33}(x), \\ \hdotsfor{1}, \\ F_\mu(x)=\varphi_{\mu 1}(x)+x\varphi_{\mu 2}(x)+x^{2}\varphi_{\mu 3}(x)+\ldots+x^{\mu-1}\varphi_{\mu\mu}(x), \end{array}\]
\emph{where the functions \(\varphi(x)\) are single-valued periodic functions of the second kind, with period \(\omega\) and the same multiplier \(\varepsilon\). These functions \(\varphi(x)\) can be expressed as homogeneous linear functions, with constant coefficients, of those among them whose second index is \(1\), and in particular \(\varphi_{11}\), \(\varphi_{22}\), \(\ldots\), \(\varphi_{\mu\mu}\), whose two indices are equal, differ from one another only by constant factors.}

\NFolio{FL83}{60}And consequently:

\emph{The elements of the fundamental system \(S\) that make up each of the groups \(\Phi_1\), \(\Phi_2\), \(\ldots\), \(\Phi_n\) have the preceding form, the multiplier in each group \(\Phi\) being the corresponding root \(\varepsilon\) of the fundamental equation.}

\Head{\HeadMark{1-h63}{III. — On a Fundamental System of the Same Form as S}III. --- On a Fundamental System of the Same Form as S.}
\textbf{7.} Let \(F_1(x)\) be a periodic function of the second kind, with period \(\omega\) and multiplier \(\varepsilon_1\), satisfying the differential equation \(P=0\). The multiplier \(\varepsilon_1\) is consequently (no. \textbf{1}) a root of the fundamental equation. By setting
\[y=F_1(x)\int z dx\]
in the equation \(P=0\), we get the transformed equation of order \(m-1\),
\[Q(z)=\frac{d^{m-1}z}{dx^{m-1}}+q_1\frac{d^{m-2}z}{dx^{m-2}}+\ldots+q_{m-1}z=0.\]

I observe first that, like the given equation, \emph{this transformed equation has single-valued periodic coefficients with period \(\omega\), and its general integral is single-valued.}

Indeed, since \(F_1(x)\) is single-valued, this follows simply by inspecting the coefficients \(q\):
\[\begin{array}{l} q_1=\frac{1}{F_1(x)}\left[m\frac{dF_1(x)}{dx}+p_1F_1(x)\right], \\ q_2=\frac{1}{F_1(x)}\left[\frac{m(m-1)}{1\cdot 2}\frac{d^{2}F_1(x)}{dx^{2}}+(m-1)p_1\frac{dF_1(x)}{dx}+p_2F_1(x)\right], \\ \hdotsfor{1}, \end{array}\]
and noting that \(Q=0\) admits the \(m-1\) distinct integrals
\[\frac{d}{dx}\frac{f_2(x)}{F_1(x)}, \frac{d}{dx}\frac{f_3(x)}{F_1(x)}, \ldots, \frac{d}{dx}\frac{f_m(x)}{F_1(x)},\]
where \(F_1(x)\), \(f_2(x)\), \(f_3(x)\), \(\ldots\), \(f_m(x)\) denote a fundamental system of integrals of \(P=0\).

I say next that, \emph{if \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\), \(\varepsilon_m\) are the \(m\) roots of the \NFolio{FL83}{61}fundamental equation \(\Delta=0\), the \(m-1\) roots of the fundamental equation for \(Q\) will be the quotients \(\frac{\varepsilon_2}{\varepsilon_1}\), \(\frac{\varepsilon_3}{\varepsilon_1}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_1}\).}

Indeed, suppose we have
\[\begin{array}{l} F_1(x+\omega)=\varepsilon_1F_1(x), \\ f_2(x+\omega)=L_{21}F_1(x)+L_{22}f_2(x)+\ldots+L_{2m}f_m(x), \\ \hdotsfor{1}, \\ f_m(x+\omega)=L_{m1}F_1(x)+L_{m2}f_2(x)+\ldots+L_{mm}f_m(x), \end{array}\]
the determinant of the constants \(L\) being nonzero. We then have
\[\Delta=(\varepsilon_1-\varepsilon)\begin{vmatrix} L_{22}-\varepsilon & \ldots & L_{2m} \\ \ldots & \ldots & \ldots \\ L_{m2} & \ldots & L_{mm}-\varepsilon \end{vmatrix}.\]

Now let us divide the left-hand sides of the preceding equations by \(F_1(x+\omega)\) and the right-hand sides by the identical expression \(\varepsilon_1F_1(x)\), and then differentiate with respect to \(x\); we get
\[\begin{array}{l} \frac{d}{dx}\frac{f_2(x+\omega)}{F_1(x+\omega)}=\frac{L_{22}}{\varepsilon_1}\frac{d}{dx}\frac{f_2(x)}{F_1(x)}+\ldots+\frac{L_{2m}}{\varepsilon_1}\frac{d}{dx}\frac{f_m(x)}{F_1(x)}, \\ \hdotsfor{1}, \\ \frac{d}{dx}\frac{f_m(x+\omega)}{F_1(x+\omega)}=\frac{L_{m2}}{\varepsilon_1}\frac{d}{dx}\frac{f_2(x)}{F_1(x)}+\ldots+\frac{L_{mm}}{\varepsilon_1}\frac{d}{dx}\frac{f_m(x)}{F_1(x)}. \end{array}\]

It follows that the fundamental equation for \(Q\), after multiplying its left-hand side by \(\varepsilon_1^{m-1}\), can be written
\[\begin{vmatrix} L_{22}-\varepsilon_1\varepsilon & \ldots & L_{2m} \\ \ldots & \ldots & \ldots \\ L_{m2} & \ldots & L_{mm}-\varepsilon_1\varepsilon \end{vmatrix}=0,\]
which proves the proposition.

If, in particular, the equation \(\Delta=0\) has several roots equal to \(\varepsilon_1\), the fundamental equation for \(Q\) will have at least one root equal to unity, so that there will certainly be an integral of \(Q=0\) with period \(\omega\).

\textbf{8.} I now look for the properties of the integral
\[\int\zeta(x)dx\]
\NFolio{FL83}{62}when it is single-valued, where \(\zeta(x)\) denotes a single-valued periodic function of the second kind, with period \(\omega\) and multiplier \(\varepsilon\).

Suppose first that \(\varepsilon=1\), in which case \(\zeta(x)\) is periodic of the first kind, and let \(H(x)\) stand for any integral of \(\zeta(x)dx\). We have
\[\frac{dH(x)}{dx}=\zeta(x),\]
and also
\[\frac{dH(x+\omega)}{dx}=\zeta(x+\omega)=\zeta(x).\]

Thus \(H(x+\omega)\) and \(H(x)\) differ by a constant:
\[H(x+\omega)=H(x)+C.\]

From this I deduce the analytic form of \(H(x)\). Indeed, if I set
\[H(x)-\frac{Cx}{\omega}=h(x),\]
the function \(h(x)\) will obviously be single-valued and periodic. Thus \emph{the integral \(H(x)\) is of the form}
\[H(x)=h(x)+\alpha x,\]
\emph{where \(h(x)\) is a single-valued periodic function with period \(\omega\), and \(\alpha\) is a constant, which may, of course, be zero.}

Now suppose that \(\varepsilon\neq 1\). If I again let \(H(x)\) stand for any integral of \(\zeta(x)dx\), I likewise have
\[\frac{dH(x)}{dx}=\zeta(x).\]
Now we have
\[\frac{dH(x+\omega)}{dx}=\zeta(x+\omega)=\varepsilon\zeta(x).\]

The functions \(H(x+\omega)\) and \(\varepsilon H(x)\) therefore have the same derivative. I conclude that
\[H(x+\omega)=\varepsilon H(x)+C.\]
This is the property of any integral.

The indefinite integral will be \(H(x)+C'\), where \(C'\) is an arbitrary constant, \NFolio{FL83}{63}and we will have
\[H(x+\omega)+C'=\varepsilon H(x)+C+C'=\varepsilon[H(x)+C']+C-C'(\varepsilon-1).\]
If, then, for the value of \(C'\) we take
\[C'=\frac{C}{\varepsilon-1},\]
which we may do since \(\varepsilon\) differs from unity, and if we set
\[H(x)+C'=l(x),\]
the particular integral \(l(x)\) will have the property
\[l(x+\omega)=\varepsilon l(x).\]

Consequently:

\emph{When \(\zeta(x)\) is genuinely of the second kind, we can always choose the constant of integration so that the single-valued integral \(\int\zeta(x)dx\) is also periodic of the second kind, with the same period and multiplier as \(\zeta(x)\).}

\textbf{9.} We know that we get a fundamental system of integrals \(y_1\), \(y_2\), \(\ldots\), \(y_m\) of the differential equation \(P=0\) by deriving these integrals from one another through successive substitutions \(y=y_1\int z dx\). Clearly, we can choose the successive solutions \(z\) so as to arrive at exactly the fundamental system \(S\). But I will confine myself to directing the calculation, with the help of the preceding propositions, toward a system of the same form as \(S\), for that form is all we are interested in finding.

Let us first examine the case in which the \(m\) roots \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\) of the fundamental equation \(\Delta=0\) are distinct.

Let \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_m(x)\) be the elements of the system \(S\), which are then \(m\) periodic functions of the second kind with multipliers \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\).

In \(P=0\), let us set
\[y=F_1(x)\int z dx.\]

\NFolio{FL83}{64}We get an equation in \(z\), \(Q=0\), satisfying the same conditions as \(P=0\) (no. \textbf{7}), and the roots of the new fundamental equation are (no. \textbf{7}) the quotients \(\frac{\varepsilon_2}{\varepsilon_1}\), \(\frac{\varepsilon_3}{\varepsilon_1}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_1}\).

Let \(R_2(x)\), \(R_3(x)\), \(\ldots\), \(R_m(x)\) be the solutions of \(Q=0\) that make up the system \(S\) for this equation, so that
\[R_i(x+\omega)=\frac{\varepsilon_i}{\varepsilon_1}R_i(x)\quad (i=2, 3, \ldots, m).\]

Let us take \(z=R_2(x)\). The integral \(\int R_2(x)dx\) is single-valued, since \(F_1(x)\int R_2(x)dx\) is a solution of \(P=0\). We can therefore (no. \textbf{8}), by choosing the constant of integration suitably, take
\[\int R_2(x)dx=l(x),\]
where \(l(x)\) is a periodic function of the second kind with multiplier \(\frac{\varepsilon_2}{\varepsilon_1}\). We will then have
\[y=F_1(x)l(x),\]
and consequently the integral \(y\) of \(P=0\) is a periodic function of the second kind with multiplier \(\varepsilon_2\). It is therefore of the same form as \(F_2(x)\).

Likewise, in \(Q=0\), let us set
\[z=R_2(x)\int t dx.\]

The roots of the new fundamental equation will be the quotients \(\frac{\varepsilon_3}{\varepsilon_2}\), \(\frac{\varepsilon_4}{\varepsilon_2}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_2}\), and, proceeding as before, I will get for \(z\) a periodic function of the second kind with multiplier \(\frac{\varepsilon_2}{\varepsilon_1}\times\frac{\varepsilon_3}{\varepsilon_2}\) or \(\frac{\varepsilon_3}{\varepsilon_1}\), and hence, for \(y=F_1(x)\int z dx\), a function with multiplier \(\frac{\varepsilon_3}{\varepsilon_1}\times\varepsilon_1\) or \(\varepsilon_3\), which will therefore be of the same form as \(F_3(x)\).

And so on.

Let us now examine the case in which the fundamental equation has multiple roots. Let \(\varepsilon_1\), \(\varepsilon_1\), \(\ldots\), \(\varepsilon_1\), \(\varepsilon_{\mu+1}\), \(\ldots\), \(\varepsilon_m\) be its roots, of which \(\mu\) are equal to \(\varepsilon_1\).

\NFolio{FL83}{65}Let \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_\mu(x)\), \(\ldots\), \(F_m(x)\) denote the elements of the system \(S\), the first \(\mu\) of which make up the group \(\Phi_1\) corresponding to the root \(\varepsilon_1\).

In \(P=0\), I set
\[y=F_1(x)\int z dx.\]

The roots of the new fundamental equation are (no. \textbf{7}) unity repeated \(\mu-1\) times and the quotients \(\frac{\varepsilon_{\mu+1}}{\varepsilon_1}\), \(\frac{\varepsilon_{\mu+2}}{\varepsilon_1}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_1}\). Let \(R_2(x)\), \(R_3(x)\), \(\ldots\), \(R_\mu(x)\), \(\ldots\), \(R_m(x)\) be the elements that make up the system \(S\) for the equation \(Q=0\) in \(z\). The first, \(R_2(x)\), is a periodic function of the first kind. Let us take \(z=R_2(x)\). Since the integral \(\int R_2(x)dx\) is single-valued, we have (no. \textbf{8})
\[\int R_2(x)dx=h_2(x)+\alpha_2x,\]
where \(h_2(x)\) is a single-valued periodic function and \(\alpha_2\) a constant. Hence
\[y=F_1(x)[h_2(x)+\alpha_2x].\]
The integral \(y\) of \(P=0\) is therefore of the same form as
\[F_2(x)=\varphi_{21}(x)+x\varphi_{22}(x).\]

Likewise, in \(Q=0\), let us set
\[z=R_2(x)\int t dx.\]
The roots of the new fundamental equation will be unity repeated \(\mu-2\) times and the quotients \(\frac{\varepsilon_{\mu+1}}{\varepsilon_1}\), \(\frac{\varepsilon_{\mu+2}}{\varepsilon_1}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_1}\), that is, the same roots as before, except that unity occurs once fewer.

Proceeding as above, I will have
\[z=R_2(x)[h_3(x)+\alpha_3x],\]
where \(h_3(x)\) is periodic and \(\alpha_3\) constant. Hence
\[y=F_1(x)\int R_2(x)[h_3(x)+\alpha_3x]dx.\]
\NFolio{FL83}{66}Now we have
\[\int R_2(x)[h_3(x)+\alpha_3x]dx=\int R_2(x)h_3(x)dx+\alpha_3\int R_2(x)x dx.\]
Since \(R_2(x)h_3(x)\) is periodic, the first integral is of the form
\[\int R_2(x)h_3(x)dx=h_1(x)+\alpha_1x.\]
As for the second, if we take
\[\int R_2(x)dx=h_2(x)+\alpha_2x,\]
we see that integration by parts,
\[\int R_2(x)x dx=x[h_2(x)+\alpha_2x]-\int[h_2(x)+\alpha_2x]dx,\]
will give its form. In this way we find, for the integral \(y\) of \(P=0\), an expression of the same form as
\[F_3(x)=\varphi_{31}(x)+x\varphi_{32}(x)+x^{2}\varphi_{33}(x).\]

We can continue in the same way, and obtain in succession integrals of \(P=0\) having the same forms as \(F_4(x)\), \(F_5(x)\), \(\ldots\), \(F_\mu(x)\), and then as \(F_{\mu+1}(x)\), \(\ldots\), \(F_m(x)\), respectively.

In every case, then, this procedure lets us construct a fundamental system of the same form as the system \(S\).

\Head{\HeadMark{1-h99}{IV. — Characteristic Property of the Integrals of P(y) = 0}IV. --- Characteristic Property of the Integrals of \(P(y)=0\).}
\textbf{10.} We have found the analytic form of the \(m\) elements that make up a particular fundamental system \(S\). From it the form of any solution follows. If we first form a linear combination of the elements of a single group \(\Phi\), corresponding to the root \(\varepsilon\) of order \(\mu\), we get a polynomial in \(x\), of degree at most \(\mu-1\), whose coefficients are periodic functions of the second kind with the same multiplier \(\varepsilon\). To get any solution, \NFolio{FL83}{67}we need only combine all these polynomials corresponding to the various groups \(\Phi\). Consequently:

\emph{If \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) are the distinct roots of the fundamental equation, of orders \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\), respectively, the general integral is the sum of \(n\) polynomials in \(x\) whose coefficients are single-valued periodic functions of the second kind; the degrees of these polynomials are generally \(\mu_1-1\), \(\mu_2-1\), \(\ldots\), \(\mu_n-1\), and the multipliers, constant within each polynomial, are \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\), respectively.}

This integral can also be written in the form
\[\begin{array}{rl} & \psi_{11}(x)+x\psi_{12}(x)+\ldots+x^{\mu_1-1}\psi_{1\mu_1}(x), \\ + & \psi_{21}(x)+x\psi_{22}(x)+\ldots+x^{\mu_2-1}\psi_{2\mu_2}(x), \\ + & \hdotsfor{1}, \\ + & \psi_{n1}(x)+x\psi_{n2}(x)+\ldots+x^{\mu_n-1}\psi_{n\mu_n}(x), \end{array}\]
where the \(\psi(x)\) denote single-valued periodic functions of the second kind, with period \(\omega\), those whose first index is \(i\) having multiplier \(\varepsilon_i\).

The analytic form found for the elements of the fundamental system \(S\) is characteristic of the linear differential equations that satisfy the conditions imposed on \(P=0\). For, more generally, we can prove the following converse theorem:

\emph{Let \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) be \(m\) single-valued, linearly independent functions: if the new values \(f_1(x+\omega)\), \(f_2(x+\omega)\), \(\ldots\), \(f_m(x+\omega)\) that these \(m\) functions take when \(x\) is replaced by \(x+\omega\) can be expressed as homogeneous linear functions, with constant coefficients, of their original values, then these \(m\) functions satisfy a homogeneous linear differential equation of order \(m\) with single-valued periodic coefficients of period \(\omega\).}

Indeed, suppose we have
\[\begin{array}{llll} f_1(x+\omega) & =A_{11}f_1(x) & +A_{12}f_2(x) & +\ldots+A_{1m}f_m(x), \\ f_2(x+\omega) & =A_{21}f_1(x) & +A_{22}f_2(x) & +\ldots+A_{2m}f_m(x), \\ \hdotsfor{4}, \\ f_m(x+\omega) & =A_{m1}f_1(x) & +A_{m2}f_2(x) & +\ldots+A_{mm}f_m(x), \end{array}\]
the determinant of the constants \(A\) being nonzero. Let us write down what it means for \NFolio{FL83}{68}the functions \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) to satisfy an equation such as
\[\frac{d^{m}y}{dx^{m}}+p_1\frac{d^{m-1}y}{dx^{m-1}}+p_2\frac{d^{m-2}y}{dx^{m-2}}+\ldots+p_m y=0.\]
To determine the \(m\) unknowns \(p_1\), \(p_2\), \(\ldots\), \(p_m\), we will then have \(m\) equations of the first degree whose determinant is not zero. Solving these equations, we get for \(p_i\) the quotient of two determinants. Now both are single-valued; moreover, if we replace \(x\) by \(x+\omega\) in this function, its numerator and denominator are multiplied by the same determinant, that of the constants \(A\). Thus \(p_i\) is indeed a single-valued periodic function with period \(\omega\).

\Head{\HeadMark{1-h106}{V. — Various Theorems}V. --- Various Theorems.}
\textbf{11.} We have seen that, in the most general case, an element of the fundamental system \(S\) is of the form
\[\mathcal{P}(x)=\chi_1(x)+x\chi_2(x)+\ldots+x^{\eta-1}\chi_\eta(x),\]
where the functions \(\chi(x)\) are single-valued periodic functions of the second kind with period \(\omega\) and the same multiplier \(\varepsilon\). For brevity, I will call \(\varepsilon\) the multiplier of the expression \(\mathcal{P}(x)\), and the functions \(\chi(x)\) its coefficients.

We can easily see that:

\emph{If an expression \(\mathcal{P}(x)\) is identically zero, all its coefficients are identically zero.}

Indeed, on dividing by \(\varepsilon^{k}\) we have
\[\chi_1(x)+(x+k\omega)\chi_2(x)+(x+k\omega)^{2}\chi_3(x)+\ldots+(x+k\omega)^{\eta-1}\chi_\eta(x)=0\]
for any integer \(k\); thus the polynomial in \(V\)
\[\chi_1(x)+V\chi_2(x)+V^{2}\chi_3(x)+\ldots+V^{\eta-1}\chi_\eta(x)\]
has infinitely many roots, and therefore all its coefficients are zero.

More generally:

\emph{If the sum of several expressions \(\mathcal{P}(x)\) with different multipliers is identically zero, each of them is identically zero.}

\NFolio{FL83}{69}Indeed, let
\[\mathcal{P}_1(x)+\mathcal{P}_2(x)+\ldots+\mathcal{P}_k(x)=0\]
be such an identity, where \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_k\) are the multipliers of the \(k\) expressions. Suppose that none of these expressions is identically zero, and let \(\chi_{1\eta_1}(x)\), \(\chi_{2\eta_2}(x)\), \(\ldots\), \(\chi_{k\eta_k}(x)\) denote the coefficients of the highest powers of \(x\) in \(\mathcal{P}_1(x)\), \(\mathcal{P}_2(x)\), \(\ldots\), \(\mathcal{P}_k(x)\). In the identity, replace \(x\) in turn by \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+(k-1)\omega\). We will have \(k\) equations in all, from which we deduce
\[\begin{vmatrix} \mathcal{P}_1(x) & \ldots & \mathcal{P}_k(x) \\ \mathcal{P}_1(x+\omega) & \ldots & \mathcal{P}_k(x+\omega) \\ \ldots & \ldots & \ldots \\ \mathcal{P}_1[x+(k-1)\omega] & \ldots & \mathcal{P}_k[x+(k-1)\omega] \end{vmatrix}=0.\]
Now, if we expand this determinant and arrange the terms by powers of \(x\), we can easily put it in the form
\[\chi_1(x)+x\chi_2(x)+\ldots+x^{\eta-1}\chi_\eta(x),\]
where the functions \(\chi(x)\) are periodic functions of the second kind with the same multiplier, equal to the product \(\varepsilon_1\varepsilon_2\ldots\varepsilon_k\). So, by the preceding theorem, each of these functions must be identically zero, and in particular \(\chi_\eta(x)\). Now this is impossible, for we have
\[\chi_\eta(x)=\begin{vmatrix} 1 & 1 & \ldots & 1 \\ \varepsilon_1 & \varepsilon_2 & \ldots & \varepsilon_k \\ \varepsilon_1^{2} & \varepsilon_2^{2} & \ldots & \varepsilon_k^{2} \\ \ldots & \ldots & \ldots & \ldots \\ \varepsilon_1^{k-1} & \varepsilon_2^{k-1} & \ldots & \varepsilon_k^{k-1} \end{vmatrix}\chi_{1\eta_1}(x)\chi_{2\eta_2}(x)\ldots\chi_{k\eta_k}(x),\]
that is, a product of factors none of which is zero by hypothesis.

The preceding two theorems have the following consequences:

\emph{If two expressions \(\mathcal{P}(x)\) are identical, each coefficient of one is identical to the corresponding coefficient of the other.}

\emph{If two sums of expressions \(\mathcal{P}(x)\) with different multipliers are identical, the expressions making up the two sums are identical} \NFolio{FL83}{70}\emph{term for term, and consequently the coefficients of these expressions are the same.}

\textbf{12.} Applying these propositions to the integrals of the differential equation \(P(y)=0\), we draw these consequences:

\emph{There is only one way to put an integral in the form of no.} \textbf{10}.

\emph{If the expression}
\[\psi_1(x)+x\psi_2(x)+\ldots+x^{i-1}\psi_i(x),\]
\emph{assumed to be of the form \(\mathcal{P}(x)\) with multiplier \(\varepsilon\), is an integral, then \(\varepsilon\) is a root of the fundamental equation, and this expression is a linear combination of the elements of the system \(S\) that make up the group \(\Phi\) corresponding to the root \(\varepsilon\).}

\emph{Given an integral, if we write it as a sum of expressions \(\mathcal{P}(x)\) so that no two terms have the same multiplier, each term \(\mathcal{P}(x)\) of the integral so arranged will also be an integral.}

We will even see that in such a term the coefficient of the highest power of \(x\) is itself a solution.

\textbf{13.} This last property follows from the following theorem:

\emph{If the expression}
\[\psi_1(x)+x\psi_2(x)+\ldots+x^{i-1}\psi_i(x),\]
\emph{assumed to be of the form \(\mathcal{P}(x)\), is an integral of \(P=0\), so is the coefficient \(\psi_i(x)\) of the highest power of \(x\).}

This theorem is obvious in the case of a complete element of the fundamental system \(S\), since then (no. \textbf{6}) \(\psi_i(x)\) differs from \(\varphi_{11}(x)\) only by a constant factor. It can be proved in every case, and \emph{a priori}, by an argument like that of no. \textbf{11}. But I will deduce it from a much more general proposition.

\emph{If the expression}
\[F(x)=\psi_1(x)+x\psi_2(x)+x^{2}\psi_3(x)+\ldots+x^{i-1}\psi_i(x),\]
\emph{assumed to be of the form \(\mathcal{P}(x)\), is an integral of the equation \(P=0\), so} \NFolio{FL83}{71}\emph{are the \(i-1\) successive derivatives of this integral, taken by treating the coefficients \(\psi(x)\) as constants.}

I will use the symbol \(\partial\) for these derivatives \(\frac{\partial F}{\partial x}\), \(\frac{\partial^{2}F}{\partial x^{2}}\), \(\ldots\), \(\frac{\partial^{i-1}F}{\partial x^{i-1}}\).

Since \(F(x)\) is a solution, so is \(F(x+k\omega)\), and the same holds for
\[\varepsilon^{-k}F(x+k\omega)=\psi_1(x)+(x+k\omega)\psi_2(x)+(x+k\omega)^{2}\psi_3(x)+\ldots+(x+k\omega)^{i-1}\psi_i(x),\]
whatever the integer \(k\) may be, where \(\varepsilon\) denotes the multiplier of \(F(x)\). Now we obviously have
\[\varepsilon^{-k}F(x+k\omega)=F(x)+\frac{k\omega}{1}\frac{\partial F}{\partial x}+\frac{(k\omega)^{2}}{1\cdot 2}\frac{\partial^{2}F}{\partial x^{2}}+\ldots+\frac{(k\omega)^{i-1}}{1\cdot 2\ldots(i-1)}\frac{\partial^{i-1}F}{\partial x^{i-1}},\]
and since this expression satisfies \(P=0\) for infinitely many values of \(k\omega\), the derivatives \(\frac{\partial F}{\partial x}\), \(\frac{\partial^{2}F}{\partial x^{2}}\), \(\ldots\), \(\frac{\partial^{i-1}F}{\partial x^{i-1}}\) are necessarily integrals.

Thus the expressions
\[\begin{array}{rl} \frac{\partial F}{\partial x} & =\psi_2(x)+2x\psi_3(x)+\ldots+(i-1)x^{i-2}\psi_i(x), \\ \frac{1}{1\cdot 2}\frac{\partial^{2}F}{\partial x^{2}} & =\psi_3(x)+3x\psi_4(x)+\ldots+\frac{(i-1)(i-2)}{1\cdot 2}x^{i-3}\psi_i(x), \\ \hdotsfor{2}, \\ \frac{1}{1\cdot 2\ldots(i-2)}\frac{\partial^{i-2}F}{\partial x^{i-2}} & =\psi_{i-1}(x)+(i-1)x\psi_i(x), \\ \frac{1}{1\cdot 2\ldots(i-1)}\frac{\partial^{i-1}F}{\partial x^{i-1}} & =\psi_i(x) \end{array}\]
are solutions.

We see in particular that \(\psi_i(x)\) is an integral.

\textbf{14.} Let us apply the preceding general proposition to one of the elements of the fundamental system \(S\), for example to
\[F_i(x)=\varphi_{i1}(x)+x\varphi_{i2}(x)+\ldots+x^{i-1}\varphi_{ii}(x).\]
We see first that even if this element is not complete, that is, even if \(\varphi_{ii}(x)\) is identically zero, the coefficient \NFolio{FL83}{72}of the highest power of \(x\) that actually appears in \(F_i(x)\) is an integral. We see next that \(\frac{\partial F_i}{\partial x}\), \(\frac{\partial^{2}F_i}{\partial x^{2}}\), \(\ldots\), \(\frac{\partial^{i-1}F_i}{\partial x^{i-1}}\) are solutions. It follows (no. \textbf{12}) that if \(\Phi\) denotes the group corresponding to the root \(\varepsilon\) to which the element \(F_i(x)\) belongs, these derivatives are linear combinations of the elements \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_\mu(x)\) of the group \(\Phi\).

I will prove that \(\frac{\partial^{j}F_i}{\partial x^{j}}\) \emph{is obtained by combining only the \(i-j\) elements \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{i-j}(x)\):}
\[\frac{\partial^{j}F_i}{\partial x^{j}}=C_1F_1(x)+C_2F_2(x)+\ldots+C_{i-j}F_{i-j}(x)\quad (j=1, 2, 3, \ldots, i-1).\]
This may seem obvious, at least when none of the functions \(\varphi_{11}(x)\), \(\varphi_{22}(x)\), \(\ldots\), \(\varphi_{\mu\mu}(x)\) is identically zero. But the method I will use will also let us calculate \(C_1\), \(C_2\), \(\ldots\), \(C_{i-j}\) if need be.

On the one hand, we have
\[\begin{aligned} F_i(x+k\omega)=\varepsilon^{k}&\left[F_i(x)+\frac{k\omega}{1}\frac{\partial F_i}{\partial x}+\ldots\right. \\ &\left.+\frac{k^{j}\omega^{j}}{1\cdot 2\ldots j}\frac{\partial^{j}F_i}{\partial x^{j}}+\ldots+\frac{k^{i-1}\omega^{i-1}}{1\cdot 2\ldots(i-1)}\frac{\partial^{i-1}F_i}{\partial x^{i-1}}\right], \end{aligned}\]
where \(k\) denotes an arbitrary integer. On the other hand, the formulas of no. \textbf{5} give
\[\begin{aligned} F_i(x+k\omega)=\varepsilon^{k}[&k_{i-1}F_1(x)+k_{i-2}F_2(x)+\ldots \\ &+k_jF_{i-j}(x)+\ldots+k_1F_{i-1}(x)+F_i(x)], \end{aligned}\]
where \(k_{i-1}\), \(k_{i-2}\), \(\ldots\), \(k_j\), \(\ldots\), \(k_1\) denote polynomials in \(k\), of degrees indicated by their respective indices. Equating the two expressions for \(F_i(x+k\omega)\), we have, whatever the integer \(k\) may be,
\[\begin{aligned} &\frac{k\omega}{1}\frac{\partial F_i}{\partial x}+\ldots+\frac{k^{j}\omega^{j}}{1\cdot 2\ldots j}\frac{\partial^{j}F_i}{\partial x^{j}}+\ldots+\frac{k^{i-1}\omega^{i-1}}{1\cdot 2\ldots(i-1)}\frac{\partial^{i-1}F_i}{\partial x^{i-1}} \\ &=k_{i-1}F_1(x)+k_{i-2}F_2(x)+\ldots+k_jF_{i-j}(x)+\ldots+k_1F_{i-1}(x). \end{aligned}\]
To calculate \(\frac{\partial^{j}F_i}{\partial x^{j}}\), then, we need only equate \(\frac{\omega^{j}}{1\cdot 2\cdot 3\ldots j}\frac{\partial^{j}F_i}{\partial x^{j}}\) to the coefficient of \(k^{j}\) on the right-hand side. Now only the polynomials \(k_{i-1}\), \(k_{i-2}\), \(\ldots\), \(k_j\) contain \NFolio{FL83}{73}the power \(j\) of \(k\); thus the expression for \(\frac{\omega^{j}}{1\cdot 2\cdot 3\ldots j}\frac{\partial^{j}F_i}{\partial x^{j}}\) will involve only the functions \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{i-j}(x)\), and therefore \(\frac{\partial^{j}F_i}{\partial x^{j}}\) is of the form
\[\frac{\partial^{j}F_i}{\partial x^{j}}=C_1F_1(x)+C_2F_2(x)+\ldots+C_{i-j}F_{i-j}(x).\]
The constants \(C\) are always finite.

In particular, we find
\[\begin{aligned} \frac{\partial F_2}{\partial x}&=\frac{\varepsilon_{21}}{\omega\varepsilon}F_1(x), \\ \frac{\partial F_3}{\partial x}&=\frac{2\varepsilon_{31}\varepsilon-\varepsilon_{32}\varepsilon_{21}}{2\omega\varepsilon^{2}}F_1(x)+\frac{\varepsilon_{32}}{\omega\varepsilon}F_2(x), \\ \frac{\partial^{2}F_3}{\partial x^{2}}&=\frac{\varepsilon_{32}\varepsilon_{21}}{\omega^{2}\varepsilon^{2}}F_1(x), \\ \frac{\partial F_4}{\partial x}&=\frac{2\varepsilon_{43}\varepsilon_{32}\varepsilon_{21}-3\varepsilon_{43}\varepsilon_{31}\varepsilon-3\varepsilon_{42}\varepsilon_{21}\varepsilon+6\varepsilon_{41}\varepsilon^{2}}{6\omega\varepsilon^{3}}F_1(x) \\ &\quad+\frac{2\varepsilon_{42}\varepsilon-\varepsilon_{43}\varepsilon_{32}}{2\omega\varepsilon^{2}}F_2(x)+\frac{\varepsilon_{43}}{\omega\varepsilon}F_3(x), \\ \frac{\partial^{2}F_4}{\partial x^{2}}&=\frac{\varepsilon_{43}\varepsilon_{31}\varepsilon+\varepsilon_{42}\varepsilon_{21}\varepsilon-\varepsilon_{43}\varepsilon_{32}\varepsilon_{21}}{\omega^{2}\varepsilon^{3}}F_1(x)+\frac{\varepsilon_{43}\varepsilon_{32}}{\omega^{2}\varepsilon^{2}}F_2(x), \\ \frac{\partial^{3}F_4}{\partial x^{3}}&=\frac{\varepsilon_{43}\varepsilon_{32}\varepsilon_{21}}{\omega^{3}\varepsilon^{3}}F_1(x). \end{aligned}\]

Notice that, since the coefficients of \(x^{i-j-1}\) must be identical (no. \textbf{11}) on the two sides of the equality
\[\frac{\partial^{j}F_i}{\partial x^{j}}=C_1F_1(x)+C_2F_2(x)+\ldots+C_{i-j}F_{i-j}(x),\]
we have
\[(i-1)(i-2)\ldots(i-j)\varphi_{ii}(x)=C_{i-j}\varphi_{i-j,i-j}(x),\]
and therefore
\[C_{i-j}=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\varepsilon_{i-2,i-3}\ldots\varepsilon_{i-j+1,i-j}}{(\omega\varepsilon)^{j}},\]
by the formula (no. \textbf{6})
\[\varphi_{ii}(x)=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{i-j+1,i-j}}{(i-1)(i-2)\ldots(i-j)(\omega\varepsilon)^{j}}\varphi_{i-j,i-j}(x).\]

\NFolio{FL83}{74}\textbf{15.} We have just seen that, when
\[F_i(x)=\varphi_{i1}(x)+x\varphi_{i2}(x)+\ldots+x^{i-1}\varphi_{ii}(x)\]
is an element of the group \(\Phi\) of integrals, the solutions \(\frac{\partial F_i}{\partial x}\), \(\frac{\partial^{2}F_i}{\partial x^{2}}\), \(\ldots\), \(\frac{\partial^{i-1}F_i}{\partial x^{i-1}}\) are of the form
\[\begin{array}{rl} \frac{\partial F_i}{\partial x} & =C_{11}F_1(x)+C_{12}F_2(x)+\ldots+C_{1,i-1}F_{i-1}(x), \\ \frac{\partial^{2}F_i}{\partial x^{2}} & =C_{21}F_1(x)+C_{22}F_2(x)+\ldots+C_{2,i-2}F_{i-2}(x), \\ \hdotsfor{2}, \\ \frac{\partial^{i-2}F_i}{\partial x^{i-2}} & =C_{i-2,1}F_1(x)+C_{i-2,2}F_2(x), \\ \frac{\partial^{i-1}F_i}{\partial x^{i-1}} & =C_{i-1,1}F_1(x). \end{array}\]
Let us find the condition under which we can replace the elements \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{i-1}(x)\) by \(\frac{\partial^{i-1}F_i}{\partial x^{i-1}}\), \(\frac{\partial^{i-2}F_i}{\partial x^{i-2}}\), \(\ldots\), \(\frac{\partial F_i}{\partial x}\), respectively, without the whole system ceasing to be fundamental. As we know, the condition is that the determinant of the coefficients \(C\) be nonzero, that is,
\[C_{1,i-1}C_{2,i-2}\ldots C_{i-2,2}C_{i-1,1}\neq 0.\]
Now this product is easy to calculate, since \(C_{j,i-j}\) is simply the coefficient of \(F_{i-j}(x)\) in the linear expression for \(\frac{\partial^{j}F_i}{\partial x^{j}}\), a coefficient we calculated in the preceding section:
\[C_{j,i-j}=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{i-j+1,i-j}}{(\omega\varepsilon)^{j}}\quad (j=1, 2, 3, \ldots, i-1).\]
After simplification the condition thus becomes
\[\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\varepsilon_{i-2,i-3}\ldots\varepsilon_{32}\varepsilon_{21}\neq 0,\]
which can also be written
\[\varphi_{ii}(x)\neq 0,\]
by the formula (no. \textbf{6})
\[\varphi_{ii}(x)=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{32}\varepsilon_{21}}{(i-1)(i-2)\ldots 2\cdot 1(\omega\varepsilon)^{i-1}}\varphi_{11}(x).\]

\NFolio{FL83}{75}Consequently:

\emph{When the function \(\varphi_{ii}(x)\) is not identically zero, or, what amounts to the same thing, when the product \(\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{32}\varepsilon_{21}\) is nonzero, we can, in the group of integrals \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{i-1}(x)\), \(\ldots\), \(F_\mu(x)\), replace the first \(i-1\) by \(\frac{\partial^{i-1}F_i}{\partial x^{i-1}}\), \(\frac{\partial^{i-2}F_i}{\partial x^{i-2}}\), \(\ldots\), \(\frac{\partial F_i}{\partial x}\), without the whole system ceasing to be fundamental.}

We should also note, from a remark made in no. \textbf{5}, that the properties of the group in question are preserved.

For example, if none of the constants \(\varepsilon_{\mu,\mu-1}\), \(\varepsilon_{\mu-1,\mu-2}\), \(\ldots\), \(\varepsilon_{32}\), \(\varepsilon_{21}\) is zero, that is, if the function \(\varphi_{\mu\mu}(x)\) is not identically zero, the whole group of elements \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_\mu(x)\) can be replaced by the simple group
\[\frac{\partial^{\mu-1}F_\mu(x)}{\partial x^{\mu-1}},\quad \frac{\partial^{\mu-2}F_\mu(x)}{\partial x^{\mu-2}},\quad \ldots,\quad \frac{\partial F_\mu}{\partial x},\quad F_\mu.\]

We can therefore replace certain elements of one group by a simpler partial group that brings out the relations among the functions \(\varphi(x)\), each solution in this partial group being derived from the last by differentiation. This leads us to study how groups of integrals divide into \emph{subgroups.}

\Head{\HeadMark{1-h141}{VI. — Subgroups of Integrals}VI. --- Subgroups of Integrals.}
\textbf{16.} Given a homogeneous linear differential equation with single-valued coefficients, we know that groups of integrals of a particular form correspond to each singular point. Each of these groups in turn gives rise to partial groups independent of one another, so that each relation among the single-valued coefficients of the powers of the logarithm holds within a single partial group. Moreover, the elements of a partial group have an analytic form that lets us see these relations at a glance.

Mr. Hamburger was the first to make this division of groups of fundamental integrals into \NFolio{FL83}{76}partial groups\Fn{\emph{Journal de Crelle}, vol. 76.}, using a procedure published by M. Jordan in 1871\Fn{\emph{Sur la résolution des équations différentielles linéaires} (\emph{Comptes rendus}, vol. LXXIII).}.

Now Mr. Hamburger's method can be used in an entirely analogous way in the present case of the equation \(P(y)=0\) with periodic coefficients. I will apply it, confining myself to a brief account of the results.

\textbf{17.} Let \(\varepsilon_1\) be a root of multiplicity \(\mu_1\) of the fundamental equation \(\Delta=0\).

Suppose that for \(\varepsilon=\varepsilon_1\) all minors through order \(\lambda-1\) inclusive vanish in \(\Delta\), but those of order \(\lambda\) do not all vanish. It can then be proved that there are \(\lambda\) distinct integrals \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_\lambda(x)\) satisfying the conditions
\[g_i(x+\omega)=\varepsilon_1g_i(x)\quad (i=1, 2, 3, \ldots, \lambda).\]

If, then, \(\lambda=\mu_1\), these \(\lambda\) periodic functions of the second kind with the same multiplier \(\varepsilon_1\) are all the integrals corresponding to the root \(\varepsilon_1\), and we say that they form \(\mu_1\) partial groups of one element each.

If \(\lambda\neq\mu_1\), in the fundamental system \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) used to write \(\Delta=0\), let us replace \(\lambda\) elements by the functions \(g(x)\), so that the new system \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_\lambda(x)\), \(f_{\lambda+1}(x)\), \(\ldots\), \(f_m(x)\) is also fundamental, and form the determinant \(\Delta\) for this last system. It is of the form \((\varepsilon_1-\varepsilon)^{\lambda}\Delta'\), where \(\Delta'\) is a determinant of order \(m-\lambda\), and we have (no. \textbf{2})
\[\Delta=(\varepsilon_1-\varepsilon)^{\lambda}\Delta'.\]
Thus \(\lambda\) is less than \(\mu_1\).

This being so, \(\varepsilon_1\) will be a root of the equation \(\Delta'=0\) repeated \(\mu_1-\lambda\) times. Suppose that for \(\varepsilon=\varepsilon_1\) all minors through order \(\lambda'-1\) inclusive vanish in \(\Delta'\), but those of order \(\lambda'\) do not all vanish. It can be proved that in this case \(\lambda'\) is at most equal to \(\lambda\), and that there are \(\lambda'\) distinct integrals \(g_1'(x)\), \(g_2'(x)\), \(\ldots\), \(g_{\lambda'}'(x)\) satisfying the conditions
\[g_i'(x+\omega)=\varepsilon_1g_i'(x)+\gamma_i[g_1(x), g_2(x), \ldots, g_\lambda(x)]\quad (i=1, 2, 3, \ldots \lambda'),\]
\NFolio{FL83}{77}where \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{\lambda'}\) denote linearly independent homogeneous linear functions, with constant coefficients, of \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_\lambda(x)\).

If then \(\lambda+\lambda'=\mu_1\), we have the \(\mu_1\) integrals corresponding to the root \(\varepsilon_1\), namely
\[g_1'(x), g_2'(x), \ldots, g_{\lambda'}'(x), \gamma_1, \gamma_2, \ldots, \gamma_{\lambda'}\text{ and }\gamma_{\lambda'+1}, \gamma_{\lambda'+2}, \ldots, \gamma_\lambda,\]
the last \(\lambda-\lambda'\) being the \(\lambda-\lambda'\) other linear combinations of \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_\lambda(x)\) that have no linear relation either among themselves or with \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{\lambda'}\). We say that these \(\mu_1\) integrals form \(\lambda'\) partial groups of two elements
\[\begin{array}{lcll} \text{First} & \text{partial group} & g_1'(x) & \gamma_1 \\ \text{Second} & \text{»} & g_2'(x) & \gamma_2 \\ \hdotsfor{4} \\ \lambda'^{\text{ième}} & \text{»} & g_{\lambda'}'(x) & \gamma_{\lambda'} \end{array}\]
with the properties
\[g_i'(x+\omega)=\varepsilon_1g_i'(x)+\gamma_i(x),\quad \gamma_i(x+\omega)=\varepsilon_1\gamma_i(x),\]
and \(\lambda-\lambda'\) partial groups of one element
\[\gamma_{\lambda'+1}(x), \gamma_{\lambda'+2}(x), \ldots, \gamma_\lambda(x),\]
such that
\[\gamma(x+\omega)=\varepsilon_1\gamma(x).\]

If \(\lambda+\lambda'\neq\mu_1\), in the fundamental system \(g_1(x)\), \(g_2(x)\), \(\ldots\), \(g_\lambda(x)\), \(f_{\lambda+1}(x)\), \(\ldots\), \(f_m(x)\), let us replace \(\lambda+\lambda'\) elements by the \(\lambda\) functions \(\gamma(x)\) and the \(\lambda'\) functions \(g'(x)\), so that the new system \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_\lambda\), \(g_1'\), \(g_2'\), \(\ldots\), \(g_{\lambda'}'\), \(f_{\lambda+\lambda'+1}(x)\), \(\ldots\), \(f_m(x)\) is also fundamental, and form the determinant \(\Delta\) for this last system. It is of the form \((\varepsilon_1-\varepsilon)^{\lambda+\lambda'}\Delta''\), where \(\Delta''\) is a determinant of order \(m-(\lambda+\lambda')\), and we have
\[\Delta=(\varepsilon_1-\varepsilon)^{\lambda+\lambda'}\Delta''.\]
Thus \(\lambda+\lambda'\) is less than \(\mu_1\).

This being so, \(\varepsilon_1\) will be a root of the equation \(\Delta''=0\) repeated \(\mu_1-(\lambda+\lambda')\) times. Let \(\lambda''\) be the number for \(\Delta''\) analogous to the numbers \(\lambda\) and \(\lambda'\). It can be proved that \(\lambda''\) is at most equal to \(\lambda'\), and, if \(\lambda+\lambda'+\lambda''=\mu_1\), there are \(\mu_1\) integrals corresponding to the root \(\varepsilon_1\) and forming \(\lambda''\) partial groups of three elements, \NFolio{FL83}{78}\(\lambda'-\lambda''\) partial groups of two elements, and \(\lambda-\lambda'\) partial groups of one element.

If \(\lambda+\lambda'+\lambda''\neq\mu_1\), we find that it is less than \(\mu_1\), and we continue in the same way until we reach the number \(\lambda^{(\varkappa)}\) such that \(\lambda+\lambda'+\lambda''+\ldots+\lambda^{(\varkappa)}=\mu_1\).

In the sequence \(\lambda\), \(\lambda'\), \(\lambda''\), \(\ldots\), \(\lambda^{(\varkappa)}\), each number will be at most equal to the preceding one, and we will then have a group of \(\mu_1\) integrals corresponding to the root \(\varepsilon_1\), divided into \(\lambda\) partial groups as follows:
\[\begin{array}{cccc} \lambda^{(\varkappa)} & \text{partial groups of} & \varkappa+1 & \text{elements.} \\ \lambda^{(\varkappa-1)}-\lambda^{(\varkappa)} & \text{»} & \varkappa & \text{»} \\ \hdotsfor{4} \\ \lambda'-\lambda'' & \text{»} & 2 & \text{»} \\ \lambda-\lambda' & \text{»} & 1 & \text{»} \end{array}.\]
The \(\nu\) integrals \(G_1(x)\), \(G_2(x)\), \(\ldots\), \(G_\nu(x)\) that make up one of the partial groups of \(\nu\) elements satisfy the relations
\[\begin{array}{lll} G_1(x+\omega) & =\varepsilon_1G_1(x), & \\ G_2(x+\omega) & =G_1(x) & +\varepsilon_1G_2(x), \\ G_3(x+\omega) & =G_2(x) & +\varepsilon_1G_3(x), \\ \hdotsfor{3}, \\ G_\nu(x+\omega) & =G_{\nu-1}(x) & +\varepsilon_1G_\nu(x). \end{array}\]

The numbers \(\lambda\) are, moreover, well determined by the final statement of no. \textbf{2}, and are entirely independent of the fundamental system \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) chosen arbitrarily at the start.

\textbf{18.} Mr. Casorati has recently shown\Fn{\emph{Comptes rendus}, vol. XCII, n\textsuperscript{os}. 4 and 5.} how, by making Mr. Hamburger's procedure more precise, we can state the preceding conclusions in a simpler form, which Mr. Stickelberger reached by another route. We can link directly to the determinant \(\Delta\) both the number of partial groups and the number of elements in each of them. We need only make suitable use of Mr. Weierstrass's notion of elementary divisors.

Indeed, let \(l^{(i)}\) be the exponent of the highest power of \(\varepsilon_1-\varepsilon\) by \NFolio{FL83}{79}which all the minors of order \(i\) in the determinant \(\Delta\) are divisible, in which case \(l^{(\lambda)}=0\) and \(l=\mu_1\). We necessarily have
\[l>l'>l''\ldots>l^{(\lambda-1)},\]
and, if we set
\[l-l'=w,\quad l'-l''=w',\quad \ldots,\quad l^{(\lambda-2)}-l^{(\lambda-1)}=w^{(\lambda-2)},\quad l^{(\lambda-1)}=w^{(\lambda-1)},\]
the numbers \(w\), \(w'\), \(w''\), \(\ldots\), \(w^{(\lambda-1)}\) are all positive. Mr. Weierstrass calls the powers
\[(\varepsilon_1-\varepsilon)^{w}, (\varepsilon_1-\varepsilon)^{w'}, \ldots, (\varepsilon_1-\varepsilon)^{w^{(\lambda-1)}}\]
the \emph{elementary divisors} of the determinant \(\Delta\) for the factor \(\varepsilon_1-\varepsilon\); the last \(\lambda-i\) of them, when multiplied together, give \((\varepsilon_1-\varepsilon)^{l^{(i)}}\).

Now the determinants \(\Delta\) and \(\Delta_1\) of no. \textbf{2} have the same elementary divisors. Mr. Hamburger's proof itself\Fn{\emph{Journal de Crelle}, vol. 76, pp. 115, 116, and 117.}, concerning the properties common to these two determinants, shows this. With that established, Mr. Casorati shows that Mr. Hamburger's conclusion amounts to the following proposition:

\emph{Let \(\varepsilon_1\) be a root of multiplicity \(\mu_1\) of the fundamental equation \(\Delta=0\), and let}
\[(\varepsilon_1-\varepsilon)^{w},\quad (\varepsilon_1-\varepsilon)^{w'},\quad \ldots,\quad (\varepsilon_1-\varepsilon)^{w^{(\lambda-1)}}\]
\emph{be the sequence of elementary divisors of the determinant \(\Delta\) for the factor \(\varepsilon_1-\varepsilon\); the group of \(\mu_1\) integrals corresponding to the root \(\varepsilon_1\) gives rise to as many partial groups as there are divisors in the preceding sequence, and each partial group contains a number of elements equal to the exponent of its corresponding divisor.}

For example, if \(\lambda=1\), there is only one partial group of \(\mu_1\) elements. If \(\lambda=\mu_1\), there are \(\mu_1\) partial groups, each of one element.

\textbf{19.} Proceeding as Mr. Hamburger did in his analogous investigation\Fn{\emph{Journal de Crelle}, vol. 76, pp. 122 and 123.}, we can easily find the analytic form of the \(\nu\) single-valued integrals \NFolio{FL83}{80}\(G_1(x)\), \(G_2(x)\), \(\ldots\), \(G_\nu(x)\) that make up a partial group of \(\nu\) elements and satisfy the conditions
\[G_i(x+\omega)=G_{i-1}(x)+\varepsilon_1G_i(x)\quad (i=1, 2, 3, \ldots, \nu).\]

If \(g(x)\) denotes an expression of the form \(\mathcal{P}(x)\) of no. \textbf{11},
\[g(x)=\varpi_1(x)+x\varpi_2(x)+x^{2}\varpi_3(x)+\ldots+x^{\nu-1}\varpi_\nu(x),\]
of degree \(\nu-1\), with \(\varpi_\nu(x)\) not identically zero, we get the following expressions:
\[\begin{array}{ll} G_1(x) & =\varepsilon_1^{\nu-1}\delta^{\nu-1}g(x), \\ G_2(x) & =\varepsilon_1^{\nu-2}\delta^{\nu-2}g(x), \\ G_3(x) & =\varepsilon_1^{\nu-3}\delta^{\nu-3}g(x), \\ \hdotsfor{2}, \\ G_{\nu-1}(x) & =\varepsilon_1\delta g(x), \\ G_\nu(x) & =g(x), \end{array}\]
where \(\delta^{i}g(x)\) represents the difference of order \(i\) of \(g(x)\) for the increment \(\omega\) in \(x\), but with \(x\) replaced by \(x+\omega\) only outside the coefficients \(\varpi(x)\), which remain unchanged.

\textbf{20.} I will replace the partial group \(G_1(x)\), \(G_2(x)\), \(\ldots\), \(G_\nu(x)\) by an equivalent partial group whose analytic form is more convenient in applications, since each element will be derived from the last by simple differentiation.

Since the conditions
\[G_i(x+\omega)=G_{i-1}(x)+\varepsilon_1G_i(x)\]
satisfied by the functions \(G(x)\) are a special case of the conditions of no. \textbf{6},
\[F_i(x+\omega)=\varepsilon_{i1}F_1(x)+\varepsilon_{i2}F_2(x)+\ldots+\varepsilon_{i,i-1}F_{i-1}(x)+\varepsilon F_i(x),\]
satisfied by the \(\mu\) functions \(F(x)\), we can already see (no. \textbf{6}) that \(G_\nu(x)\) is of the form
\[G_\nu(x)=g(x)=\varpi_1(x)+x\varpi_2(x)+\ldots+x^{\nu-1}\varpi_\nu(x),\]
where the functions \(\varpi(x)\) are periodic functions of the second kind with the same multiplier \(\varepsilon_1\); moreover, the relation
\[\varphi_{ii}=\frac{\varepsilon_{i,i-1}\varepsilon_{i-1,i-2}\ldots\varepsilon_{32}\varepsilon_{21}}{(i-1)(i-2)\ldots 2\cdot 1\cdot (\omega\varepsilon)^{i-1}}\varphi_{11}\]
\NFolio{FL83}{81}of no. \textbf{6} shows that \(\varpi_\nu(x)\) is not identically zero, for here \(\varepsilon_{21}\), \(\varepsilon_{32}\), \(\ldots\), \(\varepsilon_{\nu,\nu-1}\) are equal to unity. In this way we recover the form of \(G_\nu(x)\) mentioned above.

But let us now reason about the partial group \(G(x)\) as we did in no. \textbf{14} about the group of the \(F(x)\). We see that the integral \(\frac{\partial^{j}G_\nu(x)}{\partial x^{j}}\), that is, the derivative taken by treating the coefficients \(\varpi(x)\) as constants, is a linear combination of \(G_1(x)\), \(G_2(x)\), \(\ldots\), \(G_{\nu-j}(x)\). On the other hand, \(\varpi_\nu(x)\) is not identically zero. So we can (no. \textbf{15}), without the whole system ceasing to be fundamental, replace the partial group \(G_1(x)\), \(G_2(x)\), \(\ldots\), \(G_\nu(x)\) by the partial group \(\frac{\partial^{\nu-1}G_\nu(x)}{\partial x^{\nu-1}}\), \(\frac{\partial^{\nu-2}G_\nu(x)}{\partial x^{\nu-2}}\), \(\ldots\), \(\frac{\partial G_\nu(x)}{\partial x}\), \(G_\nu(x)\).

It is this new partial group that I will specifically call a \emph{subgroup.} Its distinguishing feature is that all its elements are derived from the last by differentiation. If we replace \(x\) by \(x+\omega\) in an element of this subgroup, its new value will no longer be expressed in terms of that element and the preceding one alone, as it was for the \(G(x)\), but as a linear function of that element and all the preceding ones, by formulas that are easy to write down. To each of the partial groups found above there corresponds a subgroup, and conversely. The general form of a subgroup of \(\nu\) elements is
\[\begin{array}{rl} \frac{\partial^{\nu-1}g(x)}{\partial x^{\nu-1}} & =1\cdot 2\cdot 3\ldots(\nu-1)\varpi_\nu(x), \\ \frac{\partial^{\nu-2}g(x)}{\partial x^{\nu-2}} & =1\cdot 2\cdot 3\ldots(\nu-2)[\varpi_{\nu-1}(x)+(\nu-1)x\varpi_\nu(x)]. \\ \frac{\partial^{\nu-3}g(x)}{\partial x^{\nu-3}} & =1\cdot 2\cdot 3\ldots(\nu-3)\left[\varpi_{\nu-2}(x)+(\nu-2)x\varpi_{\nu-1}(x)+\frac{(\nu-1)(\nu-2)}{1\cdot 2}x^{2}\varpi_\nu(x)\right], \\ \hdotsfor{2}, \\ \frac{\partial g(x)}{\partial x} & =\varpi_2(x)+2x\varpi_3(x)+\ldots+(\nu-1)x^{\nu-2}\varpi_\nu(x), \\ g(x) & =\varpi_1(x)+x\varpi_2(x)+x^{2}\varpi_3(x)+\ldots+x^{\nu-1}\varpi_\nu(x), \end{array}\]
where the functions \(\varpi(x)\) are periodic functions of the second kind with the same multiplier, and the last, \(\varpi_\nu(x)\), is not identically zero.

I obtained the subgroups using the considerations of n\textsuperscript{os}. \textbf{14} and \textbf{15}, which are my own. But clearly we can deduce them from the \NFolio{FL83}{82}expressions found in no. \textbf{19} for the elements of a partial group. We need only observe that \(\delta^{i}g(x)\) is a linear combination of the derivatives \(\frac{\partial^{i}g(x)}{\partial x^{i}}\), \(\frac{\partial^{i+1}g(x)}{\partial x^{i+1}}\), \(\ldots\), \(\frac{\partial^{\nu-1}g(x)}{\partial x^{\nu-1}}\).

\textbf{21.} I will close this topic with a remark about an integral of the form
\[\psi_1(x)+x\psi_2(x)+x^{2}\psi_3(x)+\ldots+x^{i-1}\psi_i(x),\]
where the functions \(\psi(x)\) are periodic functions of the second kind with the same multiplier \(\varepsilon\).

This integral is necessarily (no. \textbf{12}) a linear combination of the elements of the subgroups corresponding to the root \(\varepsilon\) of the fundamental equation \(\Delta=0\). But I claim that \emph{it can contain at most those elements in which the highest exponent of \(x\) is less than \(i\), that is, the first \(i\) elements of each subgroup, such as}
\[\frac{\partial^{\nu-1}g(x)}{\partial x^{\nu-1}}, \frac{\partial^{\nu-2}g(x)}{\partial x^{\nu-2}}, \ldots, \frac{\partial^{\nu-i}g(x)}{\partial x^{\nu-i}}.\]

Indeed, if it contained any other elements, let
\[\begin{array}{l} \varpi_{11}(x)+x\varpi_{12}(x)+\ldots+x^{i-1+j}\varpi_{1,i+j}(x), \\ \varpi_{21}(x)+x\varpi_{22}(x)+\ldots+x^{i-1+j}\varpi_{2,i+j}(x), \\ \hdotsfor{1} \end{array}\]
be those among the latter in which the highest exponent of \(x\) is greatest. Equating coefficients would give
\[C_1\varpi_{1,i+j}(x)+C_2\varpi_{2,i+j}(x)+\ldots=0,\]
which is impossible, for none of the functions \(\varpi_{1,i+j}(x)\), \(\varpi_{2,i+j}(x)\), \(\ldots\) that conclude the elements of the subgroups is identically zero, and moreover these functions are linearly independent, since, apart from constant factors, they are elements of the subgroups.

\Head{\HeadMark{1-h171}{VII. — Conclusions}VII. --- Conclusions.}
\textbf{22.} We found (no. \textbf{4}) that:

\emph{The differential equation \(P(y)=0\) always admits at least one periodic function of the second kind as an integral.}

\NFolio{FL83}{83}We even found that:

\(P=0\) \emph{admits as linearly independent integrals at least as many periodic functions of the second kind as the fundamental equation has distinct roots, that is, as many as there are groups \(\Phi\).}

\emph{If, in particular, the fundamental equation has only simple roots, \(P=0\) admits \(m\) distinct periodic integrals of the second kind.}

It is easy to find exactly, in every case, the number of distinct integrals that are periodic of the second kind.

If I consider the \(m\) integrals making up all the subgroups corresponding to the various roots of the fundamental equation \(\Delta=0\), I observe that the first of each subgroup, and only those, are periodic functions of the second kind. We can therefore already conclude that \(P=0\) admits as distinct integrals at least as many periodic functions of the second kind as there are subgroups.

I claim now that \(P=0\) admits no more. Indeed, let \(\beta\) be the total number of subgroups, and let \(y_1\), \(y_2\), \(\ldots\), \(y_\beta\) be their first elements. An integral periodic of the second kind must (no. \textbf{21}) be a linear combination involving at most \(y_1\), \(y_2\), \(\ldots\), \(y_\beta\). Now from \(\beta\) quantities we can form no more than \(\beta\) distinct linear combinations; thus there are no more than \(\beta\) linearly independent periodic integrals.

Hence this proposition:

\emph{The equation \(P=0\) admits as distinct integrals exactly as many periodic functions of the second kind as there are subgroups.}

Suppose that the root \(\varepsilon_1\) of \(\Delta=0\) makes all the minors of \(\Delta\) vanish up to but not including order \(\lambda\); then \(\lambda\) subgroups correspond to this root (no. \textbf{17}). Hence this statement, equivalent to the preceding one:

\emph{Let \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) be the \(n\) distinct roots of the fundamental equation \(\Delta=0\); if \(\lambda_i\) denotes the least order at which the minors of \(\Delta\) do not all vanish for \(\varepsilon=\varepsilon_i\), the sum \(\lambda_1+\lambda_2+\ldots+\lambda_n\) is the exact number of linearly independent periodic functions of the second kind satisfying \(P=0\).}

\NFolio{FL83}{84}\textbf{23.} From this we deduce that:

\emph{For \(P=0\) to admit \(m\) periodic functions of the second kind as distinct integrals, it is necessary and sufficient that there be \(m\) subgroups.}

Or, again:

\emph{For \(P=0\) to admit \(m\) periodic functions of the second kind as distinct integrals, it is necessary and sufficient that each root of \(\Delta=0\) make all the minors of \(\Delta\) of order less than the multiplicity of that root vanish.}

The same propositions can be stated just as simply using Mr. Weierstrass's elementary divisors.

\textbf{24.} \emph{The multipliers of the periodic solutions are the roots of the fundamental equation.}

Since one or more of these roots may equal unity, there may be periodic solutions of the first kind.

If to each of the roots \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) of the fundamental equation there corresponds only one subgroup, that is, if the number of subgroups is equal to the number of groups \(\Phi\), or again (no. \textbf{17}), if \(\lambda_1=\lambda_2=\ldots=\lambda_n=1\), then the periodic solutions, of which there are \(n\), have distinct multipliers equal to \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\), respectively. Otherwise, several periodic solutions will have the same multiplier. The condition for them all to have the same multiplier would be that all the roots of the fundamental equation be equal to one another. In particular:

\emph{For \(P=0\) to admit \(m\) periodic functions of the first kind as distinct integrals, it is necessary and sufficient that all the entries of the determinant \(\Delta\) be zero for \(\varepsilon=1\).}

\textbf{25.} Since the equation \(P=0\) has \(\lambda_1+\lambda_2+\ldots+\lambda_n\) distinct periodic integrals of the second kind and no more, it admits \(m-(\lambda_1+\lambda_2+\ldots+\lambda_n)\) distinct nonperiodic integrals, and in every fundamental system of integrals there are at least that many. If we consider the fundamental system formed by the elements of all the subgroups, we see that \emph{the nonperiodic solutions in this system, \(m-(\lambda_1+\lambda_2+\ldots+\lambda_n)\) in number, take the form of polynomials in \(x\) with periodic functions} \NFolio{FL83}{85}\emph{of the second kind as coefficients. In each polynomial, the periodic coefficients have the same multiplier, which is, moreover, a root of the fundamental equation.}

\textbf{26.} Finally, let us observe that periodic functions of the second kind can be expressed in terms of functions of the first kind.

Indeed, let \(\mathcal{F}(x)\) be a single-valued function such that
\[\mathcal{F}(x+\omega)=\varepsilon\mathcal{F}(x).\]
Let us set \(\varepsilon=e^{\omega r}\) and take for \(r\) any value of \(\frac{\log\varepsilon}{\omega}\). The function \(e^{-rx}\mathcal{F}(x)\) obviously has period \(\omega\). If I denote it by \(\theta(x)\), we have
\[\mathcal{F}(x)=e^{rx}\theta(x),\]
and consequently:

\emph{A single-valued periodic function of the second kind, with period \(\omega\) and multiplier \(\varepsilon\), is of the form \(e^{rx}\theta(x)\), where \(r\) denotes any value of \(\frac{\log\varepsilon}{\omega}\) and \(\theta(x)\) is a single-valued periodic function of the first kind with period \(\omega\).}

For two periodic functions of the second kind with the same period and multiplier, the two quantities \(r\) will differ by either zero or a multiple of \(\frac{2\pi}{\omega}\sqrt{-1}\); if the multipliers are distinct, the difference of the quantities \(r\) will be neither zero nor a multiple of \(\frac{2\pi}{\omega}\sqrt{-1}\).

This gives the following consequences:

\emph{If the fundamental equation has only simple roots, the elements of the system \(S\) are of the form}
\[e^{r_i x}\theta^{(i)}(x)\quad (i=1, 2, 3, \ldots, m),\]
\emph{the differences between the quantities \(r_i\) being neither zero nor a multiple of \(\frac{2\pi}{\omega}\sqrt{-1}\).}

\emph{If the fundamental equation has multiple roots, the \(\mu\) elements of the system \(S\) making up the group \(\Phi\) corresponding to the root \(\varepsilon=e^{\omega r}\)} \NFolio{FL83}{86}\emph{of order \(\mu\) are of the form}
\[\begin{aligned} & e^{rx}\theta_{11}(x), \\ & e^{rx}[\theta_{21}(x)+x\theta_{22}(x)], \\ & e^{rx}[\theta_{31}(x)+x\theta_{32}(x)+x^2\theta_{33}(x)], \\ \hdotsfor{2}, \\ & e^{rx}[\theta_{\mu 1}(x)+x\theta_{\mu 2}(x)+x^2\theta_{\mu 3}(x)+\ldots+x^{\mu-1}\theta_{\mu\mu}(x)], \end{aligned}\]
\emph{the differences between the quantities \(r_1\), \(r_2\), \(\ldots\), \(r_n\) belonging to the different groups being neither zero nor a multiple of \(\frac{2\pi}{\omega}\sqrt{-1}\). Moreover, the periodic functions \(\theta(x)\) belonging to one group are linear combinations of those among them whose second index is unity, and in particular \(\theta_{11}(x)\), \(\theta_{22}(x)\), \(\ldots\), \(\theta_{\mu\mu}(x)\) differ from one another only by constant factors.}

\emph{The elements making up a subgroup of \(\nu\) elements derived from the group \(\Phi\) will be of the form}
\[\begin{aligned} & \frac{\partial^{\nu-1}g(x)}{\partial x^{\nu-1}} && =1\cdot 2\cdot 3\ldots(\nu-1)e^{rx}\theta_\nu(x), \\ & \frac{\partial^{\nu-2}g(x)}{\partial x^{\nu-2}} && =1\cdot 2\cdot 3\ldots(\nu-2)e^{rx}[\theta_{\nu-1}(x)+(\nu-1)x\theta_\nu(x)], \\ \hdotsfor{4}, \\ & \frac{\partial g(x)}{\partial x} && =e^{rx}[\theta_2(x)+2x\theta_3(x)+\ldots+(\nu-1)x^{\nu-2}\theta_\nu(x)], \\ & g(x) && =e^{rx}[\theta_1(x)+x\theta_2(x)+x^2\theta_3(x)+\ldots+x^{\nu-1}\theta_\nu(x)], \end{aligned}\]
\emph{where the periodic function \(\theta_\nu(x)\) is not identically zero.}

\Head{\HeadMark{1-h202}{VIII. — The Case Where P(y) = 0 Has Constant Coefficients}VIII. --- The Case Where \(P(y)=0\) Has Constant Coefficients.}
\textbf{27.} When the coefficients \(p_1\), \(p_2\), \(\ldots\), \(p_m\) of the proposed differential equation are constants, they can be regarded as periodic, with an arbitrary period. This makes it possible to recover, by the preceding considerations, the analytic form of the solutions, which is well known in this case. There are several ways to do this.

Let \(\omega\) be any quantity. Let us regard \(p_1\), \(p_2\), \(\ldots\), \(p_m\) as periodic, with period \(\omega\). I will confine myself to the case where \NFolio{FL83}{87}the fundamental equation \(\Delta=0\), relative to the period \(\omega\), has only simple roots \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\).

\(P=0\) then admits, as distinct integrals, \(m\) periodic functions of the second kind, with period \(\omega\) and respective multipliers \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_m\). Let \(F(x)\) denote one of them, so that
\[F(x+\omega)=\varepsilon F(x).\]
Since the constant coefficients \(p\) can also be regarded as having the arbitrary periods \(\omega'\), \(\omega''\), \(\ldots\), the functions \(F(x+\omega')\), \(F(x+\omega'')\), \(\ldots\) are also integrals. Now we have
\[F(x+\omega'+\omega)=\varepsilon F(x+\omega'),\quad F(x+\omega''+\omega)=\varepsilon F(x+\omega''),\quad \ldots..\]
These integrals therefore acquire the same multiplier \(\varepsilon\) as \(F(x)\) when \(x\) is replaced by \(x+\omega\). Hence (no. \textbf{12}) the equalities
\[F(x+\omega')=\varepsilon' F(x),\quad F(x+\omega'')=\varepsilon'' F(x),\quad \ldots,\]
where \(\varepsilon'\), \(\varepsilon''\), \(\ldots\) are constants; consequently, the function \(F(x)\) is periodic of the second kind with an arbitrary period. It is therefore of the form
\[F(x)=Ce^{\rho x},\]
with \(C\) and \(\rho\) constants. Since
\[F(x+\omega)=\varepsilon F(x),\]
we have
\[e^{\omega\rho}=\varepsilon,\]
that is, \(\rho\) is one of the values of \(\frac{\log\varepsilon}{\omega}\).

So if the equation \(\Delta=0\) has only simple roots, \(P=0\) admits \(m\) distinct integrals of the form
\[e^{\rho_1 x}, e^{\rho_2 x}, \ldots, e^{\rho_m x},\]
and the pairwise differences of the quantities \(\rho\) can be neither zero nor a multiple of \(\frac{2\pi}{\omega}\sqrt{-1}\).

The periodic functions denoted by \(\theta(x)\) in no. \textbf{26} are here of the form \(Ce^{\frac{2k\pi x}{\omega}\sqrt{-1}}\).

\NFolio{FL83}{88}We know that the quantities \(\rho\) are the roots of the algebraic equation
\[\rho^m+p_1\rho^{m-1}+\ldots+p_{m-1}\rho+p_m=0,\]
which is usually called the characteristic equation. We see, then, that the roots of the characteristic equation are the logarithms, divided by \(\omega\), of the roots of the fundamental equation relative to the period \(\omega\).

In the case under consideration, where \(\Delta=0\) has only simple roots, the characteristic equation also has distinct roots. But the latter equation may have only simple roots while \(\Delta=0\) has multiple roots. This happens when some of the pairwise differences of the roots of the characteristic equation are integer multiples of \(\frac{2\pi}{\omega}\sqrt{-1}\).

In this work I have considered a homogeneous linear differential equation, \(P=0\), with single-valued coefficients and admitting a period \(\omega\), the general integral being assumed single-valued. I have found the analytic form of the solutions. Since equations with constant coefficients fall under the type \(P=0\), we can recover in this way the known expressions for their integrals. Lamé's equation, which M. Hermite's profound investigations have illuminated, and, more generally, the important class of equations with doubly periodic coefficients recently studied by M. Picard, also fall under the type \(P=0\) and make up the intermediate case between coefficients with a single period and constant coefficients. These equations therefore have a fundamental system of integrals such as \(S\), and finding the form of their solutions comes down to finding the more particular form taken by the periodic functions denoted by \(\theta(x)\) when the coefficients \(p\) admit a second period \(\omega'\). Stated in these terms, the problem has an easy solution, which I intend to present later.

\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. Doubly periodic coefficients (1884)}
\Source{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (3) 1 (1884), pp.~181--238}
\PaperTitle{\NFolio{FL84a}{181}On Linear Differential Equations with Doubly Periodic Coefficients,}
\Center{\Name{By} M. G. FLOQUET,}
\Center{PROFESSOR AT THE FACULTY OF SCIENCE IN NANCY.}
In an earlier work\Fn{\emph{Annales de l'École Normale supérieure} (February and March 1883).}, I considered a homogeneous linear differential equation of order \(m\), with single-valued coefficients, whose general integral was assumed single-valued. I took the coefficients to be singly periodic, all with the same period \(\omega\), and established that this periodicity entails the existence of \(m\) distinct integrals of the form
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+x^2\varphi_2(x)+\ldots+x^i\varphi_i(x),\]
where \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\) denote singly periodic functions of the second kind, with the same multiplier and with period \(\omega\). The expressions \(\mathcal{P}(x)\) generally reduce to their first term, so that in general there are \(m\) distinct integrals that are singly periodic of the second kind. Moreover, there is always a solution of this kind.

The natural next step is to examine the more special case of doubly periodic coefficients. It was M. Hermite's fine work on Lamé's equation that suggested studying this important case, and the integration of that equation and of certain particular equations, together with the investigations of M. Picard\Fn{\emph{Journal de Crelle}, vol. 90.} and Mr. Mittag-Leffler \NFolio{FL84a}{182}on equations of arbitrary order, have shown how interesting the properties of the integrals are in this case.

Here I set out, \emph{given that the coefficients of the equation under consideration admit two distinct periods \(\omega\) and \(\omega'\), to find how this double periodicity shows itself in the form of the integrals.}

I have answered the question by proving that there are \(m\) distinct integrals in the form of polynomials in the two variables \(x\) and \(Z(x)\), the coefficients of each polynomial being doubly periodic functions of the second kind with the same multipliers for the periods \(\omega\) and \(\omega'\); \(Z(x)\) denotes a single-valued function that increases by constant quantities when \(x\) is replaced by \(x+\omega\) or by \(x+\omega'\),
\[Z(x+\omega)=Z(x)+q,\quad Z(x+\omega')=Z(x)+q'\]
and for which \(\omega q'-q\omega'\) is not zero. If the coefficient of \(\sqrt{-1}\) in the ratio \(\frac{\omega'}{\omega}\) is positive, we take
\[Z(x)=\mathcal{D}\log\theta(x)=\frac{\theta'(x)}{\theta(x)},\]
where \(\theta(x)\) is one of the four \(\theta\) functions, in which case we have
\[q=0,\quad q'=-\frac{2\pi\sqrt{-1}}{\omega},\quad \omega q'-q\omega'=-2\pi\sqrt{-1}.\]
If, on the other hand, the coefficient of \(\sqrt{-1}\) is negative, we take
\[Z(x)=\mathcal{D}\log\vartheta(x)=\frac{\vartheta'(x)}{\vartheta(x)},\]
where \(\vartheta(x)\) is one of the \(\vartheta\) functions, and we have
\[q=\frac{2\pi\sqrt{-1}}{\omega'},\quad q'=0,\quad \omega q'-q\omega'=-2\pi\sqrt{-1}.\]

Our polynomials in \(x\) and \(Z(x)\) generally reduce to their term independent of these variables, so that in general there is a fundamental system of integrals that are doubly periodic of the second kind. This is M. Picard's beautiful theorem. I also prove that for this to hold it is necessary and sufficient that two algebraic equations, called fundamental equations, have \NFolio{FL84a}{183}distinct roots, or at least that their multiple roots meet certain definite conditions. There is always a solution of the second kind, and I study how many distinct ones there are in an arbitrary case.

Since the doubly periodic functions of either the first or the second kind that will appear in this work always have periods \(\omega\) and \(\omega'\), I will not specify these two periods each time.

For brevity, I will write s. p. d. s. e. and d. p. d. s. e. instead of singly periodic of the second kind and doubly periodic of the second kind. I will likewise write s. p. d. p. e. and d. p. d. p. e. for functions of the first kind.

I will continue to use the notation \(\mathcal{P}(x)\) for an expression of the form
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^i\varphi_i(x),\]
where \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\) are s. p. d. s. e. functions with the same multiplier and with period \(\omega\). I will then say that the expression is of the form \(\mathcal{P}(x)\), with that multiplier and degree \(i\).

Similarly, I will denote by \(\mathcal{P}'(x)\) an expression such as
\[\mathcal{P}'(x)=\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\]
where \(\varphi_0'(x)\), \(\varphi_1'(x)\), \(\ldots\), \(\varphi_{i'}'(x)\) are s. p. d. s. e., with the same multiplier and with period \(\omega'\).

\Head{\HeadMark{2-h222}{I. — Fundamental Equations}I. --- Fundamental Equations.}
\textbf{1.} Consider the homogeneous linear differential equation
\[P(y)=\frac{d^m y}{dx^m}+p_1\frac{d^{m-1}y}{dx^{m-1}}+p_2\frac{d^{m-2}y}{dx^{m-2}}+\ldots+p_m y=0\]
with single-valued, doubly periodic coefficients of periods \(\omega\) and \(\omega'\), whose general integral is assumed single-valued.

Let us set aside the period \(\omega'\) for the moment and regard the coefficients as periodic, with period \(\omega\).

The integration then depends on a certain algebraic equation \(\Delta=0\), \NFolio{FL84a}{184}which I have called the \emph{fundamental equation relative to the period \(\omega\)}, and whose left-hand side is a determinant
\[\Delta=\begin{vmatrix} A_{11}-\varepsilon & A_{12} & \ldots & A_{1m} \\ A_{21} & A_{22}-\varepsilon & \ldots & A_{2m} \\ \hdotsfor{4} \\ A_{m1} & A_{m2} & \ldots & A_{mm}-\varepsilon \end{vmatrix}\]
of degree \(m\) in the unknown \(\varepsilon\)\Fn{\emph{Annales de l'École Normale supérieure}, p. 49; 1883.}.

Each root \(\varepsilon_i\) of \(\Delta=0\) has, so to speak, two characteristics: its multiplicity \(\mu_i\) and the order \(\lambda_i\) from which onward the minors of \(\Delta\) are no longer all zero at \(\varepsilon=\varepsilon_i\), in which case we have \(\lambda_i\leq\mu_i\)\Fn{\emph{Ibid.}, p. 76.}. The first, \(\mu_i\), gives the maximum number of distinct integrals of the form \(\mathcal{P}(x)\) with multiplier \(\varepsilon_i\)\Fn{\emph{Ibid.}, p. 70.}, and the second, \(\lambda_i\), gives the maximum number of distinct integrals that are s. p. d. s. e., with period \(\omega\) and multiplier \(\varepsilon_i\)\Fn{\emph{Ibid.}, p. 83.}.

The \(\mu_i\) distinct integrals \(\mathcal{P}(x)\) with multiplier \(\varepsilon_i\) come from the \emph{group}\Fn{\emph{Ibid.}, p. 52.} of integrals corresponding to the root \(\varepsilon_i\), and the number of \emph{subgroups}\Fn{\emph{Ibid.}, p. 75.} generated by this group is equal to \(\lambda_i\).

If \(n\) is the number of distinct roots \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) of \(\Delta=0\), there are thus \(n\) groups corresponding to the various roots, and together they comprise \(\mu_1+\mu_2+\ldots+\mu_n\) elements, that is, \(m\) elements, forming a fundamental system. As for the total number of subgroups, it is equal to \(\lambda_1+\lambda_2+\ldots+\lambda_n\), and I will set
\[\lambda_1+\lambda_2+\ldots+\lambda_n=\nu,\]
so that \(\nu\) is the maximum number of distinct integrals that are s. p. d. s. e., with period \(\omega\): \(P=0\) admits \(\nu\) of them, and no more. I will write \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\) for \(\nu\) distinct integrals of this kind.

Every integral of the form \(\mathcal{P}(x)\) has as its multiplier a root \NFolio{FL84a}{185}of \(\Delta=0\), and if \(\varepsilon_i\) is that root, the integral is a linear combination of the elements of the group corresponding to \(\varepsilon_i\). I even proved\Fn{\emph{Annales de l'École Normale supérieure}, p. 82; 1883.} that if this integral of the form \(\mathcal{P}(x)\) is of degree \(i\), it can be formed by combining only certain elements of the various subgroups corresponding to \(\varepsilon_i\), namely, those of degree equal to or less than \(i\). In particular, an s. p. d. s. e. solution with period \(\omega\) is a linear combination of those among the functions \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\) that have its multiplier.

Finally, the necessary and sufficient condition for there to be \(m\) distinct integrals that are s. p. d. s. e., with period \(\omega\), is that \(\nu=m\), or
\[\lambda_1+\lambda_2+\ldots+\lambda_n=\mu_1+\mu_2+\ldots+\mu_n.\]
This is equivalent to
\[\lambda_1=\mu_1,\quad \lambda_2=\mu_2,\quad \ldots,\quad \lambda_n=\mu_n,\]
since \(\lambda_i\leq\mu_i\). In other words, each root must make all the minors of \(\Delta\) vanish up to, but not including, the order given by its multiplicity. This condition is automatically met when \(\Delta=0\) has only simple roots.

\textbf{2.} If we now set aside the period \(\omega\) and consider only the period \(\omega'\) of the coefficients \(p_1\), \(p_2\), \(\ldots\), \(p_m\), we will have properties analogous in every respect to the preceding ones. We will get a fundamental system of solutions of the form \(\mathcal{P}'(x)\), which divides into groups and subgroups and is linked to a certain algebraic equation
\[\Delta'=\begin{vmatrix} A_{11}'-\varepsilon' & A_{12}' & \ldots & A_{1m}' \\ A_{21}' & A_{22}'-\varepsilon' & \ldots & A_{2m}' \\ \hdotsfor{4} \\ A_{m1}' & A_{m2}' & \ldots & A_{mm}'-\varepsilon' \end{vmatrix}=0,\]
which, like \(\Delta=0\), has neither zero nor infinite roots and will be called the \emph{fundamental equation relative to the period \(\omega'\)}.

I will write \(n'\) for the number of distinct roots of \(\Delta'=0\), \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_{n'}'\) for those roots, \(\mu_1'\), \(\mu_2'\), \(\ldots\), \(\mu_{n'}'\) for their multiplicities \NFolio{FL84a}{186}in that order, and \(\lambda_1'\), \(\lambda_2'\), \(\ldots\), \(\lambda_{n'}'\) for the orders from which onward the minors of \(\Delta'\) are no longer all zero when \(\varepsilon'\) is replaced in turn by \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_{n'}'\).

If I set
\[\lambda_1'+\lambda_2'+\ldots+\lambda_{n'}'=\nu',\]
\(P=0\) then admits \(\nu'\) distinct s. p. d. s. e. integrals with period \(\omega'\), and admits no more. I will write \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_{\nu'}'(x)\) for \(\nu'\) distinct integrals of this kind. To express that there are \(m\) of them, we write
\[\lambda_1'=\mu_1',\quad \lambda_2'=\mu_2',\quad \ldots,\quad \lambda_{n'}'=\mu_{n'}'.\]

\Head{\HeadMark{2-h234}{II. — On the Number of Distinct Integrals That Are Doubly Periodic of the Second Kind}II. --- On the Number of Distinct Integrals That Are Doubly Periodic of the Second Kind.}
\textbf{3.} Taking the two periods \(\omega\) and \(\omega'\) together now, I consider the integrals denoted in no. \textbf{1} by \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\), and those denoted in no. \textbf{2} by \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_{\nu'}'(x)\).

Since the coefficients of \(P=0\) have period \(\omega'\), the functions \(S_1(x+\omega')\), \(S_2(x+\omega')\), \(\ldots\), \(S_\nu(x+\omega')\) are also solutions. Moreover, replacing \(x\) by \(x+\omega'\) in the identity
\[S_i(x+\omega)=\varepsilon_i S_i(x)\]
gives
\[S_i(x+\omega'+\omega)=\varepsilon_i S_i(x+\omega'),\]
so these solutions are s. p. d s. e., with the same period \(\omega\) as \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\) and, in the same order, the same multipliers.

Likewise, the functions \(S_1'(x+\omega)\), \(S_2'(x+\omega)\), \(\ldots\), \(S_{\nu'}'(x+\omega)\) are s. p. d. s. e. integrals, with period \(\omega'\) and the same multipliers, in the same order, as \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_{\nu'}'(x)\).

This observation and a proposition recalled above give the following theorem:

\emph{If, among the integrals \(S(x)\) or among the integrals \(S'(x)\), a function is the only one with its multiplier, it is doubly periodic of the second kind.}

Indeed, \(S_i(x+\omega')\), for example, is an integral with the same period \NFolio{FL84a}{187}\(\omega\) and the same multiplier \(\varepsilon_i\) as \(S_i(x)\), so it can be formed by linearly combining \(S_i(x)\) and all the other functions \(S(x)\) with multiplier \(\varepsilon_i\). Thus if \(S_i(x)\) is the only one with this multiplier, we have
\[S_i(x+\omega')=\varepsilon_i' S_i(x),\]
where \(\varepsilon_i'\) is a constant; that is, \(S_i(x)\) also admits \(\omega'\) as a period of the second kind.

Suppose one of the two fundamental equations, \(\Delta=0\) for example, has no multiple roots; we then have\Fn{\emph{Annales de l'École Normale supérieure}, p. 52; 1883.}
\[\nu=n=m.\]
In other words, there are \(m\) integrals \(S(x)\), and each is the only one with its multiplier. Hence this proposition, a consequence of the preceding theorem:

\emph{If one of the two fundamental equations has only simple roots, the equation \(P=0\) admits, as distinct integrals, \(m\) doubly periodic functions of the second kind.}

Since, \emph{in general}, one of the fundamental equations will have all its roots distinct, we can say that:

\emph{In general, the equation \(P=0\) admits, as distinct integrals, \(m\) doubly periodic functions of the second kind.}

This is M. Picard's theorem.

\textbf{4.} It is clear that \(P=0\) does not always admit these \(m\) solutions. Obviously, the number of distinct integrals that are d. p. d. s. e. cannot exceed the number of s. p. d. s. e. integrals for either period. In other words:

\emph{The maximum number \(N\) of distinct doubly periodic functions of the second kind that satisfy the equation \(P=0\) cannot exceed either of the two numbers \(\nu\) and \(\nu'\).}

The smaller of these two numbers is thus an upper bound on the \NFolio{FL84a}{188}number \(N\). Since this bound can be less than \(m\), so can the number \(N\).

If, for example, one of the two fundamental equations has only one root, of multiplicity \(m\), which does not make all the first-order minors vanish, \(P=0\) will not have two distinct d. p. d. s. e. integrals.

\textbf{5.} But we will see that \(P=0\) always admits at least one solution of this kind, and we will find a lower bound on the number \(N\).

To do this, I note that the theorem in no. \textbf{3} can be extended as follows:

\emph{If, among the integrals \(S(x)\) or among the integrals \(S'(x)\), several functions have the same multiplier, there is at least one linear combination of these functions that is doubly periodic of the second kind.}

Indeed, suppose \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\) have the same multiplier. The functions \(S_1(x+\omega')\), \(S_2(x+\omega')\), \(\ldots\), \(S_\lambda(x+\omega')\) are then solutions (no. \textbf{3}) with this same multiplier for the period \(\omega\). It follows (no. \textbf{1}) that these solutions are \(\lambda\) linear combinations of the integrals \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\), for we are assuming that these are the only integrals with the multiplier in question. Moreover, the determinant of the \(\lambda^2\) constant coefficients is not zero. Now I proved\Fn{\emph{Annales de l'École Normale supérieure}, p. 55; 1883.} that under these conditions there is always at least one linear combination of \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\) that is s. p. d. s. e., with period \(\omega'\). Such a combination obviously has \(\omega\) as a period of the second kind, since for that period the multipliers of \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\) are equal; it is therefore a d. p. d. s. e. integral.

From this theorem and the theorem in no. \textbf{3}, I conclude that:

\emph{The equation \(P=0\) always admits, as an integral, a doubly periodic function of the second kind.}

This is the proposition first established by Messrs. Picard\Fn{\emph{Comptes rendus des séances de l'Académie des Sciences}, February 16, 1880.} and Mittag-Leffler\Fn{\emph{Ibid.}}.

\NFolio{FL84a}{189}By the same two theorems, to each multiplier of the functions \(S(x)\), for example, there corresponds at least one d. p. d. s. e. integral. So there are at least as many integrals of this kind as there are multipliers, that is, at least \(n\). They are also distinct, for a homogeneous linear relation between them would give one between the functions \(S(x)\). Consequently:

\emph{The equation \(P=0\) admits as linearly independent integrals at least as many doubly periodic functions of the second kind as either fundamental equation has distinct roots.}

We thus have a lower bound on the number \(N\). This number is at least as large as the greater of the two integers \(n\) and \(n'\), and in any case is at least one.

\textbf{6.} We found (no. \textbf{3}) that if one of the fundamental equations has only simple roots, \(P=0\) admits, as distinct integrals, \(m\) d. p. d. s. e. functions. We concluded that \(P=0\) is \emph{generally} in this case, in the sense that \emph{generally} one of the fundamental equations will have all its roots distinct. But it is important to say precisely under what circumstances \(P=0\) will meet these conditions, which can happen, as we will see, when \(n\) and \(n'\) both differ from \(m\).

First observe that if \(N\) equals \(m\), so do \(\nu\) and \(\nu'\), by the inequality
\[N\leq\nu\text{ and }\nu'\]
established in no. \textbf{4}, since the numbers \(\nu\) and \(\nu'\) cannot exceed \(m\).

Conversely, if \(\nu\) and \(\nu'\) are equal to \(m\), then so is \(N\).

Indeed, if \(\nu\) equals \(m\), the \(m\) integrals \(S(x)\) form a fundamental system.

Let \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\mu(x)\) be all those with a certain multiplier. We have seen that \(S_1(x+\omega')\), \(S_2(x+\omega')\), \(\ldots\), \(S_\mu(x+\omega')\) are then \(\mu\) distinct linear combinations of the solutions \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\mu(x)\). Now I proved\Fn{\emph{Annales de l'École Normale supérieure}, p. 52; 1883.} that in this case we can always combine these \(\mu\) solutions linearly so as to get \NFolio{FL84a}{190}\(\mu\) distinct functions \(D(x)\), either of the form \(\varphi_0'(x)\) or of the form
\[\varphi_0'(x)+x\varphi_1'(x)+x^2\varphi_2'(x)+\ldots+x^i\varphi_i'(x),\]
the \(\varphi'(x)\) being s. p. d. s. e., with period \(\omega'\). So suppose we have constructed these \(\mu\) integrals \(D(x)\).

They obviously have \(\omega\) as a period of the second kind; but they also admit \(\omega'\) as a period of the second kind, that is, they are all of the first form, the form \(\varphi_0'(x)\). For since \(\nu'\) equals \(m\), the solutions \(S'(x)\) form a fundamental system. The \(\mu\) functions \(D(x)\) are thus linear combinations of these solutions. Now this requires, among other things, that none of them contain \(x\) explicitly. They are all, then, of the form \(\varphi_0'(x)\).

We thus have \(\mu\) d. p. d. s. e. functions \(D(x)\), which are distinct linear combinations of the \(\mu\) elements \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\mu(x)\) and can therefore take the place of those \(\mu\) elements in the fundamental system \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_m(x)\).

Once we have made this substitution, let us consider the integrals \(S(x)\) with another multiplier and proceed in the same way, then do the same for all the multipliers in turn. We see that in the end we will have replaced the fundamental system of the \(S(x)\) by one made up solely of d. p. d. s. e. functions.

Consequently, if we have \(\nu=\nu'=m\), there are \(m\) distinct functions of this kind that satisfy \(P=0\).

The necessary and sufficient conditions for \(N\) to equal \(m\) are therefore
\[\nu=\nu'=m,\]
which, as we know (n\textsuperscript{os}. \textbf{1} and \textbf{2}), are equivalent to the \(n+n'\) equalities
\[\begin{aligned} & \lambda_1=\mu_1, && \lambda_2=\mu_2, && \ldots, && \lambda_n=\mu_n, \\ & \lambda_1'=\mu_1', && \lambda_2'=\mu_2', && \ldots, && \lambda_{n'}'=\mu_{n'}'. \end{aligned}\]

Hence this proposition:

\emph{For \(P=0\) to admit, as distinct integrals, \(m\) doubly periodic functions of the second kind, it is necessary and sufficient that every root of each fundamental equation make all the minors of the left-hand} \NFolio{FL84a}{191}\emph{side vanish up to, but not including, the order given by its multiplicity.}

Note that when one of the fundamental equations, \(\Delta=0\) for example, has only simple roots, in which case \(\nu=m\), the number \(\nu'\) will also equal \(m\), since then \(N=m\). In other words, the condition that the minors vanish will necessarily be met for the other fundamental equation.

\textbf{7.} We may ask what happens when only one of the two numbers \(\nu\) and \(\nu'\) equals \(m\). It is easy to see that \(N\) then equals the other.

Set, then, \(\nu'=m\), and repeat the proof of the preceding converse, assuming this time that \(\nu\neq m\). We will see that we can combine the \(\lambda\) integrals \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\) with the same multiplier linearly so as to get \(\lambda\) d. p. d. s. e. functions. These \(\lambda\) functions are distinct and can therefore replace \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\lambda(x)\) in the sequence \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\). By making the analogous substitution for each multiplier, we will end up with \(\nu\) distinct d. p. d. s. e. integrals. Since \(N\) cannot exceed \(\nu\), we therefore have \(N=\nu\).

Hence this theorem:

\emph{When one of the numbers \(\nu\) and \(\nu'\) equals \(m\), \(N\) equals the other.}

This theorem, and the converse in no. \textbf{6}, which is a special case of it, can also be established just as easily as follows:

Since \(\nu'\) equals \(m\), the integrals \(S'(x)\) form a fundamental system. By expressing \(S_1'(x+\omega)\), \(S_2'(x+\omega)\), \(\ldots\), \(S_m'(x+\omega)\) as linear combinations of \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_m'(x)\), we then derive the fundamental equation \(\Delta=0\). Since \(S_i'(x+\omega)\) is formed by combining only those functions \(S'(x)\) with the same multiplier, we will see that the determinant \(\Delta\) takes a particular form, as the product of several determinants. In this form the number \(\nu\) for the whole determinant \(\Delta\) is the sum of the corresponding numbers for its factors. We readily conclude that \(N\) equals \(\nu\).

\NFolio{FL84a}{192}\textbf{8.} Now let the numbers \(\nu\) and \(\nu'\) be arbitrary. Given the integrals \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\), for example, I propose to calculate the d. p. d. s. e. solutions and consequently the number \(N\) as well.

As always, let \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) be the \(n\) distinct multipliers of the functions \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\). A d. p. d. s. e. integral admits\Fn{\emph{Annales de l'École Normale supérieure}, p. 50; 1883.} one of these multipliers for the period \(\omega\). To get all these integrals, it will therefore suffice to construct in turn all those that, for the period \(\omega\), have multiplier \(\varepsilon_1\), then those with multiplier \(\varepsilon_2\), and so on.

Let us look for those with multiplier \(\varepsilon_1\).

Let \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_{\lambda_1}(x)\) be all the functions \(S(x)\) with multiplier \(\varepsilon_1\). Every linear combination of these \(\lambda_1\) functions has the same property. Thus if I construct those combinations that have \(\omega'\) as a period of the second kind, I will get d. p. d. s. e. integrals with the common multiplier \(\varepsilon_1\) for \(\omega\). Moreover, all the integrals we are looking for will be found this way, for we know (no. \textbf{1}) that an integral that admits \(\omega\) as a period of the second kind and has multiplier \(\varepsilon_1\) is a linear combination of \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_{\lambda_1}(x)\).

The question thus comes down to this problem: ``Find the expressions
\[C_1 S_1(x)+C_2 S_2(x)+\ldots+C_{\lambda_1}S_{\lambda_1}(x)\]
that admit \(\omega'\) as a period of the second kind, where \(C_1\), \(C_2\), \(\ldots\), \(C_{\lambda_1}\) are constants.''

Now, once we note that \(S_1(x+\omega')\), \(S_2(x+\omega')\), \(\ldots\), \(S_{\lambda_1}(x+\omega')\) are linear combinations of \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_{\lambda_1}(x)\), we know how to solve the preceding problem. Indeed, let
\[\begin{aligned} S_1(x+\omega') & =L_{11}S_1(x)+\ldots+L_{1\lambda_1}S_{\lambda_1}(x), \\ S_2(x+\omega') & =L_{21}S_1(x)+\ldots+L_{2\lambda_1}S_{\lambda_1}(x), \\ \hdotsfor{2}, \\ S_{\lambda_1}(x+\omega') & =L_{\lambda_1 1}S_1(x)+\ldots+L_{\lambda_1\lambda_1}S_{\lambda_1}(x) \end{aligned}\]
\NFolio{FL84a}{193}be the distinct linear relations. We form the equation
\[\begin{vmatrix} L_{11}-\varepsilon & \ldots & L_{1\lambda_1} \\ L_{21} & \ldots & L_{2\lambda_1} \\ \hdotsfor{3} \\ L_{\lambda_1 1} & \ldots & L_{\lambda_1\lambda_1}-\varepsilon \end{vmatrix}=0.\]
If its various roots make the minors vanish up to the respective orders \(\lambda_{11}\), \(\lambda_{12}\), \(\ldots\), \(\lambda_{1n_1}\), and if we set
\[\lambda_{11}+\lambda_{12}+\ldots+\lambda_{1n_1}=\nu_1,\]
we will find \(\nu_1\) distinct expressions \(C_1 S_1(x)+\ldots+C_{\lambda_1}S_{\lambda_1}(x)\) admitting \(\omega'\) as a period of the second kind, that is, \(\nu_1\) d. p. d. s. e. integrals.

Proceeding in this way for all the multipliers \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\), we will get, in turn, all the d. p. d. s. e. solutions that admit these multipliers for the period \(\omega\), that is, all the d. p. d. s. e. functions that satisfy \(P=0\).

Note also that if we form distinct functions for each multiplier, all the integrals thus found for the various multipliers will themselves be distinct. We will therefore get the greatest possible number of them by taking the maximum number each time. Now for \(\varepsilon_1\) this maximum was \(\nu_1\); so if I write \(\nu_2\), \(\nu_3\), \(\ldots\), \(\nu_n\) for the analogous numbers for \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\), \(\varepsilon_n\), we see that
\[N=\nu_1+\nu_2+\ldots+\nu_n;\]
in other words:

\emph{The equation \(P=0\) admits, as distinct integrals, \(\nu_1+\nu_2+\ldots+\nu_n\) doubly periodic functions of the second kind, and admits no more.}

\textbf{9.} It is easy to find other representations of the number \(N\). First I will establish a lemma.

A d. p. d. s. e. integral that has a certain multiplier for the period \(\omega\) is a combination of those functions \(S(x)\) with that multiplier. Likewise, the integral under consideration \NFolio{FL84a}{194}is a linear combination of the functions \(S'(x)\) with its multiplier for the period \(\omega'\).

It follows that a sum of d. p. d. s. e. integrals can be written in the form
\[C_1 S_1(x)+C_2 S_2(x)+\ldots+C_\nu S_\nu(x)\]
and also in the form
\[C_1'S_1'(x)+C_2'S_2'(x)+\ldots+C_{\nu'}'S_{\nu'}'(x),\]
where the \(C\)'s denote constants.

I claim that, conversely, every expression that can be written in both forms is a sum of d. p. d. s. e. integrals.

Indeed, let \(y\) be such an expression. In the linear combination of \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\) that by hypothesis represents \(y\), let us group the terms with the same multiplier and denote by \(s_i(x)\) the sum of the terms with multiplier \(\varepsilon_i\). Likewise, let \(s_i'(x)\) be the sum of the terms with multiplier \(\varepsilon_i'\) in the linear combination of \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_{\nu'}'(x)\) that expresses \(y\). We will have
\[y=s_1(x)+s_2(x)+\ldots+s_n(x)=s_1'(x)+s_2'(x)+\ldots+s_{n'}'(x),\]
where the functions \(s(x)\) and \(s'(x)\) are such that
\[s_i(x+\omega)=\varepsilon_i s_i(x),\quad s_i'(x+\omega')=\varepsilon_i's_i'(x).\]

In the identity
\[s_1(x)+s_2(x)+\ldots+s_n(x)=s_1'(x)+s_2'(x)+\ldots+s_{n'}'(x)\]
replace \(x\) in turn by \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+(n-1)\omega\). We will have \(n\) equations from which we can find \(s_1(x)\), \(s_2(x)\), \(\ldots\), \(s_n(x)\), since the determinant is the product of the differences of the \(n\) distinct quantities \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\), and is therefore not zero. I thus get
\[\begin{aligned} s_i(x)= & L_1 s_1'(x)+L_2 s_1'(x+\omega)+\ldots+L_n s_1'[x+(n-1)\omega] \\ & +L_1 s_2'(x)+L_2 s_2'(x+\omega)+\ldots+L_n s_2'[x+(n-1)\omega] \\ & +\ldots \\ & +L_1 s_{n'}'(x)+L_2 s_{n'}'(x+\omega)+\ldots+L_n s_{n'}'[x+(n-1)\omega], \end{aligned}\]
that is,
\[s_i(x)=\sigma_1(x)+\sigma_2(x)+\ldots+\sigma_{n'}(x),\]
\NFolio{FL84a}{195}the functions \(\sigma(x)\) being solutions, and solutions such that
\[\sigma_j(x+\omega')=\varepsilon_j'\sigma_j(x).\]
Indeed, each line \(L_1 s_j'(x)+L_2 s_j'(x+\omega)+\ldots+L_n s_j'[x+(n-1)\omega]\) is of this kind.

In the identity
\[s_i(x)=\sigma_1(x)+\sigma_2(x)+\ldots+\sigma_{n'}(x)\]
now replace \(x\) by \(x+\omega\), and we get
\[\varepsilon_i s_i(x)=\sigma_1(x+\omega)+\sigma_2(x+\omega)+\ldots+\sigma_{n'}(x+\omega)\]
or, equivalently,
\[\sigma_1(x+\omega)-\varepsilon_i\sigma_1(x)+\sigma_2(x+\omega)-\varepsilon_i\sigma_2(x)+\ldots+\sigma_{n'}(x+\omega)-\varepsilon_i\sigma_{n'}(x)=0.\]
Now the differences \(\sigma_j(x+\omega)-\varepsilon_i\sigma_j(x)\) each admit \(\omega'\) as a period of the second kind, with different multipliers. They are therefore\Fn{\emph{Annales de l'École Normale supérieure}, p. 69; 1883.} separately zero; hence
\[\sigma_j(x+\omega)=\varepsilon_i\sigma_j(x),\]
that is, the integrals \(\sigma(x)\) are d. p. d. s. e.

Each solution \(s_i(x)\) is therefore a sum of integrals of this kind, and consequently so is the expression \(y\).

\textbf{10.} The preceding lemma leads to two interpretations of the number \(N\).

A linear combination of d. p. d. s. e. integrals, expressed in the form
\[C_1 S_1(x)+C_2 S_2(x)+\ldots+C_\nu S_\nu(x)\]
and also in the form
\[C_1'S_1'(x)+C_2'S_2'(x)+\ldots+C_{\nu'}'S_{\nu'}'(x),\]
gives rise to the equality
\[C_1 S_1(x)+C_2 S_2(x)+\ldots+C_\nu S_\nu(x)=C_1'S_1'(x)+C_2'S_2'(x)+\ldots+C_{\nu'}'S_{\nu'}'(x),\]
that is, a homogeneous linear relation with constant coefficients between the \(\nu+\nu'\) functions \(S(x)\) and \(S'(x)\). Since one can form \(N\) distinct linear combinations with the \(N\) \NFolio{FL84a}{196}doubly periodic integrals, there will be \(N\) distinct relations of this form.

There are no more. Indeed, let us consider \(N+1\) of them and write them as follows:
\[\sigma_1=\sigma_1',\quad \sigma_2=\sigma_2',\quad \ldots,\quad \sigma_N=\sigma_N',\quad \sigma_{N+1}=\sigma_{N+1}',\]
the \(\sigma\)'s containing only the \(S(x)\) and the \(\sigma'\)'s only the \(S'(x)\). By the lemma, the \(\sigma\)'s and the \(\sigma'\)'s are then linear combinations of the \(N\) d. p. d. s. e. integrals. Since from \(N\) quantities we can form no more than \(N\) distinct linear combinations, it is easy to see that one of the \(N+1\) relations is a consequence of the others. There are therefore no more than \(N\) distinct ones.

Hence this proposition:

\emph{Between the integrals \(S_1(x)\), \(\ldots\), \(S_\nu(x)\), \(S_1'(x)\), \(\ldots\), \(S_{\nu'}'(x)\), there are as many distinct linear relations as \(P=0\) has distinct integrals that are doubly periodic of the second kind, and no more.}

The integrals \(S_1(x)\), \(S_2(x)\), \(\ldots\), \(S_\nu(x)\) satisfy\Fn{\emph{Annales de l'École Normale supérieure}, p. 67; 1883.} a homogeneous linear differential equation \(P_\omega=0\) of order \(\nu\), with periodic coefficients of period \(\omega\), for the \(S(x+\omega)\) are linear combinations of the \(S(x)\). Likewise, the integrals \(S_1'(x)\), \(S_2'(x)\), \(\ldots\), \(S_{\nu'}'(x)\) satisfy an analogous equation \(P_{\omega'}=0\) of order \(\nu'\). A theorem proved below even shows that the coefficients of these two equations are doubly periodic. A d. p. d. s. e. solution of \(P=0\), or a sum of such solutions, is both a linear combination of the \(S(x)\) and a combination of the \(S'(x)\), and so will satisfy both equations \(P_\omega=0\) and \(P_{\omega'}=0\). Conversely, every integral common to these two equations, since it can be written in both forms, is by the lemma a sum of d. p. d. s. e. solutions.

The integrals common to the equations \(P_\omega=0\) and \(P_{\omega'}=0\) are therefore the solutions of this kind and their linear combinations. Consequently:

\(P_\omega=0\) \emph{and \(P_{\omega'}=0\) have as many distinct common integrals as} \NFolio{FL84a}{197}\(P=0\) \emph{has distinct integrals that are doubly periodic of the second kind, and no more.}

\textbf{11.} We found (n\textsuperscript{os}. \textbf{4} and \textbf{5}) that the number \(N\) satisfies the inequalities
\[n\text{ and }n'\leq N\leq\nu\text{ and }\nu',\]
which shows in passing that
\[n\leq\nu'\text{ and }n'\leq\nu.\]
The first proposition of the preceding section leads to the new inequality
\[\nu+\nu'-N\leq m.\]
Indeed, since there are, between the \(\nu\) integrals \(S(x)\) and the \(\nu'\) integrals \(S'(x)\), \(N\) distinct linear relations, and only \(N\), there are \(\nu+\nu'-N\) of these integrals that are linearly independent, and consequently:

\emph{The positive integer \(\nu+\nu'-N\) is always at most the order \(m\) of the differential equation.}

This last inequality contains the proposition in no. \textbf{7} and consequently the converse in no. \textbf{6}, which is a special case of it. It shows, indeed, that if \(\nu'\), for example, equals \(m\), then \(N\) equals \(\nu\), which it cannot exceed.

If we suppose \(\nu=\nu'=m-1\), it shows that \(N\) equals \(m-1\) or \(m-2\).

As for the inequalities
\[n\text{ and }n'\leq N\leq\nu\text{ and }\nu',\]
I have already used them. Here are two consequences I have not stated.

\emph{If none of the roots of one of the fundamental equations makes all the first-order minors in its left-hand side vanish, the number \(N\) equals the number of distinct roots of that equation.}

\emph{If the number \(\nu\) for one fundamental equation equals the number of distinct roots of the other, it gives exactly the value of \(N\).}

\NFolio{FL84a}{198}\Head{\HeadMark{2-h311}{III. — Properties of the Integrals}III. --- Properties of the Integrals.}
\textbf{12.} Let \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) denote \(m\) arbitrarily chosen distinct integrals of the equation \(P=0\). Since the coefficients of \(P=0\) have period \(\omega\), the values \(f_1(x+\omega)\), \(f_2(x+\omega)\), \(\ldots\), \(f_m(x+\omega)\) that these \(m\) integrals take when \(x\) is replaced by \(x+\omega\) can be expressed as homogeneous linear functions, with constant coefficients, of the original values. Likewise, because of the period \(\omega'\),
\[f_1(x+\omega'),\quad f_2(x+\omega'),\quad \ldots,\quad f_m(x+\omega')\]
are linear combinations of \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\).

These properties characterize the differential equations that meet the conditions imposed on \(P=0\), for conversely:

\emph{Let \(f_1(x)\), \(f_2(x)\), \(\ldots\), \(f_m(x)\) be \(m\) linearly independent single-valued functions. If the values these functions take when \(x\) is replaced by \(x+\omega\), and the values they take when \(x\) is replaced by \(x+\omega'\), can be expressed as homogeneous linear functions, with constant coefficients, of the original values, then these \(m\) functions satisfy a homogeneous linear differential equation of order \(m\), with single-valued, doubly periodic coefficients of periods \(\omega\) and \(\omega'\).}

Indeed, since the \(f(x+\omega)\) are distinct linear combinations of the functions \(f(x)\), these functions satisfy\Fn{\emph{Annales de l'École Normale supérieure}, p. 67; 1883.} a differential equation of the same form as \(P=0\), with single-valued coefficients that are, however, singly periodic, with period \(\omega\). On the other hand, since the \(f(x+\omega')\) are combinations of the functions \(f(x)\), these same functions satisfy a differential equation, again of the form \(P=0\), with single-valued coefficients, but with period \(\omega'\). Now the left-hand sides of these two differential equations are identical: they have a common fundamental system of integrals, and if the left-hand sides did not coincide, their difference, which is of order at most \(m-1\), would be made to vanish by \(m\) distinct functions, which is impossible.

\NFolio{FL84a}{199}This theorem shows, in particular, that the equations \(P_\omega=0\) and \(P_{\omega'}=0\) of no. \textbf{10} have doubly periodic coefficients.

\textbf{13.} I now propose to construct a fundamental system of integrals with simple properties.

This problem is solved in the case where
\[\nu=\nu'=m,\]
and consequently in the general case, where at least one of the two fundamental equations has no multiple roots. We have seen, indeed, that \(P=0\) then admits a fundamental system made up of d. p. d. s. e. functions.

\textbf{14.} I will examine the most general case after that one: both fundamental equations have multiple roots, but none of their roots makes all the first-order minors in its left-hand side vanish. This is the case in which
\[n<m,\quad n'<m,\quad \nu=n,\quad \nu'=n'.\]

Since \(\nu\) and \(\nu'\) are not both equal to \(m\), \(P=0\) does not admit \(m\) distinct d. p. d. s. e. integrals. Moreover, our inequalities here give
\[N=n=\nu=n'=\nu',\]
that is, the number of distinct roots is the same for the two fundamental equations, and this number is the number of distinct integrals that are d. p. d. s. e. These \(n\) solutions therefore have distinct multipliers for each period.

Let us consider the coefficients of \(P=0\) as periodic with period \(\omega\). Since none of the roots of \(\Delta=0\) makes all the first-order minors of \(\Delta\) vanish, the group of integrals corresponding to each gives rise to only one subgroup\Fn{\emph{Annales de l'École Normale supérieure}, p. 78; 1883.}. Let \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\) be the elements that make up the group corresponding \NFolio{FL84a}{200}to the root \(\varepsilon_1\) of multiplicity \(\mu_1\). We know\Fn{\emph{Annales de l'École Normale supérieure}, p. 59; 1883.} that they are of the form
\[\EqKey{en-eq-321-1}\left\{\begin{aligned} & F_1(x)=\varphi_{11}(x), \\ & F_2(x)=\varphi_{21}(x)+x\varphi_{22}(x), \\ \hdotsfor{2}, \\ & F_i(x)=\varphi_{i1}(x)+x\varphi_{i2}(x)+\ldots+x^{i-1}\varphi_{ii}(x), \\ \hdotsfor{2}, \\ & F_{\mu_1}(x)=\varphi_{\mu_1 1}(x)+x\varphi_{\mu_1 2}(x)+\ldots+x^{\mu_1-1}\varphi_{\mu_1\mu_1}(x), \end{aligned}\right.\tag{1}\]
where the functions \(\varphi(x)\) are such that
\[\varphi(x+\omega)=\varepsilon_1\varphi(x).\]
These functions are linear combinations of those among them whose second index is 1, and we have
\[\varphi_{ij}(x)=C_1\varphi_{11}(x)+C_2\varphi_{21}(x)+\ldots+C_{i-1}\varphi_{i-1,1}(x).\]
In particular, \(\varphi_{11}(x)\), \(\varphi_{22}(x)\), \(\ldots\), \(\varphi_{\mu_1\mu_1}(x)\) differ from one another only by constant factors. Finally, none of these last functions, whose two indices agree, is identically zero. Indeed, since the group \Go{en-eq-321-1}{(1)} gives rise to only one subgroup, an element of that subgroup will contain the power \(\mu_1-1\) of \(x\). This could not happen if \(\varphi_{\mu_1\mu_1}(x)\) were zero, for the elements of the subgroup either coincide with the expressions \Go{en-eq-321-1}{(1)} or are linear combinations of them. Thus \(\varphi_{\mu_1\mu_1}(x)\) must be nonzero. But then \(\varphi_{ii}(x)\) is nonzero too\Fn{\emph{Ibid.}, p. 59.}.

Since the coefficients of \(P=0\) also have period \(\omega'\), \(F_1(x+\omega')\), \(F_2(x+\omega')\), \(\ldots\), \(F_{\mu_1}(x+\omega')\) are also solutions, and, because of
\[\varphi(x+\omega'+\omega)=\varepsilon_1\varphi(x+\omega'),\]
each of these solutions has the same form as the corresponding one of \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\). It follows\Fn{\emph{Ibid.}, p. 80.} that \(F_i(x+\omega')\) is a linear combination of \NFolio{FL84a}{201}\(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_i(x)\), and we therefore have
\[\EqKey{en-eq-322-2}\left\{\begin{aligned} F_1(x+\omega') & =L_{11}F_1(x), \\ F_2(x+\omega') & =L_{21}F_1(x)+L_{22}F_2(x), \\ \hdotsfor{2}, \\ F_{\mu_1}(x+\omega') & =L_{\mu_1 1}F_1(x)+L_{\mu_1 2}F_2(x)+\ldots+L_{\mu_1\mu_1}F_{\mu_1}(x), \end{aligned}\right.\tag{2}\]
the coefficients \(L\) being constant.

I claim that the coefficients \(L_{11}\), \(L_{22}\), \(\ldots\), \(L_{\mu_1\mu_1}\), whose two indices agree, are all equal.

Indeed, if in the equalities \Go{en-eq-322-2}{(2)} we substitute for the \(F(x+\omega')\) and the \(F(x)\) their values from \Go{en-eq-321-1}{(1)}, the coefficients of the powers of \(x\) must be identical\Fn{\emph{Annales de l'École Normale supérieure}, p. 69; 1883.} on the two sides of each equality. Let us equate, in particular, the coefficients of the highest powers of \(x\). We get
\[\begin{aligned} \varphi_{11}(x+\omega') & =L_{11}\varphi_{11}(x), \\ \varphi_{22}(x+\omega') & =L_{22}\varphi_{22}(x), \\ \hdotsfor{2}, \\ \varphi_{\mu_1\mu_1}(x+\omega') & =L_{\mu_1\mu_1}\varphi_{\mu_1\mu_1}(x). \end{aligned}\]
Now \(\varphi_{11}(x)\), \(\varphi_{22}(x)\), \(\ldots\), \(\varphi_{\mu_1\mu_1}(x)\) are nonzero and differ from one another only by constant factors. So we have
\[L_{11}=L_{22}=\ldots=L_{\mu_1\mu_1}.\]
Since the coefficients \(L\) whose two indices agree are equal, I will denote their common value by \(\varepsilon_1'\).

If we now consider in turn the \(n-1\) other groups corresponding to the \(n-1\) other roots \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\), \(\varepsilon_n\) of \(\Delta=0\), each will give relations like \Go{en-eq-322-2}{(2)}. Write down all these relations, let \(\varepsilon_2'\), \(\varepsilon_3'\), \(\ldots\), \(\varepsilon_n'\) denote the common values of the coefficients with equal indices, and form the determinant \(\Delta'\) which, when set equal to zero, gives the fundamental equation relative to the period \(\omega'\). We will then see that this equation in \(\varepsilon'\) is
\[(\varepsilon_1'-\varepsilon')^{\mu_1}(\varepsilon_2'-\varepsilon')^{\mu_2}\ldots(\varepsilon_n'-\varepsilon')^{\mu_n}=0.\]
\NFolio{FL84a}{202}The constants \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_n'\), associated in that order with \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\), are therefore the roots of \(\Delta'=0\), as was quite clear. But we see, moreover, that each has the same multiplicity as the root of \(\Delta=0\) with which it is associated, for \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_n'\) are distinct, since \(n'\) equals \(n\).

With that settled, let us return to the group \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\) corresponding to \(\varepsilon_1\). It thus contains as many integrals as there are units in the multiplicity of the root \(\varepsilon_1'\) of \(\Delta'=0\), and consequently, in view of \Go{en-eq-322-2}{(2)}, it forms a complete group for the period \(\omega'\). We have
\[\EqKey{en-eq-326-3}\left\{\begin{aligned} F_1(x) & =\varphi_{11}'(x), \\ F_2(x) & =\varphi_{21}'(x)+x\varphi_{22}'(x), \\ F_3(x) & =\varphi_{31}'(x)+x\varphi_{32}'(x)+x^2\varphi_{33}'(x), \\ \hdotsfor{2}, \\ F_{\mu_1}(x) & =\varphi_{\mu_1 1}'(x)+x\varphi_{\mu_1 2}'(x)+x^2\varphi_{\mu_1 3}'(x)+\ldots+x^{\mu_1-1}\varphi_{\mu_1\mu_1}'(x), \end{aligned}\right.\tag{3}\]
where the functions \(\varphi'(x)\) are s. p. d. s. e., with period \(\omega'\) and the same multiplier \(\varepsilon_1'\). These functions are linear combinations of those among them whose second index is 1, and, in particular, \(\varphi_{11}'(x)\), \(\varphi_{22}'(x)\), \(\ldots\), \(\varphi_{\mu_1\mu_1}'(x)\) differ from one another only by constant factors. Finally, note that none of the functions \(\varphi_{11}'(x)\), \(\varphi_{22}'(x)\), \(\ldots\), \(\varphi_{\mu_1\mu_1}'(x)\) will be identically zero, since by hypothesis \(\varepsilon_1'\) does not make all the first-order minors of \(\Delta'\) vanish, so there will be only one subgroup corresponding to \(\varepsilon_1'\).

Thus every group of integrals of the equation \(P=0\), when we regard its coefficients as periodic with period \(\omega\), is made up of elements each of which can be written in both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\) with the same degree, as formulas \Go{en-eq-321-1}{(1)} and \Go{en-eq-326-3}{(3)} show. We have the following proposition:

\emph{When both fundamental equations have multiple roots and none of their roots makes all the first-order minors vanish, each root of \(\Delta=0\) is associated with a root of \(\Delta'=0\) having the same multiplicity. Let \(n\) be the common number of distinct roots; let \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) be these roots for \(\Delta=0\), and let \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_n'\) be the corresponding associated roots of \(\Delta'=0\); let \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) be the common values of their multiplicities. There is a fundamental system} \NFolio{FL84a}{203}\emph{of integrals that divides into \(n\) groups, one for each of the \(n\) pairs of associated roots, and the \(\mu\) elements that make up the group corresponding to the pair \((\varepsilon, \varepsilon')\) of multiplicity \(\mu\) can be expressed in the two forms}
\[\left\{\begin{aligned} \varphi_{11}(x) & =\varphi_{11}'(x), \\ \varphi_{21}(x)+x\varphi_{22}(x) & =\varphi_{21}'(x)+x\varphi_{22}'(x), \\ \varphi_{31}(x)+x\varphi_{32}(x)+x^2\varphi_{33}(x) & =\varphi_{31}'(x)+x\varphi_{32}'(x)+x^2\varphi_{33}'(x), \\ \hdotsfor{2}, \\ \varphi_{\mu 1}(x)+x\varphi_{\mu 2}(x)+\ldots+x^{\mu-1}\varphi_{\mu\mu}(x) & =\varphi_{\mu 1}'(x)+x\varphi_{\mu 2}'(x)+\ldots+x^{\mu-1}\varphi_{\mu\mu}'(x), \end{aligned}\right.\tag{4}\]
\emph{where the functions \(\varphi(x)\) and \(\varphi'(x)\) are single-valued and satisfy}
\[\varphi(x+\omega)=\varepsilon\varphi(x),\quad \varphi'(x+\omega')=\varepsilon'\varphi'(x),\]
\emph{and none of those multiplying the highest powers of \(x\) in each expression is identically zero. This fundamental system contains the maximum number \(n\) of distinct integrals, doubly periodic of the second kind, that \(P=0\) has in this case; these are also the maximum number of distinct integrals singly periodic of the second kind for either period. Moreover, each of the functions \(\varphi_{ij}(x)\) is a linear combination of those among them whose second index is 1 and whose first index is less than \(i\), and, in particular, \(\varphi_{11}(x)\), \(\varphi_{22}(x)\), \(\ldots\), \(\varphi_{\mu\mu}(x)\) differ only by constant factors. The same holds for the functions \(\varphi'(x)\).}

\textbf{15.} Turning now to an arbitrary case, I still aim to find a fundamental system whose elements behave simply and, if possible, exhibit the d. p. d. s. e. solutions and the s. p. d. s. e. solutions.

Let us consider the coefficients of \(P=0\) as periodic with period \(\omega\). Each of the roots \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) of \(\Delta=0\) has a corresponding group of integrals. Let \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\) be those that make up the group corresponding to the root \(\varepsilon_1\) of multiplicity \(\mu_1\). We know that they are of the form \Go{en-eq-321-1}{(1)} of no. \textbf{14}, that is, of the form \(\mathcal{P}(x)\). But now the functions \(\varphi(x)\) whose two indices agree need not all be nonzero.

Since the coefficients of \(P=0\) also have period \(\omega'\), \(F_1(x+\omega')\), \(F_2(x+\omega')\), \(\ldots\), \(F_{\mu_1}(x+\omega')\) are also solutions, and \NFolio{FL84a}{204}solutions of the same form as \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\), with the same multiplier \(\varepsilon_1\). It follows that
\[\begin{aligned} F_1(x+\omega') & =L_{11}F_1(x)+\ldots+L_{1\mu_1}F_{\mu_1}(x), \\ \hdotsfor{2}, \\ F_{\mu_1}(x+\omega') & =L_{\mu_1 1}F_1(x)+\ldots+L_{\mu_1\mu_1}F_{\mu_1}(x), \end{aligned}\]
where the coefficients \(L\) are constant.

If we now consider the equation
\[\begin{vmatrix} L_{11}-\varepsilon' & \ldots & L_{1\mu_1} \\ \hdotsfor{3} \\ L_{\mu_1 1} & \ldots & L_{\mu_1\mu_1}-\varepsilon' \end{vmatrix}=0\]
and write \(\nu_1'\) for the sum of the orders from which onward the minors of this determinant are no longer all zero at its various roots, we know\Fn{\emph{Annales de l'École Normale supérieure}, p. 78; 1883.} that there are \(\mu_1\) distinct linear combinations of \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\), that is, \(\mu_1\) integrals of the form \(\mathcal{P}(x)\), which divide into \(\nu_1'\) subgroups whose elements are of the form \(\mathcal{P}'(x)\), the first in each subgroup being s. p. d. s. e., with period \(\omega'\).

Thus the group \(F_1(x)\), \(F_2(x)\), \(\ldots\), \(F_{\mu_1}(x)\) corresponding to the root \(\varepsilon_1\) of \(\Delta=0\) gives \(\mu_1\) distinct integrals that have both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\), of which \(\nu_1'\) admit \(\omega'\) as a period of the second kind.

Let us now consider the \(n-1\) other groups, corresponding to the \(n-1\) other roots \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\), \(\varepsilon_n\) of \(\Delta=0\). Each will lead to analogous integrals.

It follows that \(P=0\) admits a fundamental system of solutions that can be written in both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\), of which \(\nu_1'+\nu_2'+\ldots+\nu_n'\) admit \(\omega'\) as a period of the second kind, where \(\nu_2'\), \(\nu_3'\), \(\ldots\), \(\nu_n'\) are the numbers analogous to \(\nu_1'\).

It is also easy to see that
\[\nu_1'+\nu_2'+\ldots+\nu_n'=\nu',\]
so that \(\nu_1'+\nu_2'+\ldots+\nu_n'\) is the maximum number of distinct integrals that admit \(\omega'\) as a period of the second kind.

\NFolio{FL84a}{205}Hence this proposition:

\(P=0\) \emph{always admits \(m\) distinct integrals, each of which can be written in both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\), including the maximum number \(\nu'\) of distinct integrals that are singly periodic of the second kind with period \(\omega'\).}

And, by analogy:

\(P=0\) \emph{always admits \(m\) distinct integrals, each of which can be written in both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\), including the maximum number \(\nu\) of distinct integrals that are singly periodic of the second kind with period \(\omega\).}

With this established, let
\[\EqKey{en-eq-341-1}S_1, S_2, \ldots, S_\nu;\quad T_1, T_2, \ldots, T_{m-\nu}\tag{1}\]
and
\[\EqKey{en-eq-341-2}S_1', S_2', \ldots, S_{\nu'}';\quad T_1', T_2', \ldots, T_{m-\nu'}'\tag{2}\]
denote, in that order, the fundamental systems of the second and first statements above.

As always, let \(N\) be the maximum number of distinct integrals \(D_1\), \(D_2\), \(\ldots\), \(D_N\) that are doubly periodic of the second kind.

First I note that in each of the systems \Go{en-eq-341-1}{(1)} and \Go{en-eq-341-2}{(2)}, we can replace \(N\) of the elements periodic of the second kind by the \(N\) distinct integrals \(D_1\), \(D_2\), \(\ldots\), \(D_N\). Indeed, take system \Go{en-eq-341-1}{(1)}, for example. The functions \(D_1\), \(D_2\), \(\ldots\), \(D_N\) are \(N\) distinct linear combinations of \(S_1\), \(S_2\), \(\ldots\), \(S_\nu\). Among the determinants of \(N^2\) entries that we can form by taking \(N\) columns in every possible way from the array of constant coefficients of these combinations, at least one, therefore, is not zero. The \(N\) functions \(S\) corresponding to it can therefore be replaced by \(D_1\), \(D_2\), \(\ldots\), \(D_N\) without system \Go{en-eq-341-1}{(1)} ceasing to be fundamental.

Let
\[\EqKey{en-eq-344-3}D_1, D_2, \ldots, D_N;\quad S_{N+1}, S_{N+2}, \ldots, S_\nu;\quad T_1, T_2, \ldots, T_{m-\nu}\tag{3}\]
and
\[\EqKey{en-eq-344-4}D_1, D_2, \ldots, D_N;\quad S_{N+1}', S_{N+2}', \ldots, S_{\nu'}';\quad T_1', T_2', \ldots, T_{m-\nu'}'\tag{4}\]
be the new systems.

\NFolio{FL84a}{206}Consider the first one. I note that we have (no. \textbf{11})
\[\nu'-N\leq m-\nu,\]
that is, the number of elements \(S'\) in the second is at most the number of elements \(T\), and I will prove that in system \Go{en-eq-344-3}{(3)} we can replace \(\nu'-N\) of the functions \(T\) by the functions \(S_{N+1}'\), \(S_{N+2}'\), \(\ldots\), \(S_{\nu'}'\) of system \Go{en-eq-344-4}{(4)}.

Indeed, the integrals \(S_{N+1}'\), \(S_{N+2}'\), \(\ldots\), \(S_{\nu'}'\) are \(\nu'-N\) linear combinations of the elements \(D_1\), \(D_2\), \(\ldots\), \(D_N\), \(S_{N+1}\), \(S_{N+2}\), \(\ldots\), \(S_\nu\), \(T_1\), \(T_2\), \(\ldots\), \(T_{m-\nu}\) of system \Go{en-eq-344-3}{(3)}. It therefore suffices to show that if we consider the array of coefficients of the functions \(T\) in these combinations, and then the determinants formed by choosing \(\nu'-N\) columns in every possible way from that array, at least one of these determinants will not be zero. Now suppose they are all zero. This would give an equality of the form
\[C_{N+1}'S_{N+1}'+\ldots+C_{\nu'}'S_{\nu'}'=C_1 D_1+\ldots+C_N D_N+C_{N+1}S_{N+1}+\ldots+C_\nu S_\nu,\]
which is impossible, for then each side of that equality would be (no. \textbf{9}) a linear combination of \(D_1\), \(D_2\), \(\ldots\), \(D_N\), so that we would have a linear relation between \(D_1\), \(D_2\), \(\ldots\), \(D_N\) and \(S_{N+1}'\), \(S_{N+2}'\), \(\ldots\), \(S_{\nu'}'\), for example. We can therefore always replace \(\nu'-N\) of the functions \(T\) in system \Go{en-eq-344-3}{(3)} by \(S_{N+1}'\), \(S_{N+2}'\), \(\ldots\), \(S_{\nu'}'\), without that system ceasing to be fundamental.

Let us make this substitution, and we get a system of the form
\[D_1 D_2\ldots D_N S_{N+1}S_{N+2}\ldots S_\nu S_{N+1}'S_{N+2}'\ldots S_{\nu'}'T_1 T_2\ldots T_{m-(\nu+\nu'-N)}.\]

Hence this general proposition:

\emph{The equation \(P=0\) always admits a fundamental system of integrals, each of which can be written in both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\), and which includes:} 1° \(N\) \emph{functions \(D(x)\);} 2° \(\nu-N\) \emph{functions \(S(x)\);} 3° \(\nu'-N\) \emph{functions \(S'(x)\). This system therefore contains at once the maximum number of distinct integrals singly periodic of the second kind for each period and, among them, the maximum number of distinct integrals doubly periodic of the second kind.}

Thus, in an arbitrary case, a fundamental integral of \(P=0\) \NFolio{FL84a}{207}has the property that it can be written in both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\). It is this property that will lead us to the expression for the integral. But first I will apply what precedes to the case where \(P=0\) is of the second order.

\textbf{16.} Since \(P=0\) is of the second order, the fundamental equations are of the second degree and the integers \(n\), \(n'\), \(\nu\), \(\nu'\) can take only the values 1 and 2.

If both fundamental equations, or just one of them, have distinct roots, \(P=0\) admits two distinct integrals \(D(x)\). The same holds if each fundamental equation has a double root that makes all the first-order minors in its left-hand side vanish.

It remains to see what happens when each equation has a double root, but these roots do not make all the first-order minors vanish in both left-hand sides. These are the cases \(\nu=1\) with \(\nu'=1\), then \(\nu=1\) with \(\nu'=2\), and \(\nu=2\) with \(\nu'=1\).

In these three cases there are not two distinct d. p. d. s. e. integrals, and there is a fundamental system in which one element \(y_1\) has the form \(D(x)\), while the other, \(y_2\), can be written in both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\), at least one of these forms being of degree one and both being of degree at most one, since the multiplicity of the roots is 2.

1° \(\nu=1\), \(\nu'=1\). This is the case of no. \textbf{14}, and so we have
\[y_1=\varphi_{11}(x)=\varphi_{11}'(x),\quad y_2=\varphi_{21}(x)+x\varphi_{22}(x)=\varphi_{21}'(x)+x\varphi_{22}'(x),\]
where \(\varphi_{22}(x)\) and \(\varphi_{22}'(x)\) are nonzero and each differs from \(\varphi_{11}(x)\) or \(\varphi_{11}'(x)\) only by a constant factor. Thus
\[y_1=D(x),\quad y_2=\varphi(x)+CxD(x)=\varphi'(x)+C'xD(x),\quad \text{with } C\neq 0,\quad C'\neq 0.\]

2° \(\nu=1\), \(\nu'=2\). We can take \(y_2\) to be of the form \(S'(x)\), by no. \textbf{15}, and so we have
\[y_1=D(x),\quad y_2=\varphi_0(x)+x\varphi_1(x)=S'(x),\]
with \(\varphi_1(x)\) nonzero, for otherwise \(P=0\) would admit two distinct d. p. d. s. e. integrals. Moreover, \(\varphi_1(x)\) differs from \(D(x)\) only by a \NFolio{FL84a}{208}constant factor, for since \(\varphi_0(x)+x\varphi_1(x)\) is a solution, so is \(\varphi_1(x)\); we therefore have
\[\varphi_1(x)=CD(x)+C_1[\varphi_0(x)+x\varphi_1(x)],\]
which gives \(C_1\varphi_1(x)=0\), or \(C_1=0\), since \(\varphi_1(x)\) is not zero. It follows that
\[y_1=D(x),\quad y_2=\varphi(x)+CxD(x)=S'(x),\quad \text{with } C\neq 0.\]

3° \(\nu=2\), \(\nu'=1\). By analogy, we have
\[y_1=D(x),\quad y_2=S(x)=\varphi'(x)+C'xD(x),\quad \text{with } C'\neq 0.\]

\Head{\HeadMark{2-h358}{IV. — Expression for a Function That Can Take Both Forms P(x) and P′(x)}IV. --- Expression for a Function That Can Take Both Forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\).}
In No. \textbf{15} we found that there are \(m\) distinct integrals, each of which can take both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\). If these forms are both of degree zero, the corresponding integral is doubly periodic of the second kind; but if not, what is the analytic expression for the integral? In other words, what is the expression for a function that can take both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\) with arbitrary degrees? That is the problem we will take up now.

The function \(Z(x)\) will denote the logarithmic derivative \(\frac{\theta'(x)}{\theta(x)}\) or \(\frac{\vartheta'(x)}{\vartheta(x)}\) of any one of the four functions \(\theta\) or \(\vartheta\) (according as the coefficient of \(\sqrt{-1}\) in the ratio \(\frac{\omega'}{\omega}\) is positive or negative). Since it satisfies
\[Z(x+\omega)=Z(x)+q,\quad Z(x+\omega')=Z(x)+q',\quad \omega q'-q\omega'=-2\pi\sqrt{-1}\]
(\(q\) being zero in the first case and \(q'\) in the second), I will set
\[+\frac{\omega\omega'}{2\pi\sqrt{-1}}\left[Z(x)-\frac{qx}{\omega}\right]=u(x),\quad -\frac{\omega\omega'}{2\pi\sqrt{-1}}\left[Z(x)-\frac{q'x}{\omega'}\right]=u'(x),\]
so that
\[\begin{gathered}\begin{aligned}u(x+\omega)&=u(x), & u'(x+\omega)&=u'(x)-\omega, \\ u(x+\omega')&=u(x)-\omega', & u'(x+\omega')&=u'(x),\end{aligned} \\ u+u'+x=0.\end{gathered}\]

\NFolio{FL84a}{209}Let \(F(x)\), then, be a function that can take both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\), with multipliers \(\varepsilon\) and \(\varepsilon'\). I will look for its analytic expression, assuming first that \(\mathcal{P}'(x)\) has degree zero. The case in which \(\mathcal{P}(x)\) has degree zero and \(\mathcal{P}'(x)\) has degree \(i'\) follows by analogy. As for the general case of arbitrary degrees \(i\) and \(i'\), it will reduce to the preceding cases.

\textbf{18.} Consider the expression
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x),\]
with multiplier \(\varepsilon\) and degree \(i\), where \(\varphi_i(x)\) is not identically zero. Suppose that \(\mathcal{P}(x)\) admits \(\omega'\) as a period of the second kind with multiplier \(\varepsilon'\).

We have
\[\mathcal{P}(x+\omega')=\varepsilon'\mathcal{P}(x),\]
that is,
\[\begin{aligned}&\varphi_0(x+\omega')+(x+\omega')\varphi_1(x+\omega')+\ldots+(x+\omega')^{i}\varphi_i(x+\omega') \\ &\quad =\varepsilon'[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)].\end{aligned}\]
Let us arrange the left-hand side in powers of \(x\). This gives an expression of the form \(\mathcal{P}(x)\), with multiplier \(\varepsilon\) and degree \(i\), that agrees term by term \Fn{\emph{Annales de l'École Normale supérieure}, p. 69; 1883.} with the right-hand side. Equating coefficients gives us \((i+1)\) linear equations, from which we can express \(\varphi_0(x+\omega')\), \(\varphi_1(x+\omega')\), \(\ldots\), \(\varphi_i(x+\omega')\) in terms of \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\). These equations are
\[\begin{gathered}\begin{aligned}&\varphi_{i-k}(x+\omega')+\frac{i-k+1}{1}\omega'\varphi_{i-k+1}(x+\omega') \\ &\quad +\frac{(i-k+1)(i-k+2)}{1\cdot 2}\omega'^{2}\varphi_{i-k+2}(x+\omega')+\ldots \\ &\quad +\frac{(i-k+1)(i-k+2)\ldots(i-1)i}{1\cdot 2\cdot 3\ldots k}\omega'^{k}\varphi_i(x+\omega')=\varepsilon'\varphi_{i-k}(x),\end{aligned} \\ k=0,1,2,3,\ldots,i.\end{gathered}\]

\NFolio{FL84a}{210}They give
\[\begin{aligned}\varphi_i(x+\omega')&=\varepsilon'\varphi_i(x), \\ \varphi_{i-1}(x+\omega')&=-\frac{i}{1}\varepsilon'\omega'\varphi_i(x)+\varepsilon'\varphi_{i-1}(x), \\ \varphi_{i-2}(x+\omega')&=+\frac{i(i-1)}{1\cdot 2}\varepsilon'\omega'^{2}\varphi_i(x)-\frac{i-1}{1}\varepsilon'\omega'\varphi_{i-1}(x)+\varepsilon'\varphi_{i-2}(x), \\ \hdotsfor{2}, \\ \varphi_{i-k}(x+\omega')&=(-1)^{k}\frac{i(i-1)\ldots(i-k+1)}{1\cdot 2\cdot 3\ldots k}\varepsilon'\omega'^{k}\varphi_i(x)+\ldots \\ &\quad -\frac{i-k+1}{1}\varepsilon'\omega'\varphi_{i-k+1}(x)+\varepsilon'\varphi_{i-k}(x), \\ \hdotsfor{2}, \\ \varphi_0(x+\omega')&=(-1)^{i}\varepsilon'\omega'^{i}\varphi_i(x)+\ldots+\varepsilon'\omega'^{2}\varphi_2(x)-\varepsilon'\omega'\varphi_1(x)+\varepsilon'\varphi_0(x).\end{aligned}\]

Thus when \(x\) is replaced by \(x+\omega'\), the singly periodic functions of the second kind \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\) behave in a simple way that will allow us to express them.

I first observe that, by the first equation, the function \(\varphi_i(x)\) is doubly periodic of the second kind with multipliers \(\varepsilon\) and \(\varepsilon'\). I set
\[\varphi_i(x)=\varpi_{00}(x).\]

Consider the next function, \(\varphi_{i-1}(x)\). We have
\[\frac{\varphi_{i-1}(x+\omega')}{\varphi_i(x+\omega')}=\frac{\varphi_{i-1}(x)}{\varphi_i(x)}-i\omega',\]
so that the single-valued periodic function with period \(\omega\),
\[\frac{\varphi_{i-1}(x)}{\varphi_i(x)}-iu(x),\]
is unchanged when \(x\) is replaced by \(x+\omega'\). I can therefore write
\[\frac{\varphi_{i-1}(x)}{\varphi_i(x)}-iu(x)=\chi_1(x),\]
where \(\chi_1(x)\) denotes a doubly periodic function. Then, on setting
\[\chi_1(x)\varphi_i(x)=\varpi_{10}(x),\]
\NFolio{FL84a}{211}we get
\[\varphi_{i-1}(x)=\varpi_{10}(x)+\frac{i}{1}\varpi_{00}(x)u(x),\]
where \(\varpi_{10}(x)\), like \(\varpi_{00}(x)\), is a single-valued function doubly periodic of the second kind with multipliers \(\varepsilon\) and \(\varepsilon'\).

Let us turn to the function \(\varphi_{i-2}(x)\). We have
\[\frac{\varphi_{i-2}(x+\omega')}{\varphi_i(x+\omega')}=\frac{\varphi_{i-2}(x)}{\varphi_i(x)}-\frac{i-1}{1}\omega'\frac{\varphi_{i-1}(x)}{\varphi_i(x)}+\frac{i(i-1)}{1\cdot 2}\omega'^{2},\]
that is,
\[\frac{\varphi_{i-2}(x+\omega')}{\varphi_i(x+\omega')}=\frac{\varphi_{i-2}(x)}{\varphi_i(x)}-\frac{i-1}{1}\omega'[iu(x)+\chi_1(x)]+\frac{i(i-1)}{1\cdot 2}\omega'^{2}.\]
It follows that the periodic function with period \(\omega\),
\[\frac{\varphi_{i-2}(x)}{\varphi_i(x)}-\frac{i-1}{1}\chi_1(x)u(x)-\frac{i(i-1)}{1\cdot 2}u^{2}(x),\]
also admits the period \(\omega'\). If we now denote this doubly periodic function by \(\chi_2(x)\) and then set
\[\chi_2(x)\varphi_i(x)=\varpi_{20}(x),\]
we get
\[\varphi_{i-2}(x)=\varpi_{20}(x)+\frac{i-1}{1}\varpi_{10}(x)u(x)+\frac{i(i-1)}{1\cdot 2}\varpi_{00}(x)u^{2}(x),\]
where \(\varpi_{20}(x)\), like \(\varpi_{10}(x)\) and \(\varpi_{00}(x)\), is a single-valued function doubly periodic of the second kind with multipliers \(\varepsilon\) and \(\varepsilon'\).

We can now see the rule governing the form of the functions \(\varphi(x)\). To show that it holds in general, I assume it has been established for \(\varphi_i(x)\), \(\varphi_{i-1}(x)\), \(\varphi_{i-2}(x)\), \(\ldots\), \(\varphi_{i-k+1}(x)\), and I will prove that it still holds for \(\varphi_{i-k}(x)\).

Indeed, I can always set
\[\begin{aligned}\varphi_{i-k}(x)&=\varpi_{k0}(x)+\frac{i-k+1}{1}\varpi_{k-1,0}(x)u(x) \\ &\quad +\frac{(i-k+2)(i-k+1)}{1\cdot 2}\varpi_{k-2,0}(x)u^{2}(x)+\ldots \\ &\quad +\frac{i(i-1)\ldots(i-k+2)(i-k+1)}{1\cdot 2\cdot 3\ldots k}\varpi_{00}(x)u^{k}(x),\end{aligned}\]
leaving \(\varpi_{k0}(x)\) to be determined accordingly.

\NFolio{FL84a}{212}Now the function \(\varpi_{k0}(x)\) is necessarily single-valued and periodic of the second kind, with period \(\omega\) and multiplier \(\varepsilon\), since the same is true of \(\varphi_{i-k}(x)\), \(\varpi_{k-1,0}(x)\), \(\varpi_{k-2,0}(x)\), \(\ldots\), \(\varpi_{00}(x)\), and \(u(x)\). I say that it also admits the period \(\omega'\) with multiplier \(\varepsilon'\); for on the one hand we have
\[\begin{aligned}\varphi_{i-k}(x+\omega')&=\varpi_{k0}(x+\omega')+\varepsilon'\frac{i-k+1}{1}\varpi_{k-1,0}(x)[u(x)-\omega'] \\ &\quad +\varepsilon'\frac{(i-k+2)(i-k+1)}{1\cdot 2}\varpi_{k-2,0}(x)[u(x)-\omega']^{2}+\ldots \\ &\quad +\varepsilon'\frac{i(i-1)\ldots(i-k+2)(i-k+1)}{1\cdot 2\cdot 3\ldots k}\varpi_{00}(x)[u(x)-\omega']^{k}\end{aligned},\]
and on the other
\[\begin{aligned}\varphi_{i-k}(x+\omega')&=(-1)^{k}\frac{i(i-1)\ldots(i-k+2)(i-k+1)}{1\cdot 2\cdot 3\ldots k}\varepsilon'\omega'^{k}\varpi_{00}(x)+\ldots \\ &\quad -\frac{i-k+1}{1}\varepsilon'\omega'\left[\varpi_{k-1,0}(x)+\frac{i-k+2}{1}\varpi_{k-2,0}(x)u(x)+\ldots\right. \\ &\qquad \left.+\frac{i(i-1)\ldots(i-k+2)}{1\cdot 2\ldots(k-1)}\varpi_{00}(x)u^{k-1}(x)\right] \\ &\quad +\varepsilon'\left[\varpi_{k0}(x)+\frac{i-k+1}{1}\varpi_{k-1,0}(x)u(x)+\ldots\right. \\ &\qquad \left.+\frac{i(i-1)\ldots(i-k+2)(i-k+1)}{1\cdot 2\cdot 3\ldots k}\varpi_{00}(x)u^{k}(x)\right],\end{aligned}\]
and if we equate these two values we get an equality that reduces to
\[\varpi_{k0}(x+\omega')=\varepsilon'\varpi_{k0}(x).\]

The rule therefore holds in general, and so:

\emph{When the form}
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x),\]
\emph{with multiplier \(\varepsilon\) and degree \(i\), admits \(\omega'\) as a period of the second kind with multiplier \(\varepsilon'\), its coefficients \(\varphi(x)\) are expressed as} \NFolio{FL84a}{213}\emph{follows:}
\[\begin{aligned}\varphi_i(x)&=\varpi_{00}(x), \\ \varphi_{i-1}(x)&=\varpi_{10}(x)+\frac{i}{1}\varpi_{00}(x)u(x), \\ \varphi_{i-2}(x)&=\varpi_{20}(x)+\frac{i-1}{1}\varpi_{10}(x)u(x)+\frac{i(i-1)}{1\cdot 2}\varpi_{00}(x)u^{2}(x), \\ \hdotsfor{2}, \\ \varphi_1(x)&=\varpi_{i-1,0}(x)+\frac{2}{1}\varpi_{i-2,0}(x)u(x)+\frac{3\cdot 2}{1\cdot 2}\varpi_{i-3,0}(x)u^{2}(x)+\ldots+\frac{i(i-1)\ldots 3\cdot 2}{1\cdot 2\cdot 3\ldots(i-1)}\varpi_{00}(x)u^{i-1}(x). \\ \varphi_0(x)&=\varpi_{i0}(x)+\frac{1}{1}\varpi_{i-1,0}(x)u(x)+\frac{2\cdot 1}{1\cdot 2}\varpi_{i-2,0}(x)u^{2}(x)+\ldots+\frac{i(i-1)\ldots 2\cdot 1}{1\cdot 2\cdot 3\ldots i}\varpi_{00}(x)u^{i}(x),\end{aligned}\]
\emph{where the functions \(\varpi(x)\) are single-valued and doubly periodic of the second kind, with multipliers \(\varepsilon\) and \(\varepsilon'\).}

Since \(\mathcal{P}(x)\) is assumed to have degree \(i\), \(\varpi_{00}(x)\) is not identically zero, and the coefficients \(\varphi_i(x)\), \(\varphi_{i-1}(x)\), \(\varphi_{i-2}(x)\), \(\ldots\), \(\varphi_0(x)\) always have degrees 0, 1, 2, \(\ldots\), \(i\) in \(u(x)\), respectively.

Now that we have the expression for the coefficients \(\varphi(x)\) of \(\mathcal{P}(x)\), we can deduce the expression for \(\mathcal{P}(x)\) itself. We will have
\[\begin{aligned}\mathcal{P}(x)&=\varphi_0(x)+x\varphi_1(x)+x^{2}\varphi_2(x)+\ldots+x^{i-2}\varphi_{i-2}(x)+x^{i-1}\varphi_{i-1}(x)+x^{i}\varphi_i(x) \\ &=\varpi_{i0}(x)+x\varpi_{i-1,0}(x)+x^{2}\varpi_{i-2,0}(x)+\ldots+x^{i-2}\varpi_{20}(x)+x^{i-1}\varpi_{10}(x)+x^{i}\varpi_{00}(x) \\ &\quad +\frac{u(x)}{1}[\varpi_{i-1,0}(x)+2x\varpi_{i-2,0}(x)+\ldots+(i-1)x^{i-2}\varpi_{10}(x)+ix^{i-1}\varpi_{00}(x)] \\ &\quad +\frac{u^{2}(x)}{1\cdot 2}[2\cdot 1\cdot \varpi_{i-2,0}(x)+\ldots+i(i-1)x^{i-2}\varpi_{00}(x)] \\ &\quad +\ldots \\ &\quad +\frac{u^{i}(x)}{1\cdot 2\cdot 3\ldots i}i(i-1)\ldots 3\cdot 2\cdot 1\cdot \varpi_{00}(x).\end{aligned}\]
Now it is immediately clear that if we set
\[\varpi_{i0}(x)+x\varpi_{i-1,0}(x)+x^{2}\varpi_{i-2,0}(x)+\ldots+x^{i}\varpi_{00}(x)=\Pi(x),\]
the coefficients of \(\frac{u(x)}{1}\), \(\frac{u^{2}(x)}{1\cdot 2}\), \(\ldots\), \(\frac{u^{i}(x)}{1\cdot 2\cdot 3\ldots i}\) in the preceding expression are the derivatives of \(\Pi(x)\) taken with \(\varpi_{i0}(x)\), \(\varpi_{i-1,0}(x)\), \(\varpi_{i-2,0}(x)\), \(\ldots\), \(\varpi_{00}(x)\) treated as constants. Thus, if we use the symbol \(\partial\) for this kind of \NFolio{FL84a}{214}derivative, we get
\[\mathcal{P}(x)=\Pi(x)+\frac{u(x)}{1}\frac{\partial\Pi(x)}{\partial x}+\frac{u^{2}(x)}{1\cdot 2}\frac{\partial^{2}\Pi(x)}{\partial x^{2}}+\ldots+\frac{u^{i}(x)}{1\cdot 2\cdot 3\ldots i}\frac{\partial^{i}\Pi(x)}{\partial x^{i}};\]
it follows that \(\mathcal{P}(x)\) coincides with what we get by replacing \(x\) by \(x+u(x)\) in \(\Pi(x)\), but only outside \(\varpi_{i0}(x)\), \(\varpi_{i-1,0}(x)\), \(\varpi_{i-2,0}(x)\), \(\ldots\), \(\varpi_{00}(x)\). Now \(x+u(x)\) is equal to \(-u'(x)\). So we finally have
\[\begin{aligned}\mathcal{P}(x)&=\varpi_{i0}(x)-\varpi_{i-1,0}(x)u'(x)+\varpi_{i-2,0}(x)u'^{2}(x)+\ldots \\ &\quad +(-1)^{j}\varpi_{i-j,0}(x)u'^{j}(x)+\ldots+(-1)^{i}\varpi_{00}(x)u'^{i}(x),\end{aligned}\]
which I will write as
\[\mathcal{P}(x)=\varpi_0(x)+\varpi_1(x)u'(x)+\varpi_2(x)u'^{2}(x)+\ldots+\varpi_i(x)u'^{i}(x),\]
setting
\[(-1)^{j}\varpi_{i-j,0}(x)=\varpi_j(x).\]

Notice that
\[\varpi_i(x)=(-1)^{i}\varpi_{00}(x)=(-1)^{i}\varphi_i(x).\]
Hence the following proposition:

\emph{When the form}
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x),\]
\emph{with multiplier \(\varepsilon\) and degree \(i\), admits \(\omega'\) as a period of the second kind with multiplier \(\varepsilon'\), its expression is}
\[\varpi_0(x)+\varpi_1(x)u'(x)+\varpi_2(x)u'^{2}(x)+\ldots+\varpi_i(x)u'^{i}(x),\]
\emph{where the functions \(\varpi(x)\) are doubly periodic of the second kind with periods \(\omega\) and \(\omega'\) and multipliers \(\varepsilon\) and \(\varepsilon'\). The two forms of \(\mathcal{P}(x)\), in \(x\) and in \(u'(x)\), always have the same degree, and the coefficients \(\varphi_i(x)\) and \(\varpi_i(x)\) of the terms of highest degree are equal up to sign:}
\[\varpi_i(x)=(-1)^{i}\varphi_i(x).\]

\textbf{19.} The expression for
\[\mathcal{P}'(x)=\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\]
\NFolio{FL84a}{215}with multiplier \(\varepsilon'\) and degree \(i'\), follows by analogy when \(\mathcal{P}'(x)\) admits \(\omega\) as a period of the second kind with multiplier \(\varepsilon\). This expression will be
\[\varpi_0'(x)+\varpi_1'(x)u(x)+\varpi_2'(x)u^{2}(x)+\ldots+\varpi_{i'}'(x)u^{i'}(x),\]
where the functions \(\varpi'(x)\) are doubly periodic of the second kind and \(\varpi_{i'}'(x)\) is equal up to sign to \(\varphi_{i'}'(x)\):
\[\varpi_{i'}'(x)=(-1)^{i'}\varphi_{i'}'(x).\]

\textbf{20.} What, then, is the expression for the function \(F(x)\) that can take both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\) when both forms have arbitrary degrees? To find it, I will first prove a theorem that will allow us to reduce this general case to the preceding cases.

Suppose that the function
\[\mathcal{P}(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x),\]
with multiplier \(\varepsilon\) and degree \(i\), can take the form
\[\mathcal{P}'(x)=\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\]
with multiplier \(\varepsilon'\) and degree \(i'\), in which case
\[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)=\mathcal{P}'(x).\]

In this identity, replace \(x\) successively by \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+i\omega\). We get \(i\) new identities which, together with the preceding one, give the \(i+1\) equations
\[\begin{array}{rrrl}\varphi_0(x)+ & x\varphi_1(x)+\ldots+ & x^{i}\varphi_i(x) & =\mathcal{P}'(x), \\ \varepsilon\varphi_0(x)+ & (x+\omega)\varepsilon\varphi_1(x)+\ldots+ & (x+\omega)^{i}\varepsilon\varphi_i(x) & =\mathcal{P}'(x+\omega), \\ \hdotsfor{4}, \\ \varepsilon^{i}\varphi_0(x)+ & (x+i\omega)\varepsilon^{i}\varphi_1(x)+\ldots+ & (x+i\omega)^{i}\varepsilon^{i}\varphi_i(x) & =\mathcal{P}'(x+i\omega),\end{array}\]
enough to determine the \(i+1\) unknowns \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\).

Let us do the calculation. The value of \(\varphi_k(x)\) will be
\[\varphi_k(x)=\frac{1}{L}[L_0\mathcal{P}'(x)+L_1\mathcal{P}'(x+\omega)+\ldots+L_j\mathcal{P}'(x+j\omega)+\ldots+L_i\mathcal{P}'(x+i\omega)],\]
where \(L\) denotes the determinant of the coefficients of the unknowns and \(L_j\) is \NFolio{FL84a}{216}the product of \((-1)^{j+k}\) and the determinant obtained from the preceding one by deleting the \((j+1)\)st row and the \((k+1)\)st column.

Now we can take \(\varepsilon^{1+2+3+\ldots+i}\), that is, \(\varepsilon^{\frac{i(i+1)}{2}}\), out of the determinant of the coefficients of the unknowns, and we see at once that the other factor is the product of the pairwise differences of the \(i+1\) quantities \(x\), \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+i\omega\), a product equal to \(\omega^{\frac{i(i+1)}{2}}\cdot 1^{i}\cdot 2^{i-1}\ldots(i-1)^{2}\cdot i^{1}\). Thus
\[L=(\varepsilon\omega)^{\frac{i(i+1)}{2}}\cdot 1^{i}\cdot 2^{i-1}\cdot 3^{i-2}\ldots(i-1)^{2}\cdot i^{1}.\]

Let us now calculate \(L_j\). If we delete the \((j+1)\)st row and the \((k+1)\)st column from the determinant of the coefficients of the unknowns, we get a determinant from which we can take the power \(1+2+\ldots+(j-1)+(j+1)+\ldots+i\) of \(\varepsilon\) as a factor, that is, \(\varepsilon^{\frac{i(i+1)}{2}-j}\). The other factor is of the form
\[\begin{vmatrix}1 & \alpha & \ldots & \alpha^{k-1} & \alpha^{k+1} & \ldots & \alpha^{i} \\ 1 & \beta & \ldots & \beta^{k-1} & \beta^{k+1} & \ldots & \beta^{i} \\ \hdotsfor{7} \\ 1 & \eta & \ldots & \eta^{k-1} & \eta^{k+1} & \ldots & \eta^{i}\end{vmatrix},\]
where \(\alpha\), \(\beta\), \(\ldots\), \(\eta\) denote the \(i\) quantities \(x\), \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+(j-1)\omega\), \(x+(j+1)\omega\), \(\ldots\), \(x+i\omega\). Now we know that a determinant of this kind is the product of the pairwise differences of the \(i\) quantities \(\alpha\), \(\beta\), \(\ldots\), \(\eta\), multiplied by the sum of the products of \(i-k\) factors formed by taking those quantities \(i-k\) at a time. Let \(S_{j,i-k}\), then, be the sum of the products of \(i-k\) factors taken \(i-k\) at a time from the \(i\) quantities \(x\), \(x+\omega\), \(x+2\omega\), \(\ldots\), \(x+(j-1)\omega\), \(x+(j+1)\omega\), \(\ldots\), \(x+i\omega\). The product of their pairwise differences is easily calculated and is equal to \(\omega^{\frac{i(i-1)}{2}}\cdot 1^{i-1}\cdot 2^{i-2}\cdot 3^{i-3}\ldots(i-2)^{2}\cdot (i-1)^{1}C_i^{(j)}\), where \(C_i^{(j)}\) is the number of combinations of size \(j\) formed by choosing \(j\) from \(i\) objects. We will therefore have
\[L_j=(-1)^{j+k}\varepsilon^{\frac{i(i+1)}{2}-j}\omega^{\frac{i(i-1)}{2}}\cdot 1^{i-1}\cdot 2^{i-2}\ldots(i-1)^{1}\cdot C_i^{(j)}\cdot S_{j,i-k}.\]

Knowing \(L\) and \(L_j\), I deduce that
\[\frac{L_j}{L}=(-1)^{j+k}\frac{C_i^{(j)}\varepsilon^{i-j}S_{j,i-k}}{(\varepsilon\omega)^{i}\cdot 1\cdot 2\cdot 3\ldots i},\]
\NFolio{FL84a}{217}from which we get
\[\begin{aligned}\varphi_k(x)=\frac{(-1)^{k}}{(\varepsilon\omega)^{i}\cdot 1\cdot 2\cdot 3\ldots i}\{&C_i^{(0)}\varepsilon^{i}S_{0,i-k}\mathcal{P}'(x)-C_i^{(1)}\varepsilon^{i-1}S_{1,i-k}\mathcal{P}'(x+\omega) \\ &+C_i^{(2)}\varepsilon^{i-2}S_{2,i-k}\mathcal{P}'(x+2\omega)-\ldots \\ &+(-1)^{i-1}C_i^{(i-1)}\varepsilon S_{i-1,i-k}\mathcal{P}'[x+(i-1)\omega] \\ &\quad +(-1)^{i}C_i^{(i)}S_{i,i-k}\mathcal{P}'(x+i\omega)\},\end{aligned}\]
for \(k=0,\penalty300 1,\penalty300 2,\penalty300 3,\penalty300 \ldots,\penalty300 i\). In particular, we have
\[\varphi_i(x)=\frac{1}{(\varepsilon\omega)^{i}\cdot 1\cdot 2\cdot 3\ldots i}\delta_{\omega,\varepsilon}^{i}\mathcal{P}'(x),\]
with the general definition
\[\begin{aligned}&f(x+i\omega)-C_i^{(i-1)}\varepsilon f[x+(i-1)\omega]+\ldots \\ &\quad +(-1)^{i-1}C_i^{(1)}\varepsilon^{i-1}f(x+\omega)+(-1)^{i}\varepsilon^{i}f(x)=\delta_{\omega,\varepsilon}^{i}f(x).\end{aligned}\]

Thus we see that \(\varphi_k(x)\) is a homogeneous linear function of the quantities \(\mathcal{P}'(x)\), \(\mathcal{P}'(x+\omega)\), \(\ldots\), \(\mathcal{P}'(x+i\omega)\), with coefficients that are polynomials in \(x\), all of degree \(i-k\). Now \(\mathcal{P}'(x+\omega)\), \(\mathcal{P}'(x+2\omega)\), \(\ldots\), \(\mathcal{P}'(x+i\omega)\) are expressions of the same form as \(\mathcal{P}'(x)\), with the same multiplier \(\varepsilon'\) and the same degree \(i'\). It follows that \(\varphi_k(x)\) is also an expression of the form \(\mathcal{P}'(x)\), with the same multiplier \(\varepsilon'\), but of degree at most \(i'+i-k\).

By taking \(k=i\), \(i-1\), \(i-2\), \(\ldots\), 1, 0 in turn, we get for \(\varphi_i(x)\), \(\varphi_{i-1}(x)\), \(\varphi_{i-2}(x)\), \(\ldots\), \(\varphi_1(x)\), \(\varphi_0(x)\) expressions of the form \(\mathcal{P}'(x)\), with the same multiplier \(\varepsilon'\), but with degrees at most \(i'\), \(i'+1\), \(i'+2\), \(\ldots\), \(i'+i-1\), \(i'+i\), respectively. Moreover, the coefficients of the terms in \(x^{i'}\), \(x^{i'+1}\), \(\ldots\), \(x^{i'+i}\) in these expressions are
\[\EqKey{en-eq-387-1}\left\{\begin{aligned}&\frac{C_i^{(0)}}{(\varepsilon\omega)^{i}\cdot 1\cdot 2\cdot 3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x), \\ &\frac{-C_i^{(1)}}{(\varepsilon\omega)^{i}\cdot 1\cdot 2\cdot 3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x), \\ &\ldots, \\ &\frac{(-1)^{i}C_i^{(i)}}{(\varepsilon\omega)^{i}\cdot 1\cdot 2\cdot 3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x),\end{aligned}\right.\tag{1}\]
and differ from one another only by constant factors.

\NFolio{FL84a}{218}We can therefore state the following theorem:

\emph{If the two forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\), of degrees \(i\) and \(i'\), represent the same function, each coefficient of either form can take the other form with its multiplier, but with a degree at most the difference between \(i+i'\) and the exponent of the power of \(x\) multiplying that coefficient.}

If \(i'=0\), we see that \(\varphi_i(x)\) will have degree zero, giving the following corollary, already found in No. \textbf{18}:

\emph{If the form \(\mathcal{P}(x)\) admits the period \(\omega'\) with multiplier \(\varepsilon'\), so does the coefficient \(\varphi_i(x)\) of the highest power of \(x\), and that coefficient is therefore doubly periodic of the second kind.}

\textbf{21.} With the preceding theorem in hand, I will use it to find the expression for a function \(F(x)\) that takes the form
\[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)\]
with multiplier \(\varepsilon\) and degree \(i\), and also the form
\[\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x)\]
with multiplier \(\varepsilon'\) and degree \(i'\).

Indeed, since \(\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)\) can take the form \(\mathcal{P}'(x)\), with multiplier \(\varepsilon'\) and degree \(i'\), the coefficients \(\varphi_i(x)\), \(\varphi_{i-1}(x)\), \(\ldots\), \(\varphi_0(x)\) have the same form and the same multiplier \(\varepsilon'\), with degrees that are in general equal to \(i'\), \(i'+1\), \(\ldots\), \(i'+i\), respectively. Thus
\[\begin{gathered}\varphi_{i-k}(x)=\varphi_{k0}'(x)+x\varphi_{k1}'(x)+\ldots+x^{i'+k}\varphi_{k,i'+k}'(x) \\ (k=0,1,2,3,\ldots,i),\end{gathered}\]
where the functions \(\varphi'(x)\) with two indices are entirely analogous to the functions \(\varphi'(x)\) with a single index. Notice that by equations \Go{en-eq-387-1}{(1)} of No. \textbf{20} we have
\[\EqKey{en-eq-393-2}\varphi_{k,i'+k}'(x)=\frac{(-1)^{k}C_i^{(k)}}{(\varepsilon\omega)^{i}1\cdot 2\cdot 3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x).\tag{2}\]

But the form \(\varphi_{k0}'(x)+x\varphi_{k1}'(x)+\ldots+x^{i'+k}\varphi_{k,i'+k}'(x)\), being equal to \NFolio{FL84a}{219}\(\varphi_{i-k}(x)\), admits the period \(\omega\) with multiplier \(\varepsilon\), and consequently (No. \textbf{19}) we have
\[\begin{gathered}\varphi_{i-k}(x)=\varpi_{k0}'(x)+\varpi_{k1}'(x)u(x)+\ldots+\varpi_{ki'}'(x)u^{i'}(x)+\ldots+\varpi_{k,i'+k}'(x)u^{i'+k}(x) \\ (k=0,1,2,3,\ldots,i),\end{gathered}\]
where the functions \(\varpi'(x)\) are doubly periodic of the second kind, with multipliers \(\varepsilon\) and \(\varepsilon'\). Notice in passing that the same No. \textbf{19} gives
\[\EqKey{en-eq-394-3}\varpi_{k,i'+k}'(x)=(-1)^{i'+k}\varphi_{k,i'+k}'(x).\tag{3}\]

The function \(F(x)\) under consideration, which is equal to
\[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x),\]
is therefore expressed as follows:
\[F(x)=U_{i'+i}+xU_{i'+i-1}+x^{2}U_{i'+i-2}+\ldots+x^{i}U_{i'},\]
where \(U_{i'+k}\) denotes a polynomial in \(u(x)\), of degree \(i'+k\), whose coefficients are doubly periodic functions of the second kind with multipliers \(\varepsilon\) and \(\varepsilon'\).

Hence the following proposition:

\emph{If a function can take the form \(\mathcal{P}(x)\) with multiplier \(\varepsilon\) and degree \(i\), and also the form \(\mathcal{P}'(x)\) with multiplier \(\varepsilon'\) and degree \(i'\), it coincides with a polynomial in the two variables \(x\) and \(u(x)\), of degree at most \(i+i'\) and always of degree just \(i\) in \(x\), the coefficients of this polynomial being doubly periodic functions of the second kind with multipliers \(\varepsilon\) and \(\varepsilon'\).}

The converse is not true. Not every polynomial of this kind necessarily has the form \(\mathcal{P}'(x)\) with degree \(i'\). For there must be certain homogeneous linear relations among the coefficients that are doubly periodic of the second kind, and these are easy to find as follows.

As written, the polynomial in \(x\) and \(u(x)\) that expresses \(F(x)\) is plainly of the form
\[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x).\]
But it must also be of the form
\[\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\]
\NFolio{FL84a}{220}and that form is not apparent. To bring it out, replace \(u(x)\) in the polynomial by its equal \(-x-u'(x)\) and arrange the result in powers of \(x\). We get
\[F(x)=\varphi_0''(x)+x\varphi_1''(x)+\ldots+x^{i'}\varphi_{i'}''(x)+x^{i'+1}\varphi_{i'+1}''(x)+\ldots+x^{i'+i}\varphi_{i'+i}''(x),\]
where the \(\varphi''(x)\) are singly periodic functions of the second kind with period \(\omega'\). This form of \(F(x)\) is indeed the form \(\mathcal{P}'(x)\), but with degree \(i'+i\). For it to coincide with
\[\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x),\]
we must have
\[\varphi_{i'+1}''(x)=0,\quad \varphi_{i'+2}''(x)=0,\quad \ldots,\quad \varphi_{i'+i}''(x)=0.\]
Now the left-hand sides of these equations are polynomials in \(u'(x)\) whose coefficients are doubly periodic of the second kind. All these coefficients must vanish, by a theorem we will see later (No. \textbf{23}). Setting them equal to zero, we readily see that:

\emph{There are \(\frac{i(i+1)}{2}\) homogeneous linear relations among the coefficients of the polynomial \(F(x)\): one among the coefficients of the terms of degree \(i'+1\), two among the coefficients of the terms of degree \(i'+2\), \(\ldots\), \(i\) among the coefficients of the terms of degree \(i'+i\).}

Since there are \(i+1\) terms of degree \(i'+i\) and \(i\) homogeneous linear relations among their coefficients, these coefficients differ from one another only by constant factors.

This also follows from what was said above. Indeed, consider the term in \(x^{i-k}u^{i'+k}(x)\). Its coefficient is \(\varpi_{k,i'+k}'(x)\). Now equations \Go{en-eq-394-3}{(3)} and \Go{en-eq-393-2}{(2)} give
\[\begin{gathered}\varpi_{k,i'+k}'(x)=(-1)^{i'+k}\frac{(-1)^{k}C_i^{(k)}}{(\varepsilon\omega)^{i}1\cdot 2\cdot 3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x)=(-1)^{i'}\frac{\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x)}{(\varepsilon\omega)^{i}1\cdot 2\cdot 3\ldots i}C_i^{(k)} \\ (k=0,1,2,3,\ldots,i).\end{gathered}\]

The coefficients \(\varpi_{0,i'}'(x)\), \(\varpi_{1,i'+1}'(x)\), \(\varpi_{2,i'+2}'(x)\), \(\ldots\), \(\varpi_{i,i'+i}'(x)\) of the terms of degree \(i+i'\) therefore differ from the function
\[\frac{(-1)^{i'}}{(\varepsilon\omega)^{i}1\cdot 2\cdot 3\ldots i}\delta_{\omega,\varepsilon}^{i}\varphi_{i'}'(x)\]
\NFolio{FL84a}{221}only by the constant factors \(C_i^{(0)}\), \(C_i^{(1)}\), \(C_i^{(2)}\), \(\ldots\), \(C_i^{(i)}\), in that order. These are the binomial coefficients.

\textbf{22.} I found the expression
\[F(x)=U_{i'+i}+xU_{i'+i-1}+x^{2}U_{i'+i-2}+\ldots+x^{i-1}U_{i'+1}+x^{i}U_{i'}\]
by calculating \(\varphi_0(x)\), \(\varphi_1(x)\), \(\ldots\), \(\varphi_i(x)\) so that
\[\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)\]
could take the form \(\mathcal{P}'(x)\). We could have done the reverse and calculated \(\varphi_0'(x)\), \(\varphi_1'(x)\), \(\ldots\), \(\varphi_{i'}'(x)\) so that
\[\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i'}\varphi_{i'}'(x)\]
could take the form \(\mathcal{P}(x)\). It is clear that if we proceed in this way, we will get the following expression for \(F(x)\):
\[F(x)=U_{i+i'}'+xU_{i+i'-1}'+x^{2}U_{i+i'-2}'+\ldots+x^{i'-1}U_{i+1}'+x^{i'}U_i',\]
where \(U_{i+k}'\) denotes a polynomial in \(u'(x)\), of degree \(i+k\), whose coefficients are doubly periodic functions of the second kind with multipliers \(\varepsilon\) and \(\varepsilon'\).

\textbf{23.} Each of the two expressions for \(F(x)\) found in Nos. \textbf{21} and \textbf{22} makes only one of the two forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\) apparent, and to get the other we have to introduce certain relations among the coefficients. But these two expressions for \(F(x)\) will give us a third, which we will adopt in the end and which will have the advantage of containing both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\) at once, with no need for any relations.

First, here are a few theorems that will be useful.

\Name{Theorem} I. --- \emph{If the polynomial in \(u(x)\)}
\[\psi_0'(x)+\psi_1'(x)u(x)+\psi_2'(x)u^{2}(x)+\ldots+\psi_{\rho}'(x)u^{\rho}(x),\]
\emph{whose coefficients \(\psi'(x)\) admit the period of the second kind \(\omega'\) with the same multiplier \(\varepsilon'\), is identically zero, all its coefficients are identically zero.}

\NFolio{FL84a}{222}Indeed, we have
\[\psi_0'(x+k\omega')+\psi_1'(x+k\omega')u(x+k\omega')+\ldots+\psi_{\rho}'(x+k\omega')u^{\rho}(x+k\omega')=0,\]
which, on dividing by \(\varepsilon'^{k}\), becomes
\[\psi_0'(x)+\psi_1'(x)[u(x)-k\omega']+\ldots+\psi_{\rho}'(x)[u(x)-k\omega']^{\rho}=0,\]
whatever the integer \(k\) may be. The polynomial in \(W\)
\[\psi_0'(x)+\psi_1'(x)W+\psi_2'(x)W^{2}+\ldots+\psi_{\rho}'(x)W^{\rho}\]
therefore has infinitely many roots, and so all the coefficients \(\psi_0'(x)\), \(\psi_1'(x)\), \(\psi_2'(x)\), \(\ldots\), \(\psi_{\rho}'(x)\) are identically zero.

By analogy we get the following theorem:

\Name{Theorem} II. --- \emph{If the polynomial in \(u'(x)\),}
\[\psi_0(x)+\psi_1(x)u'(x)+\psi_2(x)u'^{2}(x)+\ldots+\psi_{\rho'}(x)u'^{\rho'}(x),\]
\emph{whose coefficients \(\psi(x)\) admit the period of the second kind \(\omega\) with the same multiplier \(\varepsilon\), is identically zero, all its coefficients are identically zero.}

This is the theorem we invoked in advance a little earlier.

\Name{Theorem} III. --- \emph{If a polynomial in the two variables \(u(x)\) and \(u'(x)\), whose coefficients admit the periods of the second kind \(\omega\) and \(\omega'\) with the same multipliers \(\varepsilon\) and \(\varepsilon'\), is identically zero, all its coefficients are identically zero.}

Indeed, arrange it in powers of \(u(x)\). The coefficients of the various powers of \(u(x)\) then have the form \(\psi'(x)\) of Theorem I. So by that theorem they are identically zero; but they are polynomials in \(u'(x)\) whose coefficients have the form \(\psi(x)\) of Theorem II. Thus the various coefficients of these polynomials are all identically zero.

From this we deduce the following proposition:

\Name{Theorem} IV. --- \emph{If two polynomials in the two variables \(u(x)\) and \(u'(x)\), whose coefficients admit the periods of the second kind \(\omega\) and \(\omega'\) with} \NFolio{FL84a}{223}\emph{the same multipliers \(\varepsilon\) and \(\varepsilon'\), are identical, their corresponding coefficients are all identical.}

\textbf{24.} Now that these theorems have been proved, I return to the search for an expression for \(F(x)\) such that, conversely, every expression of the same kind can take the forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\).

We found
\[F(x)=U_{i'+i}+xU_{i'+i-1}+x^{2}U_{i'+i-2}+\ldots+x^{i-1}U_{i'+1}+x^{i}U_{i'}.\]
Outside the \(U\), replace \(x\) by its equal \(-[u(x)+u'(x)]\), and we get
\[\begin{aligned}F(x)&=U_{i'+i}-[u(x)+u'(x)]U_{i'+i-1} \\ &\quad +[u(x)+u'(x)]^{2}U_{i'+i-2}+\ldots+(-1)^{i}[u(x)+u'(x)]^{i}U_{i'}.\end{aligned}\]
This gives \(F(x)\) in the form of a polynomial in the two variables \(u(x)\) and \(u'(x)\) whose coefficients are doubly periodic of the second kind and whose degree is always \(i\) in \(u'(x)\) and at most \(i+i'\) in \(u(x)\).

I say that this polynomial has degree \(i'\) in \(u(x)\).

Indeed, we also have
\[F(x)=U_{i+i'}'+xU_{i+i'-1}'+x^{2}U_{i+i'-2}'+\ldots+x^{i'-1}U_{i+1}'+x^{i'}U_i',\]
or, on replacing \(x\) by \(-[u(x)+u'(x)]\),
\[\begin{aligned}F(x)&=U_{i+i'}'-[u(x)+u'(x)]U_{i+i'-1}' \\ &\quad +[u(x)+u'(x)]^{2}U_{i+i'-2}'+\ldots+(-1)^{i'}[u(x)+u'(x)]^{i'}U_i'\end{aligned}.\]
This second expression for \(F(x)\) must be identical to the first, which, by Theorem IV, requires that the corresponding coefficients of these two polynomials in \(u(x)\) and \(u'(x)\) be identical. Now the second has degree only \(i'\) in \(u(x)\). The same is therefore true of the first.

Hence the following proposition, which solves the problem posed at the beginning of this chapter (No. \textbf{17}):

\emph{If a function \(F(x)\) can take the form \(\mathcal{P}(x)\) with multiplier \(\varepsilon\) and degree \(i\), and also the form \(\mathcal{P}'(x)\) with multiplier \(\varepsilon'\) and degree \(i'\), it coincides with a polynomial in the two variables \(u(x)\) and \(u'(x)\) whose coefficients are doubly periodic functions of} \NFolio{FL84a}{224}\emph{the second kind with multipliers \(\varepsilon\) and \(\varepsilon'\). This polynomial is generally of degree \(i+i'\). It always has degree \(i'\) in \(u\) and always has degree \(i\) in \(u'\). Moreover, there is only one way of expressing \(F(x)\) in this form} (No. \textbf{23}).

Conversely, every polynomial of this kind, of degree \(i'\) in \(u\) and degree \(i\) in \(u'\), represents a function \(F(x)\) that can take the forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\) of degrees \(i\) and \(i'\). To bring them out, we need only replace \(u'\) in the polynomial by its equal \(-(x+u)\), which gives \(\mathcal{P}(x)\), or \(u\) by \(-(x+u')\), which gives \(\mathcal{P}'(x)\).

\textbf{25.} The polynomial in \(u\) and \(u'\) that expresses \(F(x)\), and which I will denote by \(\mathcal{R}(x,u,u')\), is generally of degree \(i+i'\). But it can have lower degree and still have degree \(i'\) in \(u\) and degree \(i\) in \(u'\). Here is a case in which its degree is indeed lower:

Let us take up the argument of No. \textbf{21} again, supposing now that \(i'=i\), so that
\[F(x)=\varphi_0(x)+x\varphi_1(x)+\ldots+x^{i}\varphi_i(x)=\varphi_0'(x)+x\varphi_1'(x)+\ldots+x^{i}\varphi_i'(x).\]
Suppose also that the coefficients \(\varphi_i(x)\), \(\varphi_{i-1}(x)\), \(\ldots\), \(\varphi_1(x)\), \(\varphi_0(x)\), which are then of the form \(\mathcal{P}'(x)\), have degrees at most 0, 1, \(\ldots\), \(i-1\), \(i\), respectively, with \(\varphi_i(x)\) of degree zero.

\(\varphi_i(x)\) will be doubly periodic of the second kind, and we will have
\[\varphi_{i-k}(x)=U_k,\quad (k=1,2,3,\ldots,i),\]
where \(U_k\) denotes a polynomial in \(u\) of degree at most \(k\), with coefficients doubly periodic of the second kind.

Consequently,
\[F(x)=U_i+xU_{i-1}+\ldots+x^{i-1}U_1+x^{i}\varphi_i(x),\]
or, on replacing \(x\) by \(-(u+u')\),
\[F(x)=U_i-(u+u')U_{i-1}+\ldots+(-1)^{i-1}(u+u')^{i-1}U_1+(-1)^{i}(u+u')^{i}\varphi_i(x),\]
a polynomial in the two variables \(u\) and \(u'\) of degree only \(i\), not \(2i\).

\NFolio{FL84a}{225}Thus in this case the polynomial \(\mathcal{R}(x,u,u')\) has degree only \(i\). The terms in \(u^{i}\) and \(u'^{i}\) are \((-1)^{i}\varphi_i'(x)u^{i}\) and \((-1)^{i}\varphi_i(x)u'^{i}\).

\textbf{26.} Let \(r(x)\) be a polynomial in \(u\)
\[r(x)=\psi_0'(x)+\psi_1'(x)u+\psi_2'(x)u^{2}+\ldots+\psi_{\rho}'(x)u^{\rho},\]
whose coefficients \(\psi'(x)\) all admit \(\omega'\) as a period of the second kind with one common multiplier. Let \(r'(x)\) be a polynomial in \(u'\)
\[r'(x)=\psi_0(x)+\psi_1(x)u'+\ldots+\psi_{\rho'}(x)u'^{\rho'},\]
whose coefficients \(\psi(x)\) all admit \(\omega\) as a period of the second kind with one common multiplier. Let \(\mathcal{R}\), as before, be a polynomial in the two variables \(u\) and \(u'\) whose coefficients admit \(\omega\) and \(\omega'\) as periods of the second kind, with the same respective multipliers.

To the four theorems proved above (No. \textbf{23}) for these polynomials \(r(x)\), \(r'(x)\), and \(\mathcal{R}\), we can add the following:

\Name{Theorem} V. --- \emph{If the sum of several polynomials \(r(x)\) with different multipliers is identically zero, each of them is identically zero.}

Indeed, let
\[r_0(x)+r_1(x)+r_2(x)+\ldots+r_k(x)=0\]
be such an identity, with \(\varepsilon_0'\), \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_k'\) as the multipliers of the \(k+1\) polynomials. Suppose these polynomials are not zero, and denote by \(\psi_{0\rho_0}'(x)\), \(\psi_{1\rho_1}'(x)\), \(\psi_{2\rho_2}'(x)\), \(\ldots\), \(\psi_{k\rho_k}'(x)\) the coefficients of the highest powers of \(u\) in \(r_0(x)\), \(r_1(x)\), \(r_2(x)\), \(\ldots\), \(r_k(x)\), in that order. In the identity, replace \(x\) successively by \(x+\omega'\), \(x+2\omega'\), \(\ldots\), \(x+k\omega'\). We have \(k+1\) equations in all, from which we deduce
\[\begin{vmatrix}r_0(x) & r_1(x) & \ldots & r_k(x) \\ r_0(x+\omega') & r_1(x+\omega') & \ldots & r_k(x+\omega') \\ \hdotsfor{4} \\ r_0(x+k\omega') & r_1(x+k\omega') & \ldots & r_k(x+k\omega')\end{vmatrix}=0.\]
Now if we expand the determinant, noting that \(u^{i}(x+j\omega')\) is \NFolio{FL84a}{226}equal to \([u(x)-j\omega']^{i}\), the preceding equation takes the form
\[\psi_0'(x)+\psi_1'(x)u(x)+\psi_2'(x)u^{2}(x)+\ldots+\psi_{\rho}'(x)u^{\rho}(x)=0,\]
where the functions \(\psi'(x)\) are singly periodic of the second kind with period \(\omega'\) and the same multiplier, equal to the product \(\varepsilon_0'\varepsilon_1'\varepsilon_2'\ldots\varepsilon_k'\). Thus, by Theorem I (No. \textbf{23}), each of these functions must be identically zero, in particular \(\psi_{\rho}'(x)\). But that is not possible, for we have
\[\psi_{\rho}'(x)=\begin{vmatrix}1 & 1 & \ldots & 1 \\ \varepsilon_0' & \varepsilon_1' & \ldots & \varepsilon_k' \\ \varepsilon_0'^{2} & \varepsilon_1'^{2} & \ldots & \varepsilon_k'^{2} \\ \hdotsfor{4} \\ \varepsilon_0'^{k} & \varepsilon_1'^{k} & \ldots & \varepsilon_k'^{k}\end{vmatrix}\psi_{0\rho_0}'(x)\psi_{1\rho_1}'(x)\ldots\psi_{k\rho_k}'(x),\]
which means that \(\psi_{\rho}'(x)\) is a product of factors none of which is zero by hypothesis.

Similarly:

\Name{Theorem} VI. --- \emph{If the sum of several polynomials \(r'(x)\) with different multipliers is identically zero, each of them is zero.}

\Name{Theorem} VII. --- \emph{If the sum of several polynomials \(\mathcal{R}\) is identically zero, and any two of them differ in at least one multiplier, each of them is identically zero.}

Indeed, let
\[\mathcal{R}_0+\mathcal{R}_1+\mathcal{R}_2+\ldots+\mathcal{R}_k=0\]
be such an identity.

I denote by \(\varepsilon_{\gamma_1}\), \(\varepsilon_{\gamma_2}\), \(\ldots\), \(\varepsilon_{\gamma_i}\) the distinct multipliers of the \(k+1\) polynomials \(\mathcal{R}\) for the period \(\omega\), and I call \(\mathcal{R}_{\gamma_1}\) the sum of those whose multiplier for \(\omega\) is \(\varepsilon_{\gamma_1}\); \(\mathcal{R}_{\gamma_2}\), \(\mathcal{R}_{\gamma_3}\), \(\ldots\), \(\mathcal{R}_{\gamma_i}\) denote the analogous sums.

The proposed identity then reads
\[\mathcal{R}_{\gamma_1}+\mathcal{R}_{\gamma_2}+\ldots+\mathcal{R}_{\gamma_i}=0.\]

Now in \(\mathcal{R}_{\gamma_1}\) the coefficients of the various powers of \(u'\) plainly admit the period of the second kind \(\omega\) with the same multiplier \(\varepsilon_{\gamma_1}\), and similarly for \(\mathcal{R}_{\gamma_2}\), \(\mathcal{R}_{\gamma_3}\), \(\ldots\), \(\mathcal{R}_{\gamma_i}\). Our identity is therefore of the form
\[r_{\gamma_1}'(x)+r_{\gamma_2}'(x)+\ldots+r_{\gamma_i}'(x)=0,\]
\NFolio{FL84a}{227}where the multipliers \(\varepsilon_{\gamma_1}\), \(\varepsilon_{\gamma_2}\), \(\ldots\), \(\varepsilon_{\gamma_i}\) are distinct, and consequently, by Theorem VI, the sums \(\mathcal{R}_{\gamma_1}\), \(\mathcal{R}_{\gamma_2}\), \(\ldots\), \(\mathcal{R}_{\gamma_i}\) are identically zero.

But the functions \(\mathcal{R}\) whose sum is \(\mathcal{R}_{\gamma_1}\) are plainly of the form \(r(x)\) and, moreover, have distinct multipliers for \(\omega'\). Hence by Theorem V each is zero, since \(\mathcal{R}_{\gamma_1}\) is zero, and the same is true of the functions \(\mathcal{R}\) making up \(\mathcal{R}_{\gamma_2}\), \(\mathcal{R}_{\gamma_3}\), \(\ldots\), \(\mathcal{R}_{\gamma_i}\), that is, of the \(k+1\) functions \(\mathcal{R}\).

From this we deduce the following proposition:

\Name{Theorem} VIII. --- \emph{Take two sums of polynomials \(\mathcal{R}\) such that within each sum any two polynomials differ in at least one multiplier: if the two sums are identical, the polynomials \(\mathcal{R}\) making them up are identical one for one, and consequently (Theorem IV) the coefficients of these polynomials are the same.}

\Head{\HeadMark{2-h442}{V. — Analytic Form of the Integrals}V. --- Analytic Form of the Integrals.}
\textbf{27.} We saw (No. \textbf{15}) that in every case \(P(y)=0\) admits \(m\) distinct integrals, each of which can take both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\). This property gives us the analytic form of the integrals. Indeed, it follows from the preceding chapter that each of these \(m\) solutions coincides with a polynomial \(\mathcal{R}(x,u,u')\), that is, with \emph{a polynomial in the two variables \(u\) and \(u'\) whose coefficients are doubly periodic functions of the second kind with periods \(\omega\) and \(\omega'\). Moreover, the two multipliers in this polynomial are two roots of the fundamental equations \(\Delta=0\) and \(\Delta'=0\).}

Any integral of \(P=0\) is therefore a sum of \(m\) polynomials \(\mathcal{R}\), and by Theorem VIII of No. \textbf{26}, it can be put in this form in only one way.

Thus \emph{the analytic form of a fundamental integral is that of a polynomial in the two variables \(x\) and \(Z(x)\), whose coefficients are doubly periodic functions of the second kind with the same multipliers, which are roots of the fundamental equations.}

\textbf{28.} When \(\nu=\nu'=m\), the \(m\) polynomials that express the fundamental integrals reduce to their terms independent of \(u\) \NFolio{FL84a}{228}and \(u'\), and these \(m\) integrals are doubly periodic of the second kind (No. \textbf{6}). This is what happens in the general case when at least one of the fundamental equations has no multiple roots.

The next most general case is the one in which both fundamental equations have multiple roots but none of their roots makes all the first-order minors on the left-hand side vanish. This is the case of No. \textbf{14}. Let us go back to the proposition and formulas \Go{en-eq-344-4}{(4)} in that section.

The first formula shows that \(\varphi_{11}(x)\) is doubly periodic of the second kind.

In the second, \(\varphi_{22}(x)\) differs from \(\varphi_{11}(x)\) only by a constant factor and so is also doubly periodic of the second kind. But then this second formula, which gives
\[\varphi_{21}(x)=\varphi_{21}'(x)+x[\varphi_{22}'(x)-\varphi_{22}(x)],\]
shows that \(\varphi_{21}(x)\) has the form \(\mathcal{P}'(x)\) with degree at most one.

In the third, \(\varphi_{33}(x)\) is doubly periodic of the second kind for the same reason as \(\varphi_{22}(x)\). Then \(\varphi_{32}(x)\), being a linear combination of \(\varphi_{21}(x)\) and \(\varphi_{11}(x)\), has the form \(\mathcal{P}'(x)\) with degree at most one. But then this third formula, which gives
\[\varphi_{31}(x)=\varphi_{31}'(x)+x[\varphi_{32}'(x)-\varphi_{32}(x)]+x^{2}[\varphi_{33}'(x)-\varphi_{33}(x)],\]
shows that \(\varphi_{31}(x)\) has the form \(\mathcal{P}'(x)\) with degree at most 2.

And so on. The function \(\varphi_{\mu\mu}(x)\) will be doubly periodic of the second kind. Then \(\varphi_{\mu,\mu-1}(x)\), \(\varphi_{\mu,\mu-2}(x)\), \(\ldots\), \(\varphi_{\mu,2}(x)\) \(\varphi_{\mu,1}(x)\) will have the form \(\mathcal{P}'(x)\), with degrees at most 1, 2, \(\ldots\), \(\mu-2\), \(\mu-1\), respectively.

The \(\mu\) elements \Go{en-eq-344-4}{(4)} of No. \textbf{14} thus fall exactly under the remark in No. \textbf{25}, and consequently, if we apply what was said there, we see that they are expressed as follows:
\[\EqKey{en-eq-452-1}\left\{\begin{aligned}&a_{11}, \\ &a_{22}+(b_{20}u+b_{21}u'), \\ &a_{33}+(b_{30}u+b_{31}u')+(c_{30}u^{2}+c_{31}uu'+c_{32}u'^{2}), \\ &\ldots, \\ &a_{ii}+(b_{i0}u+b_{i1}u')+(c_{i0}u^{2}+c_{i1}uu'+c_{i2}u'^{2})+\ldots+(h_{i0}u^{i-1}+\ldots+h_{i,i-1}u'^{i-1}), \\ &\ldots, \\ &a_{\mu\mu}+(b_{\mu0}u+b_{\mu1}u')+(c_{\mu0}u^{2}+c_{\mu1}uu'+c_{\mu2}u'^{2})+\ldots+(l_{\mu0}u^{\mu-1}+\ldots+l_{\mu,\mu-1}u'^{\mu-1}),\end{aligned}\right.\tag{1}\]
\NFolio{FL84a}{229}where the coefficients \(a\), \(b\), \(c\), \(\ldots\), \(h\), \(\ldots\), \(l\) denote doubly periodic functions of the second kind with multipliers \(\varepsilon\) and \(\varepsilon'\), and none of the coefficients \(b_{20}\), \(b_{21}\), \(c_{30}\), \(c_{32}\), \(\ldots\), \(h_{i0}\), \(h_{i,i-1}\), \(\ldots\), \(l_{\mu0}\), \(l_{\mu,\mu-1}\) that multiply the highest powers of \(u\) and \(u'\) is identically zero.

There are also certain relations among the coefficients. For instance, the coefficients that multiply the highest powers of \(u\) and \(u'\) differ from one another only by constant factors. Indeed, the same remark in No. \textbf{25} gives
\[h_{i0}=(-1)^{i-1}\varphi_{ii}'(x),\quad h_{i,i-1}=(-1)^{i-1}\varphi_{ii}(x).\]
Now \(\varphi_{ii}(x)\) and \(\varphi_{ii}'(x)\) differ from \(\varphi_{11}(x)\) and \(\varphi_{11}'(x)\), that is, from \(a_{11}\), only by constant factors. If, then, we set
\[\varphi_{ii}(x)=C_ia_{11},\quad \varphi_{ii}'(x)=C_i'a_{11},\]
we get
\[h_{i0}=(-1)^{i-1}C_i'a_{11},\quad h_{i,i-1}=(-1)^{i-1}C_ia_{11},\]
and consequently all the coefficients that multiply the highest powers of \(u\) and \(u'\) differ from one another only by constant factors.

The proposition of No. \textbf{14} thus gives the following:

\emph{When both fundamental equations have multiple roots but none of these roots makes all the first-order minors vanish, each root of \(\Delta=0\) is associated with a root of \(\Delta'=0\) of the same multiplicity. Let \(n\) be the common number of distinct roots; let \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_n\) be these roots for \(\Delta=0\) and \(\varepsilon_1'\), \(\varepsilon_2'\), \(\ldots\), \(\varepsilon_n'\) the corresponding associated roots of \(\Delta'=0\); let \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) be the common multiplicities of the paired roots. There is a fundamental system of integrals divided into \(n\) groups corresponding to the \(n\) pairs of associated roots, and the \(\mu\) elements of the group for the pair \((\varepsilon,\varepsilon')\), of multiplicity \(\mu\), have analytic form \Go{en-eq-452-1}{(1)}, that is, they coincide with polynomials \(\mathcal{R}_0\), \(\mathcal{R}_1\), \(\ldots\), \(\mathcal{R}_{\mu-1}\) of degrees 0, 1, 2, \(\ldots\), \(\mu-1\) and multipliers \(\varepsilon\) and \(\varepsilon'\). The coefficients \(b_{20}\), \(b_{21}\), \(c_{30}\), \(c_{32}\), \(\ldots\), \(l_{\mu0}\), \(l_{\mu,\mu-1}\) that multiply the highest powers of \(u\) and \(u'\) are all nonzero and differ from one another only by constant factors. This fundamental system contains the greatest possible number of distinct integrals doubly periodic of the second} \NFolio{FL84a}{230}\emph{kind, and these also give the greatest possible number of distinct integrals singly periodic of the second kind for each of the two periods.}

\textbf{29.} Turning finally to an arbitrary case, I observe that \(P=0\) admits (No. \textbf{15}) a fundamental system of integrals comprising: 1° \(N\) functions \(D(x)\); 2° \(\nu-N\) functions \(S(x)\); 3° \(\nu'-N\) functions \(S'(x)\); 4° \(m-(\nu+\nu'-N)\) functions \(T(x)\), all these integrals being able to take both forms \(\mathcal{P}(x)\) and \(\mathcal{P}'(x)\). Hence the following general proposition, which follows from Nos. \textbf{18}, \textbf{19}, and \textbf{24}:

\emph{\(P=0\) always admits \(m\) polynomials \(\mathcal{R}\) as distinct integrals. Their multipliers are the roots of the fundamental equations. A polynomial belonging to multipliers \(\varepsilon\) and \(\varepsilon'\), which are multiple roots of multiplicities \(\mu\) and \(\mu'\), has degree less than \(\mu'\) in \(u\) and less than \(\mu\) in \(u'\). Of these polynomials, \(N\) are independent of \(u\) and \(u'\), \(\nu-N\) of \(u'\), and \(\nu'-N\) of \(u\), so that this fundamental system contains at once the greatest possible number of distinct integrals singly periodic of the second kind for each period, and among them all the solutions doubly periodic of the second kind.}

\textbf{30.} I will examine the special case in which the differential equation \(P=0\) is of the second order.

Let us return to No. \textbf{16}. There are four cases to consider:

1° \(\nu=2\), \(\nu'=2\). Then \(P=0\) admits two distinct integrals \(D(x)\).

2° \(\nu=1\), \(\nu'=1\). Under this assumption I found the fundamental system
\[\begin{aligned}y_1&=D(x), \\ y_2&=\varphi(x)+CxD(x)=\varphi'(x)+C'xD(x),\end{aligned}\]
where \(C\) and \(C'\) are nonzero. This is the case of No. \textbf{28}, and consequently we have
\[\begin{gathered}y_2=a_{22}+b_{20}u+b_{21}u', \\ b_{20}=-C'D(x),\quad b_{21}=-CD(x),\end{gathered}\]
which gives
\[\begin{aligned}y_1&=D(x), \\ y_2&=\varpi_0(x)-C'D(x)u-CD(x)u',\end{aligned}\]
with \(\varpi_0(x)\) identical to \(a_{22}\).

\NFolio{FL84a}{231}3° \(\nu=1\), \(\nu'=2\). For this case we found the system
\[\begin{aligned}y_1&=D(x), \\ y_2&=\varphi(x)+CxD(x)=S'(x),\end{aligned}\]
where \(C\) is nonzero. By No. \textbf{18}, we therefore have
\[\begin{aligned}y_2&=\varpi_0(x)+\varpi_1(x)u', \\ \varpi_1(x)&=-CD(x),\end{aligned}\]
which gives
\[\begin{aligned}y_1&=D(x), \\ y_2&=\varpi_0(x)-CD(x)u'.\end{aligned}\]

4° \(\nu=2\), \(\nu'=1\). Similarly (No. \textbf{19}) we have
\[\begin{aligned}y_1&=D(x), \\ y_2&=\varpi_0(x)-C'D(x)u,\end{aligned}\]
with \(C'\) nonzero.

These four cases can be represented empirically by a single set of formulas
\[\begin{aligned}y_1&=\varpi(x), \\ y_2&=\varpi_0(x)+C'(\nu'-2)\varpi(x)u+C(\nu-2)\varpi(x)u',\end{aligned}\]
the factors \(\nu-2\) and \(\nu'-2\) making the terms in \(u\) and \(u'\) vanish when they should.

If I now replace the functions \(u\) and \(u'\) by their values
\[u=+\frac{\omega\omega'}{2\pi\sqrt{-1}}\left[Z(x)-\frac{qx}{\omega}\right],\quad u'=-\frac{\omega\omega'}{2\pi\sqrt{-1}}\left[Z(x)-\frac{q'x}{\omega'}\right],\]
the following fundamental system covers every case for the second-order equation:
\[y_1=\varpi(x),\quad y_2=\varpi_0(x)+Ax\varpi(x)+BZ(x)\varpi(x),\]
where \(\varpi_0(x)\) and \(\varpi(x)\) are doubly periodic of the second kind. The constants \(A\) and \(B\) are zero if \(\nu\) and \(\nu'\) are both equal to 2. Otherwise at least one is nonzero, and then \(\varpi_0(x)\) and \(\varpi(x)\) always have the same multipliers. We have \(A=-\frac{Bq}{\omega}\) when \(\nu=2\), \(\nu'=1\), and \(A=-\frac{Bq'}{\omega'}\) when \(\nu=1\), \(\nu'=2\).

\NFolio{FL84a}{232}\textbf{31.} I will look for the fundamental system \(y_1\), \(y_2\) for a second-order differential equation by quite a different route.

First, here are a few general properties.

Consider the equation \(P=0\), of order \(m\). Let \(\varpi(x)\) be a doubly periodic integral of the second kind, with periods \(\omega\) and \(\omega'\) and multipliers \(\varepsilon_1\) and \(\varepsilon_1'\). These multipliers satisfy the fundamental equations \(\Delta=0\) and \(\Delta'=0\), respectively.

If in \(P=0\) we set
\[y=\varpi(x)\int z\,dx,\]
we get the transformed equation of order \(m-1\)
\[Q(z)=\frac{d^{m-1}z}{dx^{m-1}}+q_1\frac{d^{m-2}z}{dx^{m-2}}+\ldots+q_{m-1}z=0.\]
This transformed equation will have \Fn{\emph{Annales de l'École Normale supérieure}, p. 60; 1883.} single-valued, doubly periodic coefficients with periods \(\omega\) and \(\omega'\), and its general integral will be single-valued. In addition:

\emph{If \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\), \(\varepsilon_m\) denote the \(m\) roots of the fundamental equation \(\Delta=0\), and \(\varepsilon_1'\), \(\varepsilon_2'\), \(\varepsilon_3'\), \(\ldots\), \(\varepsilon_m'\) the \(m\) roots of the fundamental equation \(\Delta'=0\), the \(m-1\) roots of the fundamental equations for \(Q(z)=0\) will be, respectively, the quotients \(\frac{\varepsilon_2}{\varepsilon_1}\), \(\frac{\varepsilon_3}{\varepsilon_1}\), \(\ldots\), \(\frac{\varepsilon_m}{\varepsilon_1}\), and the quotients \(\frac{\varepsilon_2'}{\varepsilon_1'}\), \(\frac{\varepsilon_3'}{\varepsilon_1'}\), \(\ldots\), \(\frac{\varepsilon_m'}{\varepsilon_1'}\).}

Now what are the properties of the integral \(\int\mathcal{G}(x)dx\), assumed single-valued, when \(\mathcal{G}(x)\) is doubly periodic of the second kind with periods \(\omega\) and \(\omega'\) and multipliers \(\varepsilon\) and \(\varepsilon'\)? We can deduce them from the very definition of periodicity and find the analytic form of \(\int\mathcal{G}(x)dx\) in every case.

Suppose first that \(\varepsilon\) and \(\varepsilon'\) both differ from unity. If I denote any integral of \(\mathcal{G}(x)dx\) by \(G(x)\), I have
\[\frac{dG(x)}{dx}=\mathcal{G}(x),\]
and I deduce from it that
\[\frac{dG(x+\omega)}{dx}=\mathcal{G}(x+\omega)=\varepsilon\mathcal{G}(x).\]
\NFolio{FL84a}{233}The functions \(G(x+\omega)\) and \(\varepsilon G(x)\) therefore have the same derivative. I conclude that
\[G(x+\omega)=\varepsilon G(x)+C.\]
Similarly we have
\[G(x+\omega')=\varepsilon'G(x)+C'.\]
These are the properties of any integral.

The indefinite integral will be \(G(x)+C_1\), where \(C_1\) is an arbitrary constant, and we have
\[\begin{aligned}&G(x+\omega)+C_1=\varepsilon G(x)+C+C_1=\varepsilon[G(x)+C_1]+(\varepsilon-1)\left(\frac{C}{\varepsilon-1}-C_1\right), \\ &G(x+\omega')+C_1=\varepsilon'[G(x)+C_1]+(\varepsilon'-1)\left(\frac{C'}{\varepsilon'-1}-C_1\right).\end{aligned}\]
Now \(G(x+\omega+\omega')\) can be expressed in the following two ways:
\[\begin{aligned}\varepsilon G(x+\omega')+C&=\varepsilon\varepsilon'G(x)+C'\varepsilon+C, \\ \varepsilon'G(x+\omega)+C'&=\varepsilon'\varepsilon G(x)+C\varepsilon'+C';\end{aligned}\]
consequently,
\[C'\varepsilon+C=C\varepsilon'+C'\text{ or }\frac{C}{\varepsilon-1}=\frac{C'}{\varepsilon'-1}.\]

So if we take for the value of \(C_1\)
\[C_1=\frac{C}{\varepsilon-1}=\frac{C'}{\varepsilon'-1},\]
which is allowed since \(\varepsilon\) and \(\varepsilon'\) differ from unity, and set
\[G(x)+C_1=g(x),\]
the particular integral \(g(x)\) will satisfy
\[\begin{aligned}g(x+\omega)&=\varepsilon g(x), \\ g(x+\omega')&=\varepsilon'g(x),\end{aligned}\]
and will therefore also be doubly periodic of the second kind with the same periods and multipliers as \(\mathcal{G}(x)\).

Suppose next that one of the two multipliers of \(\mathcal{G}(x)\) \NFolio{FL84a}{234}is equal to unity, say \(\varepsilon'=1\). Once again I denote any integral of \(\mathcal{G}(x)dx\) by \(G(x)\). I will have
\[\begin{aligned}G(x+\omega)&=\varepsilon G(x)+C, \\ G(x+\omega')&=G(x)+C'.\end{aligned}\]
But from this we get
\[\begin{aligned}G(x+\omega+\omega')&=\varepsilon G(x+\omega')+C=\varepsilon G(x)+C'\varepsilon+C, \\ G(x+\omega+\omega')&=G(x+\omega)+C'=\varepsilon G(x)+C+C'\end{aligned},\]
and hence
\[C'\varepsilon=C'\text{ or }C'(\varepsilon-1)=0,\]
that is, \(C'=0\). Thus \(G(x)\) admits the period \(\omega'\). So does the indefinite integral \(G(x)+C_1\). We also have
\[G(x+\omega)+C_1=\varepsilon[G(x)+C_1]+C-C_1(\varepsilon-1).\]

So if we take for the value of the arbitrary constant \(C_1\)
\[C_1=\frac{C}{\varepsilon-1}\]
and set
\[G(x)+C_1=g(x),\]
the particular integral \(g(x)\) will satisfy
\[\begin{aligned}g(x+\omega)&=\varepsilon g(x), \\ g(x+\omega')&=g(x)\end{aligned}\]
and will therefore again be a doubly periodic function of the second kind with the same multipliers as \(\mathcal{G}(x)\).

Thus, \emph{when the multipliers of \(\mathcal{G}(x)\) are not both equal to unity, we can always choose the constant of integration so that the single-valued integral \(\int\mathcal{G}(x)dx\) is also doubly periodic of the second kind, with the same multipliers as \(\mathcal{G}(x)\).}

In general this is no longer true when \(\varepsilon\) and \(\varepsilon'\) are both equal to unity, that is, when \(\mathcal{G}(x)\) is of the first kind. The \NFolio{FL84a}{235}preceding argument fails, and in this case, for every integral \(G(x)\) of \(\mathcal{G}(x)dx\), we have
\[\EqKey{en-eq-478-1}\left\{\begin{aligned}G(x+\omega)&=G(x)+C, \\ G(x+\omega')&=G(x)+C'.\end{aligned}\right.\tag{1}\]
It may happen, however, that one or both of the constants \(C\) and \(C'\) are zero. In the latter case \(G(x)\) is doubly periodic of the first kind. What, then, is the analytic form of \(G(x)\) that applies when \(C\) and \(C'\) are not both zero? It will follow from equations \Go{en-eq-478-1}{(1)}.

Indeed, by these equations, \(G(x)-\frac{Cx}{\omega}\) admits the period \(\omega\) and increases by \(\frac{C'\omega-C\omega'}{\omega}\) when \(x\) is replaced by \(x+\omega'\). Now, by the properties of the function \(u(x)\), \(\frac{C'\omega-C\omega'}{\omega\omega'}u(x)\) also admits the period \(\omega\) and decreases by \(\frac{C'\omega-C\omega'}{\omega}\) when \(x\) is replaced by \(x+\omega'\). Thus the function
\[G(x)-\frac{Cx}{\omega}+\frac{C'\omega-C\omega'}{\omega\omega'}u(x)\]
is doubly periodic of the first kind. Let us denote it by \(\chi(x)\); then
\[G(x)=\chi(x)+\frac{Cx}{\omega}+\frac{C\omega'-C'\omega}{\omega\omega'}u(x),\]
or, on replacing \(x\) by its equal \(-u(x)-u'(x)\),
\[G(x)=\chi(x)-\frac{C'}{\omega'}u(x)-\frac{C}{\omega}u'(x).\]
This is the analytic form of \(G(x)\).

Thus, \emph{when \(\mathcal{G}(x)\) is doubly periodic of the first kind, every integral of \(\mathcal{G}(x)dx\) is of the form}
\[\chi(x)+A_0u(x)+A_1u'(x),\]
\emph{where \(\chi(x)\) is doubly periodic of the first kind and \(A_0\) and \(A_1\) denote constants, which may also be zero.}

\NFolio{FL84a}{236}\textbf{32.} With this in hand, suppose that the differential equation \(P=0\) is of the second order.

\(P=0\) always admits a doubly periodic integral of the second kind. Let us denote it by \(\varpi(x)\) and set, in \(P=0\),
\[y=\varpi(x)\int z\,dx.\]
The transformed equation \(Q(z)=0\) is of the first order and of the same kind as \(P(y)=0\). It admits an integral \(\mathcal{G}(x)\) that is doubly periodic of the second kind.

If we now set
\[\begin{aligned}y_1&=\varpi(x), \\ y_2&=\varpi(x)\int\mathcal{G}(x)dx,\end{aligned}\]
\(y_1\) and \(y_2\) form a fundamental system of solutions of \(P=0\).

Now let \(\varepsilon_1\) and \(\varepsilon_1'\) be the multipliers of \(\varpi(x)\), roots of \(\Delta=0\) and \(\Delta'=0\), and let \(\varepsilon_2\) and \(\varepsilon_2'\) be the other roots of these two fundamental equations. By what precedes, the multipliers of \(\mathcal{G}(x)\) are the quotients \(\frac{\varepsilon_2}{\varepsilon_1}\) and \(\frac{\varepsilon_2'}{\varepsilon_1'}\).

If, then, these two quotients are not both equal to unity, that is, if at least one of the fundamental equations has unequal roots, we can choose the constant of integration so that the integral \(\int\mathcal{G}(x)dx\), which is single-valued, is doubly periodic of the second kind with the same multipliers \(\frac{\varepsilon_2}{\varepsilon_1}\) and \(\frac{\varepsilon_2'}{\varepsilon_1'}\) as \(\mathcal{G}(x)\). Then \(y_2\) itself will be doubly periodic of the second kind, with multipliers \(\varepsilon_1\times\frac{\varepsilon_2}{\varepsilon_1}\) and \(\varepsilon_1'\times\frac{\varepsilon_2'}{\varepsilon_1'}\), or \(\varepsilon_2\) and \(\varepsilon_2'\).

If, on the contrary, the two quotients are equal to unity, that is, if the roots in each of the two fundamental equations are equal, \(\varepsilon_2=\varepsilon_1\), \(\varepsilon_2'=\varepsilon_1'\), then \(\mathcal{G}(x)\) is doubly periodic of the first kind, and in general \(\int\mathcal{G}(x)dx\) will have the form
\[\chi(x)+A_0u(x)+A_1u'(x),\]
so that
\[y_2=\varpi_0(x)+A_0\varpi(x)u(x)+A_1\varpi(x)u'(x),\]
where \(\varpi_0(x)\) is doubly periodic of the second kind with the same multipliers \(\varepsilon_1\) and \(\varepsilon_1'\) as \NFolio{FL84a}{237}\(\varpi(x)\), and where \(A_0\) and \(A_1\) denote constants, which may also be zero.

These results agree completely with those we found in No. \textbf{30}.

\textbf{33.} To close this work, I return to the general case in which \(P=0\) is of order \(m\), and I will prove a theorem about the solutions that have the form of the fundamental integrals, namely, that of a polynomial in the two variables \(u(x)\) and \(u'(x)\), with coefficients doubly periodic of the second kind and having the same multipliers \(\varepsilon\) and \(\varepsilon'\).

\emph{If the polynomial \(\mathcal{R}(x,u,u')\) is an integral of \(P=0\), so are all its successive partial derivatives with respect to the two variables \(u\) and \(u'\), with the doubly periodic coefficients of the second kind treated as constants.}

Indeed, since \(\mathcal{R}[x,u(x),u'(x)]\) is a solution, so is
\[\EqKey{en-eq-490-1}\mathcal{R}[x+k\omega+k'\omega',u(x+k\omega+k'\omega'),u'(x+k\omega+k'\omega')],\tag{1}\]
whatever the integers \(k\) and \(k'\) may be. Now we have
\[\begin{aligned}u(x+k\omega+k'\omega')&=u(x)-k'\omega', \\ u'(x+k\omega+k'\omega')&=u'(x)-k\omega.\end{aligned}\]
It follows that expression \Go{en-eq-490-1}{(1)} is identical to
\[\varepsilon^{k}\varepsilon'^{k'}\mathcal{R}[x,u-k'\omega',u'-k\omega],\]
and therefore \(\mathcal{R}[x,u-k'\omega',u'-k\omega]\) is an integral. Now it expands as follows:
\[\begin{aligned}&\mathcal{R}(x,u,u')-\frac{k'\omega'}{1}\frac{\partial\mathcal{R}}{\partial u}-\frac{k\omega}{1}\frac{\partial\mathcal{R}}{\partial u'}+\frac{(k'\omega')^{2}}{1\cdot 2}\frac{\partial^{2}\mathcal{R}}{\partial u^{2}}+\frac{(k\omega)^{2}}{1\cdot 2}\frac{\partial^{2}\mathcal{R}}{\partial u'^{2}} \\ &\quad +\frac{2\cdot (k\omega)(k'\omega')}{1\cdot 2}\frac{\partial^{2}\mathcal{R}}{\partial u\cdot \partial u'}+\ldots.\end{aligned}\]
Since this expansion satisfies \(P=0\) for infinitely many values \NFolio{FL84a}{238}chosen independently for \(k\omega\) and \(k'\omega'\), the coefficients \(\frac{\partial\mathcal{R}}{\partial u}\), \(\frac{\partial\mathcal{R}}{\partial u'}\), \(\frac{\partial^{2}\mathcal{R}}{\partial u^{2}}\), \(\frac{\partial^{2}\mathcal{R}}{\partial u'^{2}}\), \(\frac{\partial^{2}\mathcal{R}}{\partial u\cdot \partial u'}\), \(\ldots\), multiplying the powers of \(k\omega\) and \(k'\omega'\), are also integrals. This proves the theorem.

We see in particular that \emph{among the terms of highest degree in \(\mathcal{R}(x,u,u')\), each coefficient is an integral.}

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. Addition to a memoir (1884)}
\Source{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (3) 1 (1884), pp.~405--408}
\PaperTitle{\NFolio{FL84b}{405}Addition to a Memoir on Linear Differential Equations,}
\Center{\Name{By} M. G. Floquet,}
\Center{Professor at the Faculty of Sciences in Nancy.}
Let \(f(x)\) be a function assumed to be single-valued around the point \(x=0\), with an essential singularity at that point. Suppose further that \(x=0\) is an isolated singular point, that is, that there are no poles or essential singular points arbitrarily close to the origin. In that case \(f(x)\) can be expanded in a two-sided series in positive and negative integer powers of \(x\), converging in the domain about the origin. The derivatives \(f'(x)\), \(f''(x)\), \(\ldots\), \(f^{(i)}(x)\), \(\ldots\) can also be expanded in this way. But the same is by no means always true of the logarithmic derivative \(\frac{f'(x)}{f(x)}\) or of the functions \(\frac{f^{(i)}(x)}{f(x)}\).

If \(f(x)\) has no zeros arbitrarily close to the origin, \(\frac{f^{(i)}(x)}{f(x)}\) will have no discontinuity arbitrarily close to the point \(x=0\) and can be expanded in a convergent two-sided series. But the equation \(f(x)=0\) may have infinitely many solutions in every domain about the point \(x=0\), however small, in which case \(\frac{f^{(i)}(x)}{f(x)}\) will have infinitely many poles. This ratio can then no longer be expanded in the same way as \(f(x)\).

This is why a restriction is needed in a remark and a \NFolio{FL84b}{406}theorem I stated in an earlier memoir, published as a supplement to vol. VIII of the \emph{Annales de l'École Normale supérieure}, in 1879. The subject was a linear differential equation
\[P(y)=\frac{d^{m}y}{dx^{m}}+p_1\frac{d^{m-1}y}{dx^{m-1}}+\ldots+p_my=0\]
whose coefficients have the form \(\sum\limits_{-\infty}^{+\infty}C_ix^{i}\), that is, can be expanded in convergent two-sided series in the domain about zero.

On page 17 (No. \textbf{18}) I assume that there is an integral of the form \(x^{\rho}\psi(x)\), where \(\psi(x)\) denotes a function holomorphic in the domain about the origin and nonzero at that point, and I make the substitution
\[y=x^{\rho}\psi(x)\int z\,dx.\]
I get the transformed equation in \(z\)
\[Q(z)=\frac{d^{m-1}z}{dx^{m-1}}+q_1\frac{d^{m-2}z}{dx^{m-2}}+\ldots+q_{m-1}z=0,\]
whose coefficients \(q\) are given by the formulas marked (1). I observe that \(q_k\) is \(p_k\) plus a sum of terms such as \(\sum\limits_{0}^{h}C_{\alpha}x^{-\alpha}\frac{\psi^{(h-\alpha)}(x)}{\psi(x)}\), where \(\psi^{(h-\alpha)}(x)\) is the \((h-\alpha)\)th derivative of \(\psi(x)\), and conclude that the coefficients \(q\) are single-valued and continuous in the domain about the point \(x=0\), except at the point itself, and are therefore of the form \(\sum\limits_{-\infty}^{+\infty}C_ix^{i}\), like the coefficients \(p\). This conclusion is entirely rigorous. But the remark that follows it (p. 18, line 3) needs to be completed. ``For the coefficients \(q\) to have these properties, it is not necessary that \(\psi(x)\) have only positive powers of \(x\) in its expansion: it is enough that \(\psi(x)\) be of the form \(\sum\limits_{-\infty}^{+\infty}C_ix^{i}\).'' We must add, in light of what was said above: ``and that \(\psi(x)\) have no zeros arbitrarily close to the origin.''

\NFolio{FL84b}{407}It follows that the theorem stated on page 121 (No. \textbf{95}) must be corrected. Although it is always possible to decompose the expression \(P(y)\) into symbolic prime factors, we cannot always assume that they have the form \(\frac{dy}{dx}-y\sum\limits_{-\infty}^{+\infty}C_ix^{i}\). For this form to be possible, it is necessary and sufficient that the functions denoted by \(\varphi_1(x)\), \(\varphi_2(x)\), \(\ldots\), \(\varphi_m(x)\) have no zeros arbitrarily close to the origin. For example, we have
\[\begin{aligned}&\frac{d^{2}y}{dx^{2}}-\frac{1}{x^{4}}\left(\sin^{2}\frac{1}{x}-\cos\frac{1}{x}\right)y \\ &\quad =\left[\frac{dy}{dx}+\frac{1}{x}\left(1+\frac{1}{x}\sin\frac{1}{x}\right)y\right]\left[\frac{dy}{dx}-\frac{1}{x}\left(1+\frac{1}{x}\sin\frac{1}{x}\right)y\right],\end{aligned}\]
whereas there is not a single decomposition of
\[\frac{d^{2}y}{dx^{2}}+\frac{2}{x}\frac{dy}{dx}+\frac{1}{x^{4}}y=\left[\frac{dy}{dx}+\frac{1}{x}\left(2-\frac{1}{x}\cot\frac{1}{x}\right)y\right]\left(\frac{dy}{dx}+\frac{1}{x^{2}}\cot\frac{1}{x}y\right)\]
in which the factors have the form in question.

Proposition I (p. 122) must therefore be stated as follows:

\emph{If the expression \(P(y)\) can be decomposed into symbolic factors of the form \(\frac{dy}{dx}-y\sum\limits_{-\infty}^{+\infty}C_ix^{i}\), the degree \(\gamma\) of its indicial function is equal to the total number \(j\) of regular factors in this decomposition.}

Proposition II is correct because of the remark at the bottom of page 124. Theorems I, II, and III on page 125 still follow from the two preceding propositions. As for the few arguments that follow, it is too easy to see what has to be changed for us to dwell on them.

Since I have been led back to this question of decomposing a linear differential expression into symbolic factors, I will close by applying it to the case in which \(P(y)=0\) has periodic coefficients and the integral is single-valued.

Suppose the coefficients are singly periodic; \(P(y)=0\) always admits as an integral a periodic function \(v_1\) of the second kind. \NFolio{FL84b}{408}I set \(y=v_1\int z\,dx\). The transformed equation \(Q(z)=0\), of order \(m-1\), has the same form as \(P(y)=0\), and I have an integral \(v_2\) like \(v_1\). I set \(z=v_2\int t\,dx\), and from the equation in \(t\) I get \(v_3\) in the same way, and so on up to \(v_m\). Consider the decomposition into symbolic prime factors
\[P=A_mA_{m-1}\ldots A_2A_1\]
associated with the fundamental system
\[y_1=v_1,\quad y_2=v_1\int v_2\,dx,\quad \ldots,\quad y_m=v_1\int v_2\,dx\ldots\int v_m\,dx.\]
We have
\[A_i=\frac{dy}{dx}-a_iy,\quad a_i=\frac{d}{dx}\log(v_1v_2\ldots v_i)\quad (i=1,2,3,\ldots,m).\]
Now the product \(v_1v_2\ldots v_i\) is periodic of the second kind, so its logarithmic derivative \(a_i\) is periodic of the first kind. Consequently, in this case the expression \(P(y)\) can always be decomposed into \(m\) factors with periodic coefficients.

The same argument will prove that if the coefficients of \(P(y)\) are doubly periodic, there is always a decomposition with doubly periodic coefficients. Take, for example, the equation
\[\frac{d^{2}y}{dx^{2}}+k^{2}\frac{\operatorname{sn}x\operatorname{cn}x}{\operatorname{dn}x}\frac{dy}{dx}+y\operatorname{dn}^{2}x=0,\]
where \(k\) denotes the modulus and the coefficients have periods \(2K\) and \(2K'\sqrt{-1}\). It admits the two solutions \(\operatorname{sn}x\) and \(\operatorname{cn}x\), which are doubly periodic of the second kind, with multipliers equal to \(-1\) for the period \(2K\), and with multipliers \(+1\) and \(-1\) for the period \(2K'\sqrt{-1}\). Its left-hand side decomposes as
\[\left(\frac{dy}{dx}-a_2y\right)\left(\frac{dy}{dx}-a_1y\right),\]
with \(a_1\) and \(a_2\) given by
\[a_1=-\frac{\operatorname{sn}x\operatorname{dn}x}{\operatorname{cn}x},\quad a_2=\frac{\operatorname{sn}x\operatorname{dn}x}{\operatorname{cn}x}-k^{2}\frac{\operatorname{sn}x\operatorname{cn}x}{\operatorname{dn}x},\]
functions that are indeed of the first kind.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Floquet wrote these papers in French. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Linear differential equations}
\TermRow{1}{équation différentielle}{differential equation, linear differential equation}{FL83-47}{1, p.~47. \Go{ref-5}{[5] Goursat}, p.~33}
\TermRow{2}{coefficients périodiques; fonction périodique; périodique}{periodic coefficients, periodic function}{FL83-47}{1, p.~47. \Go{ref-11}{[11] Whittaker and Watson}, p.~596}
\TermRow{3}{intégrale}{integral}{FL83-47}{1, p.~47. \Go{ref-3}{[3] Forsyth}, p.~25; \Go{ref-4}{[4] Forsyth~IV}, p.~403. Of a differential equation: a solution.}
\TermRow{4}{intégrale générale; intégrale particulière}{general integral, particular integral}{FL83-47}{1, p.~47. \Go{ref-5}{[5] Goursat}, p.~73}
\TermRow{5}{intégrales distinctes; solutions distinctes; distinctes}{distinct integrals}{FL83-48}{1, p.~48. \Go{ref-2}{[2] Craig}, p.~503 (\emph{linearly independent}). Floquet means linearly independent ones.}
\TermRow{6}{système fondamental; systèmes fondamentaux}{fundamental system}{FL83-48}{1, p.~48}
\TermRow{7}{expression différentielle}{differential expression}{FL84b-407}{3, p.~407}
\TermRow{8}{facteurs premiers symboliques}{symbolic prime factors}{FL84b-406}{3, p.~406. \Go{ref-2}{[2] Craig}, p.~389. Factors of the first order of a differential expression.}
\TermRow{9}{fonction déterminante}{indicial function}{FL84b-407}{3, p.~407. \Go{ref-2}{[2] Craig}, p.~379; \Go{ref-4}{[4] Forsyth~IV}, p.~231}
\TermRow{10}{équation caractéristique}{characteristic equation}{FL83-88}{1, p.~88. Of an equation with constant coefficients.}
\Subhead{Periodic functions and their multipliers}
\TermRow{11}{période}{period}{FL83-47}{1, p.~47. \Go{ref-3}{[3] Forsyth}, p.~85; \Go{ref-11}{[11] Whittaker and Watson}, p.~72}
\TermRow{12}{doublement périodique}{doubly periodic}{FL83-88}{1, p.~88. \Go{ref-3}{[3] Forsyth}, p.~87 (\emph{doubly-periodic}); \Go{ref-11}{[11] Whittaker and Watson}, p.~459 (\emph{doubly-periodic})}
\TermRow{13}{de première espèce; de seconde espèce; première espèce; seconde espèce}{of the first kind, of the second kind}{FL83-48}{1, p.~48. \Go{ref-3}{[3] Forsyth}, p.~189. A periodic function of the first kind is periodic in the usual sense.}
\TermRow{14}{fonction périodique de seconde espèce}{periodic function of the second kind}{FL83-48}{1, p.~48. \Go{ref-4}{[4] Forsyth~IV}, p.~410 (\emph{periodic of the second kind}); \Go{ref-2}{[2] Craig}, p.~503 (\emph{doubly periodic of the second kind}). A function that is multiplied by a constant when a period is added. Solutions of this kind are now called Floquet solutions.}
\TermRow{15}{multiplicateur}{multiplier}{FL83-48}{1, p.~48. \Go{ref-11}{[11] Whittaker and Watson}, p.~463; \Go{ref-4}{[4] Forsyth~IV}, p.~410. Now called a Floquet multiplier.}
\TermRow{16}{équation fondamentale}{fundamental equation}{FL83-48}{1, p.~48. \Go{ref-4}{[4] Forsyth~IV}, p.~409; \Go{ref-7}{[7] Ince}, p.~381 (\emph{characteristic equation}). Fuchs's word; today the characteristic equation of the substitution that belongs to the period.}
\Subhead{Groups of solutions}
\TermRow{17}{groupe partiel}{partial group}{FL83-76}{1, p.~76. \Go{ref-4}{[4] Forsyth~IV}, p.~416 (\emph{sub-group}). Some of the elements of a group.}
\TermRow{18}{sous-groupe}{subgroup}{FL83-48}{1, p.~48. \Go{ref-2}{[2] Craig}, p.~76 (\emph{sub-group}); \Go{ref-4}{[4] Forsyth~IV}, p.~416 (\emph{sub-group}). A partial group in which every element is derived from the last by differentiation. These groups are sets of solutions, not groups in the sense of today.}
\TermRow{19}{couple}{pair}{FL84a-202}{2, p.~202}
\TermRow{20}{déterminant; mineurs}{determinant, minor}{FL83-48}{1, p.~48. \Go{ref-9}{[9] Netto, tr. Cole}, p.~153; \Go{ref-1}{[1] Chrystal}, p.~489}
\TermRow{21}{degré de multiplicité; ordre de multiplicité; multiplicité}{multiplicity}{FL83-48}{1, p.~48}
\TermRow{22}{ordre}{order}{FL83-48}{1, p.~48}
\TermRow{23}{indice}{index}{FL83-55}{1, p.~55}
\Subhead{Functions of a complex variable}
\TermRow{24}{fonction uniforme; uniforme}{single-valued function, single-valued}{FL83-47}{1, p.~47. \Go{ref-3}{[3] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-2}{[2] Craig}, p.~52 (\emph{uniform}); \Go{ref-11}{[11] Whittaker and Watson}, p.~412 (\emph{one-valued})}
\TermRow{25}{holomorphe}{holomorphic}{FL84b-406}{3, p.~406. \Go{ref-3}{[3] Forsyth}, p.~26; \Go{ref-6}{[6] Harkness and Morley}, p.~161}
\TermRow{26}{polynôme entier; polynome entier; polynôme; polynome}{polynomial}{FL83-48}{1, p.~48. \Go{ref-11}{[11] Whittaker and Watson}, p.~95; \Go{ref-6}{[6] Harkness and Morley}, p.~101}
\TermRow{27}{point singulier; points singuliers; singularité}{singular point, singularity}{FL83-47}{1, p.~47. \Go{ref-11}{[11] Whittaker and Watson}, p.~83; \Go{ref-6}{[6] Harkness and Morley}, p.~106}
\TermRow{28}{point essentiel; singularité essentielle}{essential singular point, essential singularity}{FL84b-405}{3, p.~405. \Go{ref-3}{[3] Forsyth}, p.~36; \Go{ref-11}{[11] Whittaker and Watson}, p.~138}
\TermRow{29}{pôle}{pole}{FL84b-405}{3, p.~405. \Go{ref-11}{[11] Whittaker and Watson}, p.~138; \Go{ref-6}{[6] Harkness and Morley}, p.~23}
\TermRow{30}{développement; développer; développable}{expansion, to expand}{FL84a-237}{2, p.~237. \Go{ref-11}{[11] Whittaker and Watson}, p.~37; \Go{ref-6}{[6] Harkness and Morley}, p.~98}
\TermRow{31}{série convergente; convergente}{convergent series, convergent}{FL84b-405}{3, p.~405. \Go{ref-11}{[11] Whittaker and Watson}, p.~18; \Go{ref-6}{[6] Harkness and Morley}, p.~62}
\TermRow{32}{domaine}{domain}{FL83-47}{1, p.~47}
\TermRow{33}{module}{modulus}{FL84b-408}{3, p.~408. \Go{ref-11}{[11] Whittaker and Watson}, p.~26. Of an elliptic function.}
\TermRow{34}{limite supérieure; limite inférieure; limite}{upper bound, lower bound, bound}{FL84a-187}{2, p.~187}
\Subhead{Words of general use}
\TermRow{35}{nombre entier; nombres entiers; entier; entiers}{integer}{FL83-56}{1, p.~56. \Go{ref-10}{[10] Reid}, p.~13; \Go{ref-8}{[8] Mathews}, p.~13}
\TermRow{36}{quantité}{quantity}{FL83-56}{1, p.~56}
\TermRow{37}{condition nécessaire et suffisante; il faut et il suffit}{necessary and sufficient condition}{FL84a-185}{2, p.~185}
\TermRow{38}{théorème; lemme; proposition}{theorem, lemma, proposition}{FL83-67}{1, p.~67}
\TermRow{39}{démonstration; démontrer}{proof, to prove}{FL83-52}{1, p.~52}
\TermRow{40}{premier membre; second membre; premiers membres}{left-hand side, right-hand side}{FL83-48}{1, p.~48}
\TermRow{41}{valeur}{value}{FL83-49}{1, p.~49}
\TermRow{42}{racine}{root}{FL83-48}{1, p.~48}
\TermRow{43}{dérivée}{derivative}{FL83-62}{1, p.~62. \Go{ref-11}{[11] Whittaker and Watson}, p.~439; \Go{ref-6}{[6] Harkness and Morley}, p.~13}
\TermRow{44}{suite}{sequence}{FL83-50}{1, p.~50}
\TermRow{45}{ensemble}{set; whole}{FL83-53}{1, p.~53}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in these papers or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. By \emph{distinct} integrals he means linearly independent ones. A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{The equation and its period}
\KSym{FL83-47}{1, p.~47}{\(P(y)=0\)}{The linear differential equation of order \(m\), with the coefficients \(p_1,\ldots,p_m\). In the second paper the coefficients are doubly periodic.}
\KSym{FL83-47}{1, p.~47}{\(\omega,\quad \omega'\)}{The period of the coefficients; in the second paper (\Go{en-f-FL84a-182}{2, p.~182}) the two periods.}
\KSym{FL83-48}{1, p.~48}{\(\varepsilon\)}{The multiplier of a periodic function of the second kind: the constant by which the function is multiplied when \(x\) is replaced by \(x+\omega\). In the second paper \(\varepsilon'\) belongs to \(\omega'\).}
\KSym{FL83-50}{1, p.~50}{\(\Delta=0\)}{The fundamental equation for the period \(\omega\). Its roots are the multipliers. Today it is called the characteristic equation, and \(\Delta\) is the determinant of the monodromy matrix less \(\varepsilon\).}
\KSym{FL83-48}{1, p.~48}{\(\lambda_i\)}{The order from which on the minors of \(\Delta\) are no longer all zero for \(\varepsilon=\varepsilon_i\). By a minor of order \(k\) he means one that arises when \(k\) rows and \(k\) columns are struck out. \(\lambda_i\) is the number of independent periodic integrals of the second kind that belong to the root; its multiplicity is \(\mu_i\).}
\Subhead{The solutions}
\KSym{FL83-55}{1, p.~55}{\(S,\quad \Phi_1,\ldots,\Phi_n\)}{The fundamental system of solutions, and its groups: each group belongs to one root of the fundamental equation.}
\KSym{FL83-68}{1, p.~68}{\(\mathcal{P}(x)\)}{A polynomial in \(x\) whose coefficients are periodic functions of the second kind with the same multiplier. \(\mathcal{P}'(x)\) is the same for the period \(\omega'\) (\Go{en-f-FL84a-183}{2, p.~183}).}
\KSym{FL83-78}{1, p.~78}{\(l^{(i)}\)}{The exponent of the highest power of \(\varepsilon_1-\varepsilon\) by which all minors of the order \(i\) can be divided. Weierstrass's elementary divisors are formed from these numbers.}
\KSym{FL83-85}{1, p.~85}{\(\theta(x),\quad r\)}{A periodic function of the first kind, and the exponent of \(e^{rx}\theta(x)\), so that \(\varepsilon=e^{r\omega}\). Today \(r\) is called the characteristic exponent.}
\KSym{FL84a-183}{2, p.~183}{\textnormal{s.\,p.\,d.\,s.\,e., d.\,p.\,d.\,s.\,e.}}{Simply periodic, doubly periodic of the second kind. The letters are those of the French words \emph{simplement} (\emph{doublement}) \emph{p\'eriodique de seconde esp\`ece}; with p.\,e.\ they mean the first kind.}
\KSym{FL84a-184}{2, p.~184}{\(S_1(x),\ldots,S_\nu(x)\)}{The independent integrals that are periodic of the second kind for the period \(\omega\); with an accent (\Go{en-f-FL84a-186}{2, p.~186}) those for \(\omega'\).}
\KSym{FL84a-182}{2, p.~182}{\(Z(x)\)}{The logarithmic derivative of a theta function. It grows by constants when a period is added to \(x\).}
\KSym{FL84a-208}{2, p.~208}{\(u(x),\quad u'(x)\)}{Two functions made from \(Z(x)\) and \(x\), with \(x+u+u'=0\): \(u\) has the period \(\omega\) and falls by \(\omega'\) when \(\omega'\) is added to \(x\), and \(u'\) the other way round.}
\KSym{FL84a-224}{2, p.~224}{\(\mathcal{R}(x,u,u')\)}{A solution written as a polynomial in \(u\) and \(u'\), with doubly periodic functions of the second kind as coefficients.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood nine that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\MisW{1}{or-f-FL83-48}{1, p.~48}{\emph{de seconde espèce}, de période \(\omega\), \Hl{lorque} l'on a}{\emph{de seconde espèce}, de période \(\omega\), \Hl{lorsque} l'on a}{}
\Mis{2}{or-f-FL83-49}{1, p.~49}{\(+\ldots+\Hl{A_{m2}'}u_m)f_2(x)\)}{\(+\ldots+\Hl{A_{m2}}u_m)f_2(x)\)}{the constants \(A\) of this page have no accent; so in the equations below}
\Mis{3}{or-f-FL83-51}{1, p.~51}{des \(m^{2}\) \Hl{constantes,} \(L\) n'étant}{des \(m^{2}\) \Hl{constantes} \(L\) n'étant}{it is the determinant \(\Delta_2\) of the constants \(L\) that is not zero}
\Mis{4}{or-f-FL83-51}{1, p.~51}{On a \Hl{donc}}{On a \Hl{donc\(\Delta_2\Delta=\Delta_2\Delta_1\),}}{a formula was left out between p.~\Go{en-f-FL83-51}{51} and p.~\Go{en-f-FL83-52}{52}, which goes on "et, comme \(\Delta_2\) n'est pas nul"}
\Mis{5}{or-f-FL83-52}{1, p.~52}{\(\Hl{\varepsilon_2^{m}}\)}{\(\Hl{\varepsilon_m^{2}}\)}{the third row holds the squares of the roots}
\Mis{6}{or-f-FL83-56}{1, p.~56}{\(\displaystyle \frac{\varepsilon_{32}}{\varepsilon}F_2(x)+F_3(x)\Hl{\Big]}\}\)}{\(\displaystyle \frac{\varepsilon_{32}}{\varepsilon}F_2(x)+F_3(x)\}\)}{no bracket was opened that this one could close}
\Mis{7}{or-f-FL83-57}{1, p.~57}{\(\displaystyle \frac{F_3(x)}{F_1(x)}+\frac{\Hl{\varepsilon_{31}}}{\varepsilon}[\frac{\varepsilon_{21}}{\omega\varepsilon}\)}{\(\displaystyle \frac{F_3(x)}{F_1(x)}+\frac{\Hl{\varepsilon_{32}}}{\varepsilon}[\frac{\varepsilon_{21}}{\omega\varepsilon}\)}{from the formula before; the next formula has \(\varepsilon_{32}\)}
\Mis{8}{or-f-FL83-64}{1, p.~64}{\(\displaystyle \frac{\varepsilon_m}{\Hl{\varepsilon_3}}\)}{\(\displaystyle \frac{\varepsilon_m}{\Hl{\varepsilon_2}}\)}{all roots are divided by \(\varepsilon_2\) in this step}
\Mis{9}{or-f-FL83-67}{1, p.~67}{de seconde \Hl{espèces}, de période}{de seconde \Hl{espèce}, de période}{}
\Mis{10}{or-f-FL83-71}{1, p.~71}{\(+(x+k\omega)^{2}+\ldots+(x+k\omega\)}{\(+(x+k\omega)^{2}\Hl{\psi_3(x)}+\ldots+(x+k\omega\)}{from the formula for \(F(x)\) on p.~\Go{en-f-FL83-70}{70}}
\Mis{11}{or-f-FL83-72}{1, p.~72}{\(\displaystyle \frac{k^{i-1}\omega^{i-1}}{1.2\ldots(i-1)}\frac{\partial^{i-1}\Hl{F}}{\partial x^{i-1}}]\)}{\(\displaystyle \frac{k^{i-1}\omega^{i-1}}{1.2\ldots(i-1)}\frac{\partial^{i-1}\Hl{F_i}}{\partial x^{i-1}}]\)}{so in the other terms and in the same sum below}
\Mis{12}{or-f-FL83-77}{1, p.~77}{\(\lambda+\lambda'+\Hl{\lambda'''}=\mu_1\)}{\(\lambda+\lambda'+\Hl{\lambda''}=\mu_1\)}{\(\lambda''\) has just been introduced; so on p.~\Go{en-f-FL83-78}{78}}
\Mis{13}{or-f-FL83-79}{1, p.~79}{\(\Hl{l^{(i)}}\)}{\(\Hl{(\varepsilon_1-\varepsilon)^{l^{(i)}}}\)}{\(l^{(i)}\) is the exponent of the product, \(w^{(i)}+\ldots+w^{(\lambda-1)}=l^{(i)}\)}
\Mis{14}{or-f-FL83-79}{1, p.~79}{\((\varepsilon_1-\varepsilon)^{\Hl{w^{1}}}\)}{\((\varepsilon_1-\varepsilon)^{\Hl{w'}}\)}{so in the same sequence higher on the page}
\Mis{15}{or-f-FL83-83}{1, p.~83}{l'équation \Hl{fondamentales} a de}{l'équation \Hl{fondamentale} a de}{}
\Mis{16}{or-f-FL83-83}{1, p.~83}{intégrales \Hl{distinctesqui} sont}{intégrales \Hl{distinctes qui} sont}{}
\Mis{17}{or-f-FL83-83}{1, p.~83}{Soient \(\varepsilon_1\), \Hl{\(\varepsilon\)}, \(\ldots\), \(\varepsilon_n\) les}{Soient \(\varepsilon_1\), \Hl{\(\varepsilon_2\)}, \(\ldots\), \(\varepsilon_n\) les}{the list of the \(n\) roots}
\Mis{18}{or-f-FL83-83}{1, p.~83}{\(\Hl{\varepsilon_1}=\varepsilon_i\)}{\(\Hl{\varepsilon}=\varepsilon_i\)}{the unknown \(\varepsilon\) takes the value of the root \(\varepsilon_i\); so on p.~\Go{en-f-FL83-48}{48}}
\MisW{19}{or-f-FL84a-185}{2, p.~185}{groupes et en \Hl{sous groupes}, et qui sera}{groupes et en \Hl{sous-groupes}, et qui sera}{so everywhere else}
\Mis{20}{or-f-FL84a-195}{2, p.~195}{\(\varepsilon_i s_i(x)=\Hl{\sigma_i}(x+\omega)+\sigma_2\)}{\(\varepsilon_i s_i(x)=\Hl{\sigma_1}(x+\omega)+\sigma_2\)}{the first of the \(n'\) terms \(\sigma_1,\sigma_2,\ldots,\sigma_{n'}\)}
\Mis{21}{or-f-FL84a-196}{2, p.~196}{\Hl{\(S_1''(x)\), \(\ldots\), \(S_{\nu'}''(x)\)}, autant}{\Hl{\(S_1'(x)\), \(\ldots\), \(S_{\nu'}'(x)\)}, autant}{the second family is \(S'\) with one prime everywhere else on the page}
\Mis{22}{or-f-FL84a-200}{2, p.~200}{\Hl{1}}{\Hl{3}}{the note meant is the third at the foot of the page, marked (3)}
\Mis{23}{or-f-FL84a-201}{2, p.~201}{\(=L_{22}\Hl{\varphi_2}(x)\)}{\(=L_{22}\Hl{\varphi_{22}}(x)\)}{the coefficient of \(x\) in \(F_2(x)\), from (1) and (2)}
\Mis{24}{or-f-FL84a-202}{2, p.~202}{sont distincts, \Hl{puis} \(n'\) est égal}{sont distincts, \Hl{puisque} \(n'\) est égal}{the reason: \(n'=n\) (p.~\Go{en-f-FL84a-199}{199}), so the \(n\) roots \(\varepsilon'\) are distinct}
\Mis{25}{or-f-FL84a-202}{2, p.~202}{\(\varphi_{32}'(x)+\Hl{\ldots+}x^2\varphi_{33}'(x)\)}{\(\varphi_{32}'(x)+x^2\varphi_{33}'(x)\)}{no term stands between those in \(x\) and \(x^2\); so in (4), p.~\Go{en-f-FL84a-203}{203}}
\Mis{26}{or-f-FL84a-203}{2, p.~203}{\(\varphi_{32}'(x)+x^2\varphi_{33}'(x\Hl{)_3}\)}{\(\varphi_{32}'(x)+x^2\varphi_{33}'(x\Hl{),}\)}{a small 3 was set in place of the comma}
\Mis{27}{or-f-FL84a-204}{2, p.~204}{\(\Delta\Hl{-}0\)}{\(\Delta\Hl{=}0\)}{}
\Mis{28}{or-f-FL84a-205}{2, p.~205}{\(T_1', T_2', \ldots, T_{m-\Hl{\nu}}'\)}{\(T_1', T_2', \ldots, T_{m-\Hl{\nu'}}'\)}{this system has \(\nu'\) functions \(S'\) and \(m\) in all; so in (4)}
\Mis{29}{or-f-FL84a-205}{2, p.~205}{\(\Hl{T', T'}, \ldots, T_{m-\nu'}'\)}{\(\Hl{T_1', T_2'}, \ldots, T_{m-\nu'}'\)}{the indices are missing; so in (2)}
\Mis{30}{or-f-FL84a-206}{2, p.~206}{\(D_N\), \Hl{\(S_{N+1}'\), \(S_{N+2}'\)}, \(\ldots\), \(S_\nu\),}{\(D_N\), \Hl{\(S_{N+1}\), \(S_{N+2}\)}, \(\ldots\), \(S_\nu\),}{the elements of the system (3), p.~\Go{en-f-FL84a-205}{205}, have no prime here}
\Mis{31}{or-f-FL84a-208}{2, p.~208}{\(\text{avec } \Hl{C'}\neq 0\)}{\(\text{avec } \Hl{C}\neq 0\)}{the constant of this case is \(C\); so on p.~\Go{en-f-FL84a-231}{231}, 3°}
\Mis{32}{or-f-FL84a-208}{2, p.~208}{\(u'(x+\Hl{\omega})\)}{\(u'(x+\Hl{\omega'})\)}{\(u'\) has the period \(\omega'\); the line above gives \(u'(x+\omega)=u'(x)-\omega\)}
\Mis{33}{or-f-FL84a-211}{2, p.~211}{\(\displaystyle \frac{\varphi_{i-2}(x+\omega')}{\varphi_i(x+\omega')}\Hl{-}\frac{\varphi_{i-2}(x)}{\varphi_i(x)}\)}{\(\displaystyle \frac{\varphi_{i-2}(x+\omega')}{\varphi_i(x+\omega')}\Hl{=}\frac{\varphi_{i-2}(x)}{\varphi_i(x)}\)}{so in the formula before it}
\Mis{34}{or-f-FL84a-212}{2, p.~212}{\(\displaystyle -\frac{i-k+1}{\Hl{2}}\varepsilon'\omega'[\varpi_{k-1,0}\)}{\(\displaystyle -\frac{i-k+1}{\Hl{1}}\varepsilon'\omega'[\varpi_{k-1,0}\)}{so on p.~\Go{en-f-FL84a-210}{210}, and needed for the reduction that follows}
\Mis{35}{or-f-FL84a-213}{2, p.~213}{fonctions \Hl{\(\varpi(x\)} sont uniformes,}{fonctions \Hl{\(\varpi(x)\)} sont uniformes,}{the bracket is missing}
\Mis{36}{or-f-FL84a-214}{2, p.~214}{\(\ldots+(-1)^{i}\varpi_{00}u'^{i}(x)\)}{\(\ldots+(-1)^{i}\varpi_{00}\Hl{(x)}u'^{i}(x)\)}{the argument is missing}
\Mis{37}{or-f-FL84a-215}{2, p.~215}{\(+\ldots+\varpi_{i'}'(x)u^{\Hl{i}}(x)\)}{\(+\ldots+\varpi_{i'}'(x)u^{\Hl{i'}}(x)\)}{\(\mathcal{P}'(x)\) has the degree \(i'\)}
\Mis{38}{or-f-FL84a-216}{2, p.~216}{\(\displaystyle (\varepsilon\omega)^{\frac{i(i+\Hl{i})}{2}}.1^{i}.2^{i-1}\)}{\(\displaystyle (\varepsilon\omega)^{\frac{i(i+\Hl{1})}{2}}.1^{i}.2^{i-1}\)}{so in the lines before}
\Mis{39}{or-f-FL84a-218}{2, p.~218}{\(\Hl{P}(x)\)}{\(\Hl{\mathcal{P}}(x)\)}{\(P\) is the differential expression; the form is \(\mathcal{P}(x)\)}
\Mis{40}{or-f-FL84a-220}{2, p.~220}{\(x^{i-k}\Hl{R^{i'+k}}(x)\)}{\(x^{i-k}\Hl{u^{i'+k}}(x)\)}{the term in \(x^{i-k}u^{i'+k}(x)\), p.~\Go{en-f-FL84a-219}{219}}
\Mis{41}{or-f-FL84a-232}{2, p.~232}{\(\displaystyle \frac{\varepsilon_m'}{\Hl{\varepsilon_1}}\)}{\(\displaystyle \frac{\varepsilon_m'}{\Hl{\varepsilon_1'}}\)}{so in the other quotients of this list}
\Mis{42}{or-f-FL84a-233}{2, p.~233}{valeur \Hl{admisible}, puisque \(\varepsilon\)}{valeur \Hl{admissible}, puisque \(\varepsilon\)}{}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{Floquet theory}
\KSym{FL83-48}{1, p.~48}{The theorem of 1883}{It is now called Floquet's theorem, and the theory that grew from it Floquet theory. Floquet had announced it in the \emph{Comptes rendus} of 29~November 1880 (vol.~91, 880--882); the memoir gives the full proof. The solutions of the second kind are now called Floquet solutions, and their multipliers Floquet multipliers. In the language of today: if the coefficients have the period \(\omega\), adding \(\omega\) to \(x\) multiplies the matrix of a fundamental system by a constant matrix, and the solutions are \(e^{rx}\) times polynomials in \(x\) with periodic coefficients. Floquet works with functions of a complex variable and assumes that all solutions are one-valued; for a real variable and continuous coefficients the same reasoning needs no such assumption. His groups and subgroups (\Go{en-f-FL83-76}{1, p.~76}) are the blocks of C.~Jordan's normal form, which he takes from papers by Jordan and M.~Hamburger.}
\KSym{FL83-47}{1, p.~47}{What came after}{G.~W.~Hill had met such an equation in the motion of the Moon in 1877 (printed again in \href{https://doi.org/10.1007/bf02417081}{\emph{Acta Math.} 8 (1886), 1--36}). Astronomers took up Floquet's memoir at once: H.~Poincar\'e used it in August 1883 in a letter to A.~Lindstedt, and in 1892 he called its results well known. A.~M.~Lyapunov founded the theory of the stability of periodic motions on the multipliers in 1892 (in French in \href{https://doi.org/10.5802/afst.246}{\emph{Ann.\ Fac.\ Sci.\ Toulouse} 9 (1907), 203--474}). F.~Bloch found solutions of the same form for an electron in a crystal, where the potential has periods in three directions (\href{https://doi.org/10.1007/bf01339455}{\emph{Z.~Physik} 52 (1929), 555--600}); physicists call this Bloch's theorem.}
\KSym{FL83-83}{1, p.~83}{The number of the solutions of the second kind}{A.~R.~Forsyth gives this number in his \emph{Theory of Differential Equations}~IV (1902, p.~417) with elementary divisors and calls his result more exact than Floquet's. He overlooked this page: Floquet proves the same exact number here.}
\Subhead{Doubly periodic coefficients}
\KSym{FL84a-182}{2, p.~182}{Picard's theorem}{\'E.~Picard had proved that an equation with doubly periodic coefficients and one-valued solutions has in general a fundamental system of doubly periodic functions of the second kind (\href{https://doi.org/10.1515/crll.1881.90.281}{\emph{J.~reine angew.\ Math.} 90 (1881), 281--302}). He had announced it in 1880, and G.~Mittag-Leffler proved it in the same year; Floquet names both (\Go{en-f-FL84a-188}{2, p.~188}). Floquet finds the form of the solutions in every case. The model is Lam\'e's equation, which Hermite had integrated.}
\Subhead{The addition of 1884}
\KSym{FL84b-406}{3, p.~406}{The memoir of 1879}{This is Floquet's thesis, \emph{Sur la th\'eorie des \'equations diff\'erentielles lin\'eaires}. A theorem of it said that a differential expression with isolated singular points can always be decomposed into factors of the first order whose coefficients are Laurent series. The addition says when this fails: when solutions have infinitely many zeros close to the singular point. The equation he gives as an example (\Go{en-f-FL84b-407}{3, p.~407}) has no such decomposition with real coefficients; with imaginary ones it has two, from the solutions \(e^{\pm\sqrt{-1}/x}\), which have no zeros.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{George Chrystal, \emph{Algebra: An Elementary Text-Book}, part~II, second edition (London: Adam and Charles Black, 1900; reprint of 1906).\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-20}{20}}
\GRef{2}{Thomas Craig, \emph{A Treatise on Linear Differential Equations}, vol.~I (New York: John Wiley \& Sons, 1889).\enspace\href{https://archive.org/details/treatiseonlinear00crairich}{\sffamily\footnotesize [Online]}}{\Go{g-5}{5}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-14}{14}, \Go{g-18}{18}, \Go{g-24}{24}}
\GRef{3}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-28}{28}}
\GRef{4}{A.~R.~Forsyth, \emph{Theory of Differential Equations}, part~III, vol.~IV, \emph{Ordinary Linear Equations} (Cambridge: University Press, 1902).\enspace\href{https://archive.org/details/bwb_KV-620-604}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-9}{9}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}}
\GRef{5}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.\enspace\href{https://archive.org/details/courseinmathemat03gouruoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-4}{4}}
\GRef{6}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-25}{25}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-43}{43}}
\GRef{7}{E.~L.~Ince, \emph{Ordinary Differential Equations} (London: Longmans, Green, 1926).\enspace\href{https://archive.org/details/in.ernet.dli.2015.476224}{\sffamily\footnotesize [Online]}}{\Go{g-16}{16}}
\GRef{8}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-35}{35}}
\GRef{9}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-20}{20}}
\GRef{10}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-35}{35}}
\GRef{11}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-2}{2}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-15}{15}, \Go{g-24}{24}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-33}{33}, \Go{g-43}{43}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds the two papers of 1883 and 1884 in which Gaston Floquet studied linear differential equations with periodic coefficients, and the short addition that followed them. In the first he finds the form that the solutions have when all coefficients have one period; what is now called Floquet theory began here. The second treats coefficients with two periods.\par
\Subhead{The author}
\noindent Floquet was born in \'Epinal on 15~December 1847. He studied at the \'Ecole Normale Sup\'erieure in Paris, taught at lyc\'ees, and came to the Faculty of Science in Nancy. He took his doctorate in 1879 with a thesis on linear differential equations, got a chair in Nancy in 1880 and stayed there for the rest of his career. He died there on 7~October 1920.\par
\Subhead{Earlier translations}
\noindent We have found no translation of these papers into English or any other language. The fullest account in English is in A.~R.~Forsyth's \href{https://archive.org/details/bwb_KV-620-604}{\emph{Theory of Differential Equations}}~IV (1902), chapter~IX, which retells the main results of both memoirs, the second with Weierstrass's zeta function in place of theta functions. T.~Craig's \href{https://archive.org/details/treatiseonlinear00crairich}{\emph{Treatise on Linear Differential Equations}} (1889) treats the same subjects after Jordan, Hamburger and Picard and refers the reader to Floquet. We have compared our English and our notes with both; the word ``indicial function'' in the addition of 1884 comes from them, and Forsyth's formulas support one of our corrections (\Go{en-f-FL84a-182}{2, p.~182}). On Floquet's life and work see L.~Rollet and P.~Nabonnand, \href{https://doi.org/10.4000/11qwy}{\emph{Cahiers Fran\c{c}ois Vi\`ete}} III-16 (2024), 239--267. We searched on 29~December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, Scribd and zbMATH, and on the web by the titles in both languages.\par
\Subhead{Reading the text}
\noindent The papers are numbered in the order of their dates. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same paper in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent When Floquet refers to a formula or a section of the same paper, the reference is a link.\par
\Subhead{The original text}
\noindent The text follows the first printings in the \emph{Annales scientifiques de l'\'Ecole Normale Sup\'erieure}. Not included are Floquet's thesis of 1879, to which the addition belongs, the notes in the \emph{Comptes rendus} of 1880, 1881 and 1884 that announce the results, and the memoir of 1887 on equations with a right-hand side.\par
\noindent The text is an AI transcription of 104 printed pages. Two AI models read each page independently of each other. On 82 pages the two readings were the same, apart from different ways of writing the same print; the 29 differences on the other 22 were decided on the photographs. At the end four runs of Claude Opus 5.6 at effort high read 48~pages of this volume and of five others, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them, and besides one difference from the print, in the spacing of a word. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 42 in all.
\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), can be mistaken for each other by both readers at once, and no special comparison of them was made. The misprints in the list are those that came to light; nobody went through all proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Floquet, who goes evenly from one step to the next and tells the reader at each turn what has been shown. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, twelve words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language. The \Go{glossary}{glossary} names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29~December 2026. Claude Opus 5.6 at effort low, in three runs, made the first reading, Claude Sonnet 5.6 at effort low, in three runs, the second. Claude Opus 5.6 at effort medium decided the differences, in two runs. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort medium, in three runs, read the English beside the original; besides the words changed on purpose these readers had twelve suggestions, of which ten were taken in. Claude Opus 5.6 at effort high tested the notes on misprints in three runs. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary, wrote the guide to the notation and the notes, looked through the results of the others and set the reader.\par\smallskip
\noindent The photographs come from \href{http://www.numdam.org}{Numdam}. The text was newly transcribed and typeset from them. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/floquet-papers}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}